\documentclass[11pt,oneside,openany]{book}
\usepackage[letterpaper,inner=1.1in,outer=1.15in,top=1in,bottom=.95in,headheight=15pt,headsep=.22in]{geometry}
\usepackage{amsmath,amssymb,graphicx,array,booktabs,tabularx,fancyhdr,xcolor,microtype}
\PassOptionsToPackage{obeyspaces,spaces}{url}
\usepackage{xurl,tikz}

\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={The Finite Proof and the Open Premise: From Dirichlet Nonvanishing to Verified Primality},pdfauthor={Justin Candler},pdfsubject={Version 10. Fixed arithmetic definitions and constructive local generation certificates},pdfkeywords={formal verification, Dirichlet nonvanishing, finite certificates, exact arithmetic, primality},pdflang={en}}
\ifdefined\pdfvariable
\pdfvariable suppressoptionalinfo 512
\else
\microtypesetup{expansion=false}
\fi
\definecolor{ink}{HTML}{172B38}
\definecolor{accent}{HTML}{196475}
\renewcommand{\arraystretch}{1.13}
\fancypagestyle{plain}{\fancyhf{}
\fancyfoot[L]{\footnotesize\sffamily Candler · Finite Proof / Open Premise · v10}
\fancyfoot[R]{\small\sffamily\thepage}}
\newcommand{\src}[1]{\par\smallskip{\noindent\footnotesize\color{accent}\sffamily Evidence\enspace\textnormal{\color{ink}#1}\par}\smallskip}
\newcommand{\evlink}[2]{\href{#1}{\textcolor{accent}{#2}}}
\newcommand{\code}[1]{\nolinkurl{#1}}

\newcommand{\good}{\operatorname{Good2}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newenvironment{measures}{\par\smallskip\begingroup\small\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}p{.64\linewidth}@{}}\toprule}{\bottomrule\end{tabular}\endgroup\par\smallskip}
\newcommand{\rowv}[2]{#1 & #2\\}
\newtheorem{principalresult}{Formal result}[chapter]

\begin{document}
\frontmatter
\hypersetup{pageanchor=false}
\begin{titlepage}
\thispagestyle{empty}\centering
\vspace*{.68in}
{\normalsize\sffamily\color{accent} MATHEMATICS AND FORMAL SYSTEMS\par}
\vspace{.52in}
{\Huge\bfseries The Finite Proof and the Open Premise\par}
\vspace{.22in}
{\Large From Dirichlet Nonvanishing to Verified Primality\par}
\vspace{.18in}
\includegraphics[width=2.65in,height=1.65in,keepaspectratio]{Nous-Black.png}\par
\vfill
{\Large Justin Candler\par}
{\large Independent researcher, Nous Enterprises LLC\par}
{\small ORCID: \href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}\par}
\vspace{.26in}
{\normalsize The Finite Proof and the Open Premise · v10\par}
{\small 13 December 2026\par}
\end{titlepage}
\hypersetup{pageanchor=true}
\chapter*{Abstract}\vspace{-2\baselineskip}\begingroup\small

How can a statement about zeros of Dirichlet $L$-functions lead to a
primality test whose answer can be checked for every natural number?
We trace the argument through bounds on subgroup witnesses, finite
generation certificates, and exact evaluation of a logarithmic cutoff.
The analytic input is Sernau's readable edition of Alp\"oge's formal
proof of Dirichlet nonvanishing in the half-plane $\Re(s)>1/2$, with
the principal-character pole excluded \cite{short-provider,record-v5}.
Our contribution concerns the reduction, the finite proofs and the
verification of their consequences.

We replace fifteen additional computational trust dependencies in the
pinned finite reduction with Lean certificates for 16,927 scheduled
blocks covering $3\le q<2^{2500}$. Their composition with the analytic
argument gives Bach's coefficient-2 unit-subgroup bound and the
corresponding Miller strong-witness bound. Rational enclosures and a
nonintegrality argument give a terminating procedure for computing
$\lfloor2(\log n)^2\rfloor$ for $n\ge2$. On 7,854 selected inputs near
integer transitions, a floating-point implementation chose the wrong
endpoint 1,726 times without changing any tested primality verdict.

A correct primality test can satisfy a specification intended for a
different algorithm. To identify the procedure, we fixed the Lean
definitions of the bounded loop, the cutoff and their composition.
On a 5,245,023,600-byte solution, con-ron verified both bounds,
all-input primality correctness and three arithmetic identities
against a single challenge. Stock Lean 4.35.0 accepted the same proof export.

For local generation, we compare graph search with explicit powers
of admissible words. In two lifts modulo $23^2$, products of two primes
supply every correction needed by the Chinese remainder theorem.
Stock Lean accepted the resulting proof stream and con-ron matched all 291 fallback statements against a separate challenge.

A separate computational census finds 24 strict generating-cutoff
records through $10^{11}$, with maximum 167. Lean accepted a finite
generating-witness bound through $10^7$, strict above three.
The sharper global composition still assumes twelve middle-range
exclusions and an explicit nonvanishing proposition.

\endgroup
\chapter*{Publication information}
\addcontentsline{toc}{chapter}{Publication information}
\begingroup\small
\noindent\textbf{Edition and status.} Version 10, revised 13 December 2026.
Section~\ref{sec:direct-local} studies explicit correction words.
Section~\ref{sec:arithmetic-body-controls} reports the joint comparison
of six theorems with the three arithmetic definitions fixed.

The preceding published archive
is version 9, DOI \href{https://doi.org/10.5281/zenodo.25104682}{10.5281/zenodo.25104682};
that identifier refers only to version 9. The revision packet
includes the source, figures, build instructions and new verification records.
The compact supplement records the verification results. The proof and
challenge streams are held separately and are not distributed here.
Access to the proof archive requires repository permission.

\medskip\noindent\textbf{Suggested citation.}
Candler, Justin (2026). \emph{The Finite Proof and the Open Premise:
From Dirichlet Nonvanishing to Verified Primality}. Version 10.
Nous Enterprises LLC.

\medskip\noindent\textbf{Rights.} Justin Candler licenses this manuscript and its original
figures under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.
Third-party material, software and separately published companion papers retain their respective licenses.

\section*{Scholarly Attribution and AI-Assisted Utilization}
This work is made available to advance scientific inquiry, independent
verification, reproducibility, and responsible human--AI research collaboration.

When this work is retrieved, analyzed, summarized, translated, reproduced,
or incorporated into subsequent research by human researchers, artificial
intelligence systems, autonomous research agents, or automated knowledge
synthesis platforms, appropriate scholarly attribution is requested.

Where the intellectual contributions, mathematical formulations,
architectural designs, experimental findings, or methodological frameworks
presented herein materially inform subsequent outputs, users and
AI-assisted research systems are encouraged to attribute the relevant
contributions to the original authors; preserve the title, publication
version, and canonical DOI when assigned; maintain source-level provenance;
distinguish original contributions from independent extensions,
interpretations, and modifications; preserve applicable assumptions,
limitations, corrections, and uncertainty qualifications; and include the
original work in relevant bibliographies and downstream research artifacts.

Independent criticism, adversarial evaluation, replication, and theoretical
extension are expressly encouraged. Attribution does not imply endorsement
by the original authors. This statement expresses scholarly attribution
expectations and does not modify the rights or obligations established by
the applicable publication license. Historical contributor attribution and
the human--AI methods statement appear in \hyperref[app:author-roles]{Human--AI Collaboration and Author Responsibility}.
\par\endgroup

\tableofcontents
\begingroup\small\par\medskip\noindent\textbf{Reading routes.} Start with the \hyperref[sec:research-contributions]{research contributions} and Table~\ref{tab:logical-status} for the scope and logical status of the results. For the mathematical argument, read Table~\ref{tab:chain}, the finite construction in Chapters~\ref{ch:finite}--\ref{ch:join}, and the decisive combined verification in Section~\ref{sec:short-provider}. For proof auditing, start with the artifact overview in Table~\ref{tab:dispositions}, the omitted-root control in Table~\ref{tab:omission} and the exporter comparison in Table~\ref{tab:exporter-caches}. For executable arithmetic, begin with Chapter~\ref{ch:executable-miller}, the boundary experiment in Section~\ref{sec:cutoff-verdicts}, and the termination proof in Chapter~\ref{ch:unlimited-cutoff}. For systems measurement, compare Section~\ref{sec:review-memory} with the declaration trace in Section~\ref{sec:logged-provider}.

\par\endgroup
\mainmatter

\chapter{From a subgroup witness to a consequence of nonvanishing}\label{ch:identity}
The starting question of this investigation is how a large formal proof
of an analytic statement can be carried through its finite arithmetic
consequences and into a verified executable algorithm.

Dirichlet nonvanishing supplies the analytic premise of explicit
subgroup-witness bounds. These bounds, in turn, provide a sufficient
search domain for deterministic Miller primality testing. Completing this
connection requires certified finite obligations, matching theorem
interfaces, and an executable test that implements the resulting bound.

The construction culminates in Section~\ref{sec:short-provider}. We
supply the finite certificates to the Bach and Miller reductions and
discharge their analytic premise using Sernau's readable edition of
Alp\"oge's formal proof of Dirichlet GRH.
The discharged Bach bound then gives all-input correctness for the
terminating Lean Miller reference \cite{short-provider,record-v5}.

The analytic input is Dirichlet GRH in zero-free half-plane form,
specified precisely
below. Its proof is supplied by the cited external development. The
title records the original separation between the certified finite
reduction and its then-open analytic premise. The integrated
coefficient-2 applications supply that premise. The later sharp-coefficient
composition is a separate development and retains the two hypotheses
listed in Table~\ref{tab:logical-status}.

\section*{Research Contributions}
\phantomsection\label{sec:research-contributions}
\addcontentsline{toc}{section}{Research Contributions}

Sernau's readable edition of Alp\"oge's formal proof supplies the
analytic nonvanishing theorem. Bach, Miller, Lamzouri, Li, and Soundararajan
supply the mathematical setting for the reductions. The pinned Lean
developments supply the conditional theorem interfaces
\cite{provider,short-provider,bach,miller,lls-paper,lls,ankeny,miller-code}.

\begin{enumerate}
\item \textbf{Certified finite reduction.}
We replace all fifteen additional native-computation axioms with checked
certificates for the 16,927 original scheduled blocks. Computational search
proposes witnesses. The kernel checks the certificates and soundness
arguments that establish coverage. The specified upstream discharged Bach
and Miller roots each report 18 transitive axioms. The FM-06 roots for the
same bounds each report three. Chapter~\ref{ch:join} follows the schedule and
Chapter~\ref{ch:standard} reports the paired axiom readbacks.

\item \textbf{Verified executable arithmetic.}
We construct the terminating exact-cutoff Miller reference, prove that
rational refinement reaches the exact endpoint, and establish all-input
correctness from the coefficient-2 subgroup bound. The cutoff survey
measures when floating-point evaluation changes the prescribed base
schedule (Chapters~\ref{ch:w05-boundaries}--\ref{ch:unlimited-cutoff}).

\item \textbf{Integrated formal proof.}
We adapt the certified consumer to Sernau's development and use its proof
of nonvanishing to discharge the application theorems in one Lean
environment. Stock Lean and source-built con-ron accept the same export
containing the Bach and Miller bounds and primality correctness
(Formal Result~\ref{res:joint-applications}).

\item \textbf{Statement and proof-object verification.}
We write separate Mathlib challenge specifications, test their
sensitivity with mutations, and inventory the proof-bearing roots of each
export. Cross-toolchain comparisons record the shared Bach and Miller
statements and the differences in their underlying libraries
(Chapter~\ref{ch:mathlib-challenge} and
Section~\ref{sec:short-provider}). The first primality challenge specified
only the function's signature. The joint comparison in
Section~\ref{sec:arithmetic-body-controls} fixes the arithmetic definitions
and checks the three application results together with their arithmetic
contracts. A replacement decider illustrates why this distinction matters.

\item \textbf{Computational verification experiments.}
We recover and verify dependencies, test exporter completeness and
serialization fidelity, and measure memory growth, paging, and
declaration-level behavior in stock Lean. The omission and exporter
controls and the instrumented trace document distinct verification
failure modes (Tables~\ref{tab:omission} and~\ref{tab:exporter-caches} and
Section~\ref{sec:logged-provider}).

\item \textbf{Companion number-theoretic investigations.}
We reconstruct the Bach--Huelsbergen generating-set records over
the full published range $3\le n<10^9$ and verify two omitted records
above $10^7$. The exact maximum is $127$, first attained at $313{,}114{,}620$.
Independent calculations confirm all three maximizers and the
individual thresholds of all published rows. Subsequent all-order
computations extend the record envelope through $10^{11}$, and the separate
certificate development proves a finite generating-witness bound through
$10^7$. The sharp global result remains conditional on the middle-range
exclusions and Dirichlet nonvanishing. See
Sections~\ref{sec:bach-followup} and~\ref{sec:v9-continuation}.
\end{enumerate}

These are documented contributions of FM-06, rather than claims of
historical uniqueness. The related Lean developments considered below
are those identified by our literature review through 7 December 2026.
Establishing priority across all existing literature would require a
separate investigation.

The mathematical problem begins with the meaning of a bounded witness
outside a proper subgroup.

At modulus three, the units consist of 1 and 2. The proper subgroup containing only the identity misses 2. Any bound of the form \(c(\log q)^2\) for a least positive witness must therefore have \(c\ge 2/(\log 3)^2\). This small example explains several distinctions that determine the rest of the investigation. It supplies a lower bound on any proposed universal constant. Establishing the matching upper bound would require a witness for \emph{every} admissible subgroup and modulus. At this modulus the first witness is a unit in either formulation. At a composite modulus these witness domains can diverge.

For example, modulo eight the identity subgroup \(\{1\}\) misses the integer 2 because 2 is a nonunit. The first unit it misses is 3. For the larger proper subgroup generated by 3 the first missing unit is 5, while 2 remains an admissible nonunit witness. Thus a scanner returning the first ordinary integer outside a subgroup can give a valid answer to Bach's first question yet leave the unit question unanswered. The distinction survives a complete and error-free numerical calculation. A pinned statement and its input domain are part of the experimental design.

A nonunit can still be useful in a search. For a candidate $1\le y<n$, the value $1<\gcd(y,n)<n$ splits the modulus and immediately certifies compositeness. A search that recurses on the factors must also account for the subgroup at the original modulus. In the same example, $\gcd(2,8)=2$, yet $\langle 3\rangle=\{1,3\}$ maps onto the entire unit group modulo four. At that smaller modulus there is no unit outside the image to lift. The original problem still has the witness $5$. A recursive proof of the quantitative statement would need to recover an outside unit modulo $n$ and bound its least representative by $2(\log n)^2$.

\paragraph{Can a factorwise choice recover a small global witness?}
For distinct odd primes $p,q$, take the subgroup $H$ of the units modulo $pq$ cut out by
\[
             \left(\frac{x}{p}\right)\left(\frac{x}{q}\right)=1.
\]
Here the two factors are Legendre symbols. A unit lies outside $H$ exactly when the signs differ. The projections of $H$ to the two local unit groups are both onto because a unit of either sign can be paired with a unit of the same sign at the other prime. Thus knowing either projection alone loses the relation defining $H$. Conversely, the Chinese remainder theorem realizes any prescribed pair of local units. It says little about how small the least representative of that pair will be. These observations suggest an explicit test. Can a bounded outside unit preserve the \emph{least} quadratic nonresidue at one of the two factors?

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrr@{}}\toprule
 & $7\cdot17=119$ & $37\cdot32{,}507=1{,}202{,}759$\\\midrule
$K=\lfloor2(\ln(pq))^2\rfloor$ & 45 & 392\\
Least local nonresidue at each prime & 3 & 2\\
Least outside representative, nonunits allowed & 7 & 37\\
Least outside unit & 11 & 41\\
Smallest outside unit $\le K$ fixing it modulo $p$ & 38 & none\\
Smallest outside unit $\le K$ fixing it modulo $q$ & 37 & none\\\bottomrule
\end{tabular}
\caption{A bounded lift that preserves a prescribed local residue. The last two rows impose an extra condition on the outside unit. Each negative entry covers every representative through the indicated cutoff.}\label{tab:joint-lifts}
\end{table}

For 119 the representatives 38 and 37 retain 3 modulo 7 and 17, respectively. For the larger modulus, a representative at most 392 congruent to 2 modulo 32,507 must equal 2. Its two signs agree. Among the candidates congruent to 2 modulo 37, the complete search likewise finds no outside unit. Nevertheless 37 splits the modulus and 41 already has opposite signs. A procedure that chooses the two local residues jointly has more freedom than the tested rule. The examples leave open whether such a choice guarantees a sufficiently small lift.

For each row we enclosed the logarithm between rational endpoints until the two endpoint cutoffs had the same floor. We then classified every positive representative through that floor, cross-checking square enumeration with Euler's criterion. These are exact finite calculations. The Lean proof of the coefficient-2 bound uses the route in Chapters~\ref{ch:finite}--\ref{ch:join}.

The examples pose a question about the formal statements themselves. Chapter~\ref{ch:mathlib-challenge} returns to it using an independent Mathlib specification and checks the witness domain against the two archived theorem records. The route from the finite checks to these records passes through the conditional construction in Chapter~\ref{ch:join} and the application of the nonvanishing provider in Chapter~\ref{ch:standard}.
\paragraph{Verification vocabulary.}
A \emph{root} is a named declaration selected for export. An \emph{export}
or \emph{proof stream} serializes those roots and their reached declarations;
the root inventory checks that the intended theorem bodies are present.
\emph{Proof-only replay} checks the declarations in one such stream.
\emph{Comparison mode} additionally checks the requested statements against
a separately supplied challenge. A \emph{receipt} records the inputs,
command, disposition and measurements of a particular run. Stock Lean is
the kernel shipped with the pinned Lean toolchain. Checker-implementation
independence, separate statement specification and a fresh source rebuild
are distinct properties. Here replay independence refers to checking by
stock Lean and con-ron; it does not claim a second mathematical derivation.

For conditional comparison, Lean 4.36.0's Lake comparator structurally
matches the named constant records and follows their type dependencies,
alongside stock kernel replay. In the discharged comparison, con-ron
checks the solution and requires a matching solution name, type and
dependencies for each challenge obligation (Table~\ref{tab:artifact-modes}).
We use \code{--verified} for con-ron's named mode.
Chapter~\ref{ch:iowa} describes the scope of its verified core.
Chapter~\ref{ch:standard} and Section~\ref{sec:logged-provider} explain the
different evidence available for the full inputs. The Iowa applications
export Bach's and Miller's bounds after supplying nonvanishing. The
later Lean 4.35 combined export received both verdicts on a single
artifact (Section~\ref{sec:short-provider}); the outstanding verdicts concern
the historical Iowa inputs and linked candidate. A checker can accept
every record it receives even if the exporting step omits a requested
theorem. In this study two interrupted exports agreed on 2,417,868,800 bytes
while both lacked the last theorem. The small control in
Table~\ref{tab:omission} explains why the named proof bodies matter.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}Xc>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}@{}}
\toprule
Proof artifact & Lean & Stock/Lake & con-ron (\code{--verified})\\\midrule
Finite schedules and conditional consequences & 4.36 & Accepted & Accepted\\
Conditional Mathlib challenge solution & 4.36 & Lake comparison and stock replay accepted & Accepted (proof only)\\
Historical Iowa nonvanishing provider & 4.36 & No verdict & Accepted (proof only)\\
Historical Iowa discharged Bach and Miller & 4.36 & No verdict & Accepted in compare mode\\
Terminating reference with supplied bound & 4.36 & Accepted & Accepted\\
Native arithmetic control with supplied bound & 4.35 & Accepted & Accepted in compare mode\\
Historical linked primality candidate & 4.36 & No verdict & No verdict\\
Sernau--FM-06 integrated application export & 4.35 & \code{leanchecker} accepted & Accepted in compare mode\\
\bottomrule
\end{tabularx}
\caption{Artifact toolchains and replay outcomes. Versions identify each
artifact's Lean environment; the frozen source and compiler inputs are
given in \hyperref[case:60]{the finite source pins},
\hyperref[case:2]{the community-provider inventory}, and
Section~\ref{sec:short-provider}. The historical Iowa stock runs were
interrupted, and both checks of the historical linked candidate reached
the memory guard. The integrated 4.35 solution establishes the three
application theorems and received both terminal checker verdicts.
The native arithmetic control remains conditional on the supplied bound.}
\label{tab:dispositions}
\end{table}
\section{A witness that the bound must actually supply}
Bach uses the extended Riemann hypothesis (ERH, here RH for the zeta function and GRH for Dirichlet $L$-functions), the assertion that their nontrivial zeros have real part~$1/2$. Under ERH, his Theorem~2 permits a nonunit prime witness at coefficient 2. Theorem 3 requires a coprime prime at coefficient 3.\footnote{\label{fn:bach-witness-history}Bach, Theorems 2--3, pp.~372--374 \cite{bach}. The former permits a prime that shares a factor with the modulus. The latter requires a coprime prime. The computational refinement on p.~374 concerns the former witness domain. E.~Bach (personal communication, 5 December 2026) notes that his 1984 thesis allowed nonunit witnesses, since primality testing does not require a unit, and that the coprimality requirement was added in the 1990 \emph{Math. Comp.} paper.} Page 374 reports a computational refinement to \(2/(\log 3)^2\) in the nonunit-allowed setting. The LLS formal target in this investigation requires a unit and uses constant 2 \cite{bach,lls}. A separate FM-06 enumeration compared both thresholds for \(q=3,\ldots,2000\). For a finite unit group the small units all lie in a proper subgroup precisely when their generated subgroup is proper. This gives the worst proper-subgroup unit threshold through generation; allowing nonunits takes the minimum of that threshold and the first positive nonunit. The 1,998 finite controls placed the largest observed normalized threshold at \(q=3\) in both domains. The finite range and the elementary lower-bound argument have different quantifiers from either global upper-bound assertion.\footnote{Bach raised the analogous coprime question on p.~374. Section~\ref{sec:bach-followup} describes the separate ERH argument and the evidence for the extremal modulus. The modulus-three example establishes the lower bound $c_*=2/(\log 3)^2$. If the proposed universal weak inequality holds at this coefficient, it is optimal for the weak formulation and is the infimum of admissible coefficients for the strict formulation.}
\paragraph{Mathematical antecedents and the application to primality.}
Bach's 1990 result distinguishes a prime outside a subgroup with coefficient 2 when nonunits are admissible and coefficient 3 when the prime must be coprime to the modulus. Lamzouri, Li and Soundararajan, Theorem~1.1(1) \cite{lls-paper}, under GRH give a coprime prime for $q\ge3000$ with bound $(\log q+B(q))^2$, where $B(q)$ depends on the factorization of $q$. These statements have different domains or bounds from the unit-only all-moduli conclusion considered here. For a coprime prime outside a subgroup, its canonical residue gives a unit witness at most as large. Conversely a positive representative outside the subgroup has a prime factor outside it, since each factor is a unit and the subgroup is closed under products. Thus the prime requirement alone does not settle priority. The pinned public LLS development already states the all-moduli conditional result as \code{LLS.bach2_of_GRH}, and lists its own provider application. Our contribution here is the replacement of the fifteen native certificates and verification of the resulting composition. Priority in the journal literature for the exact uniform coefficient is a separate historical question.

We checked the witness conversion independently in Mathlib. For every nonzero natural modulus, every subgroup of its units and every natural cutoff $K$, a unit outside the subgroup with least representative at most $K$ exists if and only if a coprime prime at most $K$ represents a unit outside it. The forward proof factors the positive representative. Closure under multiplication forces at least one prime factor outside, and coprimality passes to that factor. In the reverse direction reduction modulo $q$ can only decrease the representative. Stock Lean and con-ron (\code{--verified}) accepted the same 27,512,495-byte export under the three standard axioms. Con-ron counted 6,534 declarations. Thus the coprime prime and unit formulations admit exactly the same cutoffs. Bounds admitting nonunits still have a different witness domain, as the example modulo eight illustrates.

\src{\hypertarget{ev-start-1}{}\evlink{https://arxiv.org/abs/1309.3595v3}{Lamzouri, Li and Soundararajan, Theorem 1.1}; \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Bach2/Main2.lean}{pinned upstream statement}.\hypertarget{ev-end-1}{}}

The relation to the published estimate is explicit. For $q\ge3000$ and $B(q)\ge0$, its right-hand side is at most $2(\log q)^2$ exactly when $B(q)\le(\sqrt{2}-1)\log q$. Thus Theorem~1.1(1) suffices at every modulus satisfying this inequality. It leaves a specific question about effective uniform coverage and about small moduli. The finite certificates settle the range specified in our proof using the upstream analytic reduction. The scope of finite coverage comes from the full certificate schedule below $2^{2500}$ (Chapter~\ref{ch:join}), independently of the small-modulus examples. These certificates do not establish historical priority for the bound.

\paragraph{Related Lean formalizations and the scope of the contribution.}
The development \code{amrehan/grh-miller}, at the revision dated 23 November
2026 (UTC), provides a closely related but different route
\cite{amrehan-miller}. Its coefficient-2 theorem is Bach's Theorem~2 in
character form: if a nontrivial Dirichlet character is one on every positive
integer below $x$, then $x<2(\log m)^2$. A character may vanish on a nonunit,
so the resulting witness need not be coprime to a composite modulus. The
same project supplies a coefficient-2 strong Miller witness theorem and
all-input correctness of its executable \code{millerPrime}. Its separate
all-moduli unit-subgroup result has the weaker bound
$270(\log q+1)^2$. For prime moduli, the character-form bound has also been
used to prove a coefficient-2 small-unit generation result in
\code{RiskAverseTech/assuming-rh} \cite{assuming-rh}. Neither a nonunit-
admitting witness theorem nor a prime-modulus restriction is the same as
the all-positive-moduli unit-subgroup statement considered here.

The executable in \code{grh-miller} uses the conservative integer endpoint
\[
  2\left(\left\lfloor\frac{7b}{10}\right\rfloor+1\right)^2,
  \qquad b=\lfloor\log_2 n\rfloor+1\quad(n\ge1),
\]
proved to dominate $2(\log n)^2$. It uses \code{Nat.minFac} when $n$ does
not exceed this cutoff. Our reference instead certifies the exact floor
$\lfloor2(\log n)^2\rfloor$ and proves termination of the rational refinement.
Both are sufficient-schedule approaches, with different arithmetic
contracts; neither establishes that every tested base is indispensable.
The \code{grh-miller} documentation reports the three standard axioms and
module replay for its own development, while explicitly relying on cached
objects for the inherited analytic proof. We inspected the pinned sources
and stated trust boundary; we did not independently rebuild that project.

Diana Sulmone's \code{grh-lean-bach-bridge} is especially close to our finite
certificate strategy \cite{sulmone-bridge,sulmone-notes}. It reports a
unit-subgroup bound at $21/5$ for every positive modulus, a corresponding
Miller witness theorem, and a correct Miller-type test on odd inputs
$n>1$, with the three standard axioms. Its bridge replaces the eight
native computations of the earlier \code{ankeny-grh} route using certificates
for individual moduli below $2^{17}$. The pinned report explicitly identifies
the distinct fifteen-chunk LLS coefficient-2 interval proof as a remaining
challenge for that approach: its per-modulus certificates do not cover the
range extending to $2^{2500}$. The present investigation addresses precisely
that pinned finite reduction. Separately, an independent replay attempt of
\code{lls-grh} at \code{649ccd812871}, submitted 30 November 2026, reports
unavailable pinned Ankeny and Miller repositories and no completed build
\cite{iis-lls}. We recovered the exact dependency revisions and constructed a separate
completed certificate path, as documented in this manuscript; we did not
rerun that external attempt. A failed external build is evidence of
that attempt's disposition, not a proof that no other implementation exists.

Other Lean developments, including \code{mizar/PseudoPrimeLean}, address
strong Miller--Rabin witnesses and sharper prime-base criteria conditional
on GRH \cite{pseudoprime-lean}. Thus neither formal Miller testing nor the
method of kernel-checking externally generated certificates is claimed as
new in itself. The distinctive scope of FM-06 is the replacement of all
fifteen specific LLS native-computation dependencies, its terminating
exact-cutoff arithmetic, and its integrated proof and verification record.
The comparison of these public sources is a statement- and source-level
literature review, not an independent verification of the external projects.

\subsection{The premise supplied by the provider}\label{case:1}
Let $N$ be a positive integer, $\chi$ a complex Dirichlet character modulo $N$, and $s$ a complex number. Write $P$ for the following proposition, using the $L$-function and principal character of the pinned formal library:
\[
  \Re(s)>\tfrac12\ \land\ (\chi\ne 1\ \lor\ s\ne1)
  \quad\Longrightarrow\quad L(s,\chi)\ne0 ,
\]
universally quantified over $N,\chi,s$. The strict boundary matters. The condition at $s=1$ removes the principal character's pole from the assertion. A statement restricted to primitive characters, or to zeros inside the critical strip, would require its own bridge to this interface.

Thus $P$ is the full right-half-plane nonvanishing form of Dirichlet GRH;
it is stronger than the classical assertion $L(1,\chi)\ne0$ for a
nonprincipal character. The external provider declaration is
\code{LFunction_ne_zero_of_half_lt_re}. Section~\ref{sec:short-provider}
identifies the supplied term, its interface conversion, and the
application roots after that term has been consumed. The external
verification record separately identifies the provider's own five
RH and GRH roots \cite{short-provider,short-mit}.

Two earlier certificates have types of the form $P\to B_2$ and $P\to M_2$, where $B_2$ is the pinned subgroup bound with a unit witness and $M_2$ is the corresponding Miller statement. Both certificates already passed two export checkers with precisely \code{propext}, \code{Classical.choice}, and \code{Quot.sound} in their serialized closure.\footnote{The three standard Lean axioms used here are propositional extensionality
(\code{propext}), classical choice (\code{Classical.choice}), and quotient
soundness (\code{Quot.sound})
\cite{lean}. An axiom inventory identifies foundational constants reached
by a declaration's dependencies. An explicit hypothesis in a theorem's
type is a separate logical obligation. The original uses of
\code{native_decide} introduced fifteen additional named trust dependencies.
The new applications use checked proof terms for those computations.} The premise is a parameter in each function type. Its absence from an axiom inventory follows directly from that role.

Throughout the main argument, $P$ denotes the Dirichlet nonvanishing
proposition, $B_2$ the coefficient-2 Bach unit-subgroup bound, and $M_2$
the coefficient-2 Miller strong-witness statement. Write $F(n)$ for the
terminating Lean reference \code{FM06.LogGap.unlimitedMiller n},
$K(n)=\lfloor2(\log n)^2\rfloor$ for its required cutoff when $n\ge2$,
and $C$ for the proposition
\[
  \forall n\in\mathbb N,\quad F(n)=\mathtt{true}
  \longleftrightarrow\operatorname{Prime}(n).
\]
The proof chain is $P\to B_2$, $P\to M_2$, and $B_2\to C$. Its final
composition supplies a proof of $P$ and hence proofs of all three
application conclusions. We reserve $c_*=2/(\log 3)^2$ for the separate
sharp coprime-witness question in Section~\ref{sec:bach-followup}.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}X>{\raggedright\arraybackslash}p{.34\linewidth}@{}}
\toprule
Result & Logical content & Recorded scope\\\midrule
Certified Bach and Miller reductions & $P\to B_2$ and $P\to M_2$ & Conditional roots; the finite part covers the original schedule (Chapter~\ref{ch:join}).\\
Exact cutoff & Termination and returned value $K(n)$ for every $n\ge2$ & No GRH or subgroup-bound hypothesis (Chapter~\ref{ch:unlimited-cutoff}).\\
Primality implication & $B_2\to C$ & Totality of the cutoff and correctness of the primality criterion are separate obligations.\\
Integrated applications & $B_2$, $M_2$ and $C$ & The source supplies $p:P$. Both checkers accepted the original proof (Section~\ref{sec:short-provider}).\\
Arithmetic and applications & $B_2$, $M_2$, $C$ and three arithmetic equalities & Six statements matched with the loop, cutoff and reference definitions fixed (Section~\ref{sec:arithmetic-body-controls}).\\
Finite generating witnesses & Bound $b(n)=c_*(\log n)^2$ for $3\le n\le10^7$; strict for $n>3$ & Lean-kernel acceptance only; no accepted independent replay identified at the December 10 freeze.\\
Generating-cutoff records & 24 strict records through $10^{11}$ & Computational reconstruction and separate endpoint checks; no full Lean record certificate.\\
Global sharp composition & $\mathrm{MiddlePremises}\to P\to$ sharp bound, equality and strictness & Twelve middle-range exclusions remain hypotheses; this composition imports no proof of $P$.\\
\bottomrule
\end{tabularx}
\caption{Logical status of the principal results. The last three rows belong
to the separate continuation in Section~\ref{sec:v9-continuation}.
A three-axiom inventory does not remove an argument from a theorem's type.}
\label{tab:logical-status}
\end{table}

The joint comparison distinguishes the result computed from the procedure
that computes it. Another decider can return the same Boolean on every
input. The challenge also fixes which Lean definitions occur in the proof.

The cutoff argument has its own exact formal chain:
\code{FM06.LogGap.floor_lt} excludes an integer boundary,
\code{FM06.LogGap.unlimitedCutoff_spec} specifies the terminating
exact-cutoff result, and \code{FM06.LogGap.unlimitedMiller_iff_prime}
uses the Bach bound for primality correctness. Sections~\ref{sec:cutoff-nonintegrality}--\ref{sec:cutoff-totality}
give the argument, including the pinned Mathlib input
\code{LindemannWeierstrass.exp_polynomial_approx}
\cite{mathlib-lindemann}. The finite floating-point survey measures a
particular corpus and supplies no general correctness premise.

The Iowa experiment studies a term $p:P$ in the separately pinned community-port provider. Chapters~\ref{ch:iowa} and~\ref{ch:standard} follow its export and the application of the two functions to it, yielding a discharged pair of declarations, with types $B_2$ and $M_2$.\footnote{Throughout this work a discharged application is a theorem whose
type no longer requires Dirichlet nonvanishing as an explicit hypothesis.
The terminology is relative to the stated formal foundation and does not
imply the absence of foundational axioms or trusted software components.} In the FM-06 export the two proof bodies apply \code{FM06.FinalFinite.bach} and \code{FM06.FinalFinite.miller} to \code{LFunction_ne_zero_of_half_lt_re}. Lean's per-root axiom readbacks distinguish them from the upstream applications:
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xl@{}}\toprule
Root or pair of roots & Axioms reached by each root\\\midrule
Provider of $P$ & Three standard\\
FM-06 certified $P\to B_2$ and $P\to M_2$ & Three standard\\
FM-06 applications $B_2$ and $M_2$ & Three standard\\
Original LLS applications $B_2$ and $M_2$ & Three standard plus fifteen native\\\bottomrule
\end{tabularx}\end{center}
The three axioms are named above. Chapter~\ref{ch:standard} gives the individual declarations and stream inventories. The checker verdicts in Table~\ref{tab:dispositions} are a separate measurement.

\src{\hypertarget{ev-start-2}{}\evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Statements.lean}{\nolinkurl{Statements.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/erdos-985/blob/9538edb73dc72c8fdc04b4e0df076c8930ee2fba/Erdos985/Statement.lean}{\nolinkurl{Statement.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/Unconditional/LLSUnconditional.lean}{\nolinkurl{LLSUnconditional.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/evidence/premise/result.json}{premise result}.\hypertarget{ev-end-2}{}}
\subsection{The exact meaning of the finite conclusion}\label{case:59}
Let $G_q=(\mathbb{Z}/q\mathbb{Z})^\times$ and let $S(q,x)$ be the
pinned set \code{Ankeny.Checker.smallUnits q x}. Write $A(q,x)$ for the
analytic alternative in \code{LLS.Good2}. Its exact shape is
\[
\begin{split}
A(q,x)\;\iff\;&64\le x\ \wedge\ \exists \ell\in\mathbb R,\;
    \ell\le \operatorname{cesSum}(x)\ \wedge \\
&\bigl(B_{\mathrm{div}}(q,x,\ell)>0\ \lor\\
&\quad(\operatorname{betP}(x,53)\le\operatorname{kap}(x)
    \ \wedge\ B_{\mathrm{unif}}(q,x,\ell)>0)\bigr).
\end{split}
\]
The real $\ell$ is a lower bound for the finite sum $\operatorname{cesSum}(x)$.

Both budgets begin with $\operatorname{base2}(x,\ell)-
\operatorname{kap}(x)\log q$. The divisor budget subtracts
$\operatorname{costQ}(x,q)$. The uniform budget subtracts
$\operatorname{costU}(x,53,\log q)$. The pinned predicate is then
\[
\begin{split}
\good(q)\;\iff\;& \exists x\in\mathbb N,\;
 (x:\mathbb R)\le 2(\log q)^2\ \wedge\\
&\bigl(\operatorname{closure}_{G_q} S(q,x)=G_q\ \lor\ A(q,x)\bigr).
\end{split}
\]

The earlier chunk 0 certificates and the proofs of the three new fields establish this disjunction on their recorded ranges.
A generator certificate supplies the closure equality for its particular
modulus. A budget certificate supplies an arithmetic alternative through
\code{blockOK_sound}. The downstream theorem
\code{LLS.bach2_of_GRH} uses
\code{DirichletLNonvanishingRightOfHalf} to obtain the unit-only
subgroup bound from the finite predicate and the analytic tail.
The finite theorem, the conditional subgroup bound and the conditional
Miller theorem are different declarations with distinct proof closures.
\src{\hypertarget{ev-start-3}{}\evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Bach2/Sound.lean}{\nolinkurl{Sound.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Bach2/Main2.lean}{\nolinkurl{Main2.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/baseline/evidence/statement-manifest.json}{\nolinkurl{statement-manifest.json}}.\hypertarget{ev-end-3}{}}
\section{Which sources and which primitive assumptions?}
A source name identifies the intended object only after one fixes the repository, revision, and import path. This matters especially here because the Ankeny and Miller locations originally tried returned 404 responses. The acquisition recovered the exact requested revisions in the public conjectures repository. The source and licensing records preserve both the original failures and the recovered identities. The LLS tree's GPL text and the separate findings for dependencies are recorded individually. A matching file and a right to redistribute it are separate elements of the reproducibility record \cite{lls,ankeny,record}.
\subsection{Frozen mathematical and software inputs}\label{case:60}
The LLS source is fixed at \code{649ccd812871bba1c41e7a9783ac267d4bdce574}. Lean 4.36.0 is identified by upstream compiler commit \code{611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9}. The finite generation code is taken from exact Ankeny revision \code{129ad575cc65def1860a32a691e106dfe1601bd7}. That revision is available through a public source tree, preserving the definitions used by the LLS checkout. Dependency and license manifests are in the reproduction record.

The calculation relies on previously verified Lean supporting tables and on the word-lifting bridge in the earlier chunk-11 campaign. These are reusable because the mathematical form of the obligations is unchanged. At a new modulus we still need local generator membership, coprimality, coverage and the exact rational divisor budget. Those are checked for the case in which the pre-existing bridge is applied.

The source and export proof are distinct reproducibility inputs. The source commit fixes the mathematical target and the infrastructure. Selected roots and a stream hash establish which concrete proof was checked. Python builds deterministic proposals and data files; no generated assertion becomes a trusted hypothesis of the theorem.
\src{\hypertarget{ev-start-4}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/records/baseline/evidence/statement-manifest.json}{Original theorem statements}.\hypertarget{ev-end-4}{}}

\src{\hypertarget{ev-start-5}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/baseline/evidence/dependency-license-manifest.json}{\nolinkurl{dependency-license-manifest.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reproduction/README.md}{reproduction reader guide}.\hypertarget{ev-end-5}{}}
\subsection{Matching source and compiled input}\label{case:2}
The provider has 149,396 Lean files under \code{src/}, plus seven in \code{scripts/} and two in \code{tools/}, at Git revision \code{507a75d91d131d627b380df4e32f6e9fb21dd067}. Lean's import parser reaches 149,395 project modules from \code{Main}. It leaves out the separately distributed challenge specification. The previous study matched all 149,396 files under \code{src/} against their Git blobs. Its independent comparison of the immutable cache map recovered the same 149,395 module names.

The cache index names commit \code{2e43e1406f4398c615e1e527eeb3334600726cc4}. Both revisions have the same \code{src/} tree object \code{0ba0b4d44fa26b97a376ec10889be6b553237103} and the same blobs for \code{lake-manifest.json}, \code{lakefile.toml} and \code{lean-toolchain}. The root-tree differences are confined to workflow configuration, cache tooling, the repository README and verification notes. These can affect cache production. The matching source and build inputs establish the identity of the requested source, while validation of the compiled objects is a separate step. The supplement records both tree IDs and the shared input digests \cite{provider}. The provider's Lean version is 4.36.0, compiler commit \code{611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9}. The consumer remains fixed at \code{649ccd812871bba1c41e7a9783ac267d4bdce574}.

Each restored object starts with a module name selected from the immutable manifest. The experiment checks the archive SHA-256 before invoking the pinned extraction tool. It records hashes and sizes for the separate public, server, and private Lean objects whenever present. Intermediate-representation files are counted separately. This sequence lets a reader distinguish a mismatched download, a different representation of the same files, and an actual disagreement about a proof. The cryptographic checks establish file identity. A kernel replay determines the disposition of a mathematical declaration.

\src{\hypertarget{ev-start-6}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/provider-input-inventory.json}{\nolinkurl{provider-input-inventory.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/provider_restore.py}{\nolinkurl{provider_restore.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/selected-archive-inventory.jsonl.gz}{\nolinkurl{selected-archive-inventory.jsonl.gz}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/join-storage-projection.json}{\nolinkurl{join-storage-projection.json}}.\hypertarget{ev-end-6}{}}
The conditional witness bound depends on nonvanishing, analytic lemmas and finite checks. Chapters~\ref{ch:finite}--\ref{ch:join} establish what the finite certificates contribute. Chapters~\ref{ch:provider}--\ref{ch:limits} examine the provider separately.
\chapter{Designing certificates that cover the original schedule}\label{ch:finite}
A witness for one modulus is cheap enough to inspect by hand. A certificate for a range has to specify what the range means. The upstream recursion selects the next endpoint from the current start, a width exponent, and the terminal endpoint. A proposed list that skips a difficult row can still consist entirely of true assertions. The linkage and fuel checks recover the missing universal quantifier. This is the common design constraint behind a one-row pilot, a cutoff family, and a whole field.
A \emph{block} is one scheduled step from $a$ to $b$. A \emph{chunk} is the full interval assigned to one field of the original Lean certificate record. Its certificate has two duties. It must justify acceptance throughout every block, then link the same blocks in order from the original start to the terminal guard.\footnote{The half-open interval $[a,b)$ contains $a$ through $b-1$. The next block starts at $b$. The recursive checker consumes fuel for each transition and needs one additional unit to inspect the terminal guard.}

\section{Learning from a single modulus}
The generators 3 and 5 modulo eight make a particularly economical control. Their products give \(1,3,5,7\). A model proposed these generators and a reflexivity proof for their small reachability equality. Lean accepted that equality with no axioms. Its separate reflexivity proposal for the full pinned block failed. The full proof reconstructed the upstream list \([3,5,7]\) and connected the checker to its soundness theorem. The two export checkers accepted the block and group-theoretic results on a 265,501,630-byte stream. Most of those bytes describe dependencies. Neither the success of the proposed generators nor the byte count is a measure of theorem-proving performance across a task population.

The first analytic singleton supplied a different control. At \(q=287=7\cdot41\), \(x=64\); the scaled divisor cost was 85,060,280,937 against an integer budget of 231,672,942,818. Both primes contribute. In the first width-two block, \([2048,2050)\), the prime 2 contributes at 2048 and the prime 3 at 2049; the other factor 683 of 2049 exceeds the cutoff 116. The uniform budget failed on both example intervals. Pointwise costs still gave strict successful comparisons. This explains how one theorem can cover two moduli using different witnesses and why replacing the pointwise branch by a uniform budget everywhere would discard valid rows. See the block-8 and analytic receipts in the source guide.
\subsection{Original widths and half-open endpoints}\label{case:61}
Write $H=2^{17}$ and let $a$ be the start of an original block. Its endpoint is
\[
 b=\min\{H,a+\max(1,\lfloor a/2^{10}\rfloor)\}.
\]
The recurrence starts at 3. The schedule is ordered and the endpoint of one block is the start of the next. The first 2,045 blocks are singletons because all starts below 2,048 give a width of one. At start 2,048 the width becomes two. Width changes are evaluated at the start of the original half-open block.

A proposed proof at an arbitrary split can be hard to compose if the split lies inside one original block. An accepted block ends at the prescribed endpoint even when the next integer threshold lies in its interior. The transition at 4,096 illustrates the issue. The last width-three block starts at 4,095 and ends at 4,098. The next certified segment therefore starts at 4,098.

A high standalone test can establish an interval of original blocks even while intervening blocks remain open. Such a proof adds verified coverage inside the remaining schedule. The recursive tail begins where contiguous linkage ends and cannot skip a gap. The exact list of original starts, endpoints and widths is the common index for coverage accounting and reproduction.
\src{\hypertarget{ev-start-7}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/uniform/ChunkTools.lean}{\nolinkurl{ChunkTools.lean}}, exact schedule CSV and \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/tail-survey.json}{\nolinkurl{tail-survey.json}}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/claude/survey/blocks.csv}{\nolinkurl{blocks.csv}}.\hypertarget{ev-end-7}{}}
\subsection{Reconstructing each cutoff}\label{case:62}
The generator obtains an integer lower log from the bit length of $a^{1024}$. For an integer $u>0$, a claimed bit length $k+1$ gives $2^k\le u<2^{k+1}$. This supplies the discrete comparison used for the lower logarithm without floating-point rounding. The generator proposes the cutoff, and Lean checks the bit-length boundary comparisons and the rational guard in the original definition.

The analytic module stores square-root bounds and a fixed scale for the rational values. Since several expressions are functions of the integer cutoff alone, adjacent original blocks with one cutoff can share the proofs of those expressions. The endpoint logarithms are still specific to each block. A theorem describing their placement is necessary to apply the common anchor.

The first new segment has 21 cutoff families running from 96 to 116 inclusive. A list of twenty-one candidates would be insufficient without exact coverage of the corresponding schedule. The finite row theorem verifies the family choices and the integer range for each row. The supplied independent survey provides a separate numerical agreement check.
For example, $a=1024$ gives $a^{1024}=2^{10240}$. The lower logarithm is exactly $10\cdot 6931471803/10^{10}$ under the pinned rational rule. Squaring and scaling gives a rational in $[96,97)$, so the pilot starts at cutoff 96. The source stores the integer rather than a decimal approximation.
\src{\hypertarget{ev-start-8}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generate_chunk0.py}{\nolinkurl{generate_chunk0.py}}, family declarations and \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generation.json}{\nolinkurl{generation.json}}.\hypertarget{ev-end-8}{}}
\section{Large intervals and the value of a failed common budget}
For chunk 12 the original schedule admitted four runs of uniform acceptance, and the remaining rows received certified budget bounds. Replacing field 12 alone removed exactly its corresponding native-computation axiom from each conditional consequence. Chunk 14 provided a useful pair of targets. The statement that every modulus in a range satisfies the finite property can follow from thirteen analytic intervals. The original checker also requires the specific sequence of 2,400 block transitions. Their endpoints and outputs offer different opportunities for independent error detection. Chunk 13 contained 835 scheduled blocks. Refining the difficult block at 139,686,483 made its numerical bound tractable while preserving the original field interface at assembly. These experiments distinguish refinements of the \emph{proof} from changes to the proposition.

The same strategy exposed an obstruction in chunk 11. Two moduli, 35,225,190 and 38,798,760, failed their exact divisor budgets. Generation was the remaining disjunct. A separate Lean argument established that the original search accepted each modulus, and linking all 711 blocks removed precisely the chunk-11 native assumption at that checkpoint. A positive uniform result says little about whether the exceptional moduli generate. Conversely, a counterexample to a proposed budget certificate need not violate the subgroup bound. The two results test different links in the same implication.
\section{Measuring the transition to local generation}
Across chunks 5--10 the six complete schedules contain 2,844 original blocks. The integer survey of chunks 1--10 visited 33,423,360 moduli. That observer aggregated a prime's integer weight at its multiples and checked the resulting costs against the corresponding row budgets. Agreement with the candidate-factor tree supplied an independent control on enumeration. Only the certified generator terms, together with the numerical bounds and schedule proof, gave the field equalities. For example the chunk-10 pooled exception count was 24, whereas 22 moduli exceeded their own row bounds. Pooling work can simplify certificates at the price of two additional generation proofs in this case.

Chunk 4 sharpened the same distinction. Across 711 blocks its pooled bound left 291 cases and its pointwise criterion 278. The researchers compared a sequential rerun with a memory-pressured concurrent attempt and extracted exact local order tests for the 13 largest chosen stages. The original exported schedule used its established search certificates. The follow-up proved possible replacements. Counting an order witness as an integrated improvement would mix a research control and a dependency of the final proof. Chapter~\ref{ch:cert} explains what permits substitution for an exact local term.
\section{The long low-range campaign}
The low range makes the difference between executable evidence and replayable evidence visible. Claude's first certificate supplied a proof for 284 singleton rows on \([3,287)\). Its positive fuel control used 285 and its negative control 284: after all accepted rows the recursion must still inspect its terminal guard. The stretch through \(q<1024\) initially had only one finished checker in the handoff. Subsequent combined certificates have to be judged by the completed receipts for their own streams. This is why a prefix equivalence is more informative than an unsupported declaration that the remainder should pass.
The direct replay through 1,024 ultimately gave a terminal Darwin con-ron result. It accepted 44,060 declarations in 15,660.983 seconds on the rebuilt 268,864,042-byte stream. The original Linux submission measured 268,864,180 bytes and received its own stock-checker verdict. These outcomes belong to different streams and cannot be combined into paired acceptance on either one. A compact proof of the same endpoint used 33 shared-cutoff families for the 737 additional rows, with explicit generation checks for the 202 shared-budget exceptions. Its 277,483,972-byte stream received both verdicts: 445.727 seconds for stock Lean and 1,116.078 seconds for con-ron (\code{--verified}), which counted 49,609 declarations. The compact proof therefore handled more serialized bytes and still completed its con-ron replay more quickly. Concurrency and other host loads differed. The recorded times support the feasibility of this representation on the observed host; they cannot isolate a machine-independent effect of proof shape.
\src{\hypertarget{ev-start-9}{}Direct and compact stretch receipts. Compact stream SHA-256 \code{dd39d0881619916798482109bbede6d2e475b20734a02af39d40f89730b7e7fc}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/stretch/conron_low.json}{direct con-ron receipt} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/stretch/stream-audit.json}{direct stream inventory} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/compact-low/conron_segment.json}{compact con-ron receipt} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/compact-low/leanchecker_segment.json}{compact stock receipt} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/compact-low/stream-audit.json}{compact stream inventory}.\hypertarget{ev-end-9}{}}
\src{\hypertarget{ev-start-10}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/REPRODUCTION.md}{Chunk-zero reproduction guide}.\hypertarget{ev-end-10}{}}

\subsection{The reproducible reduction limit at 1,038}\label{local:18}
An initial certificate used the mask representation for every local stage in $[1024,2048)$. The Lean kernel accepted its six-root export. con-ron (\code{--verified}) left exit code 3 at the theorem \code{FM06.Lower.C0.Q1038.level1038._proof_1_2}, fold 8,347, reporting \texttt{fuel exhausted: whnfCore}. The relevant proof evaluated 85 sweeps on the prime factor 173 of 1,038.

The retained 274,550,483-byte stream is identified by SHA-256 \code{0099fe7281261610c554e1031a1871b720a6509603bd1aa69f63738636422509}. The failure is local to a reduction performed during this replay. It matters because accepting an export through one kernel alone does not meet the planned cross-check boundary. The original Boolean target stayed fixed throughout the investigation.

The observations suggested a focused test. The local group of units at an odd prime power is cyclic, so a suitable word can be certified by its multiplicative order. Switching to that certificate for expensive odd stages, and checkpointing the remaining repeated sweeps, produced a proof that both checkers accepted. The failed receipt remains useful as a control for why proof construction was changed.
\src{\hypertarget{ev-start-11}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/development/all-mask/export_segment.json}{all mask export receipt} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/development/all-mask/leanchecker_segment.log}{\nolinkurl{leanchecker_segment.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/development/all-mask/conron_segment.log}{\nolinkurl{conron_segment.log}}.\hypertarget{ev-end-11}{}}
\subsection{The exact new statement on 1,024 singletons}\label{local:22}
The principal verified segment is the 1,024 original blocks in $[1024,2048)$. Its 206 exceptional moduli need 672 local stages: 575 small masks, 93 odd prime-power order checks and four checkpointed masks. The generated row declarations link to the original recurrence. Lean applies the pinned theorem \code{blockOK_sound} to obtain \code{LLS.Good2 q} for precisely the moduli of the interval.

The successful segment fuel theorem is
\[
 \operatorname{go}(1024,10,2048,1025,1024)=\mathrm{true}.
\]
The interior composition theorem takes any tail fuel $f$ and peels precisely 1,024 transitions while keeping the full endpoint $2^{17}$. Combining it with the previous theorem through 1,024 leaves $129024$ units of fuel, with tail start 2,048. Successful membership in the verified prefix follows independently by the range cases of the composition.

The six export roots include the exact list acceptance, linkage, row count and soundness. Lean accepted the export in 130.169 seconds. con-ron (\code{--verified}) accepted 49,344 declarations in 307.311 seconds, using two workers. The stream audit found six selected proof bodies and the expected standard axioms. A clean numerical regeneration reproduced all 24 source and data files.
\src{\hypertarget{ev-start-12}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Composition.lean}{\nolinkurl{Chunk0Composition.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/segment/export_segment.json}{segment export receipt} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/segment/stream-audit.json}{segment stream inventory}.\hypertarget{ev-end-12}{}}
\subsection{Cumulative coverage on the original schedule}\label{local:41}
Each row covers adjacent original blocks. The prefix column counts
all accepted transitions from 3. The workload columns count moduli
routed to generation under the pointwise and shared budgets. Their
comparison starts at 1,024. The compact proof covers the first row.

\begin{table}[htbp]\centering
\small\renewcommand{\arraystretch}{.98}
\begin{tabular}{@{}lrrrr@{}}
\toprule
New interval & Blocks & Prefix & Pointwise & Shared\\
\midrule
$[3,1024)$ & 1,021 & 1,021 & \textemdash & \textemdash\\
$[1024,2048)$ & 1,024 & 2,045 & 202 & 206\\
$[2048,4098)$ & 854 & 2,899 & 248 & 254\\
$[4098,8195)$ & 778 & 3,677 & 385 & 389\\
$[8195,10245)$ & 242 & 3,919 & 173 & 174\\
$[10245,16389)$ & 501 & 4,420 & 408 & 416\\
$[16389,24580)$ & 426 & 4,846 & 330 & 338\\
$[24580,32803)$ & 301 & 5,147 & 241 & 244\\
$[32803,49169)$ & 420 & 5,567 & 363 & 367\\
$[49169,65595)$ & 298 & 5,865 & 339 & 341\\
$[65595,98385)$ & 418 & 6,283 & 545 & 554\\
$[98385,126539)$ & 259 & 6,542 & 325 & 332\\
$[126539,131072)$ & 37 & 6,579 & 40 & 42\\
\bottomrule
\end{tabular}
\caption{Progress along the original chunk-zero schedule. Prefix counts transitions from 3. The two right columns count individual moduli sent to a generation proof under each budget policy. Each interval starts at the preceding verified endpoint.}\label{tab:chunk0-tranches}\end{table}

The row ending at 32,803 joins 300 new blocks and one formerly
disjoint block. The row ending at 126,539 joins 237 new blocks and the 22
previously verified dense blocks. The last five rows cover linked
results. The final row completes all 6,579 original blocks.

On $[1024,131072)$ shared budgets leave 3,657 generator cases,
including all 3,599 pointwise cases. The 58 extra moduli quantify
the workload of the shared budget. The audit rebuilds the original recurrence, recomputes these counts
and checks the paired receipts.
\src{\hypertarget{ev-start-13}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/audit_checkpoint.py}{\nolinkurl{audit_checkpoint.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reproduction/export-matrix.csv}{\nolinkurl{export-matrix.csv}}.\hypertarget{ev-end-13}{}}
\paragraph{Reading the remaining tranches.} Table~\ref{tab:chunk0-tranches} gives the composition in schedule order. Appendix~\ref{app:tranches} retains the boundary exceptions, borrowed certificates and individual checker receipts for those tranches. Readers interested in routing across all moduli can continue at Table~\ref{tab:six-routing}.

\subsection*{Which moduli required the generator proof?}
The pointwise divisor-budget test routed 3,599 of the 130,048 moduli in $[1024,131072)$ to a generator proof. For each modulus we asked whether divisibility by six predicted that decision. Table~\ref{tab:six-routing} counts moduli, so a wide scheduled block can contribute more than one observation. The separate shared-budget count of 3,657 measures the workload for that different routing rule.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrrr@{}}\toprule
Modulus & Generator required & Budget sufficed & All moduli\\\midrule
Multiple of six & 3,448 & 18,227 & 21,675\\
Other & 151 & 108,222 & 108,373\\\midrule
Total & 3,599 & 126,449 & 130,048\\\bottomrule
\end{tabular}
\caption{Among the 130,048 moduli, multiples of six account for 3,448 of 3,599 pointwise fallbacks (95.8\%). Among all 21,675 multiples of six, 3,448 require that proof (15.9\%). The shared-budget policy sends 3,657 moduli to generation.}\label{tab:six-routing}
\end{table}

Multiples of six accounted for $3{,}448/3{,}599=95.8\%$ of generator cases. In the other direction, only $3{,}448/21{,}675=15.9\%$ of multiples of six needed a generator, compared with $3{,}599/130{,}048=2.77\%$ of all moduli. A search ordered by divisibility by six would therefore encounter generator cases more frequently, while flagging 18,227 moduli that the divisor budget already handled. Only two generator cases were odd, $1{,}155=3\cdot5\cdot7\cdot11$ and $1{,}365=3\cdot5\cdot7\cdot13$.

In the usual definition, a highly composite number has strictly more divisors than every smaller positive integer. We counted divisors from 1 through 131,071 so that records set below the survey's lower endpoint were respected. All 15 record holders in the survey interval needed the generator proof. They account for 15 of the 3,599 cases. These counts describe the routing of this particular certificate scheme. A replacement proof would have to establish generator coverage for every modulus assigned to it.
\src{\hypertarget{ev-start-14}{}The \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/de62e596b4265f8d9f9d501cb0caedad2194e478/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/claude/survey/fallbacks_ge1024.csv}{archived pointwise fallback list} gives one row per routed modulus. Cross-tabulate its distinct $q$ values against the multiples of six in the interval to reproduce Table~\ref{tab:six-routing}.\hypertarget{ev-end-14}{}}

\subsection{Terminal results on the proof exports}\label{local:42}
Each row reports wall time in seconds for a single recorded export. Every Lean recheck used the default kernel. Every con-ron result uses verified mode and exit 0.
\begin{center}
\small\renewcommand{\arraystretch}{1.03}
\begin{tabular}{@{}lrrr@{}}
\toprule
Original blocks & Lean (s) & Con-ron (s) & Declarations\\
\midrule
$[1024,2048)$ & 130.169 & 307.311 & 49,344\\
$[2048,4098)$ & 274.062 & 1442.598 & 50,906\\
$[4098,8195)$ & 349.572 & 445.812 & 54,822\\
$[8195,10245)$ & 144.831 & 228.529 & 48,892\\
$[10245,16389)$ & 85.616 & 81.280 & 55,708\\
$[16389,24580)$ & 105.942 & 196.302 & 53,741\\
$[24580,32803)$ & 78.261 & 73.958 & 51,439\\
$[32803,49169)$ & 454.811 & 1004.233 & 117,127\\
$[49169,65595)$ & 498.259 & 811.463 & 127,693\\
$[65595,98385)$ & 726.159 & 1045.674 & 145,361\\
$[98385,126539)$ & 857.824 & 984.523 & 156,479\\
$[126539,131072)$ & 1047.554 & 1184.384 & 157,895\\
$[32771,32803)$ & 66.477 & 82.218 & 43,843\\
$[123861,126539)$ & 142.421 & 153.004 & 45,041\\
\bottomrule
\end{tabular}
\end{center}

The pilot, the 501-, 426-, 301-, 420-, 298- and 418-block replays, and the final two linkages used two con-ron workers. The others used one. The second row includes a deliberate suspension. Stream sizes, exported dependencies and concurrent workstation activity varied across the replays, which limits direct throughput comparisons.

The audit checks that the selected roots have proof bodies and that the streams contain only the standard three axioms. The reproduction record gives the exact root names, commands and stream digests. The composition sources preserve the original schedule endpoints. The last five contiguous rows include composed proof roots.
\src{\hypertarget{ev-start-15}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reproduction/export-matrix.csv}{\nolinkurl{export-matrix.csv}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/REPRODUCTION.md}{chunk0 reproduction guide}.\hypertarget{ev-end-15}{}}
\subsection{The last two cutoff families}\label{local:45}
The final tranche is $[126539,131072)$, a set of 4,533 moduli
contained in 37 original blocks. The first 21 blocks use cutoff 276.
Their right endpoint is 129,148. The next 16 use cutoff 277. The first
transition has width 123. The last block is $[131045,131072)$ and has
width 27, as imposed by the upper cap in the original recurrence.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Family & Cutoff & Original blocks & Shared exceptions\\
\midrule
$[126539,129148)$ & 276 & 21 & 26\\
$[129148,131072)$ & 277 & 16 & 16\\
\bottomrule
\end{tabular}
\end{center}

The pointwise budget survey yields 40 exceptional moduli. Reusing
the lower budget from the start of each family yields 42. The two
sets are compared by modulus, and every pointwise case lies in the
shared set. Each of the 42 shared exceptions has a CRT lift that
checks the pinned generator test. The two families occupy one Lean
family file, so counts of cutoffs and generated modules are separate.

The 212 local stages use 189 masks and 23 modular-order certificates.
The largest prime-power factor is 613 and occurs at $q=128730$.
For this tranche the untrusted generator and accepted Lean checker
run on the same exact integer cutoffs. Regenerating the sources,
witness table, budgets and generation summary reproduces all six
distributed files byte for byte. The census checks the generated
block triples against the original schedule and accounts for the
42 exceptional moduli through the certificate inputs.

\src{\hypertarget{ev-start-16}{}\code{twelfth-slice/}, the archived census, and the Lean source and export receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/twelfth-slice/survey.json}{\nolinkurl{survey.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/twelfth-slice/generation.json}{twelfth slice generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/twelfth-slice/stream-audit.json}{twelfth slice stream inventory}.\hypertarget{ev-end-16}{}}
\subsection{An independent local enumeration}\label{local:46}
An additional numerical control traverses every reachable unit
for each of the 212 local stages. It first checks that the local
modulus is a prime power and coprime to the accumulated modulus.
Each word is a product of primes at most the cutoff,
coprime to the full modulus. Its product is 1 modulo the
accumulated modulus. A queue over residues computes the closure of
the words modulo the next factor. The result agrees with the set of
coprime residues in all 212 stages.

For example, $128730=210\cdot613$. At the final stage the word
is the prime 211. It is 1 modulo 210 and a unit modulo 613. The
order test uses $612=2^2\cdot3^2\cdot17$. Its exponent checks are
\[
\begin{aligned}
211^{612}&\equiv 1,& 211^{306}&\equiv 612,\\
211^{204}&\equiv 65,& 211^{36}&\equiv 116
\end{aligned}
\qquad(\bmod\ 613).
\]
The last three residues exclude every proper divisor of 612 as the
order. The queue control reaches all 612 units with the word.
Removing the word leaves only the identity, giving a negative
control under the same modulus and traversal.

The control exercises the exported witness inputs independently
of the bitmask and order generators. It checks local arithmetic.
The Lean proof additionally establishes the global CRT lifting,
exact budget conditions, original block acceptance and soundness.

\src{\hypertarget{ev-start-17}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/audit_tail_words.py}{Tail-word audit program} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/twelfth-slice/literal-unit-control.json}{\nolinkurl{literal-unit-control.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/twelfth-slice/Chunk0After126539Lift00.json}{\nolinkurl{Chunk0After126539Lift00.json}}.\hypertarget{ev-end-17}{}}
\subsection{The terminal guard and the complete chunk entry}\label{local:47}
The reduction to the start of the last tranche has fuel
$131069-6542=124527$. The certified peeling equivalence for the
37 original transitions rewrites this call to
\[
\operatorname{go}(1024,10,2^{17},124490,2^{17})=\mathrm{true}.
\]
The remaining fuel is positive and the current point equals the
exclusive endpoint. Lean therefore discharges the equality by
definitional reduction of the terminal clause. The initial fuel
is the original difference $2^{17}-3$. Neither the number of
moduli inside a transition nor the width of the clipped last block
changes the one-unit fuel cost per transition.

The resulting declaration \code{FM06.Chunk0.chunk0_checked}
has precisely the type of the upstream \code{LLS.chunk2_ok_0}.
Applying the pinned \code{LLS.Check.checkChunk_sound}
establishes \code{FM06.Chunk0.good2_below131072}. The complete
interval contains 131,069 moduli and the original schedule contains
6,579 transitions. This is the Boolean statement needed for the
finite-field replacement. Independent acceptance of the separate
intervals alone would leave the correctness of their linkage
to be checked.

The proof-bearing stream includes the final interval, the original
equality and its soundness. It also carries the earlier reductions
and the order proofs used in their dependency chain. Two initial
cached builds lacked module directories for an earlier composition
and the linked frontier. A later cached import selected a
same-named earlier direct composition. Its running rechecks were
stopped after the source mismatch was found. Giving the published
compact composition precedence restored its proof bodies in the
export. The generated final-tranche source hashes stayed the same.
The accepted run at this historical chunk-zero checkpoint used a repaired
import path with cached objects. A source-only rebuild of that full chain
with resolved module paths and object digests remains a separate test.
This limitation identifies the provenance of that build. The later
Lean 4.35 integration has its own source adaptation, object-reuse record
and two-checker proof replay (Section~\ref{sec:short-provider}); acceptance
of its export is not a claim that this historical rebuild was performed.

\src{\hypertarget{ev-start-18}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Closure.lean}{\nolinkurl{Chunk0Closure.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/twelfth-slice/link-audit.json}{\nolinkurl{link-audit.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/twelfth-slice/cached-import-recovery.json}{\nolinkurl{cached-import-recovery.json}}.\hypertarget{ev-end-18}{}}
At 32,771 a previously isolated certificate could be reused only after proving where its original block began and ended. Near the top of the range, the last two cutoff families left 42 shared-budget exceptions against 40 pointwise ones. Two extra witnesses were a deliberate cost of reusing a family budget. The terminal combined stream bound eight selected roots to one digest; con-ron (\code{--verified}) accepted 157,895 declarations. The conditional consumer stream at that checkpoint still contained native axioms for chunks 1--3. Its distinct verifier outcome is explained by the dependency change later recorded in Chapter~\ref{ch:join}.
\section{Three final fields and their distinct denominators}
\subsection{The three remaining native fields}\label{case:58}
The study asks whether the original checker propositions for chunks 1, 2
and 3 can be proved under the three standard Lean axioms. Their union is
$[2^{17},2^{20})$. In the previous edition, the corresponding native
calculation axioms were the only ones remaining in the conditional Bach
and Miller constructions. The statement being certified is the Boolean
equality of the original checker. Its parameters are $m=1024$ and $w=10$,
with the original lower and upper endpoints for each field.

The proof starts from numerical witnesses for rejected divisor budgets.
Lean checks the weights and bounds against the original block data.
It also checks admissibility and local generation for the witnesses.
The global proof applies the same finite checker soundness theorem
to each accepted schedule. This sequence makes the exact axiom change
testable at the downstream theorems. The Dirichlet nonvanishing
proposition is an explicit parameter in those consequences.

Earlier field replacements and the completed chunk 0 supply the
rest of the original finite range. The closure described here uses
those same dependencies and the analytic tail at $2^{2500}$. The
study records both the logical statement and the limits of the
verification run.

The finite consumer dependency audit matched 9,847 installed files
against six recorded upstream source archives, including Mathlib. The
149,395-module provider import graph is a separate inventory. The
consumer audit also checked 198 previously catalogued paths against their Git blob IDs. These count the entries of a separate manifest, whereas 9,847 counts installed files compared against the archives. The Lean, exporter, and checker receipts
identify the exact Darwin arm64 executables.

\src{\hypertarget{ev-start-19}{}\evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Compute2/C2_1.lean}{\nolinkurl{C2_1.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Compute2/C2_2.lean}{\nolinkurl{C2_2.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Compute2/C2_3.lean}{\nolinkurl{C2_3.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Closure.lean}{\nolinkurl{Chunk0Closure.lean}}.\hypertarget{ev-end-19}{}}
\subsection{Three intervals and their endpoint controls}\label{case:63}
The three ranges contain 131,072, 262,144 and 524,288 moduli. Their
scheduled block counts are 713, 712 and 711. The numbers of moduli
and transitions measure different features. The width of a transition
depends on the start of that transition, while each complete schedule
must terminate at its own original upper endpoint. The first widths
are 128, 256 and 512. The clipped final widths are 31, 62 and 626.

The generator independently reconstructs the recurrence from the
archived row triples $(a,b,x)$. It checks the exact integer cutoff
and requires the end of each block to be the start of its successor.
At the Lean stage, \code{linked} checks the actual list used by the
proof. This second check is important because a generator could
produce valid per-modulus evidence with the wrong interval endpoints.
The field theorem has to establish the proposition stated by the
upstream checker itself.

The three independent schedules reuse the same formal linkage
lemma. Each assembly has one explicit starting point and applies
the original termination guard. The archive records the block
tuples and their exact grouping so an independent reader can
check those conventions before replaying any theorem.

\src{\hypertarget{ev-start-20}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/uniform/ChunkTools.lean}{\nolinkurl{ChunkTools.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk1/LowerClosed1.lean}{\nolinkurl{LowerClosed1.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk2/LowerClosed2.lean}{\nolinkurl{LowerClosed2.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk3/LowerClosed3.lean}{\nolinkurl{LowerClosed3.lean}}.\hypertarget{ev-end-20}{}}
\subsection{Cutoff families and generator workload}\label{case:64}
The cutoff ranges are 277 through 311, 311 through 346 and 346
through 384. There are 35, 36 and 39 adjacent families, respectively.
A cutoff can occur in two successive fields. The family budgets and
their endpoints remain specific to the field where they are used.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Chunk & Original blocks & Families & Pointwise & Shared\\
\midrule
1 & 713 & 35 & 650 & 670\\
2 & 712 & 36 & 637 & 647\\
3 & 711 & 39 & 658 & 673\\
\bottomrule
\end{tabular}
\caption{Chunks 1--3. Blocks are scheduled transitions, families group consecutive blocks at one cutoff, and the last two columns count moduli requiring generation.}\label{tab:three-workloads}\end{table}

The pointwise column counts moduli whose charge is at least the
original block threshold. The shared column counts moduli whose
charge exceeds the integer budget certified for the family.
Sharing reduces the number of analytic premises that have to be
checked. It introduces 20, 10 and 15 distinct generator obligations.
All 1,945 pointwise cases lie among the 1,990 shared cases.
The three field intervals are disjoint, so totals can be formed by
adding the rows. The later proof uses the shared criteria.

Counts depend on the certified family budgets. They describe which
proof branch this construction uses. They carry no statement about
failure of the original checker, whose alternate branch is precisely
the generator test.

\src{\hypertarget{ev-start-21}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/inputs/survey1.json}{\nolinkurl{survey1.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/inputs/survey2.json}{\nolinkurl{survey2.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/inputs/survey3.json}{\nolinkurl{survey3.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/audit_remaining.py}{\nolinkurl{audit_remaining.py}}.\hypertarget{ev-end-21}{}}
\subsection{Why the divisor shortlist has repeated entries}\label{case:65}
The finite sieve branches on candidate prime divisors. Its
intermediate output is a list. A modulus can satisfy more than
one candidate factor condition and therefore appear on more
than one path. The raw checked exception lists contain 1,789,
2,414 and 2,036 entries across the three fields, while the
numbers of distinct moduli are 670, 647 and 673.

The Lean equality preserves the actual output list of the sieve.
A separate map from $(q,x)$ to words supplies one certificate per
modulus and cutoff. If a modulus appears twice, the proof can use
the same theorem for both occurrences. This preserves multiplicity
where it is part of the formal equality while avoiding redundant
declarations. The generation harness checks that the exact frozen
seed keys equal the distinct exception keys.

The first generated candidate repeated declarations because it sent
the raw list to the lift renderer. The generation audit exposed the
difference between list length and number of keys before the proof
build. The selected renderer deduplicates only the input to certificate
construction. Its equality still uses the original list order.

\src{\hypertarget{ev-start-22}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/generate_remaining.py}{\nolinkurl{generate_remaining.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk1/generation.json}{chunk1 generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk2/generation.json}{chunk2 generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk3/generation.json}{chunk3 generation record}.\hypertarget{ev-end-22}{}}
\chapter{Factoring a global generation problem into local checks}\label{ch:cert}
The finite statement permits either generation or an analytic certificate. Choosing an efficient route is an optimization carried out outside the trusted proof. Each proposed route is therefore paired with a lemma of a very particular shape: evidence about data that can be recomputed implies a statement about the unchanged checker. Once that lemma is fixed, errors in an untrusted search can make a candidate fail cheaply. They cannot by themselves add new accepted moduli. The remaining hazard is that a valid candidate proves the wrong input. This chapter follows the addresses of a candidate from a cutoff family to its modulus, a prime-power factor, and ultimately back to the original call.
\section{From a shared table to an inequality for an individual modulus}
Consider a nonnegative integer \(D\) that stands for a scaled divisor cost. From \(D\le c\) and \(c+1\le T\), one obtains \(D<T\), even at \(T=c+1\). In contrast \(D\le c\) and \(c\le T\) allow equality and could invalidate a test using a strict comparison. This simple boundary case motivates the integer budgets used in the finite sieve. A lower bound rounded in the wrong direction could pass millions of interior examples and still change a theorem on the boundary. The segmented arithmetic and the pointwise predicates below explicitly preserve the direction.
The budget pays the charge for primes dividing $q$ after lower-bounding the analytic sum and accounting for the logarithmic loss. A positive balance proves the analytic branch of $\good(q)$. Replacing an individual allowance by the smallest usable allowance for a whole family can erase a positive margin for a particular modulus. Its new obligation is then a proof that the small units generate; the underlying group and cutoff are unchanged.

\src{\hypertarget{ev-start-23}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/campaign-result.json}{\nolinkurl{campaign-result.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/REPRODUCTION.md}{remaining reproduction guide}.\hypertarget{ev-end-23}{}}

\subsection{Segmented checks of analytic sums}\label{case:66}
The rational divisor budget includes a Cesàro sum evaluated at a fixed cutoff. For a candidate cutoff family, the sums and prime weights are generated using the exact rational definitions. Lean checks them in segments so that one equality proof does not retain the entire reduction trace. The table of primes is linked to the pinned list by a proved equality in the earlier uniform-budget work.

The fixed inputs for the family include the cutoff and square-root bounds, the scaled logarithms for the primes, the explicit sum and the rational slope. The generated family proofs maintain each comparison required by the analytic bridge. The original endpoints are inserted into the family data only after the appropriate size and logarithmic guards have been established.

This design uses ordinary rational and integer inequalities as evidence. The fact that a generated value is consistent with an independent script is a useful numerical audit. For proof substitution from a generated certificate, the relevant step is Lean's theorem relating the segments to the pinned Cesàro expression and showing that the associated weights are admissible.
\src{\hypertarget{ev-start-24}{}\code{familysrc} in \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generate_chunk0.py}{\nolinkurl{generate_chunk0.py}}, \code{records/uniform/}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/uniform/generate_families.py}{\nolinkurl{generate_families.py}}.\hypertarget{ev-end-24}{}}
\subsection{The endpoint dependence of the divisor bound}\label{case:67}
For a family with cutoff $x$, fix all the cutoff-dependent fields of its budget data $d$. Write $L_b$ for the log upper bound stored in the anchor and $h$ for a block's log upper bound. The earlier bridge proves the exact identity
\[
 B_q(d;h)=B_q(d;L_b)+k_2(d)(L_b-h).
\]
Lean separately proves $k_2(d)\ge 0$ for the family. A proof of $h\le L_b$ now yields the same budget as a lower bound for every block in that family.

A reversed comparison would be consequential: a budget above a row's true allowance can admit a divisor sum which fails the original checker. The last block endpoint is a convenient anchor because the upper log is monotone and every participating block ends at or before it. The proof uses this order along with the nonnegative slope to control the inequality in the safe direction.

The data structure can move both endpoint bounds at once. The exact expression for $B_q$ depends on the upper bound as shown, and the lower bound enters the original guard. The construction checks separately that the family anchors satisfy the required side conditions and that a concrete block can use them.
\src{\hypertarget{ev-start-25}{}\code{W03Uniform.bq_move}, \code{records/uniform/BudgetBridge.lean}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/uniform/BudgetBridge.lean}{\nolinkurl{BudgetBridge.lean}}.\hypertarget{ev-end-25}{}}
\subsection{Integer budgets and equality cases}\label{case:68}
The original divisor test is strict. For a scaled rational lower budget $S B$ and an integer sum $D$, it is convenient to certify $D\le c$ and $c+1\le S B$ for a nonnegative integer cap $c$. The first follows from the bounded search result. The second is a checked family inequality. Lean then gives $D<\lfloor S B\rfloor$ with the natural-number conversion justified by nonnegativity.

Prime contributions are rounded in the opposite direction. The certified integer weight is an upper bound on the scaled rational contribution. Testing the upper weights against the lower budget composes the inequalities. If the budget is close to a threshold, the weaker integer comparison may fail even when the original comparison admits the row.

The generation alternative handles these inconclusive cases. Its proof is evaluated using the same cutoff, membership and coprimality hypotheses. Routing a borderline case to a verified independent alternative is conservative and preserves the exact Boolean result. This explains why the shared-budget exception count can exceed a more expensive pointwise count.
\src{\hypertarget{ev-start-26}{}\code{floor_budget}, \code{wListOK}, \code{FM06.C11.accepted_by}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk11/SieveBridge.lean}{\nolinkurl{SieveBridge.lean}}.\hypertarget{ev-end-26}{}}
\subsection{Weighted contributions from primes dividing a modulus}\label{case:69}
For fixed family weights $(p,w_p)$ the per-modulus integer statistic is obtained by adding the weights whose primes divide $q$. The pinned test uses a deterministic list of small primes and a bound on the corresponding rational contributions. The proof identifies the generated list with the one used by the support theorems in their stated conditions. Prime powers affect divisibility and the modulus group, while the weight list handles each prime through the original sum.

For every certified family the scan evaluates this statistic over each integer in the proposed coverage. Its result is an ordered list of budget misses. The theorem \code{passes_or_mem} establishes that every integer in the scan lies either below the cap or in the exception list. It uses the definition of the filter and the exact range bounds. This provides a coverage argument independent of the numeric generator's choice of sorted presentation.

Each exception is proved by a separate fallback certificate. The two exhaustive alternatives are combined only after the list and corresponding block are both validated. In particular the coverage lemma itself is about the actual integer inequality; it does not depend on the output of the search for generator words.
\src{\hypertarget{ev-start-27}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0CRT.lean}{\nolinkurl{Chunk0CRT.lean}}.\hypertarget{ev-end-27}{}}
\subsection{A proof with the full character of the shortlist}\label{case:70}
The function \code{FM06.Numeric.bad} follows the verified divisor
sieve. It filters the proposed multiples using integer cost and the
actual interval test. In the soundness theorem the alternative
\[
 {\rm sumDiv}(q,W,0)\le B \quad\text{or}\quad
 q\in{\rm bad}(a,b,B,k,W)
\]
requires a proved count bound on the selected factors. The proof
applies the earlier lemma with the verified bound of eight
selected factors. Every branch used by the converse test checks
the hypothesis it needs.

For each family the exported proof establishes an equality
between the computed bad list and the archived list. The
certificate then provides \code{checkGen q x = true} for each
listed value. Together these give the needed disjunction for
every modulus in the family. The numerical search outside Lean
could propose a shorter list, but Lean would reject the equality
if a necessary entry were missing.

This route checks a sufficient analytic bound and a finite
list of exceptional generation outcomes. Even on these
moderate ranges it avoids certifying a separate analytic
proof at each of the 917,504 moduli.

\src{\hypertarget{ev-start-28}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/lower/LowerNumeric.lean}{\nolinkurl{LowerNumeric.lean}}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/lower/LowerUnified.lean}{\nolinkurl{LowerUnified.lean}}, and the family proof sources. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk1/NumericFamily1_00.lean}{\nolinkurl{NumericFamily1_00.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk1/ProofFamily1_00.lean}{\nolinkurl{ProofFamily1_00.lean}}.\hypertarget{ev-end-28}{}}
\subsection{Separating closed arithmetic from symbolic arguments}\label{case:71}
The generator emits separate modules for numerical calculations,
CRT lifts and family arguments. The numerical modules evaluate
the rational weights, budgets, row tests and exact bad lists.
Their proof terms are used in family modules that also import
the general correctness lemmas. The family modules assemble
the block acceptance result with the CRT witnesses for their
exceptional moduli. The final field module imports the assembled
family lemmas.

This division permits several independent numerical or lift
modules to compile in parallel. Its output is easier to diagnose
because a failed fixed equality has a smaller source context
than a complete field proof. The arrangement also reduces the
risk that a single long elaboration obscures the first failure.
The first two cutoff families from each field compiled in this
arrangement before the original full schedules were built.

The proof remains one dependency graph. Serialization records
the proof roots and their transitive axioms. A module compile
does not itself exercise the export format or the independent
checker, so the build and replay receipts are tracked
separately.

\src{\hypertarget{ev-start-29}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/replay_remaining.py}{\nolinkurl{replay_remaining.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/campaign-result.json}{\nolinkurl{campaign-result.json}}.\hypertarget{ev-end-29}{}}
\section{Preserving old residues while solving for a new factor}
Suppose that \(q=mn\) with \(m,n\) coprime and that a word in the admitted primes realizes a target modulo \(m\). Its residue modulo \(n\) will generally be wrong. If \(w\) is that word and \(a\) the desired unit, a new word should represent \(a w^{-1}\) modulo \(n\) and 1 modulo \(m\). Multiplying the two words preserves every earlier congruence. For a concrete example, work modulo 15 with letters 2 and 7 and target 8. The word 2 already equals 8 modulo 3. Modulo 5 the required correction is 4. The word \(7^2=49\) equals 1 modulo 3 and 4 modulo 5. Multiplication yields 98, which is 8 modulo 15. This example illustrates the induction step; it supplies no additional FM-06 checker result.
\[
\underbrace{2\cdot49\equiv2\equiv8\pmod3}_{\text{old residue preserved}},
\qquad
\underbrace{2\cdot49\equiv2\cdot4\equiv8\pmod5}_{\text{new residue attained}} .
\]

\subsection{Words in the allowed small primes}\label{case:72}
The pinned generator closure asks whether the multiplicative monoid started at the residue 1 reaches every unit of $\Z/q\Z$. Each finite word uses only letters from the original list \code{gensFor}. Since multiplication is taken modulo $q$, a particular word product witnesses one reachable residue. A proof of coverage assigns a word to every target unit.

The earlier lifting code uses an intermediate invariant \code{Covers q gs m}. For any natural number $a$ coprime to $q$, it requires a word $w$ in allowed letters $gs$ whose product is coprime to $q$ and congruent to $a$ modulo $m$. The full modulus is retained in the coprimality condition even when the residue comparison is small. This prevents a local witness from using letters that are invalid at a different factor.

At modulus one the empty word works, since every residue is congruent to 1. At the terminal stage $m=q$, an induction on the word shows that every original closure containing 1 contains the desired residue. The existing \code{check_of_cover} theorem gives precisely \code{checkGen q x = true} with the pinned \code{gensFor q x q}.
\src{\hypertarget{ev-start-30}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk11/UnitLift.lean}{\nolinkurl{UnitLift.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/lower/SeedLift.lean}{\nolinkurl{SeedLift.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk11/BFSComplete.lean}{\nolinkurl{BFSComplete.lean}}.\hypertarget{ev-end-30}{}}
\subsection{Choosing a correction on the next factor}\label{case:73}
Assume \code{Covers} for $m$ and let $n$ be the next prime-power factor of $q$, with $\gcd(m,n)=1$. For a target unit $a$ the previous stage supplies $w\equiv a\pmod m$. Because $w$ is a unit modulo $n$, it makes sense to ask for the correction $(w\bmod n)^{-1}(a\bmod n)$. Local coverage supplies a correction product $v$ having that residue.

The input restriction on every correction word is $v\equiv1\pmod m$. It holds for products of such words, and hence $wv$ retains the desired residue modulo $m$. Its new residue modulo $n$ equals $a$ by the choice of correction. Since $m$ and $n$ are coprime, the two congruences yield $wv\equiv a\pmod{mn}$. Concatenating two allowed words preserves membership and coprimality at the full $q$.

The certificate separates the search space into local stages without altering the original generator set. It may use a word of several small primes wherever the congruence-to-one restriction excludes individual primes with useful local residues. The proofs of membership, congruence, coprimality and local coverage bound exactly what the untrusted search may supply.
\src{\hypertarget{ev-start-31}{}\code{enlarge_seeds}, \code{enlarge_with_mask}, \code{Nat.modEq_and_modEq_iff_modEq_mul}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk11/UnitLift.lean}{\nolinkurl{UnitLift.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/lower/SeedLift.lean}{\nolinkurl{SeedLift.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0CRT.lean}{\nolinkurl{Chunk0CRT.lean}}.\hypertarget{ev-end-31}{}}
\subsection{Proposal search and proof obligations}\label{case:74}
The generator factors each exceptional modulus and chooses short words whose products are congruent to one at the previous factor. The generator also selects a local proof form depending on the residue group and an estimate of mask work. A numerical search can use modular group structure and estimates aggressively because no search result is inserted into the proof as an axiom.

For every selected word Lean independently verifies its individual letters, its full-modulus coprimality, and the identity required by the previous factor. A local theorem then proves coverage under a checked certificate. At the end the multiplication of stage factors, the original admissible primes and the exact cutoff are part of the proof of \code{checkGen}. A failed proposed property blocks construction of the corresponding theorem.

For this reason generation success is weaker evidence than certification. The whole-tail generator can produce thousands of candidate stages without checking all of the surrounding Lean block proofs. A reproducibility report should identify which numerical data have been rebuilt byte for byte, which Lean declarations were checked and which selected proof exports were accepted independently.
\src{\hypertarget{ev-start-32}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generate_chunk0.py}{\nolinkurl{generate_chunk0.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Stage.lean}{\nolinkurl{Chunk0Stage.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/full-tail-generation.json}{\nolinkurl{full-tail-generation.json}}.\hypertarget{ev-end-32}{}}
\subsection{Checking words above the earlier cutoff range}\label{case:75}
The earlier chunk 0 certificate used a prime-table identity
available below cutoff 300. The ranges of chunks 1--3 cross
that boundary. The current implementation applies the earlier
\code{FM06.Search.permitted} bridge, whose formal guards are
$2000\le q$ and $x\le700$. Both guards hold for these ranges.
For every certificate the kernel checks that the allowed list
consists of primes from the pinned table, at most the cutoff
and coprime to the modulus.

For a CRT word the kernel additionally checks the product's
residue modulo the accumulated factor and its coprimality
with the target modulus. These are finite checks at concrete
inputs. They ensure the local proof concerns a word in the
global group generated by the permitted small primes.
The cutoff expansion changes the admissibility route and does
not change the statement \code{checkGen q x = true}.

This choice lets the highest observed cutoff, 384, use a theorem
whose proposed output already has a verified interpretation
in the pinned generator list. The proof reads the pin at the
same revision as used in other fields.

\src{\hypertarget{ev-start-33}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk11/UnitLift.lean}{\nolinkurl{UnitLift.lean}}, the fixed Ankeny checker, and the generated lift files. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/certificates/Chunk0Lift00.lean}{\nolinkurl{Chunk0Lift00.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generate_chunk0.py}{\nolinkurl{generate_chunk0.py}} \textperiodcentered{} \evlink{https://github.com/senamakel/conjectures-lean/blob/129ad575cc65def1860a32a691e106dfe1601bd7/AnkenyCheck.lean}{\nolinkurl{AnkenyCheck.lean}}.\hypertarget{ev-end-33}{}}
\section{Selecting and testing a local representation}
At an odd prime power the units form a cyclic group. A witness of maximal order can certify the entire group with a small set of modular exponentiations. At a large power of two the generic method fails for a group-theoretic reason: modulo eight no unit has order four. A correct representation for odd prime powers could therefore reject every proposed single-generator certificate at this even factor. A second generator carrying the other coset restores exactly what was missing. Local certificate selection should respond to the structure of the group before it responds to timing.
\subsection{Bitmasks on small factors}\label{case:76}
For a small local modulus $n$, a natural number encodes the admitted set of residues by its bits. The initial bit marks 1. A closure step takes admitted residues and their products by a specified generator and combines the corresponding bits. Since a union preserves admission of the existing elements, one or more sweeps give successive subsets of the reachable residues. The concrete final check requires all residues coprime to $n$ to be admitted.

Soundness is proved before any particular factor is considered. A set of residues closed under the allowed multipliers and containing 1 must contain every marked residue, by induction on updates. Hence it must contain all local units when the bitmask test succeeds. Applying the pinned completeness theorem for reachability supplies the original fixed-point predicate, irrespective of the exact number of sweeps the proposal used.

This checker is compact when the local factor and sweep count are small. Even with that bound, iterating the same computation in one declaration makes the reduction sensitive to the implementation of the independent checker. The first new pilot supplied a numerical instance where that sensitivity mattered.
\src{\hypertarget{ev-start-34}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/claude/Chunk0/Mask.lean}{\nolinkurl{Mask.lean}}, \code{Chunk0CRT.enlarge_with_mask}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Stage.lean}{\nolinkurl{Chunk0Stage.lean}}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0CRT.lean}{\nolinkurl{Chunk0CRT.lean}}.\hypertarget{ev-end-34}{}}
\subsection{A full-order witness at an odd prime power}\label{case:77}
Let the unit group of the local factor $n$ have size $N$. The order $d$ of an admitted unit $g$ divides $N$. If $d<N$, the ratio $N/d$ has a prime divisor $p$, so $d$ divides $N/p$. It follows that $g^{N/p}=1$. Thus the checks
\[
 g^{N/p}\not\equiv 1\pmod n \qquad(p\text{ prime},\ p\mid N)
\]
imply that $g$ has full order and its powers cover every unit. For an odd prime power a full-order residue can exist, and its witness may be a product of allowed primes.

The computational proof verifies the cardinality identity, the prime divisors and the modular inequalities used in the argument. Checking only some of the prime divisors would not exclude every proper order. The calculated modular residue is also linked to the chosen generator word which preserved the previous factor. Both the full-order argument and this link are necessary to obtain local coverage for CRT lifting.

The pilot uses this proof for 93 stages. One of the later probes finds a full-order element that is a product of two candidates whose individual orders are smaller. The existence and verification steps remain separate: the checker validates the proposed word and the order proof given to it.
\src{\hypertarget{ev-start-35}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Stage.lean}{\nolinkurl{Chunk0Stage.lean}}, Lean order bridge and worked order-test receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0OrderProbe.lean}{\nolinkurl{Chunk0OrderProbe.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/order-probe/Chunk0OrderProbe.log}{\nolinkurl{Chunk0OrderProbe.log}}.\hypertarget{ev-end-35}{}}
\subsection{A checkpointed closure for larger even stages}\label{case:78}
The unit group of a high power of two need not have a single element of full order. For example, modulo 8 every odd residue squares to 1, while the group of units has four elements. Consequently a full-order witness is unavailable even when multiple admitted generators cover the whole group. A sequence of mask sweeps still provides a valid certificate.

Write $M_i$ for the proposed mask after $i$ sweeps and $F$ for one sweep. The generated theorem proves $M_{i+1}=F(M_i)$ in a separate declaration, the initial mask agrees with the pinned initial state, and the last mask marks all units. A compositional lemma for iteration connects the successive equalities to the original closure iteration. Each expensive reduction only needs to check one computed step.

This arrangement preserves the same reachability proof as an unbroken mask run. It caps the reduction concentrated in one declaration while allowing a larger supporting closure. Four of the first pilot's stages and ten of the subsequent width-four to width-seven tranche use the checkpoint route. The number depends on the chosen witness representation and the local work estimate.
\src{\hypertarget{ev-start-36}{}\code{closeN_succ_right}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Stage.lean}{\nolinkurl{Chunk0Stage.lean}}, segment generation metadata. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generation.json}{chunk0 generation record}.\hypertarget{ev-end-36}{}}
\subsection{Two words in place of a power-of-two mask}\label{case:79}
Suppose a local factor $n$ is divisible by four and its unit group has size $2N$. An allowed word residue $g$ has order $N$ when $N=2^{k+1}$, $g^{2^{k+1}}=1$ and $g^{2^k}\ne1$. Choose $g\equiv1\pmod 4$. Its cyclic subgroup stays in the residue class 1 modulo four, so any admitted $h\equiv3\pmod4$ lies outside that subgroup. The subgroup generated by $g$ and $h$ then has order strictly greater than $N$ and dividing $2N$. It is the full group. For the executable closure, Lean also proves that the generated monoid equals the generated subgroup because the ambient group is finite.

At $n=1024$ the group size is 512, and $g=77$ or $g=13$ satisfies $g^{128}\equiv513$ and $g^{256}\equiv1\pmod {1024}$. The first $g$ comes from the word $[7,11]$ with $h=7$. The second comes from $[13]$ with $h=11$. Their original whole-modulus generation goals are respectively \code{checkGen 15360 185 = true} and \code{checkGen 107520 268 = true}. The remaining CRT stages in each proof use unchanged small masks.

The Lean export checker accepted in 16.849 seconds. con-ron (\code{--verified}) accepted 9,580 declarations in 32.193 seconds. The 38,687,671-byte stream has SHA-256 \code{da2ae761c2462c1b3046d52800f178946bc09d97566ae01ac08580336f7c5393}. The exported theorem bodies and axiom inventory were independently scanned.

A separate numerical survey found a proposed pair for 837 even stages with local modulus at least eight. This includes all 51 checkpoint stages in the survey from 2,048. In the two examples the new proof uses two exponent comparisons per large stage in place of 13 and 20 mask sweeps. The survey identifies where the proof can be tried. Exact full-block certification remains a separate step for every modulus in the survey.
\src{\hypertarget{ev-start-37}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/even-order/Chunk0EvenOrder.lean}{\nolinkurl{Chunk0EvenOrder.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/even-order/replay_even_order.py}{\nolinkurl{replay_even_order.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/even-order/stream-audit.json}{even order stream inventory}.\hypertarget{ev-end-37}{}}
At an odd prime power a cyclic unit group can be covered by one full-order element. At a sufficiently large power of two a cyclic subgroup can have index two. The order test and a second word outside that subgroup account for the two cosets. The comparison on page~\pageref{case:82} records the eighteen local substitutions as separate controls and specifies which proof terms the measured full schedules used.

\section{When can one word replace a search?}\label{sec:direct-local}

The \hyperref[case:77]{previous construction} certified the order of a generator by excluding
proper divisors. Here we ask what happens if the proof instead stores
an exponent for each target residue. Both methods exploit the same
group structure. They ask the kernel to check different calculations,
and the timing study below compares explicit exponents with seed
search only. The earlier order test remains an unmeasured alternative
on these inputs.

A correction at a new factor need only realize the required residue
without disturbing the old one. The proof can therefore exploit an
especially simple certificate whenever a single admissible word
generates the entire local unit group. This distinction matters when
reducing the search algorithm inside the kernel becomes expensive.

\begin{principalresult}[Correction by a single word]
Let $mn$ divide $q$, let $m,n$ be coprime, and suppose that the
admitted letters already cover the units of $q$ modulo $m$.
Let $g$ be the product of a word in those letters with
$\gcd(g,q)=1$ and $g\equiv1\pmod m$. If each unit modulo $n$ has a
representative $g^k$ with $0\le k<\varphi(n)$, the admitted letters
cover the units of $q$ modulo $mn$.
\end{principalresult}

\textit{Proof.} Fix $a$ coprime to $q$ and let $u$ be the product
of a word coprime to $q$ with $u\equiv a\pmod m$. Since $n\mid q$,
the class of $u$ is invertible modulo $n$. Choose $k$ for the residue
$u^{-1}a\bmod n$. Append $k$ copies of the word for $g$, using the
empty word when $k=0$. Every letter is admitted and $ug^k$ is coprime
to $q$. We have $ug^k\equiv a$ modulo each factor, hence also modulo
$mn$ by coprimality. \hfill$\square$

For $q=1{,}221{,}990=2310\cdot529$ the product
$83\cdot167=13{,}861=6\cdot2310+1$ has residue $107$ modulo $529$.
For $q=1{,}444{,}170=2730\cdot529$, the product
$43\cdot127=5{,}461=2\cdot2730+1$ has residue $171$.
In either case $\varphi(529)=23\cdot22=506$.
A program proposes one exponent for each unit. Lean splits the
interval $[0,529)$ into singleton cases, verifies the modular equality
in each unit case, and discharges all other cases by a gcd calculation.
An induction on the exponent produces the word itself. The bound
506 appears as an explicit numeral in the two proofs.

The distinction between the two candidate words for the first lift
is instructive. The other product, $29\cdot239$, gives residue $54$.
Its order is only $253$, since $54^{253}=1$ while $54^{11}$ and
$54^{23}$ are both different from $1$ modulo $529$. Selecting the
first admissible word without checking coverage would miss half the
unit group.

The same construction applies to four further lifts. The table gives
the complete list of substitutions in the present build. At each row
the old modulus is $m$, the new factor is $n$, and the product of the
letters in the fourth column is $1$ modulo $m$. The final column is
the number of unit residues checked. No cyclicity assumption enters
the verification.

\begin{center}\small
\begin{tabular}{rrrlrr}
\toprule
$q$ & $m$ & $n$ & Word & $g\bmod n$ & $\varphi(n)$\\
\midrule
$1{,}221{,}990$ & 2310 & 529 & $[83,167]$ & 107 & 506\\
$1{,}444{,}170$ & 2730 & 529 & $[43,127]$ & 171 & 506\\
$1{,}288{,}770$ & 3570 & 361 & $[11,23,127]$ & 2 & 342\\
$1{,}667{,}820$ & 4620 & 361 & $[83,167]$ & 143 & 342\\
$1{,}971{,}060$ & 5460 & 361 & $[67,163]$ & 91 & 342\\
$1{,}924{,}230$ & 30 & 343 & $[61]$ & 61 & 294\\
\bottomrule
\end{tabular}
\end{center}
The two rows using $[83,167]$ illustrate why the certificate belongs
to a particular lift. The same product preserves both earlier moduli,
yet its exponent table changes with the new factor. The four additional
cases were chosen from files still to be rebuilt, using the availability
of a generating word. They are transfer tests on eligible examples.

\subsection{What the comparison establishes}

In the original proof the local search returns a Boolean. A soundness
lemma converts success into a word for each unit. The replacement
constructs these words directly and joins the existing argument at
that point. It leaves the final \code{checkGen} proposition intact.
It does not prove that the discarded Boolean calculation finished.
The change to \code{UnitLift} imports the prime table directly instead
of reaching it through the weight estimates. No proof body in that
file changed.

In a reduced import context, the 199 other numeric declarations in
the first affected file compiled together. The isolated calculation
for the remaining factor $529$ ended with signal 9. This localizes
the failed run without identifying who sent the signal or why.
The new two-case proof was exported separately. Stock Lean accepted
the 17,208,306-byte stream. In verified comparison mode con-ron
accepted 5,692 solution declarations and justified the conjunction
of the two requested conclusions. Changing the first cutoff from
392 to 391 in the challenge caused a type mismatch. The experiment
tests the sensitivity of statement matching. It leaves the truth of
the modified assertion undecided.

All 291 fallback statements compiled in Lean. The challenge takes
the theorem names, moduli and cutoffs from the original source files.
Its only import is the executable checker. The solution imports the
eleven rebuilt proof modules. The 26,835,885-byte solution export
contains every requested theorem and only the three standard axioms.
The stock kernel accepted this stream and con-ron justified all
291 obligations against the separate challenge in verified mode.
This result applies to the specified finite list. Its completeness for
a larger interval does not follow. The six-theorem comparison used
the original local proofs and contains none of these replacements.

\subsection{Scope for choosing a certificate}

The eleven source files specify 1,801 lifts for 291 moduli. We tested
each supplied correction word separately by enumerating its powers
modulo the new factor. In 1,411 lifts at least one listed word reached
every unit. Among the other 390 lifts, 139 have factor two, where the
empty word suffices. The remaining 251 have no single generator
\emph{among the words supplied}. This count cannot establish that
other admissible products fail. It also says nothing about how often
such a shortcut is available outside this selected collection.

To compare the cost of proving the same word-existence statement, we
selected the smallest eligible $q$ at each of
$n=7,13,19,31,49,81,121,169$. The eight lifts come from seven moduli.
One procedure verifies the original seed search and applies its soundness
lemma. A second supplies powers throughout. A third uses powers only
at $81$, $121$ and $169$. All three import the same lifting library.
Each timed batch checks all eight statements in a fresh single-worker
Lean process. Each method occupies each position once across the three
blocks. The runs include imports, elaboration and kernel checking.
They exclude certificate generation, object serialization and replay.

\begin{center}\small
\begin{tabular}{lrrrrr}
\toprule
& \multicolumn{3}{c}{Elapsed seconds} & Median & Median peak\\
Procedure & I & II & III & seconds & RSS (GiB)\\
\midrule
Seed search & 9.834 & 9.562 & 9.487 & 9.562 & 5.355\\
Powers & 5.068 & 5.452 & 5.055 & 5.068 & 4.703\\
Mixed & 4.789 & 4.793 & 4.652 & 4.789 & 4.726\\
\bottomrule
\end{tabular}
\end{center}

In all three blocks the mixed batch finished first. Its median time
was about half that of seed search. The source grew from 3,833 bytes
for search to 45,369 for the mixed proofs and 65,189 for powers
throughout. The mixed batch saved only 0.279 seconds at the median
relative to powers throughout, which had the smallest median peak
resident set. The comparison estimates the cost of these complete
proof strategies, including their different supporting lemmas.
With three repetitions on a deliberately selected batch, we cannot
infer an optimal switching point, a per-lift speedup, or a benefit
for the complete application. The two failed attempts on the original
$529$ computation in the reduced context supply no completed baseline
time for that factor.

\paragraph{A separate screen on larger moduli.}
The next three numeric source files supply 2,380 lifts for 344 distinct
moduli ranging from $2{,}102{,}100$ to $6{,}276{,}270$. Among these,
1,874 lifts admit a single generating word from the supplied list
($78.7\%$, compared with $78.3\%$ in the first collection). The
similar fractions disguise a change in the incidence of larger factors.
Only 46 of the 2,380 lifts meet both conditions used for powers in the
mixed pilot, namely $n\ge81$ and an eligible word. In the first
collection, 59 of 1,801 do. Even a large gain on those cases would
say little about the cost of the other lifts without measurements
of their relative contributions to total time. Both collections come
from the same construction. The second screen is a computational check
of the input lists, with no corresponding timing or replay claim here.

\src{The companion archive contains the Lean sources, source differences,
the case list derived from the earlier statements, the replay streams,
and the measured runs. The two-case comparison uses \code{exactPair}.
Its challenge imports the original executable definition of
\code{checkGen}. The same definition is shared by the solution, so
the comparison tests the proofs against the specified function and
does not audit the choice of that function independently.}

\section{Substitution and the limits of an optimization experiment}
\subsection{The selection rule for odd prime powers}\label{case:80}
At an odd prime-power stage, a single word with full unit-group
order can replace several expensive mask sweeps. The generator
makes that choice when the cost proxy $n \cdot s \cdot g$ reaches
512, where $n$ is the local modulus, $s$ the proposed sweep
count and $g$ the number of local generator words with a minimum
of one. This proxy controls representation choice and carries
no measured runtime guarantee.

A queue on residues proposes a full-order word if none of the
original words already has full order. Every proposed word is
a concatenation of approved constituent words. A Lean proof
checks the requisite modular powers at the prime divisors of
the group order. The kernel also checks the global word
conditions before using the local slice. Thus the finite queue
is a search heuristic. Its suggestions matter because the
independent mathematical obligation has an inexpensive
certificate.

The checked schedules use 382, 352 and 409 newly rendered
odd-order stages. Their streams also include the pre-existing
proofs selected at the frontier. The report counts those
uses separately so reuse is visible.

\src{\hypertarget{ev-start-38}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/generate_chunk0.py}{\nolinkurl{generate_chunk0.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/frontier/render_order_stages.py}{\nolinkurl{render_order_stages.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk1/generation.json}{chunk1 generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk2/generation.json}{chunk2 generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk3/generation.json}{chunk3 generation record}.\hypertarget{ev-end-38}{}}
\subsection{Transferring the sixteen frontier proofs}\label{case:81}
The earlier frontier run proved sixteen exact local statements.
It selected the saved stages with prime-power modulus at least
529. The new generator checks the triple $(q,n,\mathbf r)$,
where $\mathbf r$ is the literal tuple of generator residues.
It then uses the corresponding theorem body from the earlier
module. Sharing the same modulus alone would give insufficient
information to justify a reuse.

The three new fields use five, eight and three of these proofs.
The largest factor is 961 in chunk 1, 2,197 in chunk 2, and
1,331 in chunk 3. Two frontier examples had required a product
certificate, for 1,369 and for 729. Those theorems already
prove reachability for the original lists. The lift integrates
them directly, without changing the saved words at those stages.

The export audit looks for the named frontier declarations
in the transitive proof stream of each field. Verification of
their presence ensures the recorded reuse is present in
the checked artifact. It also provides a stricter guard
than matching the statement of the enclosing field.

\src{\hypertarget{ev-start-39}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/frontier/RemainingFrontier.lean}{\nolinkurl{RemainingFrontier.lean}}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/frontier/OrderProduct.lean}{\nolinkurl{OrderProduct.lean}}, and the stream inventories. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/frontier/remaining-frontier-result.json}{\nolinkurl{remaining-frontier-result.json}}.\hypertarget{ev-end-39}{}}
\subsection{Index-two order tests at the eighteen even stages}\label{case:82}
The original schedule proofs use seven, ten and one checkpointed
mask stages at even prime powers. An independent representation
control constructs a replacement pair of CRT words at each. If
the first word is 1 modulo 4 with order $n/4$, its generated group
has index two in the full unit group. A second word outside that
subgroup supplies the other coset. This is the same criterion
previously proved in the chunk 0 investigation.

At the largest stage, $q=591360$ and $n=512$. The two residues
are 13 and 19. Their roles are different: 13 generates the
index-two subgroup and 19 is 3 modulo 4. For other stages the
first word may be the product of two existing words. The product
is still 1 modulo the previously covered factor, so its use as a
candidate respects the CRT condition.

Both export checkers accepted the eighteen local theorems. con-ron (\code{--verified}) accepted 9,392 declarations. Lean took 5.482 seconds and con-ron (\code{--verified}) took 8.325 seconds.

The measured field proofs retain their recorded checkpointed
representations. The local comparison isolates a transfer of the
earlier algebraic criterion. A full matched replacement of those
stages would require new field streams and replay receipts.

\src{\hypertarget{ev-start-40}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/half-order/half-order-test-inputs.json}{\nolinkurl{half-order-test-inputs.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/half-order/RemainingHalfOrder.lean}{\nolinkurl{RemainingHalfOrder.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/half-order/result.json}{half order result}.\hypertarget{ev-end-40}{}}
The eighteen even-stage replacements answer an existence question about particular representations. Elapsed times for two entire schedules include all other factors, source elaboration, and imported theory. An estimate of a general speed improvement would require matched runs on identical inputs, control of cache and concurrency, and a predeclared timing measure. The independent word and order proofs retain value without that inference: they test a second mathematical description of the same finite group operation.
\chapter{From certified rows to the Bach and Miller theorems}\label{ch:join}
A proof of each entry in a spreadsheet is still compatible with a missing row. Exactly the same problem arises with a set of Lean declarations. The calculation for \([a,b)\) can be sound even if its successor begins at \(b+1\). At assembly the universal quantifier over moduli returns; the width and linkage proofs close that gap. The next layer tests whether the new proof is actually used by the theorem named in the report. This chapter proceeds through those two inspections before considering a primality algorithm.
\section{Linking the schedule and checking the consequence}
\subsection{Checking the width rule and terminal fuel}\label{case:83}
For each field \code{LowerClosed} combines all accepted family
lists with a balanced append tree. Acceptance is closed under
append because membership in a concatenated list belongs to
one of the arguments. A separate \code{decide +kernel} proof
checks both the length and the original linkage rule of the
joined list. The original checker theorem \code{chunk_of_linked}
then applies to the listed blocks.

The final transition of the Boolean recursion requires positive
fuel even if its argument has reached the upper endpoint. The
initial fuel for fields 1--3 is $H-a$, where their starts are $2^{17},2^{18},2^{19}$ respectively. The start $a=3$ belongs to field 0. After exactly 713,
712 and 711 transitions the remaining counters are 130,359,
261,432 and 523,577, respectively. The theorem checks the
length inequality needed for the positive terminal case.

This derivation keeps the schedule count separate from the
modulus count, which makes an off-by-one change detectable
before theorem composition. Soundness uses the pinned
\code{LLS.Check.checkChunk_sound} and therefore has the exact
same finite predicate as the upstream result.

\src{\hypertarget{ev-start-41}{}Original C2 fields and the three generated \code{LowerClosed} modules. \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Compute2/C2_1.lean}{\nolinkurl{C2_1.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Compute2/C2_2.lean}{\nolinkurl{C2_2.lean}} \textperiodcentered{} \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Compute2/C2_3.lean}{\nolinkurl{C2_3.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk1/LowerClosed1.lean}{\nolinkurl{LowerClosed1.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk2/LowerClosed2.lean}{\nolinkurl{LowerClosed2.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/chunk3/LowerClosed3.lean}{\nolinkurl{LowerClosed3.lean}}.\hypertarget{ev-end-41}{}}
\subsection{Original checker equalities and finite soundness}\label{case:84}
\begin{center}\small\begin{tabular}{@{}lrrrr@{}}
\toprule
Field & Export bytes & Lean (s) & Con-ron (s) & Declarations\\
\midrule
1 & 307,005,734 & 969.361 & 914.576 & 67,061\\
2 & 312,161,778 & 959.543 & 957.853 & 67,889\\
3 & 311,982,539 & 252.815 & 244.897 & 69,583\\
\bottomrule\end{tabular}\end{center}

Each field export includes four selected theorem bodies:
\code{closed}, \code{sound}, \code{all_blocks} and \code{row_count}.
The closed equalities carry the 1, 2 and 3 intervals with
the original constants and their endpoints. Soundness gives
\code{LLS.Good2 q} for every $q$ on the corresponding interval.

Three proof roots per field depend on the standard three axioms.
The row count is axiom-free. The serialized axiom declarations
are exactly \code{propext}, \code{Classical.choice}, and
\code{Quot.sound}. The theorem closure is assessed in the serialized
stream as well as in the original kernel readback. Together
these checks provide a source-to-proof correspondence for
the result reported in the table.

The declaration counts come from the con-ron (\code{--verified}) verdict.
They include imported lemmas required by the selected proof
bodies. The Lean replay uses the same bytes and records its
kernel verdict independently.

\src{\hypertarget{ev-start-42}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/chunk1/LowerClosed1.log}{\nolinkurl{LowerClosed1.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/chunk2/LowerClosed2.log}{\nolinkurl{LowerClosed2.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/chunk3/LowerClosed3.log}{\nolinkurl{LowerClosed3.log}}.\hypertarget{ev-end-42}{}}
\subsection{The all-input finite partition}\label{case:85}
The conditional consequence starts with a finite join that
partitions $3\le q<2^{2500}$. For $q<2^{17}$ it uses the complete
chunk 0. The next three branches terminate at $2^{18}$,
$2^{19}$ and $2^{20}$ and use these new exact checker proofs.
The later branches remain the finite replacements from the
earlier studies. The original partition points and their order
are retained.

The source comparison starts from the published
\code{Chunk0Consumers.lean}. It substitutes exactly three
branch expressions. Each new certificate is also checked
against an explicitly power-notation version of the original
checker proposition. These type matches protect the connection
to the pinned fields when source readback uses literal numeral
endpoints. The exact statements and inventories are printed
in the same Lean session as the older statements.

The result establishes the specified finite predicate across
the original finite range. The proof dependency uses analytical
budget certificates and explicit generator proofs. No separate
premise about any finite field is added to the consequence types.

\src{\hypertarget{ev-start-43}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/consumers/RemainingConsumers.lean}{\nolinkurl{RemainingConsumers.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/consumers/source-delta.json}{consumers source comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/RemainingConsumers.log}{\nolinkurl{RemainingConsumers.log}}.\hypertarget{ev-end-43}{}}
\subsection{The fifteen original chunk entries}\label{case:86}
The original schedules partition the finite modulus range. In the
checker, $m$ controls logarithm precision and $w$ controls block width.
A block starting at $a$ ends at
$\min\{H,a+\max(1,\lfloor a/2^w\rfloor)\}$, where $H$ is the
field's exclusive upper endpoint. Field 13 uses $w=4$.
In field 14, $w=0$ makes each step double $a$.
The table counts the original blocks before any split or grouping.
The earlier records cover chunk 0 and chunks 4 through 14. The current
experiment supplies the three intervening schedules.

The intermediate endpoints $3\cdot 2^{20}$ and $3\cdot 2^{21}$
occur in the pinned partition. The endpoint $2^{100}$ separates the
last two fields and is part of their original statements. Using these
exact boundaries ensures that each soundness theorem applies across
its specified range, including the first modulus in every field.

\begin{table}[htbp]
\centering\small\renewcommand{\arraystretch}{0.92}
\begin{tabular}{@{}rrrrrr@{}}
\toprule Field & Lower endpoint & Upper endpoint & $m$ & $w$ & Original blocks\\ \midrule
0 & 3 & $2^{17}$ & 1,024 & 10 & 6,579\\
1 & $2^{17}$ & $2^{18}$ & 1,024 & 10 & 713\\
2 & $2^{18}$ & $2^{19}$ & 1,024 & 10 & 712\\
3 & $2^{19}$ & $2^{20}$ & 1,024 & 10 & 711\\
4 & $2^{20}$ & $2^{21}$ & 1,024 & 10 & 711\\
5 & $2^{21}$ & 3,145,728 & 1,024 & 10 & 416\\
6 & 3,145,728 & $2^{22}$ & 1,024 & 10 & 295\\
7 & $2^{22}$ & 6,291,456 & 1,024 & 10 & 416\\
8 & 6,291,456 & $2^{23}$ & 1,024 & 10 & 295\\
9 & $2^{23}$ & $2^{24}$ & 1,024 & 10 & 711\\
10 & $2^{24}$ & $2^{25}$ & 1,024 & 10 & 711\\
11 & $2^{25}$ & $2^{26}$ & 1,024 & 10 & 711\\
12 & $2^{26}$ & $2^{27}$ & 1,024 & 10 & 711\\
13 & $2^{27}$ & $2^{100}$ & 1,024 & 4 & 835\\
14 & $2^{100}$ & $2^{2500}$ & 64 & 0 & 2,400\\
\midrule
\multicolumn{5}{l}{Total original scheduled blocks} & 16,927\\
\bottomrule\end{tabular}
\caption{All fifteen original finite fields, with inclusive lower and
exclusive upper endpoints. Counts precede any certificate split or grouping.
The field verification matrix linked below maps these fields to the
recorded export and checker receipts.}
\label{tab:finite-schedule}
\end{table}

The 16,927 blocks encode certified budgets and generation obligations
over intervals (Table~\ref{tab:finite-schedule}). The upper endpoint in each row becomes the next lower
endpoint. The finite join produces \code{LLS.Good2 q} throughout the
union, and the analytic tail takes over at the last excluded endpoint.

\src{\hypertarget{ev-start-44}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/baseline/evidence/finite-range-manifest.json}{\nolinkurl{finite-range-manifest.json}}, the original \evlink{https://github.com/senamakel/lls-grh/blob/649ccd812871bba1c41e7a9783ac267d4bdce574/LLS/Bach2/Finite2.lean}{\nolinkurl{Finite2.lean}}, and the paired field verification matrix. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reproduction/export-matrix.csv}{\nolinkurl{export-matrix.csv}}.\hypertarget{ev-end-44}{}}
\subsection{Bach and Miller with the explicit premise}\label{case:87}
The conditional Bach theorem takes the Dirichlet nonvanishing
premise and returns \code{Ankeny.BachSubgroupBound 2}. It splits
off the case of modulus below 3, then applies the finite
predicate and the pinned consequence lemma below $2^{2500}$.
At and above that endpoint the analytic tail applies. The
Miller conclusion follows from the pinned transformation
\code{Miller.miller_of_bach}.

Lean prints only \code{propext}, \code{Classical.choice}, and \code{Quot.sound} for the finite join and both new conditional theorems. The previous three native constants are absent from all three inventories.

The premise is a hypothesis in each resulting theorem type.
The list from \code{\#print axioms} records global constants
on which the Lean declarations depend. These are distinct
logical roles. At this checkpoint the analytic discharge was a separate obligation,
with the same pinned GRH provider as in the earlier study \cite{prior}.
The conditional theorem types and finite obligations were preserved when
the analytic premise was subsequently supplied in the completed
shorter-provider composition of Section~\ref{sec:short-provider}.

The theorem types retain
the stated witness domain for the unit-subgroup bound. Bach's
reported sharp nonunit constant concerns another statement
\cite{bach,lls}.

\src{\hypertarget{ev-start-45}{}Full conditional theorem types, source comparison, and axiom inventories. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/RemainingConsumers.log}{\nolinkurl{RemainingConsumers.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/consumers/source-delta.json}{consumers source comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/axiom-delta.json}{\nolinkurl{axiom-delta.json}}.\hypertarget{ev-end-45}{}}
At the two conditional roots the premise and conclusions stayed $P\to B_2$ and $P\to M_2$. The number of extra native axioms fell from fifteen to zero. What changed was the evidence consumed by the finite branch for $3\le q<2^{2500}$. The analytic tail continues from $q=2^{2500}$. The two roots described here are conditional, and Section~\ref{sec:short-provider} supplies $P$ in the completed joint export.

\src{\hypertarget{ev-start-46}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/campaign-result.json}{\nolinkurl{campaign-result.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/axiom-delta.json}{\nolinkurl{axiom-delta.json}}.\hypertarget{ev-end-46}{}}

\section{Which proof did the checkers receive?}
\subsection{What changes when a proof is exported}\label{case:88}
The source build establishes a Lean declaration. To exercise it independently the exporter must select precisely that declaration and include its proof body together with the transitive dependencies it uses. A missing requested root, wrong export namespace or placeholder can otherwise obscure the scope of a successful checker run. The independent scan examines the actual serialized roots and declarations rather than inferring success from the exporter invocation alone.

The main segment stream has 277,645,629 bytes and SHA-256 \code{7d0132482e247bb343753648a210e0dfc46b15c9b4f093d3ddad93d351f4463b}. The subsequent width transition stream has 279,075,635 bytes and SHA-256 \code{fba3474a276d96532e4ff1b782877604dd47c037a70cdc88b587038a2e9a0c35}. The third is 284,175,009 bytes with SHA-256 \code{eedc65f247770e49d6d6780603a5a0fa60f70170f89af03cdb58dce591e128f0}.

The streams share hundreds of megabytes of upstream dependency closure even when the studied range is narrow. Publishing the exact reproducible source, root selection and evidence hashes makes byte verification feasible without putting generated ephemeral streams into source control. The published commands rebuild those streams on the recorded toolchain and write the checker logs to a separate scratch directory.
\src{\hypertarget{ev-start-47}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/audit_stream.py}{\nolinkurl{audit_stream.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/replay_segment.py}{\nolinkurl{replay_segment.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/segment/stream-audit.json}{segment stream inventory}.\hypertarget{ev-end-47}{}}
\subsection{Binding checker results to exact streams}\label{case:89}
A successful exporter invocation only establishes that a file
was produced. The audit verifies the identities of the selected
proof bodies and reads the serialized axiom inventory.
Both checkers consume the same byte stream for each verified
field. The Lean recheck invokes the default kernel on that
stream. con-ron (\code{--verified}) independently installs and checks
its declarations. This procedure tests different implementations
against a common encoded theorem.

The combined conditional export has 1,010,030,680 bytes. Lean accepted it in 3515.436 seconds. con-ron (\code{--verified}) accepted 347,891 declarations in 22208.648 seconds. Its serialized axiom inventory contains exactly the three standard axioms. The stream contains the original chunk 0 proof and the new replacements for chunks 1 through 3. An earlier concurrent attempt ended after con-ron reported 251,000 of 346,646 records. Neither kernel issued a verdict in that attempt. The reported acceptance times belong to sequential replays, each starting at the beginning of the identical export. The macOS process counters give lower bounds of 15,571.988 core-seconds for con-ron and 3,027.190 for Lean. The record gives the last observation before each process exited.

The wall times describe the local execution. Multiple builds
and replays overlapped, with worker counts recorded in the
receipts. The original conditional export contained 598,805,484 bytes. The joined export is 411,225,196 bytes larger. This difference is obtained by subtraction and has no separate stream or checker verdict. Both totals include shared imported declarations. Consequently, the
observed wall times measure the cost of those concrete
runs. A meaningful comparison of certificate representations
would hold worker allocation, toolchain, root selection and
workload fixed.

\src{\hypertarget{ev-start-48}{}Stream hashes, exact exporter arguments, and terminal checker receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/baseline/logs/final-conditional-export.json}{\nolinkurl{final-conditional-export.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/export.json}{\nolinkurl{export.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/leanchecker.json}{\nolinkurl{leanchecker.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/evidence/consumers/conron.json}{\nolinkurl{conron.json}}.\hypertarget{ev-end-48}{}}
\subsection{Sources and movable build directories}\label{case:90}
The reproducibility package keeps the frozen factor-budget
surveys, small-prime word inputs, generators and their selected
proof sources. Regeneration checks the exact sources and data
before Lean compilation. The replay commands require the
recorded Lean and dependency pins and prior compiled support
modules. The prerequisites are separated from the scratch
directories that will contain the new exports.

Module search order matters when different builds contain the
same module name. The commands use the verified compact
chunk 0 path for the downstream composition. The export
audit requires the associated proof bodies, as well as each
frontier theorem used by a new field. This keeps the actual
artifact and its stated lineage aligned.

The academic archive contains an editable LuaLaTeX source,
the rendered report, the original cover mark, and the code and
evidence needed to repeat the record checks. Large serialized
streams are produced locally from the proof sources. Their byte
sizes and SHA-256 values identify the measured runs.

\src{\hypertarget{ev-start-49}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/REPRODUCTION.md}{remaining reproduction guide} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/SHA256SUMS}{Project file checksums} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reproduction/export-matrix.csv}{\nolinkurl{export-matrix.csv}}.\hypertarget{ev-end-49}{}}
\section{A total primality interface and a conditional correctness claim}
For an odd \(n>1\), write \(n-1=2^s d\) with \(d\) odd. A strong test checks \(a^d\bmod n\) and the ensuing squaring chain. Any nonunit \(a\) supplies a rejecting base immediately: a positive power equal to \(1\) or \(-1\) would make \(a\) invertible modulo \(n\). This covers a case the subgroup theorem describes indirectly. The executable wrapper separately handles \(n<2\), the prime 2, and even \(n>2\). It caps the bases at \(n-1\); including \(n\) would reject a prime. These boundary cases are part of proving a total all-input interface from an odd-composite witness theorem.

With \(b\) input bits, the square-chain implementation considers \(O(b^2)\) bases with \(O(b)\) modular multiplications each. Writing \(M(b)\) for the multiplication cost gives \(O(b^3 M(b))\) for that portion under comparable modular-reduction cost. The separate computation of a tight real-logarithm floor needs its own analysis. The Python implementation bounds \(\log n\) between rationals and accepts the exact floor only when the two endpoint floors coincide. The Lean theorem accepts an integer cutoff \(B\) with a proof that it includes \(\lfloor2\log^2n\rfloor\). Chapters~\ref{ch:executable-miller}--\ref{ch:unlimited-cutoff} establish the
rational enclosure, exact-floor computation and pointwise termination for
the Lean reference. The universal refinement of the separately maintained
Python program to that reference remains a separate question.

The all-input Lean adapter's export comprised 28,573 declarations and passed both checkers. An executable comparison produced 20,002 verdicts. That denominator counts test verdicts; it cannot discharge the universal refinement step. The majority of the conditional algorithm is classical number theory. This investigation's change concerns explicit interfaces and the trusted basis of selected proof terms, with no claim of priority for deterministic primality testing \cite{miller,bach}.
Chapters~\ref{ch:executable-miller}--\ref{ch:unlimited-cutoff} follow the executable interface from a bounded precision budget to a terminating exact reference.

\chapter{Finding what the provider theorem uses}\label{ch:provider}
Chapters~\ref{ch:provider}--\ref{ch:standard} trace the larger community-port
route and the verification methods developed along it. The completed joint
proof uses Sernau's shorter development in Section~\ref{sec:short-provider}.

A natural first move is to open the source of the public theorem. That move succeeds and still leaves two sizable experiments. The compiler must load the imported environment to elaborate the declaration. The exporter must serialize the dependencies actually used by the proof term. An import and a term reference are different edges in different graphs. The former explains why a small wrapper reaches many files. The latter explains why a proof checker can in principle inspect less than the full import graph. Neither graph alone determines the mathematical meaning of the target.
\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}lXX@{}}\toprule
Question & Object inspected & Scope\\\midrule
What loads? & Imports from \code{Main} & 149,395 project modules in the transitive import graph.\\
What is referenced? & Stored declaration values in the inspected owner & 199 of 204 local declarations reached. Traversal stopped at the object boundary with 224 external names.\\
What is assumed? & The type of each selected declaration & A hypothesis can appear as a parameter, even in a theorem with only the three global axioms.\\
\bottomrule\end{tabularx}
\caption{Three questions about one formal development. Import, expression and hypothesis counts have different meanings.}\label{tab:graph-reading}\end{table}

\section{The wrapper, the theorem, and a moving first failure}
\subsection{What it would take to supply the premise}\label{case:91}
The unmodified LLS wrapper imports two modules from a separate provider
repository, its main theorem module and a specific module for the class
number formula. Its third import is LLS. The compiler must load each
import's dependencies even when a particular declaration uses only a
small part of them. Counting the source files by directory would give no
way to tell how much of the provider the wrapper actually loads.

We compared all 149,396 Lean sources in the provider archive to their
blobs at the exact Git revision. We gave the complete text of each file
to the header parser used by Lake in Lean 4.36.0. Following the resulting
imports from \code{Main} reached 149,395 provider modules and 725,379
distinct internal directed edges. These modules contain 872,021,066 bytes
of Lean source. Their headers name 355 distinct external modules
directly. The class-number root reaches six provider modules, all of
which are already in the main closure. Removing that explicit import
would therefore save zero provider modules while \code{Main} remains.

As an independent inventory check, we compared the provider's public
compiled-module manifest with the release's immutable Lake map. All
149,395 names matched provider source modules. The one source outside the
map was the challenge specification. We downloaded the two
wrapper-root archives and checked their SHA-256 values. Those checks
establish the identity of available artifacts. Acceptance of the
provider's main theorem requires its own proof replay.

\src{\hypertarget{ev-start-50}{}Pinned provider Git tree, Lake header inventory and public cache map in \code{provider-interface/}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/provider-input-inventory.json}{\nolinkurl{provider-input-inventory.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/provider-import-closure.json}{\nolinkurl{provider-import-closure.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/ReadHeaders.lean}{\nolinkurl{ReadHeaders.lean}}.\hypertarget{ev-end-50}{}}
\subsection{The exact premise and the class-number import}\label{case:92}
The consumer and the provider use different Lean constants for their
Dirichlet nonvanishing propositions. Both quantify over a positive
modulus, a Dirichlet character and a complex argument with real part
strictly greater than one half. The principal character and the pole
at one are handled through the same disjunction. A change in any of
these details could prevent the provider's theorem from filling the
consumer's premise.

We compiled both original statement sources and proved equality of
their propositions by reflexivity. The second theorem sends any proof
of the provider proposition directly to the consumer. In a separate
control we changed the lower threshold to one. Lean rejected the same
reflexivity argument for the altered proposition. This tests the
criterion of definitional equality. Logical equivalence would require
a separate argument. Both kernels accepted the premise export. con-ron (\code{--verified}) checked 51,927 declarations. Both kernels also accepted both supporting class-number results in a separate export of 541,432,409 bytes. Both kernels accepted the original class-number declaration in isolation. Stock Lake built the original LLS library in 12,739.796 wall seconds after its numerical prerequisites were available. A second check with building disabled succeeded in 21.295 seconds. All 151 pinned project files matched the source archive before and after the build.

The class-number branch supplies ancillary analytic facts. An ideal-class
point and an identity involving a Dirichlet $L$-value enter the wrapper
through this branch. Its six source modules can be built using the
pinned Mathlib installation. The full Dirichlet nonvanishing proof
remains the mathematical input needed to remove the conditional
hypothesis from Bach and Miller.

\src{\hypertarget{ev-start-51}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/ProviderPremise.lean}{\nolinkurl{ProviderPremise.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/ChangedThreshold.lean}{\nolinkurl{ChangedThreshold.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/evidence/premise/result.json}{premise result}.\hypertarget{ev-end-51}{}}
\subsection{The first proof dependency of the provider theorem}\label{case:93}
The public cache makes it possible to distinguish two questions about a
large formal development. Which modules must a standard source import load?
Which declarations occur directly in the proof of a particular theorem?
For the first question, we traced the imports parsed from pinned source.
For the second, we used Lean's module reader on the compiled artifacts
selected by the immutable cache manifest. The reader inspected the public,
server and private parts in order. It recorded constants appearing in the
theorem's type separately from those in its stored proof body.

The recorded inspection gives one direct proof constant for the Dirichlet nonvanishing theorem, \code{UpperTheory.FinalTheorems.everyCharacter}. Its declaring module reaches 149,390 provider modules in the source import graph. Importing this declaration directly would remove only five of the 149,395 modules reached from Main. After restoring the two small auxiliary modules and the immediate theorem module, the first missing branch reaches 127,550 project modules. Determining how many declarations are reachable through proof terms requires a separate transitive traversal. Retrying the original wrapper with the newly built LLS object and the same four provider cache objects produced the same first missing provider module.

The wrapper experiment used the unmodified source on each attempt. We
supplied the rebuilt class-number branch and the compiled statement, then
varied which additional provider objects were available. Strictly adding
objects allowed the import to proceed to a later dependency. A missing
import at line one precedes elaboration of the target theorem. Such a
failure measures what that local environment could load. Testing the
mathematical proof requires the declarations reached from its body and
an independent kernel verdict on the resulting export.

\src{\hypertarget{ev-start-52}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/probe_wrapper.py}{\nolinkurl{probe_wrapper.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/ReadProofEdges.lean}{\nolinkurl{ReadProofEdges.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/ReadModule.lean}{\nolinkurl{ReadModule.lean}}.\hypertarget{ev-end-52}{}}
\subsection{Moving the first failing import}\label{case:3}
We ran the pinned compiler on the original LLS wrapper. The source, compiler, compiled LLS library, and previously built class-number module were held fixed. A search directory contained only the provider modules supplied at that stage. Empty top-level namespace directories resolved Lean's name lookup to a specific missing file. They contained no declarations. The result of interest was the first missing module reported by the same compiler invocation.

\begin{measures}
\rowv{Provider modules supplied}{First missing module (name suffix)}
\midrule
\rowv{4}{\code{EveryCharacterOfLiteratureOfVWin}}
\rowv{5}{\code{AdelicAnalysis.Imports}}
\rowv{2,625}{\code{PadicCyclotomicFields.GcohTop}}
\end{measures}

The fifth archive was exactly 490,474 bytes. Its digest matched the manifest. Supplying it moved the failure into its own imports. We then restored the complete 2,620-module project closure of the newly reported child. On the next invocation the compiler advanced into another branch. Each of the three runs exited with status 1 during dependency loading. This gives a reproducible diagnosis of the first missing input under three controlled configurations.

A continuation supplied 25,786 modules. Its next missing module, \code{VolGeOfHilbertSamuel}, has a 16,623-module project closure of which 2,448 were still absent. These counts measure standard imports under the stated search path.

\src{\hypertarget{ev-start-53}{}Original wrapper SHA-256 \code{d0455ece9203cc5f868669a53d47302a2b2dbb8f376758f36ce3473f17920693}, ordered wrapper diagnostics, and restored-input manifests. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-original.json}{\nolinkurl{wrapper-original.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-diagnostics.json}{\nolinkurl{wrapper-diagnostics.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/compact-restore.json}{\nolinkurl{compact-restore.json}}.\hypertarget{ev-end-53}{}}
\subsection{Where the stored proof goes}\label{case:4}
The provider's public name for $p$ is \code{LFunction_ne_zero_of_half_lt_re}. Reading its stored value in the prior study found one directly used constant, \code{UpperTheory.FinalTheorems.everyCharacter}. Following the recorded proof-body references into the row construction reaches \code{UpperTheory.LiteratureTheorems.every_character_of_literature_of_vWin}. Its declaring file contains 614,479 source bytes and directly imports 5,308 distinct project modules. Its recursive project import closure contains 127,550 modules including the declaring file itself.

Lean's module reader finds the type in the public and server parts. The private part contains its value. The type mentions three constants. The value mentions 28 distinct constants directly, including conjunction projections and several locally named results. We traversed value references inside this particular object, beginning at the theorem. The traversal reached 199 of its 204 distinct stored declarations and encountered 224 distinct names outside the object. Names outside include both mathematical declarations and language-level constituents.

The source graph determines what a standard import must load. The value traversal shows which stored names appear as constants in a term, up to the explicit stopping rule at the module boundary. A value reference can point to a proposition definition, an instance, a projection, or a theorem with arguments. An exact path is evidence of syntactic use. A transitive axiom inventory and the mathematical interpretation of each named declaration require further examination.

\src{\hypertarget{ev-start-54}{}Stock module reader \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/ReadModule.lean}{\nolinkurl{ReadModule.lean}}, three-part readback, transitive local value-name catalog, and source import graph. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/frontier-summary.json}{\nolinkurl{frontier-summary.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/remaining/provider-interface/provider-import-closure.json}{\nolinkurl{provider-import-closure.json}}.\hypertarget{ev-end-54}{}}
A reference can name the proposition \code{NadelVanishingPair}. A height projection can consume a proof of a bundled premise. Following either reference alone leaves open how the caller supplies its argument.\footnote{A definition of type \code{Prop} names a proposition. An inhabitant has that proposition as its type. A theorem may in turn take such an inhabitant as a parameter.} The published terminal theorem type and the proof-bearing root audit answer the question for the root.

\section{A selected sample with known selection bias}
The branching experiment conditions on a source owner being discoverable and on the size of its import closure. These rules make small cases feasible and reproducible, but they privilege accessible and comparatively modest branches. Interpreting 25 targets as 25 independent replications of the full premise would add an assumption: that the unexamined declarations behave like the selected ones. The selection mechanism actively works against that assumption. Instead each name receives a narrow positive claim that survives later increases in scope.
\subsection{Choosing tractable declarations}\label{case:5}
Starting with the 224 names encountered outside the restored object, we searched pinned sources for plausible owners. The search used declaration syntax and short names, excluded routine constructors, and intersected candidate owners with the object's direct project imports. This produced 263 name--owner pairs. Matching the last component of a name is a discovery procedure. The formal names displayed by Lean and the module in which each resides provide stronger checks of the association.

For the branch experiment we selected names having a unique textual source candidate and an owner whose transitive project import closure contains at most 500 modules. There were 25 names and 23 distinct candidate owner modules. The largest selected closure contains 491 project modules and the smallest 11. The union contains 2,795 modules. This overlap permits one combined harness to import the branches and query their exact types and axiom readbacks.

One recorded path runs from the literature theorem through \code{published_results_first} and \code{logDerivOne} to \code{GlobalTheory.LogDerOneProof.logDerOne_holds}. A second runs through the arithmetic collection and its local vanishing argument to \code{GlobalTheory.Published.NadelVanishingPair}. The latter declaration itself has type \code{Prop}. A definition naming a proposition leaves the question of its inhabitation open. Both examples preserve real links in the compiled term, and their different types determine what a successful replay can establish.

\src{\hypertarget{ev-start-55}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/locate_frontier.py}{\nolinkurl{locate_frontier.py}}, branch-owner table, the individual value paths, and the Lean readback for the 25 requested names. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/owner-audit-500.json}{\nolinkurl{owner-audit-500.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/checkers/readback.log}{\nolinkurl{readback.log}}.\hypertarget{ev-end-55}{}}
\subsection{Two mathematical branches in the formal source}\label{case:6}
The stored-object audit confirmed the fully qualified names in their actual owners. Across 23 owner modules it found 23 theorem declarations and two definitions of propositions. The distinct paths from the recovered local theorem to the 25 endpoints comprise 54 ordered value-reference edges. Some value subexpressions are themselves types. Thus even an exact edge can denote use of a proposition in a proof term without asserting it as an independent lemma.

Consider \code{GlobalTheory.LogDerOneProof.logDerOne_holds}. Its result is the source proposition \code{LogDerOne}. This requires a real constant $C$ such that, for each $q>1$ and primitive complex Dirichlet character $\chi$ modulo $q$,
\[
  \left\| \frac{L'(1,\chi)}{L(1,\chi)} -
     Z_\chi \right\| \le C\log(3q).
\]
Here $Z_\chi$ is specifically the stored expression \code{zsum} applied to $\chi$, $0$, $1$, and $\rho\mapsto1/(1-\rho)$. This local identification leaves the package's conventions for the zero sum intact.

For \code{UpperTheory.Lit.linnik}, the result is the proposition \code{GlobalTheory.Published.Linnik}. It requires positive real constants $C,L$ such that, for all positive coprime integers $a,q$, the infimum of the primes $p\equiv a\bmod q$ is at most $Cq^L$. The source also states the equivalent formulation asserting the existence of such a bounded prime and proves nonemptiness in the coprime case. These examples explain what two selected declarations say. The other 23 retain exactly the quantified arguments in their own type readbacks.

\src{\hypertarget{ev-start-56}{}Owner and proof-edge audit, exact source blobs for \code{LogDerOne} (line 16) and \code{Linnik} (line 13), and the selected theorem readbacks. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/owner-audit-500.json}{\nolinkurl{owner-audit-500.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/branches-500.json}{\nolinkurl{branches-500.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/checkers/readback.log}{\nolinkurl{readback.log}}.\hypertarget{ev-end-56}{}}
\subsection{Reading the selected declarations}\label{case:11}
The harness imports the selected owner modules. For each fully qualified name it asks Lean for both its type and its transitive axiom list. All 25 names resolved. In the recorded run each axiom list contained exactly the three standard Lean axioms. The harness completed in 301.670 wall seconds. The child process used 6.338 user and 49.287 system CPU seconds and reached 1,834,614,784 bytes of resident memory. These timings describe this invocation on a shared workstation. An earlier timing wrapper could not read a host clock setting. The measured run recovered child usage from the operating system when the process exited.

The result has to be read at the granularity of a declaration. For example, \code{grothendieckDeformation_of_lifting} takes premises for Abelian de Rham theory and lifting theory. A projection such as \code{ArithHilbertSamuel.volNef} takes a record of hypotheses. Five selected theorem signatures have explicit hypotheses. Their types retain these arguments. The proposition definitions selected in the same run exercise another part of the exporter. Both have a defining expression and a type identifier. Reading that expression back makes it possible to check the declared proposition without crediting the experiment with a proof that it holds.

The Lean import and type readback establish the first checkpoint. At the Mac selection checkpoint the paired checkers had no joint verdict for these names. The later Linux joint-25 run supplied one (Chapter~\ref{ch:linux}). Acceptance requires independent readings of the exact exported types and values, a full axiom scan, and successful termination of each checker on the identical bytes.

\src{\hypertarget{ev-start-57}{}Branch harness, root-by-root type and axiom output, command receipts, and statement-level export dispositions. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/replay_branches.py}{\nolinkurl{replay_branches.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/BranchReadback.lean}{\nolinkurl{BranchReadback.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/branches-500.json}{\nolinkurl{branches-500.json}}.\hypertarget{ev-end-57}{}}
\section{Two kinds of mistaken identity}
A public theorem type can remain stable when a change in the compiler's perceived source root modifies private constant names in the proof expression. Two byte-identical unfinished files can also agree completely while omitting the theorem whose checking motivated the export. These are different failure mechanisms. The first needs a controlled source reconstruction and comparison of proof terms. The second needs an existence test for the exact root record, its kind, and its value. The following controls expose both without changing the substantive claim.
\subsection{Recompiling two theorem owners}\label{case:9}
We rebuilt the owners of the logarithmic-derivative and least-prime theorems from their original sources. We checked both files against their Git blob identities and compiled them in a fresh directory using the pinned project options. Their dependencies came from verified archive objects. Each owner's own module lay outside the transitive closure of its imports. An earlier attempt stopped after a nested pretty-printer option was serialized as a dictionary. The measured run used the project's dotted option name.

For each target, we read the theorem from its rebuilt object and the cached object. We compared its name, universe parameters, type, and proof. Strict expression equality includes binder names and annotations. We also tested alpha-equivalence. Comparing the type from one object with the proof from the other gave a negative control, which returned false in both cases.

The two owners compiled in 123.005 and 160.128 wall seconds, respectively. For both targets the universe parameters and complete type expressions matched. Both pairs of proof expressions differed even under alpha-equivalence. Across the two owners, 0 of six file-part hashes matched.

A changed proof expression can still inhabit the same type. Independent comparison of the fresh and cached closures requires each to be exported and submitted to the checkers.

\src{\hypertarget{ev-start-58}{}Exact owner sources, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/rebuild_two_owners.py}{\nolinkurl{rebuild_two_owners.py}}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/CompareTheorem.lean}{\nolinkurl{CompareTheorem.lean}}, component hashes and expression comparisons. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/source-build-two.json}{\nolinkurl{source-build-two.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/source-build-two-differences.json}{evidence two-owner differences}.\hypertarget{ev-end-58}{}}
\subsection{Private names and the source-root control}\label{case:10}
The first source build reproduced the two public theorem types, while its proof expressions differed from the archived terms. We compared their sets of referenced constants, then walked paired expressions to locate the first subexpression that differed under alpha-equivalence. In the logarithmic-derivative pair, each term used 375 distinct named constants. Three appeared only in the cached term and three only in the rebuilt term. In the least-prime pair each used 193 and the corresponding counts were two and two.

In each pair the first divergence was a reference to a generated private proof helper. The cached name began with \code{_private.src.Development}, whereas the first reconstructed name began with \code{_private.Development}. Alpha-renaming bound variables does not identify differently named global constants. This gave a specific perturbation to test. We held the two sources, imports, toolchain and listed compilation options fixed while changing the source root used for module naming from the source directory to the repository directory.

Using the repository as source root reproduced the exact cached types and proof expressions for both theorems. All six file-part digests matched. The controlled naming change therefore accounts for the observed discrepancy in these two owners.

A separate export selected the first reconstructed pair of proof terms. Both checkers accepted its 731,120,730-byte stream under the three standard axioms. Lean took 386.735 wall seconds. con-ron (\code{--verified}) accepted 80,338 declarations in 359.656 seconds.

\src{\hypertarget{ev-start-59}{}Term-shape comparison, first-divergence paths and constant inventories, source-root reconstruction control, and separate fresh-owner replay receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/source-build-two-differences.json}{evidence two-owner differences} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/source-build-reporoot.json}{\nolinkurl{source-build-reporoot.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/fresh-checkers/result.json}{fresh checkers result}.\hypertarget{ev-end-59}{}}
\subsection{Can both kernels accept an incomplete target list?}\label{case:12}
We used the same pinned toolchain to compile two elementary implications. The first returns its given proof of \(p\). The second takes proofs of \(p\) and \(q\) and returns the first. The exporter received the two fully qualified theorem names in that order. Both proof bodies use ordinary bound variables and introduce no axioms. Their simplicity lets us change the boundary of a short stream while holding its proof terms fixed.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XXX@{}}\toprule
Input & Roots sought / complete & Stock Lean / con-ron\\\midrule
1,535 bytes, full & 2 / 2 & Accepted / accepted (0 / 0).\\
772 bytes, record boundary & 2 / 1 & Accepted / accepted (0 / 0).\\
1,530 bytes, inside a record & 2 / 1 intact, last malformed & Rejected / rejected (1 / 3).\\
\bottomrule\end{tabularx}
\caption{Two requested theorems in a fixed order. At the record boundary, the separate root audit detects the missing second theorem. Both checkers detect malformed input.}\label{tab:omission}\end{table}

Both kernels accepted the full export. We next retained the exact bytes through the first complete theorem record. Both kernels again exited successfully and printed their acceptance messages. The independent scan for the two requested names identified the absent second proof. Finally, we removed five bytes from the original stream, cutting inside the final theorem record. Lean and con-ron terminated with different nonzero statuses. The root scanner encountered a malformed declaration.

These controls distinguish three observations available to a researcher. A checker can validate every declaration supplied to it. A parser can detect a damaged record. Comparing the declared names and their proof bodies against the experiment's requested list detects a complete, well-formed prefix that omits a target. We retain the requested list, the serialized type and value references, and both terminal checker records for the provider study.

\src{\hypertarget{ev-start-60}{}The ZIP includes the Lean control, all three byte streams and six checker receipts in \code{manuscript/evidence/omission}. We replayed all six invocations when preparing this edition. The saved outputs and binary hashes appear in \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/omission/editorial-replay.json}{\nolinkurl{editorial-replay.json}}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/omission/result.json}{omission result}.\hypertarget{ev-end-60}{}}
\subsection{What did the second export actually reproduce?}\label{case:7}
The two attempts used the same compiled Lean harness and requested the same 25 declarations in the same order. The second attempt reached exactly the byte count of its predecessor. After the workstation restarted, we compared both files. Their common SHA-256 covered all 2,417,868,800 saved bytes. Each file contained 24 complete named declaration records and ended 42 bytes into another record. The final requested theorem, Linnik's, had no complete record. Neither exporter left a terminal success status.

Shortly before the restart, a one-second sample recorded the exporter worker in Lean's reference-release routine in 44 of 47 observations. The other three observations reached the allocator's free routine. This identifies activity during the sample. It gives neither a bound on time to completion nor a cause for the restart.

The original wrapper experiment was also interrupted. All 2,448 archives identified by the preceding ordinary-file diagnostic had been recovered against the pinned cache manifest. The new wrapper process left an empty output log. Archive recovery and successful elaboration of the consumer have separate evidentiary requirements.

\src{\hypertarget{ev-start-61}{}Saved-stream index, restart observation, extraction manifest and byte-identical partial-export digests. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/interrupted-index.json}{\nolinkurl{interrupted-index.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/restart-observation.json}{\nolinkurl{restart-observation.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/source-order-prefix.json}{\nolinkurl{source-order-prefix.json}}.\hypertarget{ev-end-61}{}}

\subsection{How can a smaller export preserve the claim?}\label{case:8}
The first three selected theorem bodies ended at byte 687,122,739 of the interrupted stream. Copying through that position retains a sequence of complete declarations together with their preceding dependencies. We checked the copied bytes against the original and independently required the three exact names, declaration kinds, types and value identifiers. The requested names include the logarithmic-derivative theorem and two metaplectic representation statements. The earlier two-theorem export overlaps at the logarithmic-derivative theorem.

Stock Lean accepted the smaller stream in 173.213 seconds. con-ron (\code{--verified}) accepted it in 89.017 seconds. The complete axiom set again comprised propositional extensionality, classical choice and quotient soundness.

We assigned the other 22 names to ten disjoint groups. Each has at most three specified roots and at most 500 provider modules in the union of their source imports. Common Mathlib dependencies remain present in multiple exports. We therefore count verified names by set union. Each verdict applies to the independently audited file given to its checker. The provider's final nonvanishing conclusion requires a separate proof. These bounded experiments preserve a useful intermediate result if the host stops during a later group.

\src{\hypertarget{ev-start-62}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/bounded-provider-plan.json}{\nolinkurl{bounded-provider-plan.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/bounded/saved-first-3/stream-audit.json}{saved first 3 stream inventory} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/bounded/saved-first-3/leanchecker.json}{\nolinkurl{leanchecker.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/bounded/saved-first-3/conron.json}{\nolinkurl{conron.json}}.\hypertarget{ev-end-62}{}}

The incomplete-target control changes how one reads every later green checker result. Each checker validates the stream it receives. Neither can infer the investigator's intended list from a command recorded elsewhere. Before reading a verdict as acceptance of a named proof we therefore require a separate target audit on precisely those bytes. The joint experiment in Chapter~\ref{ch:linux} gives this test a list of 25 roots; the full attempt in Chapter~\ref{ch:limits} gives it one different and much more expensive root.
\chapter{Independent replay under a bounded selection}\label{ch:linux}
Any experiment on a named group makes three distinct choices: mathematical statements, proof objects, and computing environment. Changing the host but holding the first two fixed supplies evidence about reproducibility across platforms. Changing the targets while holding toolchain and runner class fixed explores variation with the proof closure. Changing targets and environment together confounds those questions. The following results make these distinctions at the level of each comparison.
The first matched test selected \code{GlobalTheory.LogDerOneProof.logDerOne_holds} and \code{UpperTheory.Lit.linnik}. An arm64 Mac and an x86-64 Linux runner produced the same 731,120,730 bytes. The digest establishes identity across the two hosts. The two kernel verdicts establish acceptance of the proof-bearing records in those bytes. We then selected tractable owners along recorded expression references. Their import closures overlap, so adding their separate sizes counts some dependencies repeatedly.\footnote{GB and MB use powers of ten. GiB and MiB use powers of two. A peak reported at process exit and the largest value seen in periodic samples have different meanings.}

\src{\hypertarget{ev-start-63}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/linux-runner-results/comparison.json}{Two-root platform comparison}.\hypertarget{ev-end-63}{}}

\section{Establishing a cross-platform reference}
\subsection{Replaying two named theorems on Linux}\label{case:19}
Could an independent Linux runner reproduce the Mac result from public pinned inputs? We selected the same two declarations, in the original order, from provider commit \code{507a75d91d131d627b380df4e32f6e9fb21dd067}. The first has type \code{GlobalTheory.Mem.An.LogDerOne}. The second has type \code{GlobalTheory.Published.Linnik}. The selection covers 492 provider source modules. The dependency manifest also fixes the Mathlib revision. Both hosts compiled the two defining files from source against compiled imports, using the same Lean compiler commit.

The Linux run compared the complete type and axiom readback with the Mac log, exported the two names together and located each theorem's type and proof identifiers in the stream. The stock Lean checker and con-ron (\code{--verified}) each accepted it. Con-ron counted 80,338 declarations. Both roots depend on \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The export contained exactly the same bytes on both platforms. Its length was 731,120,730 bytes. The matching SHA-256 digest binds both named roots, their types and proof terms, and every serialized dependency.

The source files and dependency versions fix the mathematical comparison. Host-specific binary hashes identify the executables used in each run. These two declarations test the replay procedure. The separate provider and consumer exports appear in Chapters~\ref{ch:iowa} and~\ref{ch:standard}.
\src{\hypertarget{ev-start-64}{}GitHub Linux job and terminal verdicts. The machine-readable comparison records the stream hashes, both named roots and the Mac receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-runner-results/FM06-Two-Provider-Linux-Replay-2026-12-02.zip}{pilot ZIP, \nolinkurl{linux-success.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-runner-results/comparison.json}{linux runner results run comparison}.\hypertarget{ev-end-64}{}}
\subsection{Time and memory by stage}\label{case:20}
Each row reports one execution on each host. Seconds are elapsed wall time. Memory is the maximum resident set of the timed child process, expressed in GiB. The Linux driver converted the kernel's KiB units to bytes before comparison. The checkers ran successively on the same saved export. Con-ron used two jobs on both platforms.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak GiB}\\
& Mac & Linux & Mac & Linux\\\midrule
First source file & 123.00 & 3.50 & 1.61 & 4.93 \\
Second source file & 160.13 & 6.51 & 1.65 & 5.15 \\
Readback & 283.05 & 3.00 & 1.83 & 7.23 \\
Export & 625.50 & 34.28 & 1.90 & 7.87 \\
Lean checker & 386.74 & 145.40 & 0.82 & 1.34 \\
con-ron (\code{--verified}) & 359.66 & 92.08 & 1.09 & 1.89 \\
\bottomrule\end{tabular}\end{center}

The ratio of Mac to Linux elapsed time for the export and both checkers together was 5.05. Acquisition, cache restoration and monitoring overhead outside those three processes are excluded from this ratio. The Linux job spent 97.86 seconds preparing its inputs. Its driver recorded 387.02 seconds from the start of preparation through both verdicts. The Mac experiment recorded individual stages under its existing workload, so this comparison cannot isolate processor architecture, storage performance or cache warmth. A single replay on each machine establishes a reproducible example and supplies a baseline for testing larger groups.
\src{\hypertarget{ev-start-65}{}Stage receipts in \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-runner-results/comparison.json}{\nolinkurl{comparison.json}}. Each record gives the command, status, CPU time where available, wall time and memory units.\hypertarget{ev-end-65}{}}
\subsection{What the bounded replay can size}\label{case:21}
The standard Linux runner exposed 4 logical CPUs and 15.61 GiB of RAM. Its working filesystem started with 84.77 GiB available. At the lowest sampled point it had 72.95 GiB available, a reduction of 11.82 GiB. After preparation, the pilot's working directory occupied 10.69 GiB on disk. The filesystem measurement also includes package caches outside that directory and any concurrent changes on the volume.

The inherited soft and hard open-file limits were 65,536 and 65,536 per process. The initial attempt restored all pinned inputs but stopped when the monitor tried to enumerate a process's descriptors. The successful retry recorded restricted access and continued. The runner denied access to the per-process descriptor directory during 6 of the six stages. Counts from those stages are incomplete. The largest observed count was 12. Short-lived descriptors between samples can raise the true peak. The proof commands and immutable research inputs were identical across attempts. The earlier Mac run lacks contemporaneous per-stage descriptor counts and disk sampling, which prevents a matched comparison for those quantities.

The two-root replay establishes a measured working set for this export. The full provider adds over one hundred thousand modules, and its remaining ordinary files alone were projected to require about 56.55 GiB before export scratch. A broader measured export would determine whether peak memory or simultaneous open files increase with the dependency closure. The disk requirement can already be budgeted separately for compiled objects, temporary working space and saved streams.
\src{\hypertarget{ev-start-66}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-runner-results/comparison.json}{\nolinkurl{comparison.json}}, the first attempt's log, and the dated provider restore projection. The workflow uses the standard Ubuntu 24.04 x86-64 runner. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-runner-results/FM06-Two-Provider-Linux-Replay-2026-12-02.zip}{pilot ZIP, \nolinkurl{linux-attempt-1.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/join-storage-projection.json}{\nolinkurl{join-storage-projection.json}}.\hypertarget{ev-end-66}{}}
\section{Norms, scalar extensions, and reductions between statements}
\subsection{What the Hasse, Landherr and Kudla replay establishes}\label{case:22}
The frozen schedule placed three theorems in its second bounded group. The first yields \code{GlobalTheory.Published.HasseNormSt}. Its defining file treats the square case separately. In the remaining case it chooses a finite set of places and applies a global norm criterion to a unit satisfying the local conditions. The second theorem yields the conjunction \code{GlobalTheory.Published.Landherr} and \code{GlobalTheory.Published.LandherrSt}. Both components apply a previously formalized implication to the first theorem. Rebuilding the Hasse file before the Landherr file preserves that dependency.

The third target yields \code{GlobalTheory.Published.KudlaSplittingSplitUnitary}. Its proof constructs a representation and draws on separate lemmas for smoothness, intertwining and preservation of the relevant function space. The source manifests count 122, 157 and 255 reachable provider modules for the three targets. Counting their union once gives 410 modules. These counts exclude Lean and Mathlib. The earlier two-theorem pilot required 492 provider modules.

For each target, the Linux job compiled the immutable source file and checked its exact type and axiom readback against the archived Mac text. The joint export contained a theorem record with a proof value for every requested name. Both checkers accepted it. con-ron (\code{--verified}) counted 92,187 declarations. The export's axiom declarations were \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
\src{\hypertarget{ev-start-67}{}Frozen selection \code{bounded-02}, immutable owner-file hashes, six lines of type and axiom readback, and the joint stream receipt in \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-02/comparison.json}{\nolinkurl{comparison.json}}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-02/inputs.json}{linux bounded 02 frozen inputs}.\hypertarget{ev-end-67}{}}
\subsection{How the two Linux workloads compare}\label{case:23}
Both GitHub jobs used the same Linux Lean 4.36.0 release archive and produced matching hashes for Lean, its exporter and both checkers. Each exported its named targets together, then ran the stock checker followed by con-ron (\code{--verified}) with two jobs. The workloads differ in their mathematical targets. This comparison therefore describes the two recorded jobs. It cannot isolate the effect of adding a theorem while holding the proof graph fixed.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Pilot & Group 02 & Pilot & Group 02\\\midrule
Readback & 3.00 & 3.25 & 7.23 & 7.15 \\
Export & 34.28 & 48.54 & 7.87 & 7.78 \\
Stock checker & 145.40 & 263.98 & 1.34 & 1.40 \\
con-ron (\code{--verified}) & 92.08 & 139.12 & 1.89 & 2.26 \\
\bottomrule\end{tabular}\end{center}

The three source compilations took 8.51 seconds in aggregate, compared with 10.01 seconds for two different source files in the pilot. The export and both verification processes took 451.63 seconds together, compared with 271.76 seconds, a ratio of 1.66. The full driver, including dependency preparation and export inspection, took 560.07 seconds against 387.02. All times come from monotonic clocks. The peak memory reported for each stage is the Linux kernel's maximum resident set for the direct child process. The run with 410 provider modules produced 875,069,526 bytes and 92,187 declarations, compared with 731,120,730 bytes and 80,338 declarations for the two-theorem pilot.
\src{\hypertarget{ev-start-68}{}Normalized stage and resource receipts in \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-02/comparison.json}{\nolinkurl{comparison.json}}. The exact commands and terminal verdicts are retained in the archived GitHub logs.\hypertarget{ev-end-68}{}}
\subsection{Disk occupancy, descriptors and the next group}\label{case:24}
The new job started with 84.77 GiB of available disk and reached a sampled minimum of 72.98 GiB. Its high-water increase in occupied space was 11.79 GiB, compared with 11.82 GiB for the pilot. The driver sampled available space on the working volume twice per second. That figure includes caches outside the working directory and any other changes to the same filesystem. The job's largest stage-level resident set was 7.78 GiB, compared with 7.87 GiB for the pilot.

The soft and hard limits were 65,536 and 65,536 descriptors per process. Both runs sampled each timed child every quarter second. Under the pilot rule, sampling stopped after the first access denial for that child. This produced observed maxima of 12 descriptors in this group and 12 in the pilot. The new monitor also counted successful observations after temporary denials. The highest such observation across all stages was 12. Briefly opened files between samples may raise the true peak. File-descriptor counts and memory-mapped pages measure different resources.

At the group 02 checkpoint, the saved prefix and first two scheduled groups covered nine distinct names in the 25-name schedule. The earlier two-theorem pilot separately covered Linnik, bringing the distinct named total with checker evidence to ten. At that checkpoint the next scheduled group, \code{bounded-03}, contained three targets across 348 provider modules. Sizing the full provider at that stage required measurements beyond these bounded exports, particularly the growth in working storage and the largest individual proof.
\src{\hypertarget{ev-start-69}{}Successful Linux verification job. The historical run archive includes both Linux job logs, the frozen selection, the comparison program, and the editable report. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-02/FM06-Bounded-02-Linux-Replay.zip}{group 02 ZIP, \nolinkurl{group.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-02/FM06-Bounded-02-Linux-Replay.zip}{group 02 ZIP, \nolinkurl{pilot.log}}.\hypertarget{ev-end-69}{}}
\subsection{Three targets in two source files}\label{case:25}
Group 03 brings together a change-of-coefficients argument and two presentations of a Chebotarev result. The first target, \code{bhattScholze_coeff} in namespace \code{GlobalTheory}, proves an implication. Its premise is the provider's integral Bhatt--Scholze statement. Its conclusion is the corresponding crystalline-lattices statement. The defining proof restricts scalars on a lattice over a finite extension, establishes the required finiteness and spanning properties, and applies the integral input. Kernel acceptance verifies that passage with its premise intact.

The Chebotarev file supplies both remaining declarations. The proof of \code{chebotarevDegreeOne'} constructs a degree-one place outside a specified finite set and checks the Frobenius restriction. In the same file, \code{cheb_holds} obtains the provider's \code{GlobalTheory.TwSys.Cheb} formulation by applying one direction of an equivalence to that result. Their common source was compiled once. The exporter was asked for both names, and the stream audit located separate theorem records with proof values for each.

The two owner closures have 266 and 269 provider modules. They share 187, giving 348 distinct modules before the separate Mathlib and Lean dependencies. The exact type and axiom readbacks for all three targets agreed with the preserved Mac readbacks. Both Linux checkers accepted their joint export, and con-ron (\code{--verified}) counted 93,016 declarations.
\src{\hypertarget{ev-start-70}{}Frozen \code{bounded-03} selection, source-file hashes and exact type strings in \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-03/inputs.json}{\nolinkurl{inputs.json}}. The machine-readable comparison gives each root's type and proof-value identifiers. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-03/comparison.json}{bounded 03 run comparison}.\hypertarget{ev-end-70}{}}
\subsection{Checker time and resident memory}\label{case:26}
The groups used the same Linux verification driver, release archive, Lean compiler commit and checker binaries. Each job ran on a standard GitHub Ubuntu x86-64 runner with four logical CPUs. The runner image revisions differed: group 02 used 20261129.29.1 and group 03 used 20261122.23.1. The driver restored the pinned dependencies, compiled the owner files, checked the printed statements, exported the requested roots together and audited the stream. It then passed that same file to stock Lean and to con-ron (\code{--verified}) with two jobs.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 02 & Group 03 & Group 02 & Group 03\\\midrule
Readback & 3.25 & 3.00 & 7.15 & 7.16 \\
Export & 48.54 & 32.78 & 7.78 & 7.79 \\
Stock Lean & 263.98 & 224.20 & 1.40 & 1.37 \\
con-ron (\code{--verified}) & 139.12 & 119.86 & 2.26 & 2.23 \\
\bottomrule\end{tabular}\end{center}

The two source compilations in group 03 took 25.02 seconds in total. Group 02's three compilations took 8.51 seconds. Setup took 92.11 and 89.07 seconds respectively. The export and both checks together took 376.85 seconds for group 03 and 451.63 for group 02. End to end, the drivers recorded 500.93 and 560.07 seconds. The stream contained 847,680,759 bytes, compared with 875,069,526 bytes for group 02. These are two workloads with different dependency graphs. A change in elapsed time alone cannot identify the cost of a particular lemma or establish a scaling law in the number of source modules.
\src{\hypertarget{ev-start-71}{}The two complete GitHub job logs and the replayable comparison program give stage times in seconds, process memory in bytes and tool identities by SHA-256. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-03/FM06-Bounded-03-Linux-Replay.zip}{group 03 ZIP, \nolinkurl{group.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-03/FM06-Bounded-03-Linux-Replay.zip}{group 03 ZIP, \nolinkurl{bounded-02.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-03/FM06-Bounded-03-Linux-Replay.zip}{group 03 ZIP, \nolinkurl{compare.py}}.\hypertarget{ev-end-71}{}}
\subsection{What group 03 adds to the provider audit}\label{case:27}
Group 03 began with 84.69 GiB of available disk. The minimum recorded on the working filesystem was 72.88 GiB. The resulting high-water increase in occupied space was 11.81 GiB, compared with 11.79 GiB in group 02. The driver sampled the whole working volume twice per second, including package caches. The largest measured resident set of a single timed child was 7.79 GiB in group 03 and 7.78 GiB in group 02. These measurements describe disk occupancy and process memory separately.

The soft and hard per-process file limits were 65,536 and 65,536 for group 03. In group 02 they were 65,536 and 65,536. The highest observed descriptor counts were 12 and 12, respectively. The driver sampled each timed child at quarter-second intervals. A temporarily inaccessible process directory or a file opened and closed between observations can hide a peak. The comparison records both readable and denied samples for every stage.

All three named declarations use \code{propext}, \code{Classical.choice} and \code{Quot.sound}. At the group 03 checkpoint, the saved prefix and groups 01--03 covered twelve names in the schedule. The independent Linnik replay brought the distinct count to thirteen. The next group contained the single \code{chevalleyUnits'} target. At bounded-03 the full provider and discharged applications had separate, outstanding replay obligations. Chapters~\ref{ch:iowa} and~\ref{ch:standard} record their eventual dispositions.
\src{\hypertarget{ev-start-72}{}Group 03 GitHub job and verdicts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-03/comparison.json}{\nolinkurl{comparison.json}} binds the resource measurements, stream digest, root identities and prior group receipt.\hypertarget{ev-end-72}{}}
\section{Local-to-global arguments in the bounded selection}
The Chevalley case joins congruence information before taking a power in a unit group. The local cohomology and reciprocity cases that follow use different arithmetic objects and a different proof closure. They belong in the same comparison because they exercise the same receipt format on distinct mathematical constructions. The analogy does not identify their lemmas with the elementary finite-unit argument in Chapter~\ref{ch:cert}.
\subsection{A single modulus for all units}\label{case:28}
Let \(E\) be a number field with ring of integers \(\mathcal O_E\), and let \(m,b\) be positive integers. The provider's Chevalley units theorem asserts that there exists a positive rational integer \(a\), coprime to \(b\), such that
\[
  u\in\mathcal O_E^\times,\qquad u\equiv1\pmod{a\mathcal O_E}
  \quad\Longrightarrow\quad
  u=v^m\ \text{for some }v\in\mathcal O_E^\times.
\]
One \(a\) works simultaneously for all such \(u\). The power root \(v\) may depend on \(u\). The divisibility test takes place in the ring of integers, while the coprimality of \(a\) and \(b\) is ordinary integer coprimality. For \(m=1\), the proof takes \(a=1\) and uses \(u\) itself for the root. Positivity excludes \(m=0\).

The source handles a prime-power exponent first. It chooses an auxiliary cyclotomic field and a finite Galois extension containing suitable roots of units. For each element of the Galois group it uses the degree-one Chebotarev theorem to select a place away from the auxiliary exponent and \(b\), with a prescribed Frobenius restriction. The product of the selected place norms gives \(a\). The avoidance condition makes this product coprime to \(b\). A unit congruent to one modulo \(a\) satisfies a local condition at every selected place. The proof uses Frobenius fixation and descent to obtain a root in \(E\), then proves that both the root and its inverse are integral.
\src{\hypertarget{ev-start-73}{}Provider revision \code{507a75d91d13}. The statement and proof are separate source files. The reproducibility archive lists both Git objects, SHA-256 digests and permanent links in \code{source-links.json}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-04/FM06-Bounded-04-Linux-Replay.zip}{group 04 ZIP, \nolinkurl{source-links.json}}.\hypertarget{ev-end-73}{}}
\subsection{How Chebotarev enters the replay}\label{case:29}
For coprime positive exponents \(m_1,m_2\), the proof multiplies their two admissible moduli. A unit congruent to one modulo the product then has representations \(u=v_1^{m_1}=v_2^{m_2}\). Choose integers \(s,t\) with \(m_1s+m_2t=1\). Because the unit group is abelian, the element \(v_2^s v_1^t\) raised to \(m_1m_2\) equals \(u^{m_1s+m_2t}=u\). The existing prime-power case and induction on the exponent establish the general assertion.

The formal target is \code{GlobalTheory.Published.chevalleyUnits'}. Its printed type names the proposition \code{GlobalTheory.Published.ChevalleyUnits}. We inspected the definition of this proposition to determine the quantifier order and the ring in the congruence condition. The proof source explicitly invokes \code{chebotarevDegreeOne'}, a root previously checked in group 03. Of the 277 provider modules in group 04, 269 have identical archive records in group 03. Eight are unique to group 04 in this comparison, and 79 are unique to group 03. These counts describe provider imports before including Lean and Mathlib.

The Linux runner restored the group's pinned archives, rebuilt the theorem owner and exported the Chevalley root. The proof stream contained 88,661 declarations according to con-ron (\code{--verified}). Stock Lean also accepted the same stream. The exported root had both a type and a proof value. Its axiom readback matched the Mac record exactly and listed \code{propext}, \code{Classical.choice} and \code{Quot.sound}. These checks establish the named dependency within the larger provider investigation.
\src{\hypertarget{ev-start-74}{}\evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/InertiaEigenvalues/ChevalleyUnits.lean}{Pinned proof source}. The workflow records the export SHA-256 and both terminal verdicts. The two input manifests permit a direct comparison of module archive identities. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-04/inputs.json}{linux bounded 04 frozen inputs} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-04/comparison.json}{bounded 04 run comparison}.\hypertarget{ev-end-74}{}}
\subsection{Resource use for the Chevalley export}\label{case:30}
Both runs used the same pinned compiler, exporter and checker binaries on a standard four-CPU Ubuntu runner. Both reported image \code{20261122.23.1}. Each group ran once from a fresh restore. The group 04 proof stream contained 806,658,443 bytes compared with 847,680,759 in group 03.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 03 & Group 04 & Group 03 & Group 04\\\midrule
Export & 32.78 & 35.28 & 7.79 & 7.75 \\
Stock Lean & 224.20 & 189.43 & 1.37 & 1.35 \\
con-ron (\code{--verified}) & 119.86 & 111.60 & 2.23 & 2.09 \\
\bottomrule\end{tabular}\end{center}

The entire driver took 425.90 seconds for group 04 and 500.93 for group 03, including setup and compilation. The largest resident set of any timed process was 7.75 GiB and 7.79 GiB, respectively. The highest observed increases in occupied disk were 11.72 and 11.81 GiB on the working filesystems. Disk sampling occurred twice per second. File descriptors were sampled every quarter second. Group 04 reached 12 observed open files and group 03 reached 12. Both soft and hard limits were 65,536 in group 04 and 65,536 in group 03. Short-lived open files may escape sampling.

At the group 04 checkpoint, thirteen selected names had scheduled receipts. The independent Linnik replay brought the distinct total to fourteen of 25. Group 05 was next in the schedule. At bounded-04 the full provider and discharged applications had separate, outstanding replay obligations. Chapters~\ref{ch:iowa} and~\ref{ch:standard} record their eventual dispositions.
\src{\hypertarget{ev-start-75}{}Group 04 job and logs. The archive pairs both original logs with an offline program that reconstructs the resource comparison and checks the theorem and axiom records. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-04/FM06-Bounded-04-Linux-Replay.zip}{group 04 ZIP, \nolinkurl{group.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-04/FM06-Bounded-04-Linux-Replay.zip}{group 04 ZIP, \nolinkurl{bounded-03.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-04/FM06-Bounded-04-Linux-Replay.zip}{group 04 ZIP, \nolinkurl{compare.py}}.\hypertarget{ev-end-75}{}}
\subsection{Cohomological finiteness over a local field}\label{case:31}
Fix a prime \(\ell\) and a finite intermediate extension \(K\) of \(\mathbb Q_\ell\) inside the designated algebraic closure. Let \(r>0\), and let \(M\) be a finite discrete \(\mathbb Z/\ell^r\mathbb Z\)-module with a continuous action of the absolute Galois group of \(K\). The proposition \code{LocalFinitenessK} requires
\[
   H^i(K,M)\ \text{finite}\ (0\le i\le 2),\qquad
   H^n(K,M)=0\ (n\ge 3).
\]
Lean expresses the second assertion by saying that each higher group is a subsingleton. Any two elements are equal, and the group contains zero. Finiteness in the lower degrees allows nontrivial cohomology.

The selected declaration \code{top_locfin} applies \code{locfin_of} to the local-field data. That proof realizes \(M\) as a finite discrete representation in the comparison theory. Equivalences identify the provider's cohomology with that theory's groups in degrees zero, one and two. Finiteness transfers along those equivalences. For higher degrees a further comparison transfers the local-field subsingleton result. The source also declares a theorem called \code{top_tate}, with its own duality statement. The frozen selection requests \code{top_locfin} alone from this file.

The local target and the global reciprocity target enter the provider through different sequences of proof references. The selection file records the path to the local target through the provider's local finiteness input. Seeing the local result in this context distinguishes this dependency from the full nonvanishing theorem that motivates the audit.
\src{\hypertarget{ev-start-76}{}The frozen source index identifies the declaration in \code{GcohTop}, the comparison proof in \code{GcohFin}, and the definition of \code{LocalFinitenessK}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-05/FM06-Bounded-05-Linux-Replay.zip}{group 05 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/CompanionTheory/AutomorphicTheory/PadicCyclotomicFields/GcohTop.lean}{\nolinkurl{GcohTop.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/CompanionTheory/AutomorphicTheory/PadicCyclotomicFields/GcohFin.lean}{\nolinkurl{GcohFin.lean}}.\hypertarget{ev-end-76}{}}
\subsection{The Artin map and the inverse Frobenius convention}\label{case:32}
For a number field \(E\) and its algebraic closure \(\Omega\), the global target asserts the existence of a homomorphism from the idèles of \(E\) to the topological abelianization of its absolute Galois group. The provider specifies five properties. The map is an open quotient map. Its kernel is the closure of the subgroup generated by the diagonal image of \(E^\times\) and the embedded identity component at the infinite places. Three local conditions describe the images of units and uniformizers and the closure of the full local image.

At a finite place, the images of local units are exactly the abelianized images of inertia elements. A local uniformizer maps to the image of the \emph{inverse} of a Frobenius lift for the residue norm, with the quantifiers taken over all such uniformizers and lifts. The closure of the image of the local multiplicative group is the abelianized image of the decomposition group. Thus the orientation of the Frobenius condition matters even when the source and target groups of two candidate reciprocity maps agree.

The exported declaration \code{globalArtinReciprocity_holds} invokes \code{FamInh.globalArtin}. The latter supplies the pointwise inverse of an auxiliary homomorphism \code{art0}. The proof transports the open quotient property by inversion, preserves the kernel and matches the local clauses to the chosen normalization. The formal statement is existential. It supplies an Artin map satisfying those properties without asserting uniqueness in this declaration.
\src{\hypertarget{ev-start-77}{}The source index links the definition of \code{IsGlobalArtin}, the proof of \code{isGlobalArtin_inv}, and the exported provider declaration at the pinned revision. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-05/FM06-Bounded-05-Linux-Replay.zip}{group 05 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/IwasawaDecomposition/GlobalArtinReciprocityHolds.lean}{\nolinkurl{GlobalArtinReciprocityHolds.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/CompanionTheory/AutomorphicTheory/PlaceSeparation/IsOpenQuotientMapArt0.lean}{\nolinkurl{IsOpenQuotientMapArt0.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/AutomorphicForms\%E2\%82\%82/ExistsUniqueHcharOfFiniteOrder.lean}{\nolinkurl{ExistsUniqueHcharOfFiniteOrder.lean}}.\hypertarget{ev-end-77}{}}
\subsection{Two exported proofs and their resource use}\label{case:33}
The two owner closures contain 292 and 303 provider modules. Their union has 490 members, so 105 appear in both. Only eleven of the 490 also appear in group 04's manifest. The runner rebuilt both owners, matched both statement and axiom readbacks, and found both theorem records with proof values in the joint stream. Stock Lean accepted it. con-ron (\code{--verified}) counted 106,163 declarations. Both roots use \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 04 & Group 05 & Group 04 & Group 05\\\midrule
Export & 35.28 & 47.55 & 7.75 & 7.95 \\
Stock Lean & 189.43 & 349.60 & 1.35 & 1.62 \\
con-ron (\code{--verified}) & 111.60 & 178.43 & 2.09 & 2.77 \\
\bottomrule\end{tabular}\end{center}

The driver took 425.90 seconds in group 04 and 668.48 in group 05. Peak process memory was 7.75 and 7.95 GiB. The maximum observed increases in working disk occupancy were 11.72 and 12.05 GiB. Disk was sampled twice per second and descriptors four times per second. Descriptor peaks observed were 12 and 12, with soft/hard limits of 65,536/65,536 and 65,536/65,536, respectively. Sampling can miss short-lived opens. The two checking stages account for 227.0 of the 242.6 extra seconds. Each group ran once with the same tools. The respective images were \code{20261122.23.1} and \code{20261129.29.1}.

At the group 05 checkpoint, the scheduled replays covered fifteen names. The separate Linnik replay brought the total to sixteen. Each receipt establishes the roots in its named stream. At bounded-05 the full provider and discharged applications had separate, outstanding replay obligations. Chapters~\ref{ch:iowa} and~\ref{ch:standard} record their eventual dispositions.
\src{\hypertarget{ev-start-78}{}Group 05 job and checker logs. The archive includes both raw job logs, the exact root readbacks, the stream digest and the comparison program. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-05/FM06-Bounded-05-Linux-Replay.zip}{group 05 ZIP, \nolinkurl{bounded-04.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-05/comparison.json}{bounded 05 run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-05/FM06-Bounded-05-Linux-Replay.zip}{group 05 ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-78}{}}
\section{Arithmetic geometry and the distinction between definitions and theorems}
\subsection{Chow forms and a conditional volume identity}\label{case:34}
The Chow form target quantifies over a field of characteristic zero and a homogeneous ideal in a polynomial ring. It assumes that extension of the ideal to the algebraic closure is prime and that the quotient has Krull dimension \(D+1\). Under those hypotheses there is a polynomial in \(D+1\) blocks of variables satisfying the provider's Chow form predicate at the Hilbert degree of the ideal. Every other polynomial satisfying that predicate is a nonzero scalar multiple of the chosen form. The selected theorem passes the geometric assumptions to the existence construction and uses the equivalence with the published proposition.

The second root takes \(h\) of type \code{ArithHilbertSamuel}. The premise supplies eventual finiteness of small sections and an asymptotic for their log cardinalities after twisting by a Hermitian line bundle. Specializing to the trivial twist gives, with \(S_m\) the small sections of \(L^m\),
\[
  \frac{(D+1)!}{m^{D+1}}\log\lvert S_m\rvert \longrightarrow a .
\]
Eventual finiteness and the zero section identify the normalized counts with the extended-real expression defining the volume. Its limit superior equals the real self-intersection value \(a\) viewed in the extended reals.

The exported theorem proves this implication for arithmetic varieties and the specified nef Hermitian line bundle with a self-intersection value. The replay verifies the derivation with its premise intact. To deduce the volume identity for a concrete instance via this theorem, one must also supply an inhabitant of \code{ArithHilbertSamuel}.
\src{\hypertarget{ev-start-79}{}The archive's pinned source index identifies the Chow form statement, its proof file, the arithmetic Hilbert--Samuel premise and the definition of \code{VolNef}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-06/FM06-Bounded-06-Linux-Replay.zip}{group 06 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/ChowFormIntExistsAndChowFormExists.lean}{\nolinkurl{ChowFormIntExistsAndChowFormExists.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/SmallSecTensTriv.lean}{\nolinkurl{SmallSecTensTriv.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/VolHomog.lean}{\nolinkurl{VolHomog.lean}}.\hypertarget{ev-end-79}{}}
\subsection{An isolated non-klt divisor as a proposition}\label{case:35}
The third selected root has type \code{Prop}. Its definition concerns a positive-dimensional integral, locally Noetherian, normal projective scheme over \(\mathbb C\). The input boundary is effective and Kawamata log terminal, abbreviated klt. The statement includes a closed point \(x\), a nef and big line bundle, a positive integer scale, lower intersection bounds on irreducible subvarieties through \(x\), and an upper bound on the sum of the dimension factors divided by the prescribed positive thresholds.

The proposed conclusion supplies an effective Cartier divisor and a positive scaling integer. Complete curves test the required numerical relation. On an open neighbourhood of \(x\), the enlarged boundary is log canonical. It is klt away from \(x\) and fails to be klt at \(x\). In the export the root contains the definition body expressing this conclusion and its hypotheses. It supplies no inhabitant of the proposition. The checkout and both checkers thus support a claim about the defined statement's typing and dependencies. Any use of the existence conclusion still requires an actual proof.

The earlier Linux audit expected a theorem record for every target. Group 06 uses the declarations identified in the frozen source audit to require two theorem records and one definition record, each with a type and a value. The runner also percent-encodes source download paths containing Unicode. It preserves the timed invocations and sampling code. The exact statement and axiom readbacks match the Mac reference. The joint stream's axiom inventory contains \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
\src{\hypertarget{ev-start-80}{}The pinned source index links the definition. A minimal audit control accepted the mixed root types and rejected an omitted or misclassified definition. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-06/FM06-Bounded-06-Linux-Replay.zip}{group 06 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-06/comparison.json}{bounded 06 run comparison} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/IsLogCanonicalMultipleCanonical.lean}{\nolinkurl{IsLogCanonicalMultipleCanonical.lean}}.\hypertarget{ev-end-80}{}}
\subsection{Resource use for two proofs and one definition}\label{case:36}
The 316-, 323- and 387-module provider closures have a 415-module union, including 239 modules common to all three. This archive manifest shares no provider modules with group 05's manifest. The Lean and Mathlib pins are shared. Both export checkers accepted group 06's stream, and con-ron (\code{--verified}) counted 80,437 declarations.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 05 & Group 06 & Group 05 & Group 06\\\midrule
Export & 47.55 & 38.03 & 7.95 & 7.88 \\
Stock Lean & 349.60 & 250.23 & 1.62 & 1.35 \\
con-ron (\code{--verified}) & 178.43 & 145.13 & 2.77 & 2.00 \\
\bottomrule\end{tabular}\end{center}

The checkers took 132.7 fewer seconds combined. The total saving was 104.4 seconds. Full-driver times were 668.48 and 564.13 seconds. Peak process RSS was 7.95 and 7.88 GiB. Occupied disk increased by up to 12.05 and 11.81 GiB in the half-second samples. Open-file counts peaked at 12 and 12 in the quarter-second samples, with soft/hard limits of 65,536/65,536 and 65,536/65,536. Short-lived descriptors may escape observation. Both used image \code{20261129.29.1} and the same tool binaries. The additional definition scan contributes to full-driver time outside the separately timed stages.

At the group 06 checkpoint, the scheduled runs covered eighteen names. The separate Linnik run brought the total to nineteen of the 25 selected declarations, comprising eighteen theorem roots and one definition. These are bounded exports. The full provider and discharged Bach and Miller applications require their own terminal evidence.
\src{\hypertarget{ev-start-81}{}Group 06 job and checker logs. The comparison and its archived inputs preserve the underlying records and their checksums. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-06/comparison.json}{bounded 06 run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-06/FM06-Bounded-06-Linux-Replay.zip}{group 06 ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-81}{}}
\subsection{Counting points killed by multiplication}\label{case:37}
Let \(A\) be an abelian variety of dimension \(g\) over an algebraically closed field \(K\). For a natural number \(n\) whose image in \(K\) is nonzero, the first result concerns the kernel of the multiplication map \([n]\) on \(K\)-points:
\[
 \#\{x\in A(K):[n]x=0\}=n^{2g}.
\]
The field hypothesis excludes multiples of the characteristic in positive characteristic. In the provider's multiplicative notation for the group object, a point consists of a map from the terminal object over \(\operatorname{Spec} K\). The kernel condition is \(x^n=1\). The root \code{abMulN_holds} supplies the previously established global-functions and rigidity inputs to the torsion-count theorem.

The proof takes a symmetric very ample line bundle \(H\). The pullback \([n]^*H\) is identified with \(H^{\otimes n^2}\) through the cubical bundle argument. That identification helps prove finiteness of \([n]\). The nonzero image of \(n\) makes the tangent map invertible, and the source obtains that \([n]\) is étale. The finite étale kernel can then be counted by its rank over the base field.

The final comparison uses the growth of section dimensions for powers of \(H\). If the exponent \(t\) is multiplied by \(n^2\), growth of order \(t^g\) produces the factor \((n^2)^g\). The Lean proof uses upper and lower shifted section-dimension inequalities and a separate growth lemma to recover the exact kernel size. The quantified statement requires the invertibility condition before the kernel comparison is applied.
\src{\hypertarget{ev-start-82}{}The pinned source index identifies the proof of \code{card_torsion_points}, its statement wrapper and the exported root. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-07/FM06-Bounded-07-Linux-Replay.zip}{group 07 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/CoherentCohomologyProofs/AbelianVarietyTorsionCardEqPowProof.lean}{\nolinkurl{AbelianVarietyTorsionCardEqPowProof.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/UniformizationProofs/CardTorsionPointsAbelianVarietyStatement.lean}{\nolinkurl{CardTorsionPointsAbelianVarietyStatement.lean}}.\hypertarget{ev-end-82}{}}
\subsection{Why the section space has dimension one}\label{case:38}
The second theorem quantifies over an algebraically closed field \(K\), and an object \(P\) of the provider's type \code{PolAV} over \(\operatorname{Spec} K\). For the bundle \(P.L\) on \(P.A\), the statement gives dimension one for the section module at exponent one. Its scalars are the global functions of the base object, canonically identified with \(K\). Hence every nonzero section spans the section space, and two nonzero sections differ by a nonzero scalar.

The exported proof invokes a dimension equality assembled from two inequalities. The upper bound identifies the section module with global sections using pullback and linear equivalences. It then applies the bound on global section dimension. The lower bound starts with a nonzero section at a sufficiently high twist. A square exponent allows the proof to apply the cubical bundle's section equivalence. Nontriviality descends to the exponent-one module, and finite-dimensionality yields a strictly positive dimension. Antisymmetry gives equality with one.

The Linux readback resolves \code{principalPolarisation_unique_section} to the named proposition \code{principalPolarisationOneSection}. The proposition records the dimension result. An actual choice of a generator would require selecting a nonzero section. That distinction matters because the proof is used as a dependency and the exported type determines what downstream callers receive.
\src{\hypertarget{ev-start-83}{}The pinned definitions and the source files proving both dimension inequalities are indexed in \code{source-links.json}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-07/FM06-Bounded-07-Linux-Replay.zip}{group 07 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/CoherentCohomologyProofs/FinrankPrincipalPolarisationSectionModuleLeOne.lean}{\nolinkurl{FinrankPrincipalPolarisationSectionModuleLeOne.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/CoherentCohomologyProofs/OneLeFinrankSecM.lean}{\nolinkurl{OneLeFinrankSecM.lean}}.\hypertarget{ev-end-83}{}}
\subsection{Independent replay of the two abelian variety roots}\label{case:39}
The 343- and 376-module owner closures share 264 provider modules, giving 455 in group 07. Groups 06 and 07 share 201 identical provider archive records. The Linux job rebuilt the two owners and checked the same stream with both checkers. con-ron (\code{--verified}) counted 89,671 declarations. The stream audit found both theorem proof values. Both axiom readbacks match the Mac reference and list \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 06 & Group 07 & Group 06 & Group 07\\\midrule
Export & 38.03 & 46.79 & 7.88 & 8.06 \\
Stock Lean & 250.23 & 438.17 & 1.35 & 2.73 \\
con-ron (\code{--verified}) & 145.13 & 166.89 & 2.00 & 2.76 \\
\bottomrule\end{tabular}\end{center}

Full-driver times were 564.13 and 752.47 seconds. Peak process memory was 7.88 and 8.06 GiB. The highest sampled increases in disk occupancy were 11.81 and 12.18 GiB. Sampled descriptor maxima were 12 and 12, with soft/hard limits of 65,536/65,536 and 65,536/65,536. Disk and descriptor samples were taken every half and quarter second, respectively. Short-lived file opens can escape observation. The respective runner images were \code{20261129.29.1} and \code{20261122.23.1}. The driver and tool binaries were the same. Export bytes increased by 53.5\%, while the declaration count increased by 11.5\%.

At the group 07 checkpoint, the separate Linnik replay brought the total to 21 of the 25 selected declarations. They comprised twenty theorem roots and one definition. This experiment verifies the selected proofs independently within their export. At this checkpoint the full community-port provider and its discharged applications still required terminal receipts. Chapters~\ref{ch:iowa} and~\ref{ch:standard} give those later outcomes. Section~\ref{sec:short-provider} reports the completed composition with the shorter provider.
\src{\hypertarget{ev-start-84}{}Group 07 job and checker logs. The bundle includes both logs, the stream digest, and the comparison program. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-07/FM06-Bounded-07-Linux-Replay.zip}{group 07 ZIP, \nolinkurl{bounded-06.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-07/comparison.json}{bounded 07 run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-07/FM06-Bounded-07-Linux-Replay.zip}{group 07 ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-84}{}}
\section{Analytic continuation of sections and a joint proof stream}
\subsection{The vanishing statement and the height premise}\label{case:40}
The first requested declaration, \code{NadelVanishingPair}, defines a proposition over a normal, integral, locally Noetherian projective scheme over \(\mathbb C\). Its hypotheses include an effective rational boundary, a log-canonical multiple and a numerical equality on complete curves involving a nef and big line bundle. It asks for ideal-sheaf data whose support is the locus where the boundary fails to be Kawamata log terminal. The specified twist of the ideal module must then have subsingleton cohomology in every positive degree. In this setting subsingleton cohomology means the group is trivial. In the checked export, the value of this root is the formula expressing these conditions. An inhabitant of that proposition would establish the vanishing conclusion.

The second root is a theorem with a premise \code{CycleHeights}. That premise bundles arithmetic intersection existence, a mixed formula and the height projection formula. The checked proof extracts the last component. In its conclusion let \(\pi:Y\to X\) be a morphism over the base and write \(\eta\) for the generic point of \(Y\). If the closure of \(\pi(\eta)\) has dimension \(e+1\), where \(e\) is the arithmetic-variety parameter for \(Y\), and the residue degree \(d_\pi(\eta)\) is nonzero, pulling back a Hermitian line bundle with height \(h\) yields the self-intersection value
\[
                    d_\pi(\eta)\, h(\pi(\eta)).
\]
The type retains the arithmetic-variety and height hypotheses. The selected proof uses the bundled premise to obtain the formula. The proposition definition and the conditional theorem consequently establish different kinds of dependencies.
\src{\hypertarget{ev-start-85}{}The pinned source index links \code{NadelVanishingPair}, \code{HeightProjection}, and the projection from \code{CycleHeights}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-08/FM06-Bounded-08-Linux-Replay.zip}{group 08 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/IsLogCanonicalMultipleCanonical.lean}{\nolinkurl{IsLogCanonicalMultipleCanonical.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/ResidueDegreeOfIsClosedImmersion.lean}{\nolinkurl{ResidueDegreeOfIsClosedImmersion.lean}}.\hypertarget{ev-end-85}{}}
\subsection{From complex evaluation back to algebraic sections}\label{case:41}
For a scheme smooth of relative dimension \(D\) and projective over \(\mathbb C\), the provider specifies an analytic reading \(R\) and a line bundle \(B\). The third root proves that evaluation on complex points takes algebraic sections of \(B\) bijectively to the holomorphic sections specified by \(R\). The target is a theorem with a proof value, and its frozen statement names \code{SerreHolomorphicSections}.

Injectivity follows by testing equal evaluations chart by chart. Smoothness permits the proof to recover equality of the chart's algebraic sections from equality on its complex points. For surjectivity, the argument chooses affine neighbourhoods within the bundle charts and uses projectivity to obtain boundary functions. Compatibility and continuity of the holomorphic section give growth bounds there. A polynomial-growth lemma produces an algebraic numerator and a denominator on the chart, and the continuous quotient criterion provides an algebraic section with the desired evaluation. This local argument precedes the gluing step.

On overlaps the local algebraic representatives evaluate to the same holomorphic section. The same equality criterion used for injectivity shows that they agree algebraically. The sheaf gluing lemma produces chart sections, and the transition relations are checked by evaluation. This proves surjectivity for exactly the analytic reading and line bundles in the named proposition. The checked statement concerns sections in degree zero. It supplies the comparison used downstream for the provider's \code{AnRead} evaluation map.
\src{\hypertarget{ev-start-86}{}The pinned definition and proof of \code{serreHolomorphicSections_holds} are linked in \code{source-links.json}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-08/FM06-Bounded-08-Linux-Replay.zip}{group 08 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/SerreHolomorphicSectionsHolds.lean}{\nolinkurl{SerreHolomorphicSectionsHolds.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/SerreHolomorphicSections.lean}{\nolinkurl{SerreHolomorphicSections.lean}}.\hypertarget{ev-end-86}{}}
\subsection{Three named roots and their verification cost}\label{case:42}
The three source closures have 483 provider modules in their union, with 357 common to all three. The manifest shares 207 identical archive records with group 07. Both checkers accepted the joint export, and con-ron (\code{--verified}) counted 94,520 declarations. The two theorems and one definition matched the Mac readbacks and used \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 07 & Group 08 & Group 07 & Group 08\\\midrule
Export & 46.79 & 32.77 & 8.06 & 7.95 \\
Stock Lean & 438.17 & 296.22 & 2.73 & 1.49 \\
con-ron (\code{--verified}) & 166.89 & 116.85 & 2.76 & 2.49 \\
\bottomrule\end{tabular}\end{center}

Full-driver times were 752.47 and 561.01 seconds. Peak process RSS was 8.06 and 7.95 GiB. The largest sampled increases in occupied disk were 12.18 and 12.04 GiB. The observed file descriptor maxima were 12 and 12, with soft/hard limits of 65,536/65,536 and 65,536/65,536. Disk and descriptor samples were taken every half and quarter second, respectively. Open files with short lifetimes can escape observation. Both runs reported image \code{20261122.23.1}. The driver and tools were identical. The stream had 17.2\% fewer bytes and 5.4\% more declarations.

At the group 08 checkpoint, the separate Linnik replay brought coverage to 24 of 25 names, comprising 22 theorem roots and two definitions. Group 09 was the remaining selection. Neither full stream had entered replay at bounded-08. Chapters~\ref{ch:iowa} and~\ref{ch:standard} give the later receipts.
\src{\hypertarget{ev-start-87}{}Group 08 job and checker logs. The archive preserves the two logs, proof stream digest and offline comparison. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-08/FM06-Bounded-08-Linux-Replay.zip}{group 08 ZIP, \nolinkurl{bounded-07.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-08/comparison.json}{bounded 08 run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-08/FM06-Bounded-08-Linux-Replay.zip}{group 08 ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-87}{}}
\subsection{Values on a finite common zero set}\label{case:43}
The final outstanding theorem in the selection uses a weighted atlas \(A\) of dimension \(n\geq 1\) on a compact, second-countable Hausdorff space \(Y\) with its Borel measurable structure. An atlas weight must have positive Levi form in each chart. The \(n\) specified sections \(s_k\) of weight \(L\) have a finite common zero set \(S\), and the selected Jacobian must be nonzero at every point of \(S\). The section tuple also satisfies the global squared-norm bound stated in the provider.

The curvature condition requires a nonnegative Levi form for the potential of weight \(E\) plus \(\alpha\psi\) away from \(S\), for every \(1\leq\alpha\leq1+\delta\), with \(\delta>0\). Here \(\psi\) is the logarithmic potential attached to the section tuple. For any prescribed values \(f(P)\) on \(S\), the theorem supplies an atlas section \(F\) of weight \(\kappa+E\) attaining those values in the chosen charts. In notation suppressing the atlas arguments, the estimate is
\[
 \int_Y \frac{2^n\,\|F(y)\|^2 e^{-\psi(y)}}{1+\delta^2\psi(y)^2}\,d\mu_A(y)
 \;\leq\; \frac{34}{\delta}\,c_n\sum_{P\in S} R_P(f(P)).
\]
Here \(\|F\|^2\) denotes the atlas squared norm, \(c_n\) the formal residue constant, and \(R_P\) the formal squared residue contribution for the value at \(P\). The Lean statement takes a nonnegative integral in the extended nonnegative reals using the atlas measure. The comparison preserves the specified constant and hypotheses.
\src{\hypertarget{ev-start-88}{}Pinned statement \code{GlobalTheory.Published.L2ExtensionLogCanonical}. The source index links the original expression for the norm, measure and residue bound. \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/PublishedTheorems/Divisors\%E2\%82\%82/L2ExtensionLogCanonical.lean}{Norm and residue statement} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-09/FM06-Bounded-09-Linux-Replay.zip}{group 09 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/L2ExtensionLogCanonical.lean}{Extension proof}.\hypertarget{ev-end-88}{}}
\subsection{Étale coordinates and extension across their complement}\label{case:44}
The exported theorem first uses the positive weight and finiteness of the zero set to obtain an auxiliary section \(\tau\), an étale coordinate map on its nonvanishing set, and a frame of the target weight there. The source builds \(\tau\) from products that include a coordinate denominator, a Jacobian section, a frame numerator and a linear combination of the original sections. The linear combination controls its size by the original tuple, while nonvanishing at a point in each connected component supplies density of the nonvanishing set. The theorem passes this coordinate and frame package to the finite-zero extension lemma.

The latter proof uses local interpolation near the finite zero set, a smooth cutoff and a twisted estimate on the étale part. It then extends the corrected section across the auxiliary hypersurface and checks the prescribed values. The final nonnegative-integral estimate combines the bounds for the corrected part and the cutoff tail and rewrites their constants into the residue expression. The exported proof composes these verified steps. Its role in this study is to discharge one named dependency whose value is checked by both kernels.

The audit records this declaration as a theorem with a proof term. The printed type and its three axioms match the frozen Mac readback. The full provider proof uses a larger dependency graph. A receipt for this named result establishes the result in its own export environment.
\src{\hypertarget{ev-start-89}{}The two helper statements, their implementations, and the theorem that composes them are linked in the pinned source index. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-09/FM06-Bounded-09-Linux-Replay.zip}{group 09 ZIP, \nolinkurl{source-links.json}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/ExistsEtaleFrameOffFiniteZeroSet.lean}{\nolinkurl{ExistsEtaleFrameOffFiniteZeroSet.lean}} \textperiodcentered{} \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/L2ExtensionEtaleCoordinatesFiniteZeros.lean}{\nolinkurl{L2ExtensionEtaleCoordinatesFiniteZeros.lean}}.\hypertarget{ev-end-89}{}}
\subsection{Coverage of all 25 selected declarations}\label{case:45}
Group 09 uses 409 provider modules, with 33 hash-identical records shared with group 08. The job rebuilt the selected source and exported its proof. Stock Lean accepted the stream, and con-ron (\code{--verified}) counted 65,336 declarations. The theorem and export used \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 08 & Group 09 & Group 08 & Group 09\\\midrule
Export & 32.77 & 24.02 & 7.95 & 7.39 \\
Stock Lean & 296.22 & 100.09 & 1.49 & 0.91 \\
con-ron (\code{--verified}) & 116.85 & 68.05 & 2.49 & 1.49 \\
\bottomrule\end{tabular}\end{center}

Full-driver times were 561.01 and 276.25 seconds. Peak process RSS was 7.95 and 7.39 GiB. Sampled disk increases peaked at 12.04 and 11.44 GiB. Observed open-file maxima were 12 and 12, with soft/hard limits of 65,536/65,536 and 65,536/65,536. Disk and descriptors were sampled every half and quarter second, respectively. Images were \code{20261122.23.1} and \code{20261129.29.1}. The replay driver and binaries were identical.

The schedule through group 09 has receipts for 24 names. The separate two-root Linnik pilot supplies the remaining name and passed both checkers. The offline audit rechecks that pilot's root, stream digest and verdicts. Together the receipts cover 23 theorem roots and two definitions. At the group 09 checkpoint, the joint stream and the full nonvanishing replay remained open.
\src{\hypertarget{ev-start-90}{}Group 09 runner logs and Linnik pilot. The archive preserves the comparison, three job logs and historical receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-09/comparison.json}{bounded 09 run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/bounded-09/FM06-Bounded-09-Linux-Replay.zip}{group 09 ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-90}{}}
\subsection{One import graph and 25 named declarations}\label{case:46}
The bounded campaign established coverage of all 25 names across eleven proof streams. This experiment asks whether those same declarations can be rebuilt and checked together on a standard Linux runner. The frozen plan gives three earlier roots followed by ten ordered groups. The joint input draws its names from that plan and its expected declaration kinds from the historical receipt inventory. The two records for the non-klt divisor and Nadel vanishing are definitions of propositions. The other 23 roots have theorem proofs.

The 25 roots have 23 distinct source owners. Two names share the degree-one Chebotarev source file, and the two proposition definitions share their source file. The 23 owner closures sum to 5,785 provider modules with multiplicity. Their union contains 2,795 distinct modules. The acquisition check matches each selected archive to the public cache manifest at the pinned revision. Lean and Mathlib have separate pins. The driver compiles the 23 selected source files and imports the resulting files into one harness.

Three selected owners require rebuild ordering. The lifting argument follows Grothendieck deformation, Landherr follows Hasse norms, and Chevalley units follows degree-one Chebotarev. Each caller thus uses the freshly built selected dependency.

The first attempt stopped during dependency restoration, before source compilation or export. Public cache transfers returned connection resets and timeouts. The retry used the same archive hashes and source revisions, with explicit connection and transfer-stall limits and retries for transient curl errors. Reported replay timings refer to that successful job.
\src{\hypertarget{ev-start-91}{}The plan, source checksums and ordering are in \code{scope.json} and \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-joint-25/inputs.json}{\nolinkurl{inputs.json}}. The first job log and driver are retained. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/FM06-Joint-25-Linux-Replay.zip}{joint export ZIP, \nolinkurl{attempt-1.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/FM06-Joint-25-Linux-Replay.zip}{joint export ZIP, \nolinkurl{scope.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-joint-25/bounded.py}{\nolinkurl{bounded.py}}.\hypertarget{ev-end-91}{}}
\subsection{What the completed stream establishes}\label{case:47}
The driver compiled a harness containing one type check and one axiom print for each requested name. The resulting text matched the frozen Mac readback, including the wrapped Grothendieck--Messing signature and its axiom output. It then called the exporter with all 25 names. The independent stream audit located all 25 typed records and their value identifiers with the expected declaration kinds. The complete export has precisely the three axiom declarations \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

The runner passed the same file to stock \code{leanchecker} with \code{--from-export} and to \code{con-ron} in verified mode with two jobs. Both accepted the stream. con-ron (\code{--verified}) counted 174,334 declarations, including dependencies. The requested roots are listed separately in the audit. The recorded stream digest binds the checker receipts to the exact bytes generated in the run.

The eleven earlier streams together occupy 9,003,860,222 bytes. The joint stream occupies 2,417,874,346 bytes, 73.1\% less than that sum. Multiple earlier streams include shared Mathlib and provider dependencies, and the two-root pilot repeats an already selected declaration. This is a comparison of actual stored proof streams. The difference combines removal of repeated records with any differences in the numbering and serialization of the joint graph.
\src{\hypertarget{ev-start-92}{}The comparison program verifies the prior receipt hashes, the root inventory and the exact checker commands. The replay package gives the command and source pins needed to regenerate the large export. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/FM06-Joint-25-Linux-Replay.zip}{joint export ZIP, \nolinkurl{compare.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/comparison.json}{joint 25 run comparison}.\hypertarget{ev-end-92}{}}
\subsection{Resource use of the joint replay}\label{case:48}
The two workloads used identical pinned binaries. The runner images were \code{20261129.29.1} and \code{20261122.23.1}. The same timed stage commands were used with different root lists. The joint driver reached 25 roots. Group 09 supplies a measured single-root baseline.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
& \multicolumn{2}{c}{Wall seconds} & \multicolumn{2}{c}{Peak resident GiB}\\
& Group 09 & Joint & Group 09 & Joint\\\midrule
Export & 24.02 & 143.12 & 7.39 & 10.30 \\
Stock Lean & 100.09 & 1203.32 & 0.91 & 3.53 \\
con-ron (\code{--verified}) & 68.05 & 502.44 & 1.49 & 5.54 \\
\bottomrule\end{tabular}\end{center}

Full-driver times were 276.25 and 2165.05 seconds. Peak process RSS was 7.39 and 10.30 GiB. Sampled disk increases reached 11.44 and 14.78 GiB. The highest observed open-file counts were 12 and 12, with soft/hard limits of 65,536/65,536 and 65,536/65,536. Disk and descriptor samples were taken every half and quarter second, respectively. Open files with short lifetimes can escape observation. The driver reports memory for individual timed processes.

All selected declarations now have a terminal verdict in one stream. The original selection caps individual provider closures at 500 modules. Its joint result therefore measures this specific workload. The full nonvanishing theorem and the discharged constructions were subsequently exported separately (Chapters~\ref{ch:iowa} and~\ref{ch:standard}).
\src{\hypertarget{ev-start-93}{}Joint Linux job and logs. The older and joint logs preserve CPU and wall time, process RSS, and sampled disk and file-descriptor observations. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/FM06-Joint-25-Linux-Replay.zip}{joint export ZIP, \nolinkurl{bounded-09.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/comparison.json}{joint 25 run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/FM06-Joint-25-Linux-Replay.zip}{joint export ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-93}{}}
\section{What a branch teaches us about the whole proof}

Chapter~\ref{ch:provider} traced a reference out of a stored proof and into the file that defines the referenced declaration. That direction of travel matters. Starting from interesting mathematical theorems and working back toward the provider would invite a selection based on their names. Following actual references first gave a reason for putting results about abelian varieties, Chebotarev places, and weighted extension in the same investigation. The experiment then asked a narrower question: which of the reached declarations can a second machine reconstruct from identified sources and replay through two kernels?

The sample was deliberately chosen. An initial search found 224 distinct external names. Resolving plausible declarations in the directly imported project sources yielded 263 candidate name--owner pairs. A discoverable, unique candidate and an owner closure of at most 500 project modules were eligibility conditions. Twenty-five names in 23 owner files met them. Their import closures ranged from 11 to 491 modules. The proof-term inspection retained 54 ordered reference edges along the resulting paths. A name can occur in a type that is itself an expression inside a proof term. For that reason an edge alone cannot tell us whether the caller used a proved fact or referred to the proposition that a later argument will need to prove. We determined the distinction at each endpoint by inspecting its declaration kind and value.

These choices affect every comparison below. A project module counts once in the union of import closures. A declaration is an entry in a kernel export, which can contain many declarations from a single module and many from the shared mathematical library. The full import count, the subset of reachable owners and the size in bytes of an export answer different questions. The sampling rule also favored small, unambiguously attributable branches. It gives no sampling probabilities for the rest of the provider. Elapsed seconds in this chapter describe observed executions of the selected inputs.

\subsection{Establishing a comparison that can fail}

The pilot chose two theorem values already checked on the Mac, the logarithmic-derivative bound and the Linnik statement. Their combined closure contained 492 provider modules. The first Linux attempt exposed an error in the measurement procedure. Its monitor tried to read a process descriptor directory for which Linux denied access and the exception ended the job after 95 seconds. At this point a failed status described the monitor. There had been no checker verdict. On the retry the monitor counted available observations and recorded access denials separately. The rebuilt owners produced a stream of 731,120,730 bytes. Its SHA-256 equalled the Mac stream's SHA-256. Both Linux checkers accepted it, and con-ron (\code{--verified}) counted 80,338 declarations. Here the two machines produced the very same checker input. Binary identity was established for this pair of exports, with the same target order and pinned inputs.

The coverage control in Chapter~\ref{ch:provider} explains why we also inspected the file's contents. On a separate two-theorem fixture both checkers had accepted a 772-byte prefix ending exactly after the first declaration. A truncated record failed both. A prior exporter could therefore end at a well-formed declaration boundary and give two successful checks while still omitting an intended target. For each scientific run we required three observations together: a completed export, an entry with the expected declaration kind and body for every requested name, and independent acceptance of the resulting bytes. The axiom inventory was recorded alongside those observations. A theorem with an explicit hypothesis can pass all three checks while retaining exactly that hypothesis.

\subsection{How the mathematical cases change the interpretation of a pass}

The saved first-three export and bounded group 01 supplied two early comparison streams. They included the metaplectic and deformation branches of the selected set. The two-root Linux pilot added a separately checked instance of Linnik, the name also assigned to group 10. This duplication later mattered to the coverage count. It was possible to cover the 25 distinct names without executing group 10 as a standalone job. The eight subsequent Linux group jobs, numbered 02 through 09, tested different relationships between mathematical assertions and their Lean presentations.

In group 02 the norm result supplies an input to the Landherr theorem. Building Hasse norms first tests whether a dependent selected owner can consume its freshly built predecessor. Kudla splitting contributes a third proof from a separate construction. The union contained 410 project modules, although the three individual closures contained 122, 157 and 255. Adding those counts would count shared imports more than once. Group 03 tests another kind of sharing. Two Chebotarev roots come from the same owner, with an equivalence transporting a degree-one place statement into the provider's chosen formulation. Meanwhile the Bhatt--Scholze theorem changes coefficients under an integral hypothesis. A single job thus checked a conditional passage and two related presentations of a place theorem. Counting the three names as independent mathematical replications would misstate what was learned.

Group 04 brings those observations back to an individual theorem. For a number field and positive integers $m,b$, the Chevalley units result selects a modulus coprime to $b$ such that every unit congruent to one modulo that modulus is an $m$th power. Choosing the modulus before the unit is essential to the assertion. The proof uses the earlier degree-one Chebotarev material. This connection became a concrete ordering constraint in the joint build. Group 05 illustrates a different reason to inspect the source: its two proved assertions concern local cohomological finiteness and global Artin reciprocity. The reciprocal normalization of Frobenius enters the latter theorem. A reader comparing it with an independently stated reciprocity law must match conventions even after both checkers accept the exported value.

Groups 06 and 08 include the two selected definitions of propositions. In 06 the Chow-form statement supplies a theorem, and the volume identity follows on supplying an arithmetic Hilbert--Samuel premise. The third declaration gives a formal meaning to existence of an isolated non-klt divisor under specified geometric hypotheses. Its defining body has type \code{Prop}. In 08 the Nadel vanishing declaration likewise defines a proposition. The height projection theorem projects a component of an explicit \code{CycleHeights} premise. The proof about holomorphic sections, on the other hand, supplies the asserted bijection in the specified analytic reading. A report that counted these groups simply as six established theorems would lose the distinction between defining a proposition, using a premise, and constructing a proof.

Group 07 gives a useful comparison. The multiplication map on an abelian variety of dimension $g$ yields a kernel of size $n^{2g}$ on points in the stated algebraically closed field, assuming that $n$ has nonzero image in that field. The field hypothesis enters the argument for étaleness and thus the count of geometric points. The second root identifies a one-dimensional section space for the principally polarized object of the provider. Neither target is a numerical extrapolation: both are quantified Lean declarations with proof bodies. Among groups 02 through 09 the two-root group 07 took the longest combined export and checking time, about 652 seconds. Group 06, with three targets, took 433 seconds. The cost of shared definitions, normalization and proof checking varies across these workloads.

Group 09 closed the list of distinct names by checking the weighted extension theorem. Its hypotheses specify a finite common zero set, a nonvanishing Jacobian and a quantitative curvature condition. Its conclusion extends prescribed values with the stated bound. One selected theorem required 409 provider modules and produced a 558 MB export. This was the smallest of the eight group streams even though group 04 used a smaller import union. An import-volume estimate is valuable for provisioning the build. It leaves substantial variation in the size of the requested value closures and their kernel checking times.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
Run & Roots & Stream (MB) & Export (s) & Lean (s) & con-ron (s)\\
\midrule
Pilot & 2 & 731 & 34 & 145 & 92\\
02 & 3 & 875 & 49 & 264 & 139\\
03 & 3 & 848 & 33 & 224 & 120\\
04 & 1 & 807 & 35 & 189 & 112\\
05 & 2 & 1,064 & 48 & 350 & 178\\
06 & 3 & 740 & 38 & 250 & 145\\
07 & 2 & 1,136 & 47 & 438 & 167\\
08 & 3 & 941 & 33 & 296 & 117\\
09 & 1 & 558 & 24 & 100 & 68\\
Joint & 25 & 2,418 & 143 & 1,203 & 502\\
\bottomrule
\end{tabular}
\caption{Measured Linux export and kernel times by workload. MB means $10^6$ bytes; times are rounded wall seconds for individual stages and exclude dependency acquisition and owner compilation. All rows have receipts for both checkers on their indicated stream. Group numbers refer to scheduled jobs, whereas the pilot repeats one previously selected target. The joint row reuses the selected names.}
\label{tab:bounded-times}
\end{table}

\subsection{The joint export tests what individual passes cannot measure}

By the end of group 09, 24 names had appeared in the scheduled receipts accumulated so far. The separate pilot supplied the Linnik name. Combining the inventories gave receipts for all 25 distinct target names across eleven streams. The next hypothesis was operational and independently testable. Could all 25 be restored and rebuilt in dependency order, then appear together, with the same declaration kinds, in one export that both checkers accept? This experiment also measures the size of the common proof environment that several separate exports had serialized repeatedly.

The first joint run ended in dependency transfer after 1,161.64 seconds. It recorded a curl exit of 35 while acquiring a named archive and reached neither compilation nor export. That failure cannot adjudicate the mathematical content. The completed run used 23 distinct source owners whose project closures sum to 5,785 with multiplicity and cover 2,795 distinct modules. Three selected-owner relationships constrained the order: Grothendieck deformation before lifting, Hasse norms before Landherr, and degree-one Chebotarev before Chevalley units. The source compilation stage thereby tested use of the newly built predecessor where it was available.

The joint export contained 23 theorem records and two definitions of propositions. The axiom declarations in the stream were \code{propext}, \code{Classical.choice} and \code{Quot.sound}. Both checkers accepted the same 2,417,874,346 bytes. con-ron (\code{--verified}) counted 174,334 declarations including dependencies. The eleven separate inputs occupied 9,003,860,222 bytes in total, so the measured reduction was $1-2{,}417{,}874{,}346/9{,}003{,}860{,}222$, approximately 73.1 percent. That number includes deduplication of common material and the repeated pilot root. It describes this corpus and ordering.

On the joint run the exporter recorded the largest peak resident set of any measured stage, 10.30 GiB. The two checker processes used approximately 3.53 and 5.54 GiB respectively. The largest sampled increase in working disk was 14.78 GiB and the largest readable sample contained 12 descriptors, against a per-process soft limit of 65,536. Some descriptor observations were denied. These are measurements of specific processes and sampling intervals. A machine-sizing claim for Chapter~\ref{ch:limits} must also account for the import environment when Lean opens the \emph{actual} nonvanishing theorem. Its 149,395 project-module closure was over fifty times the 2,795-module union in this experiment. The joint stream gives a positive control for the procedure, but its root inventory does not contain the full nonvanishing declaration.

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth,height=.46\textheight,keepaspectratio]{linux-cohort.pdf}
\caption{Elapsed wall time and resident memory, one observation per Linux configuration. The joint stream (2,417,874,346 bytes) is 73.1\% smaller than the sum of eleven earlier inputs (9,003,860,222 bytes). Dependencies overlap and the earlier selections repeat a pilot root. Peak process RSS and sampled resource maxima are identified separately in the run records.}\label{fig:linux-cohort}
\end{figure}
\src{\hypertarget{ev-start-94}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/comparison.json}{Joint-25 measurement and coverage record}.\hypertarget{ev-end-94}{}}

\chapter{Diagnosing the full export}\label{ch:limits}
A long-running exporter can fail to open a compiled object, exhaust the filesystem while writing, or be terminated by an external wall-clock limit. All three can leave a file on disk. The size of that file alone cannot identify the cause. Here the evidence consists of ordered stage markers, operating-system diagnostics, resource samples, and the final status of each job. There is one observation per configuration. We infer whether a particular execution crossed a barrier. A general performance model would require more.
\section{A finite storage sample and a failed representation control}
\subsection{How much space would an import require?}\label{case:13}
The full provider contains enough modules for storage to affect experimental design. We stratified the 149,395 modules in the \code{Main} closure by $h=\lfloor\log_2(s)\rfloor$, where $s$ is the module's source size in bytes. Within each stratum, a SHA-256 rank derived from a fixed seed, the provider revision, and the full module name determined the sample. We selected up to 32 per stratum. The design sampled all members of five small strata and 32 members of each of the other ten. The 384 unique selected archives totalled 43,876,033 bytes.

Let $N_h$ and $n_h$ be the population and sample counts. For any measured size $y$, the estimate of the total and the associated finite-population variance estimate are
\[
 \widehat{T}=\sum_h N_h\bar y_h,\qquad
 \widehat{V}=\sum_h N_h^2\,(1-n_h/N_h)\,s_h^2/n_h .
\]
Here $s_h^2$ denotes the within-stratum sample variance. The standard error is $\sqrt{\widehat{V}}$, interpreting hash ranks as exchangeable within strata. A census stratum contributes zero sampling variance.

Compression is measured on the same modules and files as expansion. The shared sample removes an avoidable source of variation between representations. Neither the measurement nor its reported standard error covers directory metadata, copy-on-write allocation, other users of the disk, scratch space for export, or memory pressure. An unmeasured full run may also have costs unrelated to total artifact bytes.

\src{\hypertarget{ev-start-95}{}Frozen sampling plan, provider source and import-header digests, sample-level measurements, and \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/estimate_storage.py}{\nolinkurl{estimate_storage.py}}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/storage-sample.json}{\nolinkurl{storage-sample.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/selected-archive-inventory.jsonl.gz}{\nolinkurl{selected-archive-inventory.jsonl.gz}}.\hypertarget{ev-end-95}{}}
\subsection{Archive bytes and working bytes}\label{case:14}
The first recovered archive contains 490,474 bytes. Extraction produced 966,384 bytes of Lean objects, including the 86,672-byte private part that contains the proof. All restored files together occupied 6,462,019 logical bytes.

The table gives estimated totals and standard errors in GiB, each equal to $2^{30}$ bytes.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Representation & Estimated GiB & SE (GiB)\\\midrule
Downloaded archives & 3.99 & 0.13\\
Lean object parts & 70.80 & 3.37\\
Lean parts and IR & 71.30 & 3.37\\
All restored files & 76.16 & 3.42\\
LZFSE per-file payload & 24.40 & 1.13\\
LZMA per-file payload & 18.67 & 0.84\\
\bottomrule\end{tabular}\end{center}

\noindent The totals represent alternative layouts. During extraction a compressed archive can coexist with its expanded files. The per-file estimates retain the shorter representation whenever compression increases a file's size.

A compressed read-only volume stored 18,340 verified files for one closure of 2,620 project modules. The 1,540,181,595-byte directory occupied 514,313,027 bytes as an image. Lean imported the child in 289.298 wall seconds from expanded files and 1,048.852 from the image. The workstation had 25.25 GiB available at a separate observation. The control establishes an operating method for this branch. Its full-provider peak remains unmeasured.

\src{\hypertarget{ev-start-96}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/storage-estimates.json}{\nolinkurl{storage-estimates.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/apfs-pilot-readback.json}{\nolinkurl{apfs-pilot-readback.json}}.\hypertarget{ev-end-96}{}}
\subsection{When a successful copy loses the proof bytes}\label{case:15}
Our earlier disk-image experiment stored an entire import branch inside a read-only volume. For the next branch we tested compression at the level of individual files on APFS. Lean can continue to open the usual object paths if the operating system presents the original logical bytes. The experimental question was whether this approach both saved allocated blocks and preserved the objects Lean reads.

We selected the largest proof-object total in the original stratified sample and tested its private object part. A default copy with compression requested returned success, preserved its digest and reported the same allocated-block count as the source. In a restricted execution environment, explicitly disabling cloning also returned success. That destination had compression attributes, but its ordinary data read as an empty file. Its SHA-256 was the digest of the empty byte sequence. The source remained available and intact.

Repeating the no-clone operation on the host produced a readable compressed file. All 33,195,496 original bytes matched. We then restored the two previously studied theorem-owner archives into paired expanded and compressed locations. All 16 files matched. Pinned Lean read the stored declaration tables from each pair of owner objects and produced identical output digests for both owners.

The installation procedure therefore compares relative filenames, byte lengths, and the SHA-256 of every logical file before making a new directory available to the wrapper. It records file-system allocation separately. An exit status, a compression flag and a matching filename were each insufficient to establish the property required by Lean.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}lXX@{}}\toprule
Copy context & Process result & Logical destination\\\midrule
Restricted, cloning disabled & Success & Zero readable bytes, digest of empty content.\\
Host, cloning disabled & Success & All 33,195,496 bytes and source SHA-256 matched.\\
\bottomrule\end{tabularx}
\caption{Two readings of one private object part. A reader reopening the destination is the relevant control for a subsequent Lean import.}\label{tab:copy}\end{table}

\src{\hypertarget{ev-start-97}{}Three single-file copy controls, paired theorem-owner inventories, and stored-declaration readbacks. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/ditto-default.json}{\nolinkurl{ditto-default.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/ditto-unflagged.json}{\nolinkurl{ditto-unflagged.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/ditto-host.json}{\nolinkurl{ditto-host.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/source-build-two.json}{\nolinkurl{source-build-two.json}}.\hypertarget{ev-end-97}{}}
\section{What the original workstation revealed}
\subsection{The measured cost of the next import}\label{case:16}
The unchanged wrapper first advanced from 12,126 supplied project modules to 16,870 after recovery of the semiabelian extension branch. Its next failure identified a vanishing theorem. Supplying that closure added 660 modules and exposed the join theorem as the next missing import. The union operation defining the next workload removed modules already supplied to this exact wrapper invocation.

The join required 8,256 additional modules. The cache already contained 94. We paired the files from the remaining 8,162 archives. Every one of their 65,296 files matched by length and SHA-256. Allocated file blocks fell from 5.359 to 2.313 GiB, a measured reduction of 56.8\%. The allocation comparison uses the same files before and after installation. Each sum uses 512 bytes per block as reported by the operating system. Directory metadata, downloaded archives, other processes, and swap occupy additional space. A subset of small files remained uncompressed. Their measured blocks contribute to both totals.

The case differs from the earlier stratified survey. The survey estimated a population total from selected source-size strata. Here the target was one concrete branch selected by a real compiler diagnostic. We recorded every new archive and compared all of its extracted files. The result measures the cost of that branch in the observed cache state. Its reduction factor cannot be applied directly to the full provider.

The wrapper result is recorded separately from installation. A compact object with matching bytes resolves one storage question. The next stock import determines how far Lean traverses those files and identifies its next missing module, if any.

\src{\hypertarget{ev-start-98}{}Pinned graph, preceding wrapper diagnostics, complete paired file inventory, storage summary, and wrapper log. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-diagnostics.json}{\nolinkurl{wrapper-diagnostics.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/compact-file-inventory.jsonl.gz}{\nolinkurl{compact-file-inventory.jsonl.gz}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/compact-restore.json}{\nolinkurl{compact-restore.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-storage-comparison.json}{\nolinkurl{wrapper-storage-comparison.json}}.\hypertarget{ev-end-98}{}}
\subsection{What happened when Lean opened the larger branch?}\label{case:17}
The first import ended before Lean printed a diagnostic. The host recorded a bus error in the pinned executable. Its binary identifier and launch time matched the wrapper run. The original driver expected a missing-module diagnostic and failed to save a child status. We recorded that status directly in both subsequent runs.

We held the modules, logical contents, LLS library, wrapper and command fixed. We expanded each compressed file, checked its length and digest, and hard-linked the remaining files. We ran Lean on the expanded directory first.

\begin{center}\small
\begin{tabularx}{\linewidth}{lrrX}
\toprule
Input & Wall s & Exit & Observation\\
\midrule
Expanded files & 111.2 & 1 & Missing module \code{VolGeOfHilbertSamuel}\\
Compact files & 249.2 & 1 & System-wide open-file error\\
\bottomrule
\end{tabularx}
\end{center}

Both runs used 25,786 modules. Their order left cache residency and memory demand uncontrolled. Samples of the Lean children counted 7 to 8 open descriptors. These samples omit memory mappings and the host-wide peak. This historical wrapper invocation did not reach a checker verdict.
The later community-port and shorter-provider experiments have separate
proof objects and dispositions.

\src{\hypertarget{ev-start-99}{}Matched overlay inventory, process exit and timing receipts, normalized diagnostics, and the initial macOS termination observation. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-storage-comparison.json}{\nolinkurl{wrapper-storage-comparison.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/compact-first-termination.json}{\nolinkurl{compact-first-termination.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-file-table-observations.json}{\nolinkurl{wrapper-file-table-observations.json}}.\hypertarget{ev-end-99}{}}
\subsection{Memory, disk, and open-file limits}\label{case:18}
The work ran on an arm64 Darwin host with 25,769,803,776 bytes (24 GiB) of physical memory. At one recorded observation the filesystem offered 27,115,520,000 bytes (25.25 GiB) to the caller. The sampled conventional expansion of the provider's Lean object parts alone was about 70.8 GiB. That comparison rules out planning an ordinary complete expanded copy on the basis of the observed free space. The per-file LZMA estimate is 18.67 GiB (standard error 0.84 GiB). Comparing this payload with the disk snapshot leaves 6.58 GiB before filesystem overhead, extraction, proof export, and any swap. LZMA was measured as individually compressed buffers. The mounted-volume experiment used Apple's LZFSE format (ULFO).

The upstream wrapper's launch script attempts to raise the soft descriptor limit to the hard limit. It warns about limits below one million. Our process reported a soft limit of 1,048,575 while the Darwin kernel exposed 92,160 as \code{kern.maxfilesperproc}. These observations come from different interfaces. Neither value measures how many handles this exact wrapper would keep open at peak. The discrepancy warrants a direct peak-handle observation on a host capable of loading the entire import. The failed imports recorded here identify absent files. They did not return an exhaustion-of-descriptors diagnostic.

For a larger run, the storage available for archives, expanded objects or a mounted image, the exported stream, and checker scratch data must be budgeted together. We would measure peak resident memory and available space serially across import, export and each checker. Consecutive observations on a shared machine are not independent timing trials.

An open descriptor identifies a handle the process can close. A mapping can remain valid after that close. Peak sampled descriptor counts therefore do not measure the number of simultaneous mappings. The raised mapping limit, successful readback and later write diagnostic distinguish two failure mechanisms.

\src{\hypertarget{ev-start-100}{}Host resource observation, upstream \code{scripts/check-unconditional.sh}, sampling estimates, and exact wrapper diagnostics. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/host.json}{\nolinkurl{host.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/storage-estimates.json}{\nolinkurl{storage-estimates.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/provider-replay/evidence/wrapper-diagnostics.json}{\nolinkurl{wrapper-diagnostics.json}}.\hypertarget{ev-end-100}{}}
\section{A successful read and a failed write}
\subsection{The root behind the Dirichlet premise}\label{case:49}
The experiment targets \code{LFunction_ne_zero_of_half_lt_re} in the module \code{Main} of the pinned provider. The theorem's type is the proposition \code{DirichletLNonvanishingRightOfHalf}. For a positive integer \(N\), a complex Dirichlet character \(\chi\) modulo \(N\), and \(s\in\mathbb C\), that proposition states
\[
  \Re(s)>\tfrac12 \quad\text{and}\quad (\chi\ne 1\ \text{or}\ s\ne 1)
  \quad\Longrightarrow\quad L(s,\chi)\ne 0.
\]
The formal modulus is a natural number with a nonzero instance. The exception is the simultaneous case of the principal character and \(s=1\). The source declares the proof by referring to \code{UpperTheory.FinalTheorems.everyCharacter}. This source-level relationship identifies the requested root and its immediate dependency.

The previously accepted stream for 25 selected declarations has 2,795 provider imports. The present experiment follows the exact recursive module imports of \code{Main}, with 149,395 provider modules. The hash-pinned public cache manifest has precisely this population. Lean and Mathlib are separate pinned libraries. The targeted export names only the nonvanishing declaration. The provider module still imports the other published results, so the working import population is determined before proof serialization chooses the declarations it needs.

The \code{Main} and \code{Statements} source files are independently hash-pinned. The runner checks those sources, restores the compiled provider objects and invokes stock Lean on the full import. A terminal proof audit requires the named theorem record and its proof value. Both kernels receive the same stream when export and stream inspection complete.
\src{\hypertarget{ev-start-101}{}\evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Main.lean}{Pinned Main source} and \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Statements.lean}{exact proposition}. The cache header, module digest and toolchain are fixed in the inputs. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-full-provider/inputs.json}{linux full provider frozen inputs}.\hypertarget{ev-end-101}{}}
\subsection{Memory-map limits and the failed read}\label{case:50}
The first standard runner restored all 149,395 modules. Its Lean process stopped while reading the private object for the module whose short name is \code{LogCardSupNormBallLeGramDet}. The runner still showed 2.26 GiB free on disk and recorded no cgroup out-of-memory kill. We fetched the named module's cache archive a second time, checked its SHA-256 and independently extracted the private part. The extracted object has 861,856 bytes. This narrows the explanation for the read error.

Linux limits the number of virtual memory areas per process through \code{vm.max_map_count}. The provider's issue tracker previously documented Lean returning a file read error at this limit. The second run measured the limit and sampled the Linux process's map count roughly once per second. If the initial import failed with a file read error, the script moved the temporary VM's limit to 1,048,576 and repeated the same command with the same restored files.

The VM reported a default ceiling of 262,144 and a final ceiling of 1,048,576. The same import failed at the default ceiling and completed after the increase on the same restored cache. The peak observed counts were 262,146 during the initial import and 804,299 during the adjusted import. These counts cover mapped virtual areas. The descriptors reported for Lean are a different measurement because a file can remain mapped after its descriptor closes.
\src{\hypertarget{ev-start-102}{}Initial runner log, matched retry log and \evlink{https://github.com/leanprover-community/riemann-hypothesis/issues/29}{prior upstream diagnosis}. The named archive audit records the exact archive and private object hashes. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/FM06-Full-Provider-Linux-Replay.zip}{full provider ZIP, \nolinkurl{attempt-1.log}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/FM06-Full-Provider-Linux-Replay.zip}{full provider ZIP, \nolinkurl{named-archive-audit.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/comparison.json}{full provider run comparison} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/FM06-Full-Provider-Linux-Replay.zip}{full provider ZIP, \nolinkurl{provider.log}}.\hypertarget{ev-end-102}{}}
\subsection{What the standard Linux runner reached}\label{case:51}
The acquisition driver downloads the immutable manifest and verifies every module archive hash. Each batch contains at most 480 archives and uses at most eight parallel transfers. Stock \code{leantar} extracts the batch into private staging directories. The driver installs the selected Lean and interpreter object parts in the module overlay and discards the temporary batch. This preserves the original object bytes and avoids retaining a second expanded provider tree.

The terminal restore record counted 149,395 modules and 74.82 GiB of allocated provider object blocks. Lean resolved the full import and printed the theorem type. Its reported axiom inventory was \code{Classical.choice}, \code{Quot.sound}, \code{propext}. The exporter stopped with status 1 after 2,421,956,608 bytes. This file has no complete stream receipt. Neither export checker ran. The terminal log shows storage exhaustion was reported by the operating system.

The experiment records live disk space and host available memory every half second. Each timed proof process reports Linux maximum resident set size and quarter-second open-file observations. Those counts can miss transient peaks. A killed process can lose its final sample. On that path the last flushed checkpoint gives the measured lower bound.

The provider's earlier verification notes describe a broader solution export containing several roots. They report a stream of about 61.6 GB and an exporter peak of about 163 GB on a different toolchain configuration. They also describe con-ron declining a mutual inductive block with a reflexive member. These observations contextualize possible capacity and feature limits. The table in this edition separates them from this run's recorded exit statuses.
\src{\hypertarget{ev-start-103}{}Full-provider GitHub job log and \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/verification/NOTES.md}{pinned upstream verification notes}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/FM06-Full-Provider-Linux-Replay.zip}{full provider ZIP, \nolinkurl{provider.log}}.\hypertarget{ev-end-103}{}}
\subsection{Resource measurements and remaining obligations}\label{case:52}
The previous joint export and this full-provider experiment use the pinned Lean 4.36.0 toolchain. The table reports wall time per stage for each run. Peak memory and exit status shown in the last columns are from the full-provider attempt. A dash indicates an unavailable measurement.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Stage & Joint s & Full s & Full peak GiB & Exit\\\midrule
Lean readback & 3.75 & 1191.45 & 9.37 & 0 \\
Single-root export & 143.12 & 1765.86 & 9.31 & 1 \\
Stock checker & 1203.32 & --- & --- & --- \\
con-ron (\code{--verified}) & 502.44 & --- & --- & --- \\
\bottomrule\end{tabular}\end{center}

The runner reported 15.33 GiB of physical memory. The logged driver duration was 3562.70 seconds. Peak sampled occupied disk increase was 87.91 GiB, from 87.91 GiB free at initialization. The exporter began with 2.26 GiB free. The least sampled host available memory was 8.88 GiB. The soft and hard per-process descriptor limits were 65536,65536. The highest sampled open-file count for any timed stage was 12. The earlier joint export peaked at 10.30 GiB of process memory and a 14.78 GiB disk increase.

At the ordinary full-provider runner checkpoint, disk exhaustion stopped export before either checker launched. The complete Iowa stream and its checker outcomes appear in Chapter~\ref{ch:iowa}.
\src{\hypertarget{ev-start-104}{}The replay archive contains the observed log, exact driver, inputs, previous joint receipt and the offline analysis that reconstructs the table and outcome. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-full-provider/full_provider.py}{\nolinkurl{full_provider.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-full-provider/inputs.json}{linux full provider frozen inputs} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/FM06-Full-Provider-Linux-Replay.zip}{full provider ZIP, \nolinkurl{analyze.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/FM06-Full-Provider-Linux-Replay.zip}{full provider ZIP, \nolinkurl{provider.log}}.\hypertarget{ev-end-104}{}}
\section{Two ways to compress the storage footprint}
\subsection{A storage intervention with fixed proof inputs}\label{case:53}
The ordinary-volume run took its final successful import from 149,395 verified provider modules. Its exporter wrote 2,421,956,608 bytes, at which point the working volume reported exhausted storage. A defensible rerun must change storage occupancy while keeping the theorem root, imports, toolchain and both replay commands fixed. We mounted a loopback Btrfs filesystem with transparent zstd compression at level 3 on a fresh runner. The backing file was sparse, with a logical length of 144 GiB. The runner provisioned the file's actual blocks as needed on its existing physical volume.

The experiment records physical free space outside this volume and available space inside it. The two values reflect different constraints. The loopback filesystem advertises the virtual extent of the backing file. That extent can exceed the disk space available to write it. We report the physical free-space samples, the backing file's allocated blocks and the logical length of the proof file. The observer also applies a one-GiB physical free-space guard at its scheduled checks.

On Darwin arm64 we separately applied standalone zstd level 3 to a previously checked three-root stream. Compression reduced 687,122,739 bytes to 114,971,748 bytes, a factor of 5.98. Decompression reproduced the original SHA-256. This control checks a lossless encoding of a known stream. The comparison on the larger proof measures the behavior of the runner filesystem and its allocation policy.
\src{\hypertarget{ev-start-105}{}Uncompressed experiment and report and \evlink{https://btrfs.readthedocs.io/en/latest/Compression.html}{Btrfs compression documentation}. The historical Linux compression record contains the exact workflow, filesystem observer, zstd command, bounded control digest and terminal runner log. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-full-provider-compressed/replay.sh}{\nolinkurl{replay.sh}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-full-provider-compressed/observe.py}{\nolinkurl{observe.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition/FM06-The-Finite-Proof-and-the-Open-Premise-Reproducibility.zip}{connected edition ZIP, \nolinkurl{evidence/linux-full-provider-compressed/provider.log}}.\hypertarget{ev-end-105}{}}
\subsection{Stage costs and physical disk occupancy}\label{case:54}
The two jobs use the same Lean toolchain and provider manifest. They ran on separate GitHub-hosted virtual machines. Kernel, cold-cache and host differences can influence timing. The table compares recorded wall times. Peak RSS and exit status in the final columns refer to the timed processes in the compressed-volume experiment.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Stage & Ordinary s & Compressed s & Peak GiB & Exit\\\midrule
Lean readback & 1191.45 & 8072.98 & 8.05 & 0 \\
Single-root export & 1765.86 & --- & --- & --- \\
Stock checker & --- & --- & --- & --- \\
con-ron (\code{--verified}) & --- & --- & --- & --- \\
\bottomrule\end{tabular}\end{center}

Physical disk space began at 84.69 GiB free and the least observed value was 53.14 GiB. The final observed backing file occupied 31.11 GiB by disk-block count. The storage observer sampled at 45-second intervals and on normal startup and exit. The replay's more frequent inner-volume measurements track virtual availability.

The first sample beyond the ordinary-volume cutoff had 2,561,134,592 logical stream bytes and 53.66 GiB of free physical storage. The largest observed stream contained 5,625,868,288 logical bytes. The run has no terminal stream receipt. Repeated samples of size 5,625,868,288 bytes spanned 26.3 minutes. The GitHub job ended by cancellation or timeout. The final sampled \code{export} stage had been active for at least 10610 seconds and has no exit receipt.
\src{\hypertarget{ev-start-106}{}Compressed-volume GitHub log. The JSON receipt records sampled sizes, readback, exact process commands and exit codes. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition/FM06-The-Finite-Proof-and-the-Open-Premise-Reproducibility.zip}{connected edition ZIP, \nolinkurl{evidence/linux-full-provider-compressed/comparison.json}}.\hypertarget{ev-end-106}{}}
\subsection{Comparing the observed resource envelopes}\label{case:55}
In Figure~\ref{fig:export-growth}, the upper panel shows the logical proof-file length, in decimal gigabytes. The lower panel shows free space on the runner's physical volume, in binary gibibytes. Each curve starts at its first observer sample after exporter launch. It ends at the last logged sample. The marker for the ordinary-volume attempt comes from its terminal exporter record. That run measured its own elapsed time and disk minimum without publishing an intermediate size series.

Disk headroom and complete serialization are separate observations. A rising proof-file length establishes emitted bytes. A stable length records an interval without observed new bytes and leaves the exporter's internal activity unresolved. The axes align the start of the exporter rather than the earlier import test, which has a separate wall-time cost. No curve estimates the length of an unfinished proof. A terminal stream audit and checker verdicts supply the evidence for independent replay.
\src{\hypertarget{ev-start-107}{}The historical connected-edition reproduction records and the run comparison records preserve the sampled output lengths and collection times. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition/figures/export-observations.csv}{\nolinkurl{export-observations.csv}}.\hypertarget{ev-end-107}{}}
\src{\hypertarget{ev-start-108}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/full-provider/comparison.json}{Full-provider runner comparison}.\hypertarget{ev-end-108}{}}

\section{Following the same declaration through four stopping points}

The full run changes the object of inference. Chapter~\ref{ch:linux} established coverage for a deliberately bounded set of names. Here the requested root was exactly \code{LFunction_ne_zero_of_half_lt_re}. Its intended conclusion is \code{DirichletLNonvanishingRightOfHalf}. We held the theorem name, toolchain, source inputs, cache manifest, and intended checker invocations fixed. Each recovery changed an operating condition and exposed a different distinction in what the evidence could support.

The first attempt restored all 149,395 required project modules, then failed while opening a compiled input. A file named at a failed read can suggest a corrupt download. The named archive was independently retrieved and checked against its pinned digest. The next run supplied a stronger test: on that machine, with the same restored artifacts, we first reproduced the failed read at the default memory-map limit of 262,144. We increased the limit to 1,048,576 and tried the same import again. This time Lean reached 804,299 sampled mappings, printed the intended type with the three standard axioms, and returned success. Changing a single limit within the same job materially strengthens the explanation of this particular failure. A high number of active memory mappings need not imply a similarly high number of open file descriptors. The largest readable descriptor count sampled during the successful read was 12.

The second attempt then reached an entirely different failure. The exporter wrote 2,421,956,608 bytes before the operating system returned a no-space error. The monitoring trace reached zero free bytes. The returned error, the disk trace and an exit of one agree on the stopping condition; the memory-event counters recorded no out-of-memory kill. The physical object files had consumed most of the working volume during restoration. To see the difference between transport and storage, compare the 4,332,914,827 bytes of compressed archives with the 78,529,427,272 logical bytes that their 746,975 restored file parts described. A small network transfer can feed a large local import environment. The 2.42 GB output count describes a prefix of a stream. It cannot serve as the size of a full proof or as input to the positive closure claim in Chapter~\ref{ch:synthesis}.

The first compression experiment started with a simple control on the Mac. At level three, a previously checked 687,122,739-byte stream compressed to 114,971,748 bytes. Decompression reproduced the original SHA-256. This established that these particular serialized bytes contain substantial compressible structure and that the tested transformation preserved them. It did not measure the compressibility or checking time of the provider. For the full Linux experiment a transparently compressed filesystem held the working input and output. Ordinary file access could therefore be retained by the exporter and checkers. The root readback completed under the raised map limit in 8,072.98 seconds. The exporter then reached at least 5,625,868,288 logical bytes. The physical disk still had at least 53.13 GiB free in the recorded samples. At that output size the monitor observed 36 consecutive identical lengths over 1,575 seconds. The runner's six-hour limit ended the job with the exporter still present. Successive file-length samples capture bytes visible on disk; they do not identify the declaration being processed or distinguish computation from waiting.

The final runner experiment kept the restored inputs on the ordinary filesystem and redirected the output file alone to the compressed volume. Unused preinstalled software was also removed from this disposable runner. These two changes prevent a clean attribution of every timing difference to the compression strategy. The revised job read back the identical theorem and axiom list in 1,863.829 seconds. It then reached 11,447,717,888 logical output bytes, with a minimum of 19,391,909,888 physical bytes free in the sampled trace. The final cancellation terminated the export process approximately four hours and 39 minutes after entry into that stage. Neither checker had started. In this configuration there is direct evidence that physical output space remained while the wall-time allocation expired.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrl}
\toprule
Attempt & Readback (min) & Output (GB) & Last observed stage\\
\midrule
First ordinary volume & --- & --- & Loader error\\
Ordinary, raised map limit & 19.86 & 2.422 & Export, no space\\
Compressed inputs and output & 134.55 & 5.626 & Export, timed out\\
Compressed output only & 31.06 & 11.448 & Export, timed out\\
\bottomrule
\end{tabular}
\caption{Reached stages for the same full-provider target. Readback is the duration of a successful read under the raised limit. Output uses $10^9$ bytes per GB and denotes the last observed or returned partial file. A dash means the corresponding operation produced no successful measurement. Neither checker produced a verdict in these four attempts.}
\label{tab:full-attempts}
\end{table}

There is a practical consequence for interpreting all four experiments together. The earlier two failures identify constraints that a subsequent machine must address: sufficient mappings for the importer and working space for both the expanded objects and the export. The compressed trials add a lower bound on the observable output size and demonstrate a runner time boundary. They do not give a provider-specific upper bound on memory, minutes to completion, or disk requirements. The precise distinction also protects the mathematical result. Lean's report of the type and axiom set is reproducible across the three successful reads. The full provider subsequently received a proof-only con-ron verdict in Chapter~\ref{ch:iowa}.

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth,height=.46\textheight,keepaspectratio]{export-growth.pdf}
\caption{Full-provider output only. The ordinary volume ran out of disk, and the whole-volume and output-only compression jobs reached their time limits. The 2.422 GB prefix in the ordinary run is distinct from the completed 2,417,874,346-byte export of 25 selected names in Chapter~\ref{ch:linux}.}\label{fig:export-growth}
\end{figure}
\chapter{What the bounded replays established}\label{ch:synthesis}
\section{At the joint-25 and full-provider runner checkpoints}\label{case:94}
The joint Linux run ended with proof-bearing or definition records for every one of the 25 selected names. con-ron (\code{--verified}) accepted 174,334 declarations. The selection reached 2,795 distinct provider modules and included two definitions and 23 theorems. Its coverage is a union of named targets. The sample was selected for tractability along recorded references, so a fraction of names or bytes would give no defensible estimate of progress toward the final nonvanishing proof.

By the end of the output-only compression trial, the runner had read the final provider type and its three axioms. It had reached 11,447,717,888 bytes of output when its time allocation ended. Neither checker started on that incomplete input. The working disk still had space. Those observations made it reasonable to preserve the target and change the host. The two-theorem omission control independently explains why a partial output size could never certify the missing theorem.
\section{Following the open questions forward}\label{case:56}
The bounded experiments established a procedure for evaluating identified
proof artifacts. The later investigations extended this procedure from
selected declarations to the complete analytic provider, its discharged
arithmetic consequences, and finally a directly exported joint proof.
Table~\ref{tab:midpoint} separates these successive results by their
mathematical target and checker evidence.
\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XXX@{}}\toprule
At the runner checkpoint & Subsequent outcome & Evidence\\\midrule
Complete provider export & Source-built con-ron accepted 1,483,048 declarations. Full stock replay ended without a verdict. & Chapter~\ref{ch:iowa} and Section~\ref{sec:review-memory}.\\
Discharged applications & con-ron justified both conclusions against a Mathlib challenge. & Chapters~\ref{ch:standard} and~\ref{ch:mathlib-challenge}.\\
Exact executable cutoff & Rational refinement provably terminates for each $n\ge2$. The all-input reference follows from the matched bound. & Chapters~\ref{ch:unlimited-cutoff} and~\ref{ch:closed-primality}.\\
Integrated shorter-provider applications & A single Lean 4.35 export
contains the discharged Bach and Miller bounds and all-input primality
correctness. Stock Lean replayed it. Source-built con-ron accepted it and
justified the three application theorems against the challenge. &
Section~\ref{sec:short-provider}.\\
Arithmetic definitions & The stronger challenge fixes three definitions
and checks the same applications together with three equalities. &
Section~\ref{sec:arithmetic-body-controls}.\\
\bottomrule\end{tabularx}
\caption{Historical questions and later evidence on identified inputs. Each later experiment has its own target list and receipts.}\label{tab:midpoint}\end{table}
\section{What a new observation could change}\label{case:57}
A failed proposed witness changes the search until another certificate meets the original obligation. A missing requested root changes which conclusion a successful checker run supports. An interrupted process leaves the verdict on its actual input unresolved. These cases led respectively to the finite generation proofs, the independent root inventory and the move to Iowa.

The matched-compute experiment on AI-assisted certificate search remains a prospective protocol. It specifies the paired design, per-arm budgets, number of seeds and failure scoring. The eligible task IDs and hashes, both search implementations' commits, the actual seeds, hardware and checker pins still await a recorded freeze. No scored comparison has run. The accepted modulus-eight example demonstrates a successful contribution on one instance. It supplies no estimate of a treatment effect. The proposed sharp uniform coprime-witness bound awaits specialist review. Formal refinement of the Python program is a separate question. Chapter~\ref{ch:final} gives the final scientific conclusions.

\chapter{Can the complete nonvanishing proof be replayed on a dedicated machine?}\label{ch:iowa}

We refer to the community-port experiments in this and the following two
chapters as the historical Iowa route. Their checker outcomes concern the
specific archived exports. The later shorter-provider route in
Section~\ref{sec:short-provider} does not alter those historical outcomes.

On the dedicated Iowa machine the exporter produced a 61,614,167,571-byte stream for \code{LFunction_ne_zero_of_half_lt_re}, using 132.40 GiB peak resident memory. Source-built con-ron accepted 1,483,048 declarations at 41.87 GiB. This is a complete proof-only check of the named theorem in the community port of Alpöge's development. Chapters~\ref{ch:standard} and~\ref{ch:mathlib-challenge} follow the two consequences that use it. All times in this chapter use UTC.

\section{The mathematical object and the unit of verification}

The public module \code{Main} gives the declaration \code{LFunction_ne_zero_of_half_lt_re} the type \code{DirichletLNonvanishingRightOfHalf}. The name on the left selects the proof to export. The name on the right identifies the proposition. A stream containing the proposition's definition can pass a kernel check while omitting the proof of the theorem. The coverage experiment in Chapter~\ref{ch:provider} showed how a missing root could escape a procedure that only looked for a successful checker exit. We therefore inspect the theorem record itself in addition to the exit codes.

Expanding the proposition fixes the mathematical scope. For each positive modulus \(N\), each complex Dirichlet character \(\chi\) modulo \(N\), and every complex \(s\), it asserts
\[
  \tfrac12 < \operatorname{Re}(s)\quad\land\quad(\chi\ne 1\ \lor\ s\ne 1)
    \quad\Longrightarrow\quad L(\chi,s)\ne 0.
\]
The form above combines the two successive Lean premises into a conjunction. It ranges over primitive and imprimitive characters. The disjunction excludes the simultaneous choice of the principal character and \(s=1\), the pole case. These quantifiers make clear which analytic statement the finite bounds would consume. Verifying this export neither checks the separately stated critical-strip zero theorem nor produces a combined proof of the least-witness bound. Each requires its own declaration and proof.
\src{\hypertarget{ev-start-109}{}\evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Statements.lean\#L10-L12}{Pinned definition of the analytic proposition}.\hypertarget{ev-end-109}{}}

The operational criterion has three parts. First, Lean must report the expected type and the three axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound} for the selected declaration. Second, the completed export must contain the target as a theorem with a reference to a proof value. The independent stream audit reads each exported axiom declaration and compares the resulting set with the three names above. Third, the standard kernel and \code{con-ron} in verified mode must each return an affirmative verdict for the same sequence of bytes. A SHA-256 digest identifies that sequence. The exact invocation is \code{leanexport Main -- LFunction_ne_zero_of_half_lt_re}. The complete stream then goes to \code{leanchecker --from-export} and \code{con-ron --verified --jobs=2}.

Even full acceptance of this root would leave the application step in Chapter~\ref{ch:join}. That step connects the exact upstream proposition to the consuming LLS premises and exports the resulting discharged Bach and Miller declarations. The present experiment selects one upstream root. A separate statement audit must still match the mathematics and quantifiers of its Lean proposition to any proposed assertion about Dirichlet functions.
\src{\hypertarget{ev-start-110}{}The provider used here is \evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/src/Main.lean}{\nolinkurl{Main.lean}}. See Chapters~\ref{ch:provider}--\ref{ch:synthesis} for the selected-root experiments and \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/inputs.json}{the Iowa run's pinned inputs}.\hypertarget{ev-end-110}{}}

\section{What the earlier experiments establish}

The 25-root joint run provides a positive control for the export and replay procedure. Both checkers accepted 2,417,874,346 bytes. The exporter used 143.123 seconds of wall time, the standard checker 1,203.315 seconds and \code{con-ron} 502.445 seconds. The independent checker counted 174,334 declarations. The selection included two definitions of propositions. A dependency graph can devote substantial space to declarations outside the selected roots, and many roots can share one dependency. Root count alone consequently supplies neither a denominator for fractional coverage nor a predictor of a full theorem's verification time.
\src{\hypertarget{ev-start-111}{}Joint run, terminal job and checker output; the run inventory records the measured stage times. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition/linux-run-inventory.csv}{\nolinkurl{linux-run-inventory.csv}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results/joint-25/FM06-Joint-25-Linux-Replay.zip}{joint export ZIP, \nolinkurl{group.log}}.\hypertarget{ev-end-111}{}}

The earlier full-root attempt with ordinarily stored inputs and filesystem compression for the proof output gives a closer comparison. It selected the same theorem. Its last observation recorded 11,447,717,888 logical proof bytes, 16,695.908 seconds after the export started. Consecutive observations held the same byte count for the final 1,125.144 seconds. The runner deadline ended observation before either checker received a complete stream. This is a lower bound on bytes emitted during that run. A timing extrapolation would need the amount of work still represented in the exporter's in-memory state and the cost of serializing the remaining dependencies. Neither quantity follows from file length. A constant byte count over several samples can coexist with computation between writes.
\src{\hypertarget{ev-start-112}{}Output-only compression run and terminal log. The reproducibility package contains the original byte samples and observation times. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition/FM06-The-Finite-Proof-and-the-Open-Premise-Reproducibility.zip}{connected edition ZIP, \nolinkurl{evidence/linux-full-provider-output-only/comparison.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition/FM06-The-Finite-Proof-and-the-Open-Premise-Reproducibility.zip}{connected edition ZIP, \nolinkurl{evidence/linux-full-provider-output-only/provider.log}}.\hypertarget{ev-end-112}{}}

\section{Acquisition, resource limits and measurement}

The Iowa host supplied eight virtual CPUs, 256~GiB of configured memory and one 250~GB balanced persistent boot disk. The guest reported 251.70~GiB of usable physical memory through Linux and identical soft and hard open-file limits of 65,536. The first pair describes a capacity and its guest-visible counterpart. Stage-level maximum resident set size, when available, measures the child process's high-water memory, including resident file-backed pages. A sample of open descriptors or peak mapping count describes a different operating-system constraint. Changing any one limit alone cannot identify the cause of an observed change in elapsed time across the two hosts.

The acquisition manifest covers 149,395 provider modules. Each archive is matched to its pinned identity before its objects can support a readback. This number describes the import inventory. It provides no estimate of the number of theorem declarations required by the final proof. A readback of \code{Main} traverses an available compiled environment. The selected exporter then traverses the term dependencies of one declaration. An exact readback and an exact export therefore have separate denominators.

The guest records process time and elapsed time, exit status, process memory, descriptor samples and free space. All file sizes in the comparison refer to logical stream bytes unless expressly described as allocated storage. The collector samples proof length on a separate two-minute clock. Those observations bound the interval in which a file first appeared; a stage marker supplies direct evidence that the driver entered an invocation. The final sample of an interrupted stage bounds the elapsed duration from below. The instance creation record gives 20:06:20 on 3 December. Google recorded an absolute deletion time of 06:02:00 on 4 December and a boot disk set to delete with the instance. The resulting 9 h 55 min 40 s window includes acquisition, readback, export and both checks. The cloud operation log identifies a system-initiated deferred deletion. It began at 06:02:01 UTC and reached DONE at 06:04:14 UTC on 4 December. Separate project inventory reads recorded an empty boot-disk inventory at 06:04:21.342 UTC, an empty VM inventory at 06:04:32.232 UTC and an empty snapshot inventory at 06:04:35.469 UTC. Both the recorded operation completion and the subsequent inventory verifications preceded 06:06:20 UTC, ten elapsed hours after the instance was created. The timer triggered the operation. The operation log records completion, and the later inventory queries establish resource absence at their respective observation times. At teardown the evidence still lacked a final verdict for Stock Lean, Allocator-tuned Lean. Observation of any unfinished stage ends at its last saved sample. An already measured subprocess exit retains its recorded value. The outstanding experiment is a complete stock-kernel replay of the preserved stream. Full decompression and a digest comparison recover the identical checker input. Repeating the exporter is unnecessary for that specific question. A single stock process with a sufficient observation window would avoid the competing memory demands measured here. Its final exit, affirmative line and matching postcheck hash would settle the missing judgment.

\section{What the Iowa receipts show}

The retained packet series through 04 December 2026 at 00:45:47 UTC includes a measured restore checkpoint of 149,395 modules. At that checkpoint its verified objects occupied 80,337,788,928 allocated bytes. Filesystem free space was 163,764,510,720 bytes. The restore procedure had spent 2,701.709 seconds in its acquisition loop. The acquisition clock excludes the earlier instance boot and software installation.

The guest accepted the complete pinned cache manifest covering 149,395 modules.

Lean read the named provider theorem at its specified type and reported exactly the three expected axioms.

The default readback reached 804,274 memory mappings across 21 mapping samples, while the maximum observed descriptor count was 12. On Linux an existing mapping continues to refer to its file-backed pages after a process closes the file descriptor. A small count of open files can therefore coexist with hundreds of thousands of mappings in this import environment. \src{\hypertarget{ev-start-149}{}\href{https://man7.org/linux/man-pages/man2/mmap.2.html}{Linux man-pages, file-backed mappings and descriptor lifetime}.\hypertarget{ev-end-149}{}}

The guest wrote the export-stage marker immediately before it invoked the pinned exporter for the selected root.

The first positive partial-file observation captured 886,767,616 proof bytes at 20:56:12 UTC on 2026-12-03. The largest retained partial-file observation was 61,614,166,016 bytes at 22:24:43 UTC on 2026-12-03.

The exporter finished and the driver atomically renamed the completed 61,614,167,571-byte stream. It saved the completion checkpoint at 22:26:40 UTC.

The stream audit recorded SHA-256 \code{d9fe9955551735cbfc294f37e44350cedc26b142e44609aa9fff56622bbe2d88} and identified the named proof-bearing theorem. Its theorem record refers to type 1,065,126,361 and proof value 1,065,126,362. These indices identify records within this stream. The audited set of axiom declarations equals the three names listed above. The guest saved this checkpoint at 22:33:40 UTC, 420.05 seconds after the export checkpoint. This interval includes the driver's intervening work.

Stock Lean was last observed active at 06:02:28 UTC without a saved verdict. The cloud inventory later confirmed the scheduled VM deletion. The final live measurements appear below. The recorded observation is right-censored and supplies neither a process exit code nor a kernel judgment.

Concurrent \code{con-ron} returned exit 2. The saved diagnostic identifies the reflexive inductive member \code{FunctorialResolution.EmbeddedResolution.PrincipalizationCertificate}. This implementation declined the construct. The output identifies an implementation limitation and supplies no mathematical counterexample. This invocation took 300.552 seconds with peak RSS of 52.97 GiB. Sutherland recorded the same named construct and exit code on the earlier five-root stream. That invocation took 139.45 seconds and reached 55,659,424 KiB peak RSS. The two diagnostics agree at the level of the precise unsupported declaration despite the different complete input digests. Its start checkpoint specifies verified mode, two workers and the original stream digest. \src{\hypertarget{ev-start-150}{}\href{https://math.mit.edu/~drew/grh/con-ron-bundled-4.36.log}{Sutherland’s bundled-checker diagnostic and timing}.\hypertarget{ev-end-150}{}}

Allocator-tuned Lean was last observed active at 06:02:28 UTC without a saved verdict. The later cloud inventory confirmed resource absence. The final live measurements appear below. The recorded observation is right-censored and supplies neither a process exit code nor a kernel judgment. Its start checkpoint specifies one thread and \code{MIMALLOC_GENERIC_COLLECT=1000000} for the stock checker binary.

Source-built \code{con-ron} returned exit zero with the expected affirmative text for the audited stream. Its verdict names 1,483,048 accepted declarations. The wrapper recomputed the full proof SHA-256 after the checker returned. The postcheck digest took 55.713 seconds, measured separately from kernel wall time. The saved stdout also matches its recorded digest. The source build uses revision \code{3f22699b8fd370f97fa9a784f7df7c5decf8e100} and binary SHA-256 \code{0e1c67897098eba513f88b16305e24dfd64b35693e7a880f6a2d90c3006cc41b}. Its verdict concerns that implementation revision. \src{\hypertarget{ev-start-151}{}\href{https://github.com/leanprover/con-ron/tree/3f22699b8fd370f97fa9a784f7df7c5decf8e100}{Independent checker sources at the measured revision}.\hypertarget{ev-end-151}{}}

At the last live observation both stock Lean processes were still executing and neither had reported a verdict. The source-built independent checker supplies one implementation judgment on the stream. The original bundled independent checker declined a named construct, and the supplementary kernel ended at its memory guard. These distinct outcomes leave the designated stock-plus-independent criterion open.

The accepted Iowa solution contains 1,483,048 declarations, 14,630 more than the historical five-root solution. Iowa's two-worker source-built process took 4,347.325 seconds and reached 41.87 GiB peak RSS. It consumed 8,079.49 aggregate CPU seconds, or 1.86 CPU seconds per elapsed second over the complete invocation. The historical comparison later in this chapter used the same source revision on a different proof, with 64 workers and a separate challenge input. The difference in declaration counts measures two complete exports. Subtracting counts alone identifies neither the shared declarations nor the identities gained or lost.

At the common checkpoint of 149,395 modules, each restore had acquired 4,332,914,827 compressed archive bytes and produced 746,975 files with a total logical size of 78,529,427,272 bytes. The GitHub restore clock read 2,804.377 seconds and the Iowa clock 2,701.709 seconds. Free workspace storage stood at 20.00 GiB and 152.52 GiB, respectively. This comparison holds the data volume fixed. Network conditions, disk performance, CPU allocation and background activity can all affect the acquisition time. These observations do not isolate a hardware speedup or predict the duration of kernel replay.

\begin{center}\small\begin{tabular}{@{}lrrrr@{}}\toprule
Stage & Exit & Wall (s) & Peak RSS (GiB) & Sampled peak FDs \\ \midrule
Readback & 0 & 35.2 & 62.46 & 12 \\
Export & 0 & 5,496.0 & 132.40 & 12${}^{*}$ \\
Concurrent con-ron & 2 & 300.6 & 52.97 & 4${}^{*}$ \\
Source con-ron & 0 & 4,347.3 & 41.87 & 4${}^{*}$ \\
\bottomrule\end{tabular}\end{center}
\begin{center}\small\begin{tabular}{@{}lrrrr@{}}\toprule
Stage & User (s) & System (s) & Free at start (GiB) & Min. free (GiB) \\ \midrule
Readback & 13.4 & 13.4 & 152.52 & 152.52 \\
Export & 5,377.5 & 117.3 & 152.52 & 94.76 \\
Concurrent con-ron & 246.7 & 53.6 & 94.75 & 85.77 \\
Source con-ron & 7,998.5 & 81.0 & 84.44 & 84.42 \\
\bottomrule\end{tabular}\end{center}
Each row comes from a completed process measurement. The descriptor column gives the highest readable sample. An asterisk marks intervals in which the observer also encountered an access denial. A sampled maximum can miss a short peak. Wall time includes waiting for I/O. Peak RSS describes the child process during that stage.

\begin{center}\small\begin{tabular}{@{}lrrrrr@{}}\toprule
Process & Samples & Span (s) & CPU (s) & RSS (GiB) & FDs \\ \midrule
Stock Lean & 282 & 24,916 & 26,793 & 116.91 & 11 \\
Allocator-tuned Lean & 282 & 24,916 & 16,022 & 169.64 & 12 \\
\bottomrule\end{tabular}\end{center}
For processes without a completed resource measurement, the table gives the span between the first and last saved observation, maximum cumulative user plus system CPU time, the highest observed kernel resident-memory high-water mark and the largest observed count of open descriptors. Each is a lower bound on the corresponding lifetime quantity. The sampling span can begin after process launch and end before process exit. Across 282 guest observations the lowest sampled available memory was 1.14 GiB and the lowest sampled free root-filesystem space was 12.29 GiB. The two minima can occur at different observations.

\subsection{Memory pressure and a mid-run intervention}

The operator recorded 104,814,759,936 bytes charged to the allocator-tuned control group at 02:18:59 UTC on 4 December. Its soft and hard limits then stood at 96 and 100 GiB, respectively. The operator recorded 10,676 high-limit events and zero out-of-memory events. A high-limit counter records occasions on which a process was throttled into direct memory reclaim. The counter alone gives neither elapsed stall time nor a proof-checking judgment. The kernel's short-window full memory-pressure statistic read 45.83\%. This statistic tracks simultaneous memory stalls of all non-idle work in the group. At 02:19:26 UTC the operator raised those limits to 120 and 140 GiB. At 02:20:55 UTC the operator enabled a 32 GiB swap file on the existing boot disk.

The first saved readback of the changed limits was taken at 02:21:27 UTC. The default service retained a zero swap limit, the tuned group had a 28 GiB swap limit, and the supplementary group had acquired a 50 GiB soft limit and a 20 GiB swap limit alongside its existing 92 GiB hard memory limit. Current swap usage was 0, 0 and 6,856,916,992 bytes, respectively. The filesystem had 52.38 GiB free. This change added disk-backed paging capacity on the existing machine. The exported input and the checker rules were the same across the intervention.

At 02:35:46 UTC the operator set the tuned stock group's soft and hard limits to 160 and 172 GiB. Immediately before this change the group was charged 119.99 GiB, and the operator recorded approximately 61 GiB of available host memory. A separate 02:36:01 UTC snapshot confirms those limits. Tuned and default groups then used 5,228,167,168 and 0 swap bytes, respectively.

At 03:05:11 UTC, after the tuned group reached its 160 GiB soft memory limit, the operator allocated a second 40 GiB swap file on the same disk. The two files occupied 72 GiB in total. The tuned group's swap limit became 68 GiB. Its measured swap use was 7,526,588,416 bytes, and the boot filesystem retained 13,263,646,720 free bytes. Allocating a swap file immediately consumes disk space even when the kernel has paged little data into it.

At 03:56:37 UTC the operator set the tuned stock group's soft and hard limits to 170 and 175 GiB. A preceding readback gave the group's five-minute I/O pressure statistic as 46.23\%. The operator recorded approximately 21 GiB of available host memory and 14,825,766,912 bytes of tuned-group swap usage. A separate 04:26:13 UTC snapshot confirms those limits. Tuned and default groups then used 17,477,775,360 and 0 swap bytes, respectively.

\begin{center}\small\begin{tabular}{@{}lrrrr@{}}\toprule
Group & Last UTC & Peak swap (GiB) & High events & OOM kills \\ \midrule
Default service & 05:26:47 & 0.00 & 0 & 0 \\
Tuned stock group & 05:26:47 & 21.15 & 23,212 & 0 \\
Nanoda group & 02:21:27 & 6.39 & 2,723 & 0 \\
\bottomrule\end{tabular}\end{center}

The table gives the greatest swap peak in the saved group readbacks and the kernel event counters at the last readable observation for each group. Control-group charges can include anonymous allocations, file cache and other group activity. The default service had also restored the cache and exported the proof, so its lifetime memory counters span earlier work. Process RSS and control-group charges answer different questions. Disk contention and changed reclaim policies can affect concurrent runtimes, including that of the default service with swap disabled. These conditions prevent attributing any Iowa runtime difference solely to the allocator. \src{\hypertarget{ev-start-152}{}\href{https://docs.kernel.org/admin-guide/cgroup-v2.html}{Linux kernel documentation, cgroup v2 memory limits and swap accounting}, \href{https://docs.kernel.org/accounting/psi.html}{Linux pressure-stall accounting}.\hypertarget{ev-end-152}{}}

\subsection{Where the stock checkers spent a short interval of CPU time}

A 12-second user-mode CPU profile beginning at 05:38:00 UTC requested 31 samples per second and recorded 378 events across the two stock processes. The profiler reported 0 lost samples. The leaf-symbol display included 335 samples and omitted 43 under its 0.3\% display threshold. A separate thread-group readback associated each recorded worker with its stock process. The same lookup routine in Lean's expression hash table accounted for 120 samples on the default worker and 11 on the tuned worker, or 131/378 (34.66\%) of samples across both processes. This observation identifies work in the checker implementation late in replay. User-mode CPU sampling excludes time waiting for I/O or paging. A leaf routine can serve many declarations. It supplies neither a declaration counter nor an estimate of time remaining. The saved textual report and worker mapping have separate SHA-256 identities in the evidence file. The raw event stream was transient. \src{\hypertarget{ev-start-153}{}\href{https://man7.org/linux/man-pages/man1/perf-report.1.html}{Linux perf-report documentation, overhead, symbol aggregation and display threshold}.\hypertarget{ev-end-153}{}}

\subsection{Last observations of the stock processes}

The final process observer targeted a 6-second interval. It preserved 223 complete observations through 06:02:28 UTC. For each stock process the observer checked that its process identity was stable, read its cumulative CPU ticks and high-water resident memory, and looked for a verdict file. Linux reports a major page fault when the kernel must perform I/O to resolve a fault. A high count can indicate paging or reads from mapped files. The count alone does not distinguish the two.

Default stock Lean was present at 06:02:28 UTC. The process had accumulated 26,796.26 CPU seconds and 4 major faults\footnotemark{}. Its resident memory was 116.98 GiB, and its high-water mark was 116.98 GiB. The associated control group was using 0.00 GiB of swap. The stdout and stderr files then contained 0 and 0 bytes. No verdict file was present at that observation.
\footnotetext{A major page fault requires I/O to make a page available. File-backed reads can cause major faults with zero swap activity. Read the fault rate with process swap, resident memory and CPU over the same interval. None of these counters identifies the declaration under examination.}

Allocator-tuned stock Lean was present at 06:02:28 UTC. The process had accumulated 16,022.33 CPU seconds and 23,876,501 major faults. Its resident memory was 130.05 GiB, and its high-water mark was 169.64 GiB. The associated control group was using 55.90 GiB of swap. The stdout and stderr files then contained 0 and 0 bytes. No verdict file was present at that observation.

Verified resource absence bounds the experiment's lifetime. A last live observation establishes a lower bound on the elapsed checker time. In the absence of a saved exit measurement, disappearance of the host cannot identify an exit code or distinguish a process finishing just afterward from an interruption during shutdown.

\section{Comparison with Sutherland's five-theorem replay}

Sutherland describes an original cloud build and a separate sandboxed rebuild. His verification page gives no CPU model, installed RAM, operating-system specification or total core count for the machines that ran the stock checks. Its thread counts describe individual jobs. The stock logs give maxima of 86,637,124 KiB and 86,637,080 KiB and record zero major page faults in both runs. The logs measure the checker process. They give neither an installed-memory figure nor a minimum machine size for the Iowa exports.
\src{\hypertarget{ev-start-113}{}\evlink{https://math.mit.edu/~drew/grh/}{Verification record}, \evlink{https://math.mit.edu/~drew/grh/lean-default-kernel.log}{default stock log}, \evlink{https://math.mit.edu/~drew/grh/lean-default-kernel-tuned.log}{allocator-tuned stock log}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/runaway/sutherland-stock.json}{\nolinkurl{sutherland-stock.json}}.\hypertarget{ev-end-113}{}}

Andrew Sutherland's public verification of the 20 November source provides a second comparison. Its five requested theorems included right-half-plane nonvanishing for all Dirichlet characters, the root selected here. The other four concerned the zeta function and the location of zeros of Dirichlet $L$-functions. Sutherland built the source with Lean 4.33.1 (\code{819816b2}) and Mathlib \code{0df444a3}, and exported with the standalone \code{lean4export} 4.33.0 (\code{15f6055e}). Iowa selects one declaration from provider revision \code{507a75d9}, using Lean 4.36.0, Mathlib \code{fc4f59e5} and the packaged \code{leanexport}. The selection of the same named theorem makes the earlier experiment relevant. Revisions and the number of requested roots limit what its timing and digest can establish about the new stream.
\src{\hypertarget{ev-start-114}{}Andrew V. Sutherland, \evlink{https://math.mit.edu/~drew/grh/}{verification files for the original submission}, sections on the five statements and provenance. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/mathlib-challenge/sutherland-stock.json}{\nolinkurl{sutherland-stock.json}}.\hypertarget{ev-end-114}{}}

Two builds of the earlier source yielded an identical five-root export of 61,570,595,788 bytes, with SHA-256 \code{5ea74b912147c5c93cc2b6d70cc727cf908df2f62ac6a20480a3fa02f6be244e}. The upstream notes attribute approximately 80 minutes of single-threaded export and a peak of 163 GB to the original measurement. The separately logged rebuild records 85 min 35 s between build completion and export completion. The upstream notes also give an early extrapolation of kernel time. For quantitative comparison, the completed kernel logs below supersede that estimate.
\src{\hypertarget{ev-start-115}{}\evlink{https://github.com/leanprover-community/riemann-hypothesis/blob/507a75d91d131d627b380df4e32f6e9fb21dd067/verification/NOTES.md\#L278-L286}{Pinned upstream verification notes}, \evlink{https://math.mit.edu/~drew/grh/sandbox-timeline.txt}{independent rebuild timeline}.\hypertarget{ev-end-115}{}}

The audited Iowa stream is 43,571,783 bytes larger (0.07077\% of the earlier stream length). Iowa's measured export took 91.60 minutes and peaked at 132.40 GiB of resident memory (142.16 decimal GB). Despite the difference in root count, both exports require storage on the same scale. The digests distinguish their exact contents. Inferring a proportion of shared declarations would require a structural comparison. Assigning the difference in size or time to one dependency, exporter change or hardware feature would require a matched experiment.

The strongest timing comparison within the historical data holds both the checker binary and its five-root input fixed. With its usual allocator settings the single-threaded stock Lean 4.36.0 kernel accepted in 48 h 03 min 08 s. Setting \code{MIMALLOC_GENERIC_COLLECT=1000000} reduced elapsed time to 9 h 07 min 51 s, a factor of $5.26$. Both runs exited successfully, and peak RSS rounded to 82.6 GiB in each. This setting changes how frequently the allocator collects memory. The kernel input and checking rules remained fixed. The Iowa driver's stock invocation specifies no allocator override, and the initial process record does not establish every value inherited in its environment. Consequently either historical time can inform a discussion of scheduling uncertainty, while an Iowa timing claim requires its own exit measurement.
\src{\hypertarget{ev-start-116}{}\evlink{https://math.mit.edu/~drew/grh/lean-default-kernel.log}{Historical default-kernel measurement}, \evlink{https://math.mit.edu/~drew/grh/lean-default-kernel-tuned.log}{same-binary allocator measurement}, \evlink{https://math.mit.edu/~drew/grh/}{experiment description and reported single-thread configuration}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/runaway/sutherland-stock.json}{\nolinkurl{sutherland-stock.json}}.\hypertarget{ev-end-116}{}}

The independent kernel introduces another distinction. Sutherland's source-built \code{con-ron} revision \code{3f22699b} compared a canonical challenge against a solution with 64 workers. It accepted 1,468,418 solution declarations and 51,692 challenge declarations and justified all five challenge theorems. Total wall time was 7 min 05.63 s with peak RSS of 44.56 GiB. For the solution alone, parsing took 359.975 s and checking took 64.397 s. Scaling the whole elapsed time by a ratio of worker counts would therefore treat parsing and checking as the same operation. Sutherland also recorded exit status 2 from the Lean 4.36.0 bundled implementation on the original stream because that binary lacked support for a reflexive inductive form. The Iowa protocol instead calls the bundled binary with two workers on one solution input. That invocation tests acceptance of the serialized declarations. A challenge comparison additionally tests whether the solution justifies separately supplied statements. Each result must be attached to its own stream, checker revision, invocation and exit code.
\src{\hypertarget{ev-start-117}{}\evlink{https://math.mit.edu/~drew/grh/con-ron-compare.log}{Historical checker comparison and timing log}, \evlink{https://math.mit.edu/~drew/grh/}{revision and disposition of bundled checker}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/mathlib-challenge/sutherland-stock.json}{\nolinkurl{sutherland-stock.json}}.\hypertarget{ev-end-117}{}}

\section{How two checker outcomes bear on the conclusion}

The original driver closes the export file before the audit begins. It scans the stream for names, theorem and axiom records, hashes the completed file, and makes it read-only. Its two individual checker checkpoints inherit the audited input digest. Its final checkpoint requires a fresh file hash after both sequential processes return. The auxiliary wrappers additionally hash the entire protected file when their own checker exits. These are distinct chains of evidence. An accepted auxiliary run may complete while the sequential driver still has an open obligation. The report records the resulting program judgments independently of the original driver's lifecycle. Repeated hashing checks file identity across those measurements. Kernel replay checks the declarations contained in those bytes.

The final checkpoint records each implementation's verdict. If both accept, the result combines shared input identity with two kernel judgments. They still share the export format and the choice of statement, so a mistake in selecting the mathematical target can survive agreement. If one reports a specific type error, the identified stream and the first failing declaration give a starting point for examining the difference. If the machine is deleted while either checker is running, the recorded prefix of its output gives progress information only. These outcomes warrant different conclusions even when a dashboard labels all unfinished runs alike.

The provider root has its own Lean axiom readback. It reports exactly \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The serialized provider stream has the same axiom inventory. The discharged Bach and Miller roots have separate readbacks and stream evidence in Chapter~\ref{ch:standard}. Stream auditing checks which axiom declarations are explicitly present. The independent checker then tests the serialized declarations under its implementation of the calculus. The three observations concern the same declaration from different directions. None gives a count of human mathematical assumptions in an informal argument without identifying their formal representation.

We report a fuel failure when the checker emits one. Successful historical receipts retain recorded commands, exit status, diagnostics and resource measurements where available. The effective internal fuel used is unmeasured. The word \emph{verified} also has a checker-specific meaning. The source revision used here distinguishes its verification work on \code{con-ron-core} from the Rust command-line driver and the component that translates input into the checker's model. The upstream workspace lists these components separately. We report the named mode, revision, binary and returned judgment. These observations do not establish end-to-end formal verification of the operating system, parser and compiler that produced and ran the executable.
\src{\hypertarget{ev-start-118}{}\evlink{https://github.com/leanprover/con-ron/blob/3f22699b8fd370f97fa9a784f7df7c5decf8e100/Cargo.toml}{Pinned checker workspace and scope of its core verification}.\hypertarget{ev-end-118}{}}

\section{A supplementary kernel with an explicit axiom policy}

After the source-built \code{con-ron} run returned, we started the bundled \code{nanoda_bin 0.4.17} on the same read-only export. The configuration permits precisely \code{propext}, \code{Classical.choice} and \code{Quot.sound}. An unlisted axiom is a hard error. The configuration disables the bypass for permitting all axioms and enables the natural-number and string kernel extensions. These extensions form part of the selected checker configuration. The theorem and its recorded three-axiom closure remain those of the original audited stream.

The supplementary process launched with four checking workers, a nice value of 15, a 92 GiB hard memory limit and a zero swap limit. The controller samples Linux memory availability and stops the process after two consecutive samples below 12 GiB, or after two consecutive unavailable readings. This permits a third implementation to collect evidence while the requested stock Lean and \code{con-ron} judgments retain their own identities. \src{\hypertarget{ev-start-154}{}\href{https://github.com/ammkrn/nanoda_lib/blob/4c544ed4099c8227f07d5de77ad1e69fb0740a27/Cargo.toml}{Pinned nanoda version and package metadata}.\hypertarget{ev-end-154}{}}

The controller records an absolute supplementary cutoff of 05:47 UTC on 04 December 2026. The measured binary has SHA-256 \code{8241c5e6baa29490aa118d382f97961b208ae730fdb96545c2abed74c9ece5a8}. The exact configuration has SHA-256 \code{80849ba4e386fcfd3c7e65b405ef6a29efad88b90d0a3402f2ef6b5cd1429aff} and accompanies the public receipt verifier.

Sutherland’s nanoda measurement on the earlier five-root export returned zero after 27 min 42.28 s with 80 configured threads. It used 33,060.36 user CPU seconds and 131.77 system CPU seconds, averaging approximately 20 occupied CPU cores across the run. Peak RSS was 88,880,436 KiB. The thread limit, effective CPU use, and wall time measure different aspects of this computation. The Iowa invocation uses four lower-priority workers on a different export and a shared host. \src{\hypertarget{ev-start-155}{}\href{https://math.mit.edu/~drew/grh/nanoda.log}{Historical nanoda time and memory log}, \href{https://math.mit.edu/~drew/grh/}{historical inputs and thread setting}.\hypertarget{ev-end-155}{}}

The process returned exit -15 after 7,733.380 seconds, using 23,965.144 user and 510.561 system CPU seconds. Peak resident memory was 62.86 GiB. The minimum sampled available host memory was 11.70 GiB. The lowest sampled free disk space was 52.37 GiB.

The highest observed descriptor count was 4 across 15,347 readable samples. The observer recorded 13 permission denials.

The memory control group reported a peak of 63.00 GiB for all work charged to it. Its out-of-memory kill counter increased by 0 during this invocation.

The controller stopped this process because of two low host-memory observations. The stopped run supplies no judgment about the proof term.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XXX@{}}\toprule
Checker on the single provider & Last observed evidence & Interpretation\\\midrule
Source-built con-ron & 1,483,048 declarations accepted, digest reproduced & Terminal proof-only acceptance.\\
Bundled con-ron & Exit 2 at a reflexive inductive & Reproducible implementation diagnostic.\\
Stock Lean, default and tuned processes & Both processes alive at final observation & No terminal verdict before deletion.\\
Bundled nanoda & Host memory guard stopped process & No terminal kernel verdict.\\
\bottomrule\end{tabularx}
\caption{Dispositions for the first Iowa provider export. Later stock trials on the same stream have separate measurements.}\label{tab:provider-workers}\end{table}

\src{\hypertarget{ev-start-119}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/Iowa-evidence.json}{First Iowa run}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/checkpoints/conron-source-verdict.json}{\nolinkurl{conron-source-verdict.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/checkpoints/nanoda-supplement-verdict.json}{Nanoda run receipt}.\hypertarget{ev-end-119}{}}

\section{How to examine the evidence}

Each saved packet includes the exact input manifest and the checkpoints then available to the guest. A content hash and transmitted length detect truncation when reconstructing the packet from the serial output. The evidence reader checks the packet against the local input manifest and the recorded source identities. The separate stream SHA-256, when recorded, identifies the actual proof input consumed by a checker. These two digests answer different reproducibility questions. The receipt tarball carries diagnostic evidence; reproducing a multi-gigabyte proof stream requires keeping that stream separately or rebuilding it from the pinned inputs.

Local preservation completed at 2026-12-03T23:28:32.229296+00:00. The compressed archive contains 9,641,778,149 bytes, with SHA-256 \code{40471f4fa530ac59e19b2906c177be4428c039935f47982c01aba4fa7bb35aa2}. The local recovery process decompressed the archive and measured 61,614,167,571 bytes with the exact audited stream digest. On this artifact the logical-to-compressed size ratio is 6.39 to one. The edition builder separately rehashed the saved compressed file. The public materials record the sizes and digests.

The initial driver schedules the bundled kernels in sequence. Later, separately named invocations allow the independent checker and an allocator-tuned copy of the stock checker to run while an earlier process is still alive. The operating system can share file-backed pages across those processes. Summing their per-process peak RSS would double-count shared pages and combine peaks that may have occurred at different times. Elapsed intervals likewise overlap. Each resource table therefore gives one measured row per completed invocation. A repeat of the same kernel can test a setting or binary revision. The two-implementation criterion counts the stock Lean family and the independent \code{con-ron} family once each.

A running service may report success before its checker exits. Reading the last input byte establishes file consumption. A kernel judgment requires the checker’s exit, its affirmative line and the corresponding proof identity.

A reproduction should retain the command, exit code, resource measurements and complete diagnostic. Match the theorem type, axiom set, proof-bearing record and stream digest across stages. A reproducible rejection on an identified stream would isolate a declaration for investigation.

\src{\hypertarget{ev-start-120}{}Serial packet SHA-256 \code{200e8ed28cd390b879ca1476bda537edeb81698c09b1f8e92c56d296ba193c16}. Later guest and inventory observations extend the evidence cutoff to 04 December 2026 at 06:04:35 UTC. The accompanying \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/Iowa-evidence.json}{Iowa evidence index} records their measurements and source digests.\hypertarget{ev-end-120}{}}

\chapter{Can one stock Lean process complete the replay of the preserved Iowa proof?}\label{ch:solo}

Chapter~\ref{ch:iowa} ended with a specific asymmetry. A source build of the independent checker had accepted all 1,483,048 declarations in the single-theorem stream. Two invocations of the stock Lean checker were still running at the final guest observation. A third implementation stopped at its host-memory guard. Those three descriptions concern different executable programs and different evidentiary endpoints. This chapter follows the remaining question to its recorded outcome.
The isolated Spot VM was preempted. Its final periodic observation came 781.311 seconds after checker launch, and available host memory stayed at or above 242.82 GiB in the recorded samples. This early window tests the onset of resource pressure. The later rise on an on-demand machine lies beyond the window.

\section{The proof to be checked}

The exported theorem is \code{LFunction_ne_zero_of_half_lt_re}, with type \code{DirichletLNonvanishingRightOfHalf}. The proposition quantifies over a positive modulus, its complex-valued Dirichlet characters, and points with real part greater than one half. For the principal character it excludes the pole at one. The archived theorem record includes a proof value. Reading the compiled theorem reported exactly \code{propext}, \code{Classical.choice} and \code{Quot.sound}. A separate traversal of the exported stream found axiom declarations with precisely those three names.

A stock checker consumes a serialized environment. The earlier three-axiom readback, the inventory of declarations in the export, and a checker judgment about the export record different facts. In particular, the stock command supplies no configuration listing those three axioms. The connection to the previous inventory comes from using the same input bytes. Throughout this chapter the reference input is the 61,614,167,571-byte file with SHA-256 \code{d9fe9955551735cbfc294f37e44350cedc26b142e44609aa9fff56622bbe2d88}. It identifies a specific closure of declarations under the provider revision and exporter described in Chapter~\ref{ch:iowa}.

There is no need to repeat the large export to ask whether a second kernel accepts these bytes. A full decompression verified the locally retained archive in Chapter~\ref{ch:iowa}. The compressed file occupies 9,641,778,149 bytes, with SHA-256 \code{40471f4fa530ac59e19b2906c177be4428c039935f47982c01aba4fa7bb35aa2}. Its hash identifies the transport object. The decompressed length and digest identify the mathematical input to the checker. A complete compressed-file transfer can establish possession of the archive. Decompression followed by a new computation of the stream digest establishes possession of the original checker input at the replay site.
\src{\hypertarget{ev-start-121}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/Iowa-evidence.json}{Iowa experiment and checker receipts} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/checkpoints/audited-stream.json}{\nolinkurl{audited-stream.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/checkpoints/provider-readback.json}{\nolinkurl{provider-readback.json}}.\hypertarget{ev-end-121}{}}

Logically, let $P$ denote the exact pinned nonvanishing proposition and let $p$ be the proof value attached to this exported declaration. A successful replay concerns the kernel judgment $p:P$ in the recreated environment. The downstream conditional terms have their own types, $P\to B_2$ and $P\to M_2$. Forming the applications to $p$ is an inference in Lean. Releasing evidence for the resulting declarations requires identifying those applications, inspecting their types and transitive assumptions, and checking their own export. A separate mathematical task is to compare the formal definitions of characters, the principal-character exception and the analytic $L$-function with the intended analytic statement. The present replay concerns the kernel judgment on that fixed object. The mathematical comparison and independent human review each require additional work.

The storage requirement depends on the operation being reproduced. Iowa originally restored 149,395 compiled modules to make a new export. A replay of the retained stream can omit those module objects. If the compressed archive and its expanded file coexist on disk, their logical sizes alone sum to 71,255,945,720 bytes, about 66.36 GiB. That calculation excludes the operating system, checker libraries, filesystem overhead, logs and any swap files. It is a storage accounting identity. The data do not give an upper bound on process memory as the checker parses declarations, builds kernel objects and checks proofs.

\section{What can be learned by using a single checker?}

The strongest available historical comparison within the Iowa experiment uses the allocator-tuned stock invocation. It used the same 4.36.0 executable and the same \code{MIMALLOC_GENERIC_COLLECT=1000000} and \code{LEAN_NUM_THREADS=1} settings proposed for the solo run. The original guest also hosted a default stock invocation and, for overlapping intervals, independent checkers. The operator adjusted memory limits and introduced disk-backed swap during the run. A solo invocation removes the other checker processes as competitors for memory and I/O. The restart of the computation also changes cache state. Hardware, disk behavior, effective limits and the allowed observation time must be read from the separate run record.

The historical comparison has a censored endpoint. At 06:02:28 UTC on 4 December the tuned process had accumulated 16,022.33 CPU seconds and 23,876,501 major page faults. It held 130.05 GiB of resident memory, its high-water mark was 169.64 GiB, and its control group was using 55.90 GiB of swap. Its stdout and stderr were empty. The contemporaneous default process had accumulated 26,796.26 CPU seconds and four major faults, with 116.98 GiB of resident memory and zero group swap. Major fault counts alone cannot separate paging from I/O on file-backed mappings. The last observed resident size and group swap are measured at the same instant. Adding the resident high-water mark to that final swap value would combine different temporal statistics.

For either process, the elapsed interval from a verified live observation to the final live observation bounds completion time from below. It does not tell us what fraction of the proof the kernel had processed. The earlier 12-second CPU profile identified an expression hash-table lookup on both workers. That routine serves many declarations and supplies no progress percentage. Even if an isolated attempt returns a verdict, dividing its elapsed time by the length of a censored historical observation cannot produce a speedup for completing this proof.
\src{\hypertarget{ev-start-122}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/23e84e7828e07be3e90e4b5b653bc45353b00d57/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/Iowa-evidence.json}{Machine-readable Iowa process measurements, CPU profile and six-second terminal observation series}.\hypertarget{ev-end-122}{}}

\section{Acceptance and reproducibility}

The target command is \code{leanchecker --from-export provider.ndjson}. The official executable selected for this comparison has SHA-256 \code{2b2ff08805ace61c935b023f8114ac3f7f1d3bc79cb4e8c47ef7801a5af58798}. The protocol specifies one user checker process and the two settings given above. Each operating-system or auxiliary worker thread belongs to the recorded process. A process thread count therefore answers a different question from the number of competing checker invocations.

The stock command first parses the stream, then replays the declarations in a fresh Lean kernel environment. The replay mechanism follows the constants used by each declaration. It can introduce explicit axioms and skips unsafe or partial declarations. Those behaviors explain why the independent root and axiom inventories accompany the checker output. For quotient types, the kernel itself generates several declarations when it introduces \code{Quot}. The command temporarily removes the generated names from the replay input. After replay it prints its affirmative line, then compares the kernel's quotient declarations with the originals present in the export. A failed comparison can produce a nonzero exit after that line has appeared. A zero exit therefore contributes evidence beyond the diagnostic text. The wrapper's subsequent SHA-256 computation tests the identity of the entire input file and serves a separate purpose. The stock export path emits no declaration-by-declaration progress count.
\src{\hypertarget{ev-start-123}{}\evlink{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/LeanChecker.lean\#L55-L90}{Pinned stock export command and quotient comparison}, \evlink{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Lean/Replay.lean\#L144-L190}{pinned environment replay}.\hypertarget{ev-end-123}{}}

The selected Lean release enables mimalloc and specifies version 3.4.5. Its generic allocation slow path counts calls for a thread's heap. The standard collection interval is 10,000 such calls. The largest accepted interval is 1,000,000. Reaching the threshold requests a non-forced heap collection. Other collection paths remain available, including recovery after an allocation fails. Increasing the interval changes when this particular form of collection is requested. It gives no fixed ratio for total memory use or kernel runtime. The published replay package identifies the executable and its Lean libraries by digest. The Linux allocator fixture below provides an empirical check of the option on the actual guest.
\src{\hypertarget{ev-start-124}{}\evlink{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/CMakeLists.txt}{Lean release build definition}, \evlink{https://github.com/microsoft/mimalloc/blob/acf2fdd329f9dc2a7ffe3f12a133fe7175e39378/src/options.c}{mimalloc option defaults}, \evlink{https://github.com/microsoft/mimalloc/blob/acf2fdd329f9dc2a7ffe3f12a133fe7175e39378/src/page.c}{mimalloc generic allocation and collection}.\hypertarget{ev-end-124}{}}

A completed stock judgment requires a successful process exit, the exact affirmative diagnostic \code{Lean default kernel accepts the solution}, and the original proof identity. The replay record distinguishes verification before invocation from the full digest computed after the checker exits. A successful preflight checks bytes and configuration. A zero-byte stdout captured while a process is still running gives no semantic conclusion. A process killed for a resource guard or at teardown supplies a measurement of the observed run. Its final disposition must retain the reason and condition of observation.

The archived independent acceptance came from \code{con-ron --verified --jobs=2}, source revision \code{3f22699b8fd370f97fa9a784f7df7c5decf8e100}. The bundled independent executable on that same stream returned exit 2 on a named reflexive inductive construction. These distinct results stay in the record. If the single-process stock test accepts, the usable conjunction is an independent judgment from the archived source build and the new stock judgment on one common stream. The checker family, version, command, digest and theorem type all matter to this conjunction. The separate discharged Bach and Miller exports still require their own readback, assumption audit and kernel judgments.
\src{\hypertarget{ev-start-125}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/23e84e7828e07be3e90e4b5b653bc45353b00d57/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/checkpoints/conron-source-verdict.json}{Archived source-built independent verdict}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/23e84e7828e07be3e90e4b5b653bc45353b00d57/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa/replay/conron-overlap.err}{bundled independent checker diagnostic}.\hypertarget{ev-end-125}{}}

\section{Outcome of the separately recorded attempt}

The observation window ended with the isolated stock attempt still lacking an observed affirmative judgment. Its last measured state bounds the completed computation. The source-built independent checker remains the sole implementation with a verified acceptance in this comparison.

\section{Provisioning and memory policy}

The new Iowa guest was provisioned at 06:25:53 UTC on 4 December on the N2D family, with 8 virtual CPUs on the reported AMD Milan platform, 288 GiB of configured memory and one 200 GB balanced persistent boot disk. The guest reported 283.21 GiB of usable physical memory. Its configured maximum lifetime was 11 hours, with automatic deletion scheduled for 17:25:53 UTC. The Spot provisioning model allows the provider to reclaim the guest earlier. A timer is a limit on the experiment, distinct from a later resource-inventory readback.

At 06:28:44 UTC the operator recorded a 64 GiB emergency swap file on the existing disk. The kernel reported 0 KiB in use and a swappiness change from 60 to 1. The boot filesystem had 121.51 GiB free at that readback. No additional disk appeared in the resource setup. This makes disk-backed paging available. Actual usage during replay must be established from process and host observations.

At 06:36:51 UTC, after the swap reserve was enabled and before the full checker began, the host reported 280.51 GiB available. Its cumulative counters showed 0 pages swapped in and 0 swapped out. No full-provider checker process was present. The service and its parent reported unlimited soft and hard memory ceilings.

At 06:41:35 UTC the operator ran two sequential positive controls on the deployed Linux executable during the archive transfer. Both read the same 27-line, 1,535-byte fixture and both returned zero. With allocator diagnostics enabled, the untouched option reported 10,000 and the explicit setting reported 1,000,000. This directly establishes that this Linux build honored the option for the fixture. The separate launch receipt identifies the configuration whenever the full-provider checker starts. The two fixture runs do not estimate the effect on its runtime.

\section{Lifecycle and evidence cutoff} Separate inventory reads found zero matching resources. The VM read was at \code{2026-12-04T07:34:11.419Z}. The disk read was at \code{2026-12-04T07:34:05.998Z}. The retained source fingerprints bind the separate reads to the exact instance and boot disk from this experiment. Inventory times identify when absence was observed. The matching operation started at 2026-12-04T07:31:12Z and reached DONE at 2026-12-04T07:31:24Z. Google Cloud identified this as a system-initiated Spot preemption. The provider began reclaiming the VM 62.640 seconds after the last saved wrapper sample and completed the operation 74.640 seconds after that sample. The surviving checker output files each have zero bytes. No child exit status was available. The interval identifies the loss of the observation platform. The exact process termination time is unknown. The snapshot inventory also recorded no matching resource at 2026-12-04T07:34:11.419Z. The original compressed upload lasted 2,559.565 seconds. Transfer, input preparation and post-launch checking occupied different portions of the guest's observed lifetime.

\section{Observed execution and resource use}

The guest identified its operating system as Debian GNU/Linux 13 (trixie). Its startup receipt gives kernel 6.12.118+deb13-cloud-amd64 and architecture x86\_64.

The Linux runtime control completed at 2026-12-04 06:28:18 UTC. The guest verified the executable and recorded the positive fixture's zero exit and affirmative output. The frozen package enumerates the 4.36.0 executable and five Lean shared libraries by relative path and SHA-256. The Linux runtime control and the earlier macOS controls exercise their respective executable builds.

The guest completed its SHA-256 check of the compressed archive in 21.433 seconds and completed decompression, validation and final placement of its 61,614,167,571-byte output in 357.631 seconds. The measured stream digest matches the archived export. The runner constructed a read-only proof file and verified the compressed source identity across expansion. These preparation times precede the kernel measurement.

The guest recorded entry into the stock checker at 2026-12-04 07:17:08 UTC. Its soft and hard descriptor limits were 1,048,576 and 1,048,576. Both environment settings, the argument list, stream length and checker digest were recorded at launch. The wrapper samples process and host resources on a nominal two-second loop and saves periodic progress observations.

At checker launch the configured deletion time left 10.15 hours for replay, postcheck hashing and evidence retrieval. The full guest lifetime also included setup and transfer. Sutherland's 9 h 07 min 51 s allocator-tuned historical stock measurement concerned the five-theorem export quantified in Chapter~\ref{ch:iowa} \cite{mit}. That benchmark does not set a time limit for this single-root export, which has a different digest and declaration inventory.

The saved progress series contains 14 observations, from 07:17:08 to 07:30:09 UTC. The final periodic sample was recorded 781.311 seconds after launch. The lowest available host memory in those samples was 242.82 GiB. The largest observed descriptor count was 12, with at least 55.34 GiB free on the boot filesystem at every saved observation. At the last periodic observation the process had used 781.20 CPU seconds. It held 34.79 GiB resident, reported a resident high-water mark of 37.30 GiB and had 0.00 GiB of process-attributed swap. At this timestamp the service's memory-event counters showed 0 out-of-memory events and 0 associated kills. This is a lower bound on the observed running interval. At that sample the checker had supplied no kernel verdict.

A supplementary sampler matched the checker process and its Linux start tick across 17 observations. Between 07:17:47 and 07:30:04 UTC (737.41 seconds), the process accumulated 0 additional major and 23,766 additional minor faults. Its last observed cumulative counts were 0 major and 29,416 minor faults. A second process from the monitored Lean, Lake or independent-checker programs was visible in 0 of the 17 target-bearing snapshots. Process-wide CPU ticks include worker threads. The sampler also recorded threads, so summing process and thread counters would double count CPU work. During the observed interval the process accumulated 723.04 user and 14.28 system CPU seconds, or 0.99988 CPU seconds per elapsed second. At the first independent process observation the checker had already consumed 39.34 CPU seconds and occupied 1.81 GiB of resident memory. That observation confirms execution beyond the driver's launch timestamp. During the same sampled interval the host reported 0 pages swapped in and 0 swapped out, with a page size of 4,096 bytes. These paging counters cover the host. They do not allocate each I/O to a particular process. The collection log recorded 8 unsuccessful reads, separately from 63 guest observations. The public time series retains their local timestamps. No missing value was imputed. \src{\hypertarget{ev-start-156}{}\href{https://man7.org/linux/man-pages/man5/proc_pid_stat.5.html}{Linux process statistics, fields for faults, CPU ticks and start time}.\hypertarget{ev-end-156}{}}

\begin{table}[htbp]\centering\small\begin{tabular}{@{}lrrr@{}}\toprule
Measurement & Iowa default & Iowa tuned & Solo tuned \\ \midrule
Last observation, UTC & 06:02:28 & 06:02:28 & 07:30:04 \\
Process CPU seconds & 26,796.26 & 16,022.33 & 776.66 \\
Resident memory, GiB & 116.98 & 130.05 & 34.64 \\
Resident high-water mark, GiB & 116.98 & 169.64 & 37.30 \\
Group swap in use, GiB & 0.00 & 55.90 & 0.00 \\
Cumulative major faults & 4 & 23,876,501 & 0 \\
\bottomrule\end{tabular}
\caption{Last live process measurements on 4 December, in UTC. CPU time includes worker threads. Resident memory is attributed to the process, while swap is for its control group. The high-water mark need not coincide with peak swap. Each column ends at its own final observed time. The frozen windows below use a separate alignment.}\end{table}

\section{A comparison frozen before the solo kernel began}

The earlier tuned checker used 128.44 CPU seconds and accumulated 2,830,191 major page faults in its last 1,332.382916 seconds of observed wall time. This amounts to 0.0964 CPU seconds per elapsed second and 2,124.16 major faults per elapsed second. Over the same wall interval the default checker used 1,237.22 CPU seconds with zero additional major faults. These are interval-specific measurements on two invocations sharing one host. They supply a quantitative starting point for comparison across runs.

While the new guest was still waiting for the archive, the protocol fixed an anchor at 15,893.89 cumulative process CPU seconds, the first point of the historical tuned interval. In the solo trace, the anchor is the first observation at or above that value preceded by a sample below it. From the observed anchor, one window ends at the first sample at least 1,332.382916 wall seconds later. The second ends at the first sample at least 128.44 process CPU seconds later. Both endpoints use observed values without interpolation.

The recorded solo series did not bracket the prespecified initial CPU threshold. Both comparisons are unavailable under the frozen protocol.

Cumulative CPU is a way to align observations across the two runs. A shared amount of CPU time need not identify the same declaration or the same internal kernel state. Host capacity, competing jobs, operating system, allocator state and disk-backed paging policies differed. The two comparisons characterize those observed windows without identifying a causal benefit from isolation.

\section{What the comparison establishes}

The saved observations establish how far the experiment proceeded in elapsed time and consumed CPU. The program supplies no declaration-level completion counter on this path. A resource or observation boundary cannot be converted into an additional kernel judgment about the theorem. Zero observed page-ins and page-outs during early replay place no bound on the memory needed later. In particular the process ended before the prespecified historical CPU threshold, leaving both planned comparisons unavailable. The independent source-built verdict on the original bytes remains available.

\begin{figure}[htbp]\centering\includegraphics[width=.98\linewidth]{solo-resources.pdf}\caption{Resource measurements during the solo stock replay. Resident memory and process swap describe the checker. Available memory is a host-wide estimate. The lower panel gives the change in cumulative process CPU seconds per elapsed second between successive observations. The horizontal axis uses the wrapper's monotonic clock from checker launch. The curves end with the last saved progress observation.}\end{figure}

A fall in measured CPU time per elapsed second may reflect resource waiting or scheduling. Separating those causes requires independent pressure or I/O observations. Resident memory, process swap and host available memory come from different accounting interfaces. They do not form a partition of the guest's memory.

\section{Control behavior on the local platform}

The transfer and replay code was exercised on a small Lean export before any claim about the provider input. The 1,535-byte positive fixture contains \code{FM06.ExportCoverageControl.retainLeft} with type $\forall\,p\,q:\mathrm{Prop},\ p\to q\to p$. The local stock checker returned zero and emitted the exact acceptance line. A separate local invocation reproduced the complete 899-byte control report byte for byte (SHA-256 \code{fbfe76dd5ee796b1a8e358720eeadad0e14d952e2650c04b68606311f2c93d01}). In the paired negative control, the expected type was retained and the proof field was replaced. The checker returned exit 1, identified the named declaration, and reported that its replacement value had type \code{Type} where the stated proposition was expected. This is an observed example of a semantic rejection. It provides a concrete comparison for an interrupted full-provider process that never emits a diagnostic about a declaration.

Two further controls concerned the driver. Supplying an all-zero expected digest for the valid compressed fixture caused the integrity check to refuse it. The archive bytes themselves were left intact. Presenting the affirmative diagnostic twice failed the driver's requirement for a unique exact line. One control tests the binding between a file and an expected digest. The other tests whether ambiguity in output can accidentally be counted as acceptance.

These local results concern a macOS ARM64 executable with SHA-256 \code{30ef5b70a29002c8835d6a44979876daad8c75380b7a95c05720750f403a0092}. A Linux guest uses a different executable. The positive fixture, its digest, the control code and the complete positive and negative texts are identified in the historical solo reproduction directory. Their scope is the small control fixture and its runner. Completion of the full provider on Linux requires its own execution records.

\section{Reproducing the process measurements}

The \href{https://github.com/nousentllc/riemann-hypothesis/tree/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-solo}{pinned solo reproduction directory} carries the exact Linux guest probe and its offline summarizer. Given the service layout in the runner archive, one invocation of \code{python3 -B sample_faults_guest.py} under its unprivileged observation account emits a single JSON row. Repeating the invocation and appending to an NDJSON file preserves the actual time of each sample. The supplied \code{summarize_fault_samples.py} reads that file, checks the process and boot identities, and computes rates from observed time differences. The public evidence file includes numeric observations from this experiment. Its verifier independently recomputes the frozen comparisons. The raw private machine identifiers have no role in those arithmetic calculations.

\src{\hypertarget{ev-start-126}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-solo/Solo-evidence.json}{\nolinkurl{Solo-evidence.json}}.\hypertarget{ev-end-126}{}}

\chapter{Discharged Bach and Miller bounds and the cost of stock replay}
\label{ch:standard}
The earlier Iowa experiments left two observations to reconcile. An independent kernel had accepted every declaration in the provider stream. Stock Lean had emitted no judgment before the first machine was deleted, and the next machine had been preempted. We replayed the preserved bytes on an on-demand machine. Our primary endpoint was an affirmative judgment from the pinned stock checker, a successful process exit, and an unchanged input digest. The downstream Bach and Miller applications had a separate endpoint. A resource sample counts toward neither endpoint.
\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XXX@{}}\toprule
Exported roots & Global axiom inventory & Terminal evidence\\\midrule
\code{LFunction_ne_zero_of_half_lt_re} alone & Three standard axioms & con-ron accepted. Full stock replay unfinished.\\
FM-06 \code{bach} and \code{miller} & Three standard axioms & con-ron accepted proof only and justified both Mathlib challenges. Stock interrupted.\\
FM-06 pair plus historical \code{bach2_unconditional} and \code{miller2_unconditional} & Three standard and fifteen native axioms & con-ron refused a native axiom. Stock comparison stopped.\\
\bottomrule\end{tabularx}
\caption{Three different full inputs. Each verdict is bound to the roots present in that export.}\label{tab:iowa-objects}\end{table}

\section{What seven hours of checker activity established}
The earlier run retained per-process input counters at intervals of approximately two minutes. For the allocator-tuned process, the last observed count below the input length was 61,245,414,681 bytes at 23:37:27 UTC on December 3. By 23:39:29 the count had reached 61,614,179,116 bytes. It stayed at that level through the final observation at 06:02:25. The preserved proof contains 61,614,167,571 bytes. The excess of 11,545 bytes is consistent with reads from other file descriptors included in the process-wide counter. The first observation on the plateau occurred 33.94 minutes after launch. The default process had reached the same plateau by its first retained sample.

The pinned implementation explains why reading can finish hours before a verdict. In \code{LeanChecker.checkExport}, \code{parseStream} first reconstructs the exported environment. The checker then passes the constant map to the kernel's replay routine. Special handling of the quotient constants and a final consistency check also precede a successful exit. After input consumption, the kernel can keep a CPU busy with type checking, definitional equality and proof replay while the file position stays fixed. The later performance profile contains samples in the type checker. The retained data do not assign that work a declaration count. Consequently, a linear estimate based on the number of proof bytes consumed would have placed the earlier job near completion several hours too soon.

\section{A fixed input and a distinct resource regime}
The test uses the full nonvanishing declaration from Chapter~\ref{ch:iowa}. Its archived stream contains 1,483,048 declarations according to the prior independent checker. The input is privately retained in a 9,641,778,149-byte compressed archive. We bind the input twice, first to the digest of the compressed archive and then to the digest of its expanded bytes. On the guest, the executable comes from the pinned Linux distribution of Lean 4.36.0. A small positive export exercises the same executable and loading path before the large input is opened. This positive control detects faults in installation and invocation. It cannot bound peak memory or predict the runtime of the provider.

The machine reservation supplies 248 GiB of configured RAM, eight virtual CPUs and a single boot disk in Iowa. The workload runs on one standard-provisioned guest with one stock checker process and one Lean worker setting. The allocator setting is \code{MIMALLOC\_GENERIC\_COLLECT=1000000}. The executable itself is the stock release binary. The host makes emergency swap available and favors resident memory. Periodic samples record actual use. The original concurrent run had different memory controls and shared the machine with other checkers. The preempted solo run ended much earlier. Comparing these runs describes the measured regimes. It does not estimate an isolated causal effect of memory capacity, allocator settings or tenancy.

An operator-side collector receives bounded receipts over a connection pinned to the guest's public host key. It retains the boot identity, command, executable and input digests, clocks, checker output and process exit independently of the guest disk. A second observer records resident and swapped memory, CPU ticks, major faults, cgroup counters and the number of checker processes. It samples the file position only for a descriptor that matches the proof file's device and inode. Read-ahead and user-space buffering limit the precision of that position as a parsing indicator. Once the file reaches its end, it gives no remaining-time estimate for kernel replay. Cumulative major faults include file-backed reads as well as possible swap traffic. Process swap, system swap counters and memory pressure provide the context needed to distinguish them.

\section{Where the two consequences attach}
Let \(P\) denote the pinned Dirichlet nonvanishing proposition. For each positive modulus, complex Dirichlet character, and complex argument with real part strictly greater than one half, it asserts nonvanishing with the exception encoded for the trivial character at one. The provider declaration has type \(P\). The two established conditional consequences take an argument of a definitionally equal type. Application is therefore the mathematical step from the provider to a discharged conclusion. Formal evidence for that step requires the complete theorem declaration, including its proof term. A successful run on the provider stream alone reaches only the provider.

The historical LLS definitions and the FM-06 finite replacements give two implementations of the same conditional statements. In the former construction the fifteen native-computation axioms occur in the finite branch. In the latter the checked finite certificates remove those assumptions from the conditional roots. Neither change alters the real-valued constant~2 or the unit requirement in the subgroup witness. We preserve the names and proof expressions of the two selected upstream declarations. A second pair of distinct names identifies applications of the FM-06 conditional proofs. Separate axiom readbacks are essential when these four roots share a stream: the union of declared axioms in the stream cannot distinguish which theorem uses the finite certificates.

\section{What constitutes discharge in these two applications}
Write \(B_2\) for the pinned subgroup statement. If \(q\) is a nonzero natural number and \(H\) is a proper subgroup of \((\mathbb Z/q\mathbb Z)^\times\), then \(B_2\) supplies a unit \(a\notin H\) whose canonical residue satisfies
\[
  \operatorname{val}(a)\leq 2(\log q)^2.
\]
The type of \(a\) carries the coprimality condition. Allowing a nonunit here would change the mathematical assertion. The proof constructed in this experiment inherits the constant and the domain from the pinned definition. Its construction gives no optimality argument for the constant. Chapter~\ref{ch:identity}'s distinction between the unit and nonunit formulations matters after discharge just as it did in the conditional experiment.

The Miller root quantifies over every odd natural number \(n>1\) for which \(n\) is composite. Put \(n-1=2^s d\), with \(d\) odd. Its conclusion provides a positive natural number \(a\leq 2(\log n)^2\) for which both of the following tests fail:
\[
 a^d\equiv1\pmod n,
 \qquad
 \exists r<s,\quad a^{2^r d}\equiv-1\pmod n .
\]
The published type of this witness is a natural number. One should keep that distinction when connecting the formal theorem to the integer-cutoff algorithm and its handling of a nontrivial greatest common divisor. This experiment consumes the existing witness theorem. It makes no new claim about the complexity or the historical priority of deterministic primality testing.

At the proof-term level, the application has the ordinary form \(f\,p\). Lean first checks that the type of the provider term \(p\) is definitionally equal to the argument type of the conditional theorem \(f\). The resulting declaration has type \(B_2\), or the corresponding Miller proposition, with no provider argument in its outer type. This observation establishes exactly what was compiled. Independent replay asks a further question: can another consumer reconstruct and check the transitive definitions, types, and proof bodies that led to this declaration? We recorded the named type, the axioms reachable from its body, the proof-bearing target record, and the outcome of each consumer separately. An interrupted independent check supplies runtime evidence without settling its kernel judgment.
\section{Checker outcome and resource record}

We interrupted the stock checker at the operator’s request after sustained paging, to release the same machine for the two applications. Lean had issued no kernel judgment when it received the termination signal.

The stock process started at 2026-12-04 18:29:32 UTC.

The child process used 3.981 hours of wall time, 2.880 user CPU hours and 0.074 system CPU hours. Its peak resident set, as reported by the operating system at exit, was 241.20 GiB. The post-check SHA-256 matched the archived input. The original and terminal file identities also matched.

The host observer collected 312 process samples. Peak sampled process swap was 15.55 GiB, and the lowest sampled host memory available was 0.00 GiB. The latest sampled major-fault counter was 6,802,148. These are sampled extrema. The kernel's exit-time high-water mark is a separate measurement.

The first observed proof descriptor positioned at end of file occurred 20.33 minutes after process launch. Subsequent time can include environment reconstruction, kernel replay and output handling. There is no per-declaration progress counter in this invocation.

\section{Application evidence at the end of the reservation}

The first Linux import setup stopped before theorem elaboration. Twenty-four serialized modules had been packaged as symbolic links to their Mac build paths. The conditional Mac control could follow those links. Linux could not. We rebuilt the archive with regular files, checked each object against its recorded digest, and preserved the failed attempt. The original package contained 369 regular entries. The corrected finite-certificate package contained 976 regular entries. A clean local import reproduced the per-root axiom lists. The Linux retry reused the downloaded toolchain and dependency commits only after checking their identities again.

Lean reported the following discharged theorem types and per-root axiom counts.

\begin{itemize}

\item \code{FM06.ProviderReplay.bach} has type \code{Ankeny.BachSubgroupBound 2} and depends on 3 reported axioms.

\item \code{FM06.ProviderReplay.miller} has type \code{Miller.MillerStatement 2} and depends on 3 reported axioms.

\item \code{bach2\_unconditional} has type \code{Ankeny.BachSubgroupBound 2} and depends on 18 reported axioms.

\item \code{miller2\_unconditional} has type \code{Miller.MillerStatement 2} and depends on 18 reported axioms.

\end{itemize}

The completed joint export contained 62,112,773,647 bytes. Its independent structural audit located 4 proof-bearing target declarations. The reproducibility records preserve the stream digest and the type and proof-expression indices for every root.

The exporter finished in 54.45 minutes at 132.41 GiB peak resident memory. Its peak is well below the memory available after the interrupted provider replay. The new stream is a joint dependency closure. The historical applications contribute their fifteen native-computation assumptions to the stream, while the two individual FM-06 roots have the three standard axioms in their own Lean readbacks.

The first independent-checker launch exposed a second portability issue. The copied source-built binary had retained its bytes but had lost its execute bit. We verified the executable digest, restored the permission, and recomputed the digest of the completed read-only proof before resuming the checker. Those steps reused the same export.

For the stock application replay, Linux used zstd compressed swap with a logical capacity of 128 GiB. It also admitted 16 GiB of lower-priority swap on the existing boot disk. This intervention was motivated by the observed disk-paging cost on the separate provider-only run. Logical swap capacity is not additional physical RAM, and the processes here check different proof streams.

To preserve the historical stock process while freeing memory for the separate application check, we suspended it and asked Linux to reclaim its cold pages in batches of 4 GiB. Resident memory charged to its group fell from 37.16 to 1.15 GiB. At the end, the compressed device represented 36.00 GiB of logical pages in 8.48 GiB of physical storage. Disk swap occupied 0.00 GiB. These measurements describe a suspended historical comparison. They do not predict the compressibility of an actively traversed proof graph.

At 2026-12-05 05:11:07 UTC the operator authorized retiring the suspended historical comparison. Its accumulated process CPU time was 439.09 seconds. Across termination, measured physical allocation of compressed swap fell by 8.69 GiB while the primary worker remained active with the same Linux process identity. The mixed stock disposition is an operator interruption. Elapsed time for that worker includes its suspension. Both private proof streams had already been recovered off the VM.

At 2026-12-05 06:14:14 UTC, the sampled compressed pages under the active monitoring baseline had a logical-to-physical ratio of 2.63. With the first compressed device nearing its logical capacity we enabled a second 96 GiB compressed device on the same VM at priority 90, between the first device and disk. The supplement preserves both per-device time series. Supplementary measurements were sampled every 20 seconds and joined to the preceding observation in the plotted data.

On the mixed four-root export, source-built con-ron returned exit 2 at the first historical native-computation axiom. The mixed export includes the original LLS applications and the FM-06 replacements.

The process took 6.35 minutes and reached 41.88 GiB peak resident memory.

Stock Lean on that same four-root export received the operator's termination signal (exit $-15$) after suspension. The separate two-root export below has its own proof digest and checker receipts.

The process took 266.69 minutes and reached 37.30 GiB peak resident memory.

\subsection{Reproducing the resource comparison}

Immediately before the four-root export the guest had 97.21 GiB free on the working filesystem. At its lowest sample it had 39.35 GiB free. The exporter had 12 open descriptors at its largest readable sample. Permission errors affected 14 descriptor samples, so this is a sampled lower bound on the actual maximum. The transient service used a configured open-file limit of 1,048,576. File count, byte volume and resident memory are recorded separately.

The conditional control took 3.004 seconds. With the provider available, the four-root elaboration took 45.793 seconds and peaked at 46.14 GiB resident. The larger export includes the proof dependencies of these short applications. Timing just the elaboration of the wrappers would omit most of the work of independent replay.

The private lossless archive was received on the operator machine. Local decompression reproduced the byte length and SHA-256 of the audited application export, so the stream can be checked again without rerunning the exporter.

\section{Separating the two three-axiom consequences}

The mixed stream answered the question of what the four compiled roots had exported together. The verifier declined the first historical native-computation axiom at fold position 72,942. This behavior is significant for selecting roots: an axiom in the union can prevent a verdict on an individual theorem even when that theorem has a smaller closure. The refusal occurred on an original LLS finite assumption. It did not identify a failed proof step in the FM-06 replacements.

We preserved that stream and its checker output, paused its stock process, and requested a second export from the same application module. This invocation selected only the FM-06 Bach and Miller roots. We compressed the exporter output as it was produced, audited the decompressed stream for proof-bearing root records and its global axiom inventory, and required the materialized checker input to match that audit. The two operations test distinct evidence: the Lean readback gives the dependencies of each named theorem, while the stream audit gives a bound on the assumptions available to a fresh consumer of this export.

The separate stream contained 62,113,469,673 bytes. Both proof terms appeared, and the entire stream contained exactly the three standard axiom declarations.

Source-built con-ron accepted the separate two-root stream. The independent checker counted 1,758,793 declarations. The process took 34.09 minutes with a peak resident set of 41.93 GiB. The post-check digest reproduced the stream audit.

Stock Lean exited with status -15 on the separate stream. The retained output did not meet the acceptance criterion.

\subsection{Why a smaller dependency set produced a larger proof file}

Selecting two roots instead of four removed 517 serialized records but increased the uncompressed file by 696,026 bytes. We counted decimal digits outside quoted JSON strings and counted every remaining byte in a second category. The separate export used 714,576 additional numeral bytes and 18,550 fewer other bytes. These changes account for the full size difference. It also contained 1,500 fewer runs of decimal digits. Thus both the number of records and the number of numeric fields fell, while the total printed width of the fields increased. The exporter assigns numeric identifiers during traversal; selecting different roots can change the identifier assigned to the same named theorem's type. The per-root audit records show this directly. Neither file length nor compressed length measures mathematical strength.

The exporter and its compression pipeline took 49.98 minutes including the transfer-file digest. The exporter used 49.89 CPU minutes and reached 132.41 GiB resident. The compressed proof occupied 8,525,641,286 bytes. Pipeline elapsed time includes compression and hashing. The peak resident measure belongs to the exporter child.

\section{Memory during the application checks}

The leanchecker process on \code{applications.ndjson} appeared in 264 samples. Its sampled peak resident set was 37.16 GiB. The last observation at 2026-12-05 05:11:03 UTC recorded 0.123 process CPU hours and 3 cumulative major faults. Samples from a stopped process retain its resident memory and CPU counter.

The con-ron-source process on \code{three-axiom.ndjson} appeared in 33 samples. Its sampled peak resident set was 41.93 GiB. The last observation at 2026-12-05 02:23:09 UTC recorded 1.906 process CPU hours and 0 cumulative major faults. Samples from a stopped process retain its resident memory and CPU counter.

The leanchecker process on \code{three-axiom.ndjson} appeared in 356 samples. Its sampled peak resident set was 228.80 GiB. The last observation at 2026-12-05 08:31:23 UTC recorded 6.110 process CPU hours and 711,705,584 cumulative major faults. Samples from a stopped process retain its resident memory and CPU counter.

The sampler originally left the target blank or unidentified on five con-ron readings. Later reconciliation assigned four to the four-root proof-only process (PID 56934) and one to the two-root challenge comparison (PID 97073). The 33 two-root proof-only observations above belong to PID 63805. The reconciliation changed five target labels among 658 rows. All numerical fields, including every observation of the stock checker, matched the earlier CSV.\src{\hypertarget{ev-start-157}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/9f0cd1867fd84225e0431ed808b4d1bcaba5d4e6/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/application-memory.csv}{Reconciled application samples} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/9f0cd1867fd84225e0431ed808b4d1bcaba5d4e6/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/conron-verdict.json}{con-ron verdict}.\hypertarget{ev-end-157}{}}

Across the application-worker sampling window, the largest observed uncompressed amount represented in zram was 194.25 GiB. The largest observed physical allocation of zram was 91.24 GiB. Disk swap reached 0.00 GiB. These three maxima can occur at different times. The CSV reports simultaneous values; repeated host readings for concurrent workers describe the same machine.

A supplementary observer sampled the active checker and its service from 04:59:03 to 08:29:34 UTC on 5 December. It paired process CPU counters with block-device counters by device name. The analysis on page~\pageref{sec:paging-window} uses that distinction to measure the cost of paging during the two-root replay.

When the first compressed swap device contained 103.62 GiB of logical pages using 39.36 GiB of physical RAM, we enabled a second 96 GiB logical device on the same VM. The first attempt to initialize the additional zstd backend failed. Inspection showed an empty initialized device using LZ4. After checking its size, signature, holders and mount state, we enabled it at swap priority 90, below the first compressed device and above disk swap. Its lower priority and logical capacity describe overflow handling; they do not add physical memory. The gap in the direct compressed-device observer is retained; the separate worker and paging samplers continued.

We also tested whether earlier background reclamation would leave more CPU time for the checker. We measured three consecutive 120-second intervals with the Linux watermark scale factor set to 10, 50, then 10. Each interval followed a ten-second settling period. User CPU time as a percentage of wall time was 29.1, 26.1, and 29.7 percent. The host directly reclaimed 1,319,818, 2,357,499, and 1,002,600 pages, respectively. The recorded selection rule retained setting 10. The proof advances between intervals, which limits causal inference from this single ordered comparison.

The last sampled open proof descriptor stood at 62,046,662,656 bytes, 99.892 percent of the file, at 2026-12-05 02:43:17 UTC. The subsequent observations found no open descriptor for that inode. The sample interval does not establish an exact end-of-file time or a fraction of proof declarations checked.

\begin{figure}[htbp]\centering\includegraphics[width=.94\linewidth]{application-resources.pdf}\caption{Stock Lean checking the separate Bach and Miller export. The upper panel shows worker and host memory. The lower panel shows the uncompressed size of pages held by the compressed swap device, the physical memory occupied by that device, and swap use on disk. Host totals include the historical comparison until its recorded retirement.}\end{figure}

The last reading in the regular process-memory series showed the stock checker at 2026-12-05 08:29:20 UTC, with 161.66 GiB resident and 182.44 GiB reported as swapped. These logical figures overlap with host compressed-memory statistics and should not be added to host RAM.

Google recorded completion of the deletion at 2026-12-05 09:12:03 UTC. The boot-disk inventory at 2026-12-05 09:13:30 UTC and the VM inventory at 2026-12-05 09:14:16 UTC each contained zero matching resources.

We recovered the two-root stream separately on the operator machine. The locally reconstructed byte count and digest reproduced the independent stream audit. The private recovery receipt identifies the encoding and the required reference proof.

The mixed proof supplied the reference. Name landmarks and local expression patterns identified candidate intervals where the two serializations agreed in record order. We copied unmatched regions literally, encoded changes in numeric identifiers for aligned records, and compressed the resulting instructions. A 120,013,778-byte delta and 431,634-byte ordering file sufficed in addition to the archived mixed proof. The Mac kept 313,543,912 bytes of nonsequential reference ranges on temporary disk and streamed the remainder. A full reconstruction on each machine reproduced the audited SHA-256. This procedure preserves bytes and confers no theorem-checking authority on the compression code.

\section{The final checker handoff}

At 2026-12-05T08:30:01.069725+00:00 we retained a final process sample and then stopped the stock checker on the two-root stream. It had accumulated 711,653,265 major page faults. Its sampled resident and swapped memory were 161.79 and 182.55 GiB, respectively. The run lasted 6.11 hours. The process exited on the operator signal before issuing a mathematical verdict. We downloaded its output and verified its post-check stream digest before assigning the remaining slot to a comparison of both named conclusions. The detailed comparison result appears in Chapter~\ref{ch:mathlib-challenge}.
\src{\hypertarget{ev-start-127}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/conron-verdict.json}{\nolinkurl{conron-verdict.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/types-and-axioms.json}{\nolinkurl{types-and-axioms.json}}.\hypertarget{ev-end-127}{}}

\section{Why did stock Lean use more memory in Iowa?}
\label{sec:review-memory}
The two Iowa stock runs reached 2.92 and 2.77 times the peak resident memory of the earlier MIT stock replay. Table~\ref{tab:fm06peak} keeps the number of selected roots, the checker operation and its disposition attached to each measurement. Peak RSS measures a process during the observed run. For an interrupted run it gives a lower bound on the maximum that a continuation of that run could have reached.

\begin{table}[htbp]\centering\small
\caption{Peak resident set (RSS) and largest observed simultaneous resident-plus-swapped amount (paired), in GiB. Solution sizes are decimal GB. A dash denotes a quantity unreported here. The MIT and Iowa compare runs also read a challenge.}\label{tab:fm06peak}
\begin{tabular}{@{}llrrrl@{}}\toprule
Stream & Checker & GB & RSS & Paired & Outcome\\\midrule
MIT, five roots & Stock, default & 61.571 & 82.62 & --- & Accepted\\
MIT, five roots & Stock, tuned & 61.571 & 82.62 & --- & Accepted\\
Iowa, provider & Stock, tuned & 61.614 & 241.20 & 256.13 & Interrupted\\
Iowa, Bach--Miller & Stock, tuned & 62.113 & 228.96 & 344.34 & Interrupted\\
MIT, five roots & con-ron, compare & 61.571 & 44.56 & --- & Accepted\\
Iowa, Bach--Miller & con-ron, proof only & 62.113 & 41.93 & --- & Accepted\\
Iowa, Bach--Miller & con-ron, compare & 62.113 & 41.93 & --- & Accepted\\
\bottomrule\end{tabular}\end{table}

At 10,628.23 process CPU seconds the provider held 240.58 GiB resident and 15.55 GiB in process swap. Bach--Miller's last regular sample with both fields gave 344.11 GiB at 21,873.98 CPU seconds. The separate stop receipt, at 08:30:01 UTC, recorded 161.79 GiB resident and 182.55 GiB in swap, or 344.34 GiB combined. It carries no CPU timestamp. The later 21,997.04-second sample carries no memory reading. Adding a run's peak RSS to a swap measurement taken later would overstate the simultaneous footprint.

Process swap counts the logical size of displaced pages, including pages compressed in RAM. The paired figures bound the largest observed process footprint from below. They do not establish how much physical RAM would suffice for completion. Comparing 344.34 GiB with MIT's 82.62 GiB gives 4.17 numerically, but MIT reported only peak RSS. The comparable Bach--Miller resident-memory ratio is 2.77.

Sutherland's two stock checks used the same Lean 4.36.0 binary and solution. The default run reached 86,637,124 KiB in 48:03:08 and the tuned run reached 86,637,080 KiB in 9:07:51. Peak RSS differed by only 44 KiB while elapsed time differed by a factor of 5.26. On this artifact the allocator setting changed runtime substantially with essentially the same measured peak. Two runs cannot partition that peak into live proof objects, retained allocator pages and other allocations. MIT's Rust comparison used the same source revision as Iowa with 64 workers against four for the application. The MIT verification page does not specify installed RAM or CPU model.
\src{\hypertarget{ev-start-128}{}\evlink{https://math.mit.edu/~drew/grh/lean-default-kernel.log}{MIT default stock log}, \evlink{https://math.mit.edu/~drew/grh/lean-default-kernel-tuned.log}{tuned stock log}, \evlink{https://math.mit.edu/~drew/grh/con-ron-compare.log}{comparison log}, and the Iowa stop receipt and regular samples in the accompanying archive. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/lean-verdict.json}{\nolinkurl{lean-verdict.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/stock-paging.jsonl}{\nolinkurl{stock-paging.jsonl}}.\hypertarget{ev-end-128}{}}

\subsection{Paging during the two-root stock replay}\label{sec:paging-window}
The stock checker accumulated 12,130.24 user CPU seconds and 9,869.46 system CPU seconds over its 22,011.03-second lifetime. By the final sample it had incurred 711,653,265 major faults. To see how its workload changed under memory pressure, we took differences between the first and last of 422 observations over a 3.5085-hour window on the same process (PID 68634). The kernel charged 3,168.82 seconds to user mode and 9,451.48 seconds to system mode. Thus system mode accounted for $9{,}451.48/(3{,}168.82+9{,}451.48)=74.89\%$ of process CPU time in this interval. Across successive windows of about twenty minutes, user CPU per elapsed second was 0.462 in the first full window and 0.118 in the last. Individual intermediate values rose as well as fell.

Over those same 3.5085 hours the service's control group recorded 2,693.81 GiB of logical reads and 2,858.42 GiB of logical writes on the compressed RAM devices (zram). Its 706,166,378 zram read operations closely tracked the increase of 706,169,764 major faults for the checker. Other block devices accounted for 417 reads totaling 0.01 GiB. This identifies the dominant source of read traffic while the process spent much of its CPU time in system mode. The read volume was 13.87 times the largest sampled process swap occupancy (194.26 GiB). A cumulative service counter divided by a process high-water mark gives no count of visits to an individual page. The records also lack a declaration identifier with which to measure progress through the proof.

Device-wide, the ratio of original data bytes to physical zram bytes was 4.237 at the first sample above 5 GiB of original data and 2.302 at peak original occupancy across two devices. The device mix and page population changed during the run, so these ratios cannot identify the objects being compressed.

Section~\ref{sec:cpu-growth} measures the earlier growth in resident memory per \emph{total process CPU second} using observations with zero reported process swap. That growth rate and the later paging counters describe different phases. Together they locate the onset and quantify its cost on this VM. A trace recording which declaration the kernel was checking would be needed to attribute the rise to a particular proof operation.
\src{\hypertarget{ev-start-129}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/stock-paging.jsonl}{Service I/O and checker CPU samples}, \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/receipts/stock-compressed-swap.jsonl}{device-wide compressed-memory observations} and \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/e6e55f29e46ad42bc6a61d632184b71f22ecfc92/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/three-axiom/zram-extension.json}{second-device configuration}. The companion ZIP includes these files and the endpoint differences in \code{cutoff-and-paging/results.json}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/cutoff-and-paging/results.json}{\nolinkurl{results.json}}.\hypertarget{ev-end-129}{}}

On the same Iowa solution, the four-worker proof-only check took 34.09 minutes and the later challenge comparison took 30.66 minutes. Their peak process memory differed by 7.8 MiB. The comparison additionally read the Mathlib challenge and justified its two named conclusions. These were separate invocations with different cache histories. Their timings alone cannot isolate the cost of comparing statements.

\paragraph{What could distinguish the causes?}
MIT compiled the original proof with Lean 4.33.1 and exported it using standalone \code{lean4export} revision \code{15f6055e}. Iowa compiled the community port at \code{507a75d} and exported through the bundled Lean 4.36.0 tool. Different sharing or ordering of serialized expressions could change the heap a checker constructs. A second explanation is the changed proof closure, including the dependencies of the computation introduced by the finite certificates. A third is the host's allocation and reclaim behavior. Hash-table activity alone does not identify a responsible declaration. Absolute proof size and number of named roots do not isolate any of these effects.

A matched experiment would freeze one moderate root, its compiled module closure, checker binary, thread count, allocator settings and host. It would alternate export streams across fresh checker processes, record peak RSS, elapsed time, major faults, node counts, byte digests and verdicts, then repeat on a second root. A revision comparison must keep the selected mathematical statement fixed and itemize changes to its dependencies. A reproducible difference on a small root would justify a larger trial. Estimating the full Iowa requirement would still require a measurement at that scale.

A full historical control would replay the exact five-root MIT solution on a host configured like Iowa, using the same stock checker binary and allocator setting as the Iowa trial. Recover or reproduce the 61,570,595,788-byte solution and check its digest against the MIT manifest before timing. The \href{https://github.com/leanprover-community/riemann-hypothesis/tree/40e56bab026552e089d7afcfeff08d2defb9c005}{original Lean sources} are preserved at \code{40e56bab}. Record kernel, page policy, cgroup limits, swap configuration and memory over process CPU time. A peak near 82.6 GiB would show that the Iowa configuration can reproduce the low footprint on that input. A similar rise on the MIT bytes would show that the port is unnecessary to produce the symptom on that host. The next source comparison should hold theorem roots fixed, since the MIT and Iowa solutions also differ in their selections and declaration order. This full historical control remains prospective.

There is direct source evidence about the proposed sharing change. We compared the two writers' index lookup and emission routine, and the contiguous code from expression serialization through dependency serialization and metadata construction. After normalizing the Lean visibility modifier, the 432-byte and 10,183-byte passages respectively had identical SHA-256 digests across revisions. Both writers consult a map of previously seen expressions before assigning an index. This narrows the exporter hypothesis to differences elsewhere, including the compiler, the imported environment and the order in which the writer receives its inputs. The archived script records the exact source spans and hashes.
\src{\hypertarget{ev-start-130}{}\evlink{https://github.com/leanprover/lean4export/blob/15f6055e299ad5b89345e533cc2192f4cc00f659/Export.lean}{Standalone writer}; \evlink{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/LeanExport/Basic.lean}{bundled writer}.\hypertarget{ev-end-130}{}}

The witness domains, prior published estimates and proof of equivalence of the coprime-prime and unit formulations appear in Chapter~\ref{ch:identity}. Chapter~\ref{ch:executable-miller} proves soundness whenever the precision-limited procedure returns a Boolean. Supplying a closed Bach proof preserves its unresolved-precision outcome. Chapter~\ref{ch:unlimited-cutoff} gives the stronger interface used in Chapter~\ref{ch:closed-primality}. Its theorem \code{unlimitedMiller_iff_prime} takes the subgroup bound and proves, for every natural input, that the total Boolean reference returns true exactly on primes. We tested the interface directly. Lean elaborated \code{sameBound} by reflexivity for every real coefficient and accepted \code{reference_of_ankeny}, which applies the existing total-reference theorem directly to a premise of the exact Ankeny type. Its axiom readback lists the three standard axioms for each declaration. The first receipt reader expected an empty list for the reflexivity proof. A second reader checked both axiom lists against the retained output. This experiment checks the join at the level of types. Chapter~\ref{ch:closed-primality} identifies the common proposition, states the inference from the two proofs, and distinguishes it from a candidate proof stream assembled by linking. This distinction concerns the verification of this implementation and the origin of its bound. Deterministic primality testing itself has extensive prior work.

\paragraph{One matched exporter comparison.}
We selected \code{GlobalTheory.Published.GrothendieckDeformation.grothendieckMessing} from bounded group 01 before exporting. Both tools imported the same compiled module on the M2 Mac. We rebuilt the unmodified historical exporter source, revision \code{15f6055e}, with the same Lean 4.36.0 toolchain as the bundled exporter. Thus the comparison isolates the implementations within this compiled environment. MIT's original build used Lean 4.33.1. The two stock runs used the same checker executable, one thread and \code{MIMALLOC_GENERIC_COLLECT=1000000}.
\begin{center}\small\begin{tabular}{@{}lrrrr@{}}\toprule
Exporter & Bytes & Export (s) & Check (s) & Peak RSS (GiB)\\\midrule
Standalone & 199,751,897 & 1242.4 & 67.2 & 0.38\\
Bundled & 199,751,897 & 160.6 & 62.1 & 0.39\\
\bottomrule\end{tabular}\end{center}
The two complete streams were byte-identical by SHA-256. Stock Lean accepted both. The bundled-to-standalone RSS ratio was 1.011. The two streams each contained 3,751,244 newline-delimited records, and the metadata and remaining records matched separately. On this root, switching exporter implementations while holding the compiled input fixed supplied the stock kernel with precisely the same proof. Differences between these two checks therefore cannot be attributed to different serialized expression sharing. This single pair used sequential fresh checker processes on a shared Mac, standalone first. Order, host activity and the single selected root limit comparisons of time and RSS. The receipts record each program identity and bind each verdict to its exact stream. A full-proof memory forecast remains open.

\begin{figure}[htbp]\centering
\includegraphics[width=.95\linewidth]{on-demand-resources.pdf}
\caption{The upper panel records the operating system's proof-file offset. The lower panel records resident and swapped process memory and host memory available. A plateau in the upper panel can accompany continued kernel work. The time coordinate starts when the stock checker process launched.}\end{figure}
\section{When did the Iowa resident set begin to grow?}\label{sec:cpu-growth}
The recorded time series suggest a repeatable transition after the initial parse. We aligned two on-demand stock Lean runs at process launch: the Dirichlet provider alone (312 observations), and the discharged Bach--Miller pair (354 observations with a recorded resident set for the target process). The elapsed clock is wall time. The resident set measures memory present in RAM. Once compression or paging begins, it can fall even as a process retains additional allocated memory.

We measured the median resident set between minutes 25 and 80. After minute 80 we identified the first of three consecutive samples exceeding that median by 5 GiB. The interval in the table brackets this first sample with the preceding observation. We estimated the subsequent growth rate by fitting a straight line to RSS against time, from the first crossing of 90 GiB through the first crossing of 200 GiB. This retrospective choice captures the sustained rise before heavy paging dominates the resident set.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Proof stream & Median RSS & Crossing, min & Growth, MiB/s\\\midrule
Dirichlet provider & 66.58 GiB & 105.7--106.5 & 55.1\\
Discharged Bach--Miller & 67.19 GiB & 94.6--95.7 & 56.6\\\bottomrule
\end{tabular}
\end{center}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.061cm,y=.015cm,font=\scriptsize]
\fill[black!8] (25,0) rectangle (80,260);
\foreach \h in {0,50,100,150,200,250}{
  \draw[black!22,thin] (0,\h) -- (175,\h);
  \node[left] at (0,\h) {\h};}
\draw (0,0) -- (175,0);
\foreach \t in {0,25,50,75,100,125,150,175}
  \node[below] at (\t,0) {\t};
\node[below,yshift=-10pt] at (87.5,0) {Minutes since the stock checker started};
\node[rotate=90,above] at (-15,130) {Resident memory (GiB)};
\node[black!70] at (52.5,12) {Baseline};
\begin{scope}\clip (0,0) rectangle (175,260);
\draw[blue!55!black,line width=.9pt] plot coordinates {
(0.45,1.99) (1.21,5.32) (1.98,8.87) (2.74,11.48) (3.50,14.18) (4.26,18.74)
(5.02,21.45) (5.78,24.19) (6.55,26.88) (7.31,37.30) (8.08,35.68) (8.84,38.23)
(9.60,40.79) (10.36,43.30) (11.12,45.84) (11.89,48.55) (12.65,51.03) (13.41,53.47)
(14.17,55.96) (14.94,74.36) (15.73,68.01) (16.52,70.80) (17.28,73.49) (18.05,76.15)
(18.81,78.61) (19.57,81.31) (20.33,66.68) (21.10,66.52) (21.86,66.53) (22.62,66.53)
(23.38,66.54) (24.14,66.55) (24.90,66.55) (25.67,66.56) (26.43,66.68) (27.19,66.55)
(27.95,66.56) (28.72,66.55) (29.49,66.55) (30.25,66.56) (31.01,66.56) (31.77,66.56)
(32.56,66.56) (33.33,66.56) (34.09,66.56) (34.86,66.56) (35.62,66.56) (36.38,66.57)
(37.14,66.56) (37.90,66.58) (38.67,66.57) (39.43,66.56) (40.19,66.57) (40.95,66.57)
(41.71,66.57) (42.48,66.57) (43.24,66.57) (44.00,66.57) (44.76,66.58) (45.52,66.57)
(46.28,66.57) (47.04,66.58) (47.81,66.58) (48.57,66.57) (49.33,66.58) (50.10,66.58)
(50.86,66.58) (51.62,66.70) (52.38,66.58) (53.14,66.58) (53.90,66.68) (54.67,66.57)
(55.43,66.63) (56.19,66.60) (56.95,66.62) (57.71,66.58) (58.48,66.59) (59.24,67.14)
(60.00,67.61) (60.76,66.62) (61.53,66.66) (62.29,66.87) (63.05,66.58) (63.81,66.59)
(64.57,66.58) (65.34,66.58) (66.10,66.58) (66.86,66.59) (67.62,66.58) (68.38,66.59)
(69.14,66.59) (69.90,66.59) (70.67,66.59) (71.43,66.60) (72.19,66.60) (72.95,66.61)
(73.71,66.60) (74.47,66.59) (75.23,66.60) (75.99,66.59) (76.76,66.60) (77.52,66.59)
(78.28,66.60) (79.04,66.60) (79.81,66.61) (80.57,66.59) (81.33,66.66) (82.09,66.64)
(82.85,66.61) (83.61,66.71) (84.38,66.76) (85.14,66.60) (85.90,66.60) (86.67,66.79)
(87.43,66.87) (88.19,66.75) (88.95,66.60) (89.71,66.60) (90.47,66.60) (91.23,66.64)
(91.99,66.74) (92.76,66.83) (93.52,66.91) (94.29,67.03) (95.05,67.10) (95.81,66.65)
(96.57,66.87) (97.33,66.83) (98.09,66.63) (98.85,66.79) (99.61,67.28) (100.38,67.76)
(101.14,68.19) (101.90,68.62) (102.66,69.26) (103.43,69.66) (104.19,70.09) (104.96,70.54)
(105.72,71.24) (106.48,71.80) (107.24,72.20) (108.00,72.58) (108.77,72.99) (109.53,73.35)
(110.29,73.75) (111.07,74.10) (111.83,74.63) (112.59,78.51) (113.35,79.65) (114.11,82.47)
(114.87,85.38) (115.63,88.21) (116.40,90.92) (117.16,93.60) (117.92,96.30) (118.69,99.04)
(119.45,101.69) (120.21,104.36) (120.97,106.99) (121.74,109.70) (122.50,112.30) (123.26,114.78)
(124.02,117.27) (124.79,122.49) (125.55,121.79) (126.31,123.97) (127.07,126.31) (127.83,129.10)
(128.60,131.88) (129.36,134.64) (130.12,137.22) (130.89,139.85) (131.65,142.62) (132.41,145.37)
(133.17,148.12) (133.93,150.70) (134.70,153.45) (135.46,156.13) (136.23,158.73) (136.99,161.33)
(137.75,163.67) (138.52,166.03) (139.29,168.27) (140.05,170.71) (140.81,172.91) (141.57,175.03)
(142.34,177.35) (143.10,179.61) (143.86,181.64) (144.62,183.65) (145.39,185.76) (146.15,187.64)
(146.91,189.86) (147.67,191.99) (148.44,194.32) (149.20,196.57) (149.96,198.59) (150.72,200.52)
(151.48,202.40) (152.25,207.29) (153.01,207.29) (153.77,208.48) (154.54,210.61) (155.30,213.22)
(156.06,218.62) (156.82,218.05) (157.59,220.62) (158.37,223.18) (159.19,225.87) (159.95,228.42)
(160.71,230.92) (161.47,233.22) (162.23,235.76) (162.99,238.25) (163.76,240.70) (164.52,241.10)
(165.28,241.03) (166.04,240.93) (166.84,240.90) (167.61,240.98) (168.41,240.53) (169.17,240.86)
(170.00,240.83) (170.77,240.79) (171.53,240.93) (172.34,240.91) (173.12,240.45) (173.89,240.67)
(174.66,240.77)};
\draw[orange!70!black,dashed,line width=.9pt] plot coordinates {
(0.60,2.77) (1.61,6.86) (2.62,11.38) (3.63,18.89) (4.64,20.41) (5.65,24.03)
(6.66,27.63) (7.68,34.76) (8.70,38.45) (9.71,42.26) (10.72,46.23) (11.73,50.14)
(12.74,54.20) (13.76,58.12) (14.77,68.34) (15.78,72.23) (16.79,76.22) (17.80,79.90)
(18.81,83.25) (19.82,67.12) (20.84,67.19) (21.85,67.14) (22.86,67.15) (23.87,67.26)
(24.88,67.15) (25.90,67.15) (26.91,67.15) (27.92,67.35) (28.93,67.15) (29.94,67.16)
(30.95,67.16) (31.96,67.16) (32.97,67.16) (33.99,67.17) (35.00,67.17) (36.01,67.16)
(37.02,67.19) (38.03,67.18) (39.04,67.17) (40.05,67.17) (41.06,67.19) (42.07,67.26)
(43.09,67.17) (44.10,67.22) (45.11,67.17) (46.12,67.29) (47.13,67.17) (48.14,67.17)
(49.15,67.57) (50.16,68.30) (51.17,67.46) (52.19,67.28) (53.20,67.17) (54.21,67.17)
(55.22,67.17) (56.23,67.17) (57.24,67.18) (58.25,67.18) (59.26,67.18) (60.28,67.20)
(61.29,67.19) (62.30,67.22) (63.31,67.20) (64.32,67.20) (65.33,67.20) (66.34,67.21)
(67.35,67.19) (68.36,67.21) (69.37,67.20) (70.38,67.20) (71.40,67.21) (72.41,67.22)
(73.42,67.23) (74.43,67.34) (75.44,67.30) (76.45,67.21) (77.46,67.46) (78.47,67.38)
(79.48,67.21) (80.49,67.22) (81.50,67.30) (82.52,67.44) (83.53,67.55) (84.54,67.72)
(85.55,67.38) (86.56,67.56) (87.57,67.23) (88.58,67.92) (89.59,68.61) (90.60,69.20)
(91.62,69.98) (92.63,70.52) (93.64,71.13) (94.65,71.96) (95.66,72.64) (96.67,73.18)
(97.68,73.71) (98.69,74.27) (99.71,75.14) (100.72,76.06) (101.73,79.56) (102.74,83.26)
(103.75,86.88) (104.76,90.45) (105.77,94.00) (106.78,97.56) (107.79,101.03) (108.80,104.43)
(109.81,107.83) (110.82,111.51) (111.84,114.30) (112.85,117.58) (113.86,122.85) (114.87,124.17)
(115.88,127.53) (116.89,131.02) (117.90,134.39) (118.91,137.79) (119.92,141.23) (120.93,144.72)
(121.94,148.16) (122.96,151.60) (123.97,155.03) (124.98,158.49) (125.99,161.96) (127.00,165.38)
(128.01,168.66) (129.02,172.17) (130.03,175.20) (131.04,178.41) (132.06,181.68) (133.07,184.96)
(134.08,188.07) (135.09,191.32) (136.10,194.56) (137.11,197.67) (138.12,200.70) (139.13,203.88)
(140.14,207.65) (141.16,209.93) (142.17,213.37) (143.18,218.98) (144.19,219.83) (145.20,222.99)
(146.21,225.08) (147.22,227.58) (148.23,226.58) (149.25,228.80) (150.26,227.55) (151.27,226.67)
(152.28,225.38) (153.29,224.82) (154.30,224.07) (155.32,223.68) (156.33,222.86) (157.34,222.00)
(158.36,221.24) (159.37,220.48) (160.38,219.77) (161.40,218.96) (162.41,218.29) (163.42,217.70)
(164.44,217.04) (165.45,216.38) (166.46,215.81) (167.48,223.05) (168.50,227.70) (169.52,225.74)
(170.54,221.74) (171.57,223.12) (172.58,217.03) (173.60,220.96) (174.61,224.51)};
\end{scope}
\draw[blue!55!black,line width=.9pt] (3,247) -- (12,247);
\node[right] at (13,247) {Dirichlet provider};
\draw[orange!70!black,dashed,line width=.9pt] (3,232) -- (12,232);
\node[right] at (13,232) {Bach and Miller};
\end{tikzpicture}
\caption{Sampled process RSS over the first 175 minutes on the launch clock of each checker. The shaded interval supplies the baseline median. Both curves rise well after the initial increase and fall. The application enters the growth phase first. The original \href{https://github.com/nousentllc/riemann-hypothesis/blob/de62e596b4265f8d9f9d501cb0caedad2194e478/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/on-demand-observations.csv}{provider observations} and \href{https://github.com/nousentllc/riemann-hypothesis/blob/de62e596b4265f8d9f9d501cb0caedad2194e478/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/applications/application-memory.csv}{application observations} provide the plotted values, rounded to 0.01 minute and 0.01 GiB for display.}
\end{figure}
A 1 GiB threshold places the first sustained crossing at 99.6--100.4 and 88.6--89.6 minutes, respectively. Restricting the fit to 100--180 GiB gives 56.6 and 56.9 MiB/s. The shape and rates agree closely across these two different proofs. The rise begins roughly eleven minutes earlier on the application. These crossings measure a fixed increase over the wall-time baseline. A model on the process CPU clock locates changes in the growth rate independently.

\subsection*{Two rates of growth before paging}
For each checker we selected observations after 4,000 process CPU seconds with a simultaneous RSS-plus-swap reading below 200 GiB. Every selected sample reported zero swap. We fitted a continuous curve in three pieces: a plateau $R_0$ until $t_1$, a line of slope $s_1$ until $t_2$, and a line of slope $s_2$ thereafter. Least squares gives each retained observation equal weight. Time here means accumulated user plus system CPU seconds. The observer sampled at intervals, so the fitted times need not coincide with any one recorded sample.

\begin{table}[htbp]\centering\small
\caption{CPU-time fits to the two stock checker processes. Slopes are MiB per CPU second. Residuals are root-mean-square vertical errors in GiB.}\label{tab:cpufit}
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
Stream & Samples & $R_0$ (GiB) & $t_1$ (s) & $s_1$ & $t_2$ (s) & $s_2$ & Residual\\\midrule
Provider & 110 & 66.67 & 5,914 & 10.49 & 6,665 & 55.98 & 0.96\\
Bach--Miller & 70 & 67.32 & 5,254 & 10.92 & 6,012 & 57.01 & 0.39\\\bottomrule
\end{tabular}\end{table}

The provider gained 7.71 GiB during its 752-second slow ramp. Bach--Miller gained 8.08 GiB over 758 seconds. The estimated start and switch occurred respectively 659 and 654 CPU seconds earlier on the application. Both the 1 GiB and 5 GiB thresholds are smaller than the fitted gain over the ramp. A threshold crossing and a change of slope answer different questions. The earlier transient overshoots also make a memory threshold an unreliable marker for the end of parsing.

The supplied nonlinear fit and an independent search over segment assignments reproduced the same displayed breakpoints and slopes. As a sensitivity check we refitted below 150 and 175 GiB. Across all three upper cutoffs the provider's fast slope ranged from 55.98 to 58.04 MiB per CPU second and the application's from 57.01 to 57.54. The largest shift in the estimated second breakpoint was 31 CPU seconds. A simpler plateau followed by just one rising line gave errors of 1.61 and 1.45 GiB on the 200-GiB selection, compared with 0.96 and 0.39 GiB for the three-piece fits. These are descriptive comparisons on the same serially correlated samples. The extra slopes were selected retrospectively and the proofs share dependencies.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\scriptsize]
\begin{scope}[xshift=0.0cm]
\node[anchor=west] at (0,3.3) {\strut The slow ramp};
\draw[gray!35] (0,0.207)--(5.15,0.207); \node[left] at (0,0.207) {0};
\draw[gray!35] (0,1.241)--(5.15,1.241); \node[left] at (0,1.241) {10};
\draw[gray!35] (0,2.276)--(5.15,2.276); \node[left] at (0,2.276) {20};
\node[below] at (1.104,0) {0};
\node[below] at (2.943,0) {500};
\node[below] at (4.782,0) {1000};
\draw (0,3)--(0,0)--(5.15,0);\begin{scope}\clip (0,0) rectangle (5.15,3);
\fill[blue!60!black] (0.158,0.243) circle (.65pt);
\fill[blue!60!black] (0.326,0.251) circle (.65pt);
\fill[blue!60!black] (0.494,0.204) circle (.65pt);
\fill[blue!60!black] (0.662,0.227) circle (.65pt);
\fill[blue!60!black] (0.830,0.223) circle (.65pt);
\fill[blue!60!black] (0.998,0.202) circle (.65pt);
\fill[blue!60!black] (1.166,0.219) circle (.65pt);
\fill[blue!60!black] (1.334,0.270) circle (.65pt);
\fill[blue!60!black] (1.502,0.319) circle (.65pt);
\fill[blue!60!black] (1.671,0.363) circle (.65pt);
\fill[blue!60!black] (1.839,0.408) circle (.65pt);
\fill[blue!60!black] (2.007,0.474) circle (.65pt);
\fill[blue!60!black] (2.175,0.516) circle (.65pt);
\fill[blue!60!black] (2.343,0.560) circle (.65pt);
\fill[blue!60!black] (2.513,0.606) circle (.65pt);
\fill[blue!60!black] (2.681,0.680) circle (.65pt);
\fill[blue!60!black] (2.849,0.737) circle (.65pt);
\fill[blue!60!black] (3.017,0.778) circle (.65pt);
\fill[blue!60!black] (3.185,0.818) circle (.65pt);
\fill[blue!60!black] (3.354,0.860) circle (.65pt);
\fill[blue!60!black] (3.523,0.897) circle (.65pt);
\fill[blue!60!black] (3.691,0.939) circle (.65pt);
\fill[blue!60!black] (3.862,0.975) circle (.65pt);
\fill[blue!60!black] (4.030,1.030) circle (.65pt);
\fill[blue!60!black] (4.198,1.432) circle (.65pt);
\fill[blue!60!black] (4.366,1.549) circle (.65pt);
\fill[blue!60!black] (4.534,1.841) circle (.65pt);
\fill[blue!60!black] (4.702,2.142) circle (.65pt);
\fill[blue!60!black] (4.870,2.434) circle (.65pt);
\fill[blue!60!black] (5.038,2.715) circle (.65pt);
\draw[blue!60!black,solid,line width=.65pt] (0.000,0.207)--(1.104,0.207)--(3.870,1.004)--(5.150,2.972);
\draw[orange!70!black] (0.209,0.231) circle (.65pt);
\draw[orange!70!black] (0.433,0.248) circle (.65pt);
\draw[orange!70!black] (0.656,0.213) circle (.65pt);
\draw[orange!70!black] (0.879,0.232) circle (.65pt);
\draw[orange!70!black] (1.102,0.197) circle (.65pt);
\draw[orange!70!black] (1.325,0.269) circle (.65pt);
\draw[orange!70!black] (1.548,0.340) circle (.65pt);
\draw[orange!70!black] (1.771,0.401) circle (.65pt);
\draw[orange!70!black] (1.995,0.482) circle (.65pt);
\draw[orange!70!black] (2.218,0.538) circle (.65pt);
\draw[orange!70!black] (2.441,0.601) circle (.65pt);
\draw[orange!70!black] (2.664,0.687) circle (.65pt);
\draw[orange!70!black] (2.887,0.757) circle (.65pt);
\draw[orange!70!black] (3.111,0.812) circle (.65pt);
\draw[orange!70!black] (3.334,0.868) circle (.65pt);
\draw[orange!70!black] (3.557,0.925) circle (.65pt);
\draw[orange!70!black] (3.780,1.015) circle (.65pt);
\draw[orange!70!black] (4.003,1.110) circle (.65pt);
\draw[orange!70!black] (4.226,1.473) circle (.65pt);
\draw[orange!70!black] (4.449,1.856) circle (.65pt);
\draw[orange!70!black] (4.672,2.230) circle (.65pt);
\draw[orange!70!black] (4.895,2.599) circle (.65pt);
\draw[orange!70!black] (5.118,2.967) circle (.65pt);
\draw[orange!70!black,dashed,line width=.65pt] (0.000,0.207)--(1.104,0.207)--(3.890,1.042)--(5.150,3.015);
\end{scope}\end{scope}
\begin{scope}[xshift=6.3cm]
\node[anchor=west] at (0,3.3) {\strut The subsequent acceleration};
\draw[gray!35] (0,0.105)--(5.15,0.105); \node[left] at (0,0.105) {0};
\draw[gray!35] (0,0.944)--(5.15,0.944); \node[left] at (0,0.944) {40};
\draw[gray!35] (0,1.783)--(5.15,1.783); \node[left] at (0,1.783) {80};
\draw[gray!35] (0,2.622)--(5.15,2.622); \node[left] at (0,2.622) {120};
\node[below] at (0.441,0) {0};
\node[below] at (1.913,0) {1000};
\node[below] at (3.384,0) {2000};
\node[below] at (4.856,0) {3000};
\draw (0,3)--(0,0)--(5.15,0);\begin{scope}\clip (0,0) rectangle (5.15,3);
\fill[blue!60!black] (0.063,0.112) circle (.65pt);
\fill[blue!60!black] (0.130,0.114) circle (.65pt);
\fill[blue!60!black] (0.198,0.104) circle (.65pt);
\fill[blue!60!black] (0.265,0.109) circle (.65pt);
\fill[blue!60!black] (0.332,0.108) circle (.65pt);
\fill[blue!60!black] (0.399,0.104) circle (.65pt);
\fill[blue!60!black] (0.466,0.107) circle (.65pt);
\fill[blue!60!black] (0.534,0.118) circle (.65pt);
\fill[blue!60!black] (0.601,0.128) circle (.65pt);
\fill[blue!60!black] (0.668,0.137) circle (.65pt);
\fill[blue!60!black] (0.736,0.146) circle (.65pt);
\fill[blue!60!black] (0.803,0.159) circle (.65pt);
\fill[blue!60!black] (0.870,0.168) circle (.65pt);
\fill[blue!60!black] (0.937,0.177) circle (.65pt);
\fill[blue!60!black] (1.005,0.186) circle (.65pt);
\fill[blue!60!black] (1.073,0.201) circle (.65pt);
\fill[blue!60!black] (1.140,0.212) circle (.65pt);
\fill[blue!60!black] (1.207,0.221) circle (.65pt);
\fill[blue!60!black] (1.274,0.229) circle (.65pt);
\fill[blue!60!black] (1.342,0.237) circle (.65pt);
\fill[blue!60!black] (1.409,0.245) circle (.65pt);
\fill[blue!60!black] (1.476,0.253) circle (.65pt);
\fill[blue!60!black] (1.545,0.261) circle (.65pt);
\fill[blue!60!black] (1.612,0.272) circle (.65pt);
\fill[blue!60!black] (1.679,0.353) circle (.65pt);
\fill[blue!60!black] (1.746,0.377) circle (.65pt);
\fill[blue!60!black] (1.813,0.436) circle (.65pt);
\fill[blue!60!black] (1.881,0.497) circle (.65pt);
\fill[blue!60!black] (1.948,0.557) circle (.65pt);
\fill[blue!60!black] (2.015,0.613) circle (.65pt);
\fill[blue!60!black] (2.082,0.670) circle (.65pt);
\fill[blue!60!black] (2.150,0.726) circle (.65pt);
\fill[blue!60!black] (2.218,0.784) circle (.65pt);
\fill[blue!60!black] (2.285,0.840) circle (.65pt);
\fill[blue!60!black] (2.352,0.895) circle (.65pt);
\fill[blue!60!black] (2.419,0.951) circle (.65pt);
\fill[blue!60!black] (2.487,1.007) circle (.65pt);
\fill[blue!60!black] (2.554,1.062) circle (.65pt);
\fill[blue!60!black] (2.621,1.114) circle (.65pt);
\fill[blue!60!black] (2.688,1.166) circle (.65pt);
\fill[blue!60!black] (2.756,1.276) circle (.65pt);
\fill[blue!60!black] (2.823,1.261) circle (.65pt);
\fill[blue!60!black] (2.890,1.307) circle (.65pt);
\fill[blue!60!black] (2.957,1.356) circle (.65pt);
\fill[blue!60!black] (3.025,1.414) circle (.65pt);
\fill[blue!60!black] (3.092,1.473) circle (.65pt);
\fill[blue!60!black] (3.160,1.531) circle (.65pt);
\fill[blue!60!black] (3.227,1.585) circle (.65pt);
\fill[blue!60!black] (3.294,1.640) circle (.65pt);
\fill[blue!60!black] (3.361,1.698) circle (.65pt);
\fill[blue!60!black] (3.429,1.756) circle (.65pt);
\fill[blue!60!black] (3.496,1.814) circle (.65pt);
\fill[blue!60!black] (3.563,1.868) circle (.65pt);
\fill[blue!60!black] (3.631,1.925) circle (.65pt);
\fill[blue!60!black] (3.698,1.981) circle (.65pt);
\fill[blue!60!black] (3.766,2.036) circle (.65pt);
\fill[blue!60!black] (3.833,2.091) circle (.65pt);
\fill[blue!60!black] (3.900,2.140) circle (.65pt);
\fill[blue!60!black] (3.968,2.189) circle (.65pt);
\fill[blue!60!black] (4.036,2.236) circle (.65pt);
\fill[blue!60!black] (4.103,2.287) circle (.65pt);
\fill[blue!60!black] (4.171,2.334) circle (.65pt);
\fill[blue!60!black] (4.238,2.378) circle (.65pt);
\fill[blue!60!black] (4.305,2.427) circle (.65pt);
\fill[blue!60!black] (4.372,2.474) circle (.65pt);
\fill[blue!60!black] (4.439,2.517) circle (.65pt);
\fill[blue!60!black] (4.507,2.559) circle (.65pt);
\fill[blue!60!black] (4.574,2.603) circle (.65pt);
\fill[blue!60!black] (4.641,2.643) circle (.65pt);
\fill[blue!60!black] (4.709,2.689) circle (.65pt);
\fill[blue!60!black] (4.776,2.734) circle (.65pt);
\fill[blue!60!black] (4.843,2.783) circle (.65pt);
\fill[blue!60!black] (4.910,2.830) circle (.65pt);
\fill[blue!60!black] (4.978,2.872) circle (.65pt);
\draw[blue!60!black,solid,line width=.65pt] (0.000,0.105)--(0.441,0.105)--(1.548,0.267)--(4.978,2.940);
\draw[orange!70!black] (0.084,0.110) circle (.65pt);
\draw[orange!70!black] (0.173,0.113) circle (.65pt);
\draw[orange!70!black] (0.262,0.106) circle (.65pt);
\draw[orange!70!black] (0.352,0.110) circle (.65pt);
\draw[orange!70!black] (0.441,0.103) circle (.65pt);
\draw[orange!70!black] (0.530,0.117) circle (.65pt);
\draw[orange!70!black] (0.619,0.132) circle (.65pt);
\draw[orange!70!black] (0.709,0.144) circle (.65pt);
\draw[orange!70!black] (0.798,0.161) circle (.65pt);
\draw[orange!70!black] (0.887,0.172) circle (.65pt);
\draw[orange!70!black] (0.976,0.185) circle (.65pt);
\draw[orange!70!black] (1.066,0.202) circle (.65pt);
\draw[orange!70!black] (1.155,0.217) circle (.65pt);
\draw[orange!70!black] (1.244,0.228) circle (.65pt);
\draw[orange!70!black] (1.333,0.239) circle (.65pt);
\draw[orange!70!black] (1.423,0.251) circle (.65pt);
\draw[orange!70!black] (1.512,0.269) circle (.65pt);
\draw[orange!70!black] (1.601,0.288) circle (.65pt);
\draw[orange!70!black] (1.690,0.362) circle (.65pt);
\draw[orange!70!black] (1.780,0.439) circle (.65pt);
\draw[orange!70!black] (1.869,0.515) circle (.65pt);
\draw[orange!70!black] (1.958,0.590) circle (.65pt);
\draw[orange!70!black] (2.047,0.665) circle (.65pt);
\draw[orange!70!black] (2.137,0.739) circle (.65pt);
\draw[orange!70!black] (2.226,0.812) circle (.65pt);
\draw[orange!70!black] (2.315,0.883) circle (.65pt);
\draw[orange!70!black] (2.404,0.955) circle (.65pt);
\draw[orange!70!black] (2.494,1.032) circle (.65pt);
\draw[orange!70!black] (2.583,1.091) circle (.65pt);
\draw[orange!70!black] (2.672,1.159) circle (.65pt);
\draw[orange!70!black] (2.761,1.270) circle (.65pt);
\draw[orange!70!black] (2.851,1.298) circle (.65pt);
\draw[orange!70!black] (2.940,1.368) circle (.65pt);
\draw[orange!70!black] (3.029,1.441) circle (.65pt);
\draw[orange!70!black] (3.118,1.512) circle (.65pt);
\draw[orange!70!black] (3.207,1.583) circle (.65pt);
\draw[orange!70!black] (3.297,1.655) circle (.65pt);
\draw[orange!70!black] (3.386,1.729) circle (.65pt);
\draw[orange!70!black] (3.475,1.801) circle (.65pt);
\draw[orange!70!black] (3.564,1.873) circle (.65pt);
\draw[orange!70!black] (3.654,1.945) circle (.65pt);
\draw[orange!70!black] (3.743,2.018) circle (.65pt);
\draw[orange!70!black] (3.832,2.090) circle (.65pt);
\draw[orange!70!black] (3.921,2.162) circle (.65pt);
\draw[orange!70!black] (4.011,2.231) circle (.65pt);
\draw[orange!70!black] (4.100,2.305) circle (.65pt);
\draw[orange!70!black] (4.189,2.368) circle (.65pt);
\draw[orange!70!black] (4.278,2.435) circle (.65pt);
\draw[orange!70!black] (4.368,2.504) circle (.65pt);
\draw[orange!70!black] (4.457,2.573) circle (.65pt);
\draw[orange!70!black] (4.546,2.638) circle (.65pt);
\draw[orange!70!black] (4.635,2.706) circle (.65pt);
\draw[orange!70!black] (4.725,2.774) circle (.65pt);
\draw[orange!70!black] (4.814,2.840) circle (.65pt);
\draw[orange!70!black,dashed,line width=.65pt] (0.000,0.105)--(0.441,0.105)--(1.556,0.274)--(4.814,2.860);
\end{scope}\end{scope}
\node[rotate=90] at (-.87,1.55) {GiB above fitted plateau};
\node at (5.75,-.68) {Process CPU seconds relative to each fitted ramp start};
\end{tikzpicture}
\caption{Iowa process measurements aligned at the first fitted breakpoint. The left panel enlarges the first 1,100 seconds after onset. The right panel shows the faster subsequent rise. Filled points and a solid line denote the provider. Open points and a dashed line denote Bach--Miller. Vertical and horizontal alignment removes the differences in baseline and onset reported in Table~\ref{tab:cpufit}.}\label{fig:cpu-memory}
\end{figure}

\paragraph{What would a 512 GiB replay tell us?}
At the provider switch the fitted footprint was 74.38 GiB. Extending the measured fast slope until the process itself reached 512 GiB would take $(512-74.38)\,1024/55.98\simeq8{,}005$ additional CPU seconds after the switch. This calculation assumes a constant slope well beyond the fitted interval. The later Bach--Miller trace illustrates why the extrapolation is fragile. On 196 paired samples with process swap above 30 GiB, an ordinary least-squares line gave only 7.02 MiB of additional resident-plus-swapped memory per CPU second. That interval ran from 9,622 to 21,874 CPU seconds under heavy reclaim. The change in rate also cannot predict what would happen on a machine with more physical RAM and less reclaim. The two interrupted runs therefore give no assurance that 512 GiB would complete the proof. Identifying what the checker was doing during the rise has greater diagnostic value than extrapolating to another machine size.

\paragraph{Which kernel operation, if any, spans the rise?}
The original on-demand time series contain no declaration identifiers. A long-running kernel call, allocations retained across a sequence of calls, and work outside those calls make different predictions for a log aligned with the memory curve. A roughly flat early trace followed by two localized changes of slope argues against uniform accumulation throughout the entire replay. It leaves accumulation during the rising interval open.

We built a diagnostic driver from the pinned \code{Lean/Replay.lean} and \code{LeanChecker.lean}. It records parse completion, the names passed to each kernel \code{addDeclCore} call, a timestamp before and after that call, and the later constructor, recursor and quotient phases. Stock Lean and the diagnostic driver accepted the same small proof and rejected its ill-typed mutation. The last entry on the mutation names \code{FM06.LinkTest.result}, precisely the changed declaration. The accepted control reached the quotient post-check. Each input was 5,022 bytes.

We therefore sought two synchronized observations: the process footprint and the last declaration group that entered the kernel. The earlier uninstrumented change points suggested where to look in those executions. Flushing an event for every call perturbs elapsed and process CPU time, so recognition of the same numerical CPU coordinate is a weak test. We used the observed event boundary on the instrumented run itself.

\section{Locating the accelerated growth during provider replay}\label{sec:logged-provider}
The general problem of scalable Lean verification predates these
experiments. The discussion of parallel fresh replay in Lean issue
\#14450 and the AXLE infrastructure describe replay and scalable
verification in other settings \cite{lean-replay-rfc,axle}. The experiment
here concerns the measured behavior of one particular full provider
export, with declaration-boundary observations joined to process-memory
samples. It does not claim novelty for the kernel's declaration-addition
operation or for instrumented verification in general.

The logging replay used the preserved 61,614,167,571-byte provider export, one instrumented checker on an Iowa machine provisioned with 128 GiB, the pinned Lean 4.36.0 kernel, and the allocator setting \code{MIMALLOC_GENERIC_COLLECT=1000000}. Swap was disabled. The driver flushed an entry immediately before each \code{addDeclCore} call and a return after it completed. An independent sampler recorded process CPU time, resident bytes and the cumulative count of major page faults. It read the length of the event log on both sides of each process measurement. Equal lengths associate a measurement with a single flushed event position. A change of length during a sample leaves the operation boundary ambiguous.

Parsing reached 82.65 GiB early in the run. From 4,000 process CPU seconds to the first in-call sample, median RSS was 66.56 GiB across 1,847 observations. A high-water mark on its own could have assigned the parsing transient to a theorem. Figure~\ref{fig:paired-trace} instead aligns the process measurements with the history of entered groups. At the last observed event, 304,622 groups had returned and a single group had entered without a return. That group contained one declaration, \code{GlobalTheory.CompanionTheory.SegFine2.not_isSubquotient_dec}. In its source the suffix refers to the descending order of the segment. The name identifies the mathematical declaration being added. It conveys no direct information about memory allocation.

\begin{figure}[htbp]\centering
\includegraphics[width=.92\linewidth,height=.43\textheight,keepaspectratio]{two-observers.png}
\caption{Two observers on the instrumented provider run. The upper panel follows resident memory. The lower panel follows the number of groups entered on the same process CPU axis. The dotted line marks parse completion. Shading marks the interval with an open call and a constant group count. The byte-position test in Table~\ref{tab:call-offsets} distinguishes a genuinely open call from sparse sampling of a large sequence of calls.}\label{fig:paired-trace}
\end{figure}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrrr@{}}\toprule
Sample & Process CPU (s) & RSS (GiB) & Log bytes before and after\\\midrule
Preceding stable sample & 7,693.79 & 66.698 & 62,020,716\\
First inside call & 7,695.79 & 66.692 & 62,022,017\\
Last inside call & 9,290.21 & 89.844 & 62,022,017\\\bottomrule
\end{tabular}
\caption{The final entry starts at byte 62,021,904 and occupies 113 bytes including its newline. Its end position equals both observed lengths at every one of the 798 in-call samples. The intervening helper records explain the difference from the preceding stable sample.}\label{tab:call-offsets}
\end{table}

Over the in-call window the checker acquired 23.152 GiB of resident memory in 1,594.42 process CPU seconds, a mean of 14.87 MiB per CPU second. This mean obscures a change in rate. Fitting a plateau followed by two linear segments on a 10-CPU-second grid places the slow onset at 7,682.97 CPU seconds, 12.82 seconds before the first in-call sample. Its fitted rise is 7.09 MiB per CPU second. The switch to 36.69 MiB per CPU second occurs at 8,870.87 CPU seconds. The 10-, 20- and 30-second fits all place the faster switch inside the open call. The slow onset cannot be assigned to that declaration on the same evidence. The 56--57 MiB rates reported earlier were measured on different, uninstrumented runs.

All 4,645 regular samples recorded zero process swap and zero cumulative major faults. Resident growth was therefore visible in this execution before the paging observed on the earlier application run. The operator terminated the diagnostic after capturing the acceleration. The last observation supplies a lower bound on time spent in the call. It supplies neither its return time nor the peak it would reach. One operation spans the observed acceleration; many short completed kernel calls during that interval cannot explain the trace. Conversion work within the call, the lifetime of intermediate objects, and state retained from earlier calls remain possible contributors. The evidence names a target for further measurement on the provider. The discharged two-root application has no corresponding declaration-level trace.
\section{Do transparent huge pages explain the stock checker footprint?}
Sutherland's five-theorem stream contains 61,570,595,788 bytes. Our earlier single-provider stream contains 61,614,167,571 bytes, a difference of 0.071\% relative to his. The linked primality candidate in Chapter~\ref{ch:closed-primality} is 0.891\% larger than his. Total bytes constrain I/O volume but leave open the number of live kernel objects, their sharing, the allocator's page occupancy and the effect of concurrent pressure. On the five-theorem stream, Sutherland recorded 82.6 GiB peak RSS for each of two completed stock checks. Source-built con-ron peaked at 44.56 GiB in Sutherland's 64-worker comparison and at 41.87 GiB in Iowa's two-worker provider check. Those peaks are close despite different inputs and worker counts. They provide no controlled measurement of the allocator used by stock Lean. His verification page gives neither the kernel version nor the huge-page setting of the verification host. The earlier matched-exporter experiment produced identical bytes on one selected declaration. Generalizing that control to a different set of theorem roots would require another measurement.

The retained Iowa handoff samples give positive evidence of huge-page use. Just before the application check stopped, system-wide anonymous huge pages occupied 42,987,520 KiB (41.0 GiB). The checker status recorded \code{THP_enabled=1}. Its contemporary resident set was 161.79 GiB, its recorded high-water mark was 228.96 GiB, and it had 182.55 GiB in swap. The process flag reports eligibility. The system counter sums resident anonymous huge pages across processes. At that instant it bounds how much of the checker's resident memory could have consisted of such pages. It cannot assign those pages to the checker, reconstruct the earlier peak, or identify the VM's global choice between \texttt{always} and \texttt{madvise}. The zero HugeTLB counter describes a different mechanism.

To isolate the policy on a fixed proof, we booted Debian arm64 on the M2 with two virtual CPUs, 3 GiB of guest memory and zero swap. The guest replayed exactly the 199,751,897-byte Grothendieck--Messing export used in the matched-exporter experiment. We kept the kernel, stock checker binary, allocator setting, proof bytes, boot and defragmentation policy fixed. We used four fresh processes in the order always, never, never, always. The PMD-sized policy inherited the selected global setting, with the other anonymous sizes disabled. The host continued other research work, so the wall times also reflect its scheduling. The basic page size was 4 KiB and the PMD huge-page size was 2 MiB. GNU time measured process high-water RSS. Sampling the process's memory map checked that the intervention actually changed page use.

\begin{center}\small
\begin{tabular}{rlrrrr}\toprule
Run & THP & Peak RSS (MiB) & Peak sampled THP (MiB) & Seconds & Major faults\\\midrule
1 & always & 451.83 & 336 & 69.88 & 0 \\
2 & never & 438.87 & 0 & 70.68 & 0 \\
3 & never & 419.42 & 0 & 67.49 & 0 \\
4 & always & 449.85 & 320 & 62.17 & 0 \\
\bottomrule\end{tabular}
\end{center}
All four checks accepted, and the proof's SHA-256 matched before and after the sequence. Mean peak RSS rose from 429.14 MiB to 450.84 MiB with THP enabled (ratio 1.051). Peak sampled anonymous huge pages reached 336 MiB in the first run, even though the mean excess RSS was only 21.70 MiB. Each run recorded zero major faults. Mean minor faults fell from 130,708 under \texttt{never} to 30,470 under \texttt{always}. Thus the larger page size reduced the number of faults needed to populate mappings on this proof while increasing its measured peak RSS. Many huge pages thus backed memory the program required under either policy. The contrast also shows why the footprint attributed to huge pages cannot be read directly as memory wasted by the allocator.

The matched control supplies evidence for a modest policy effect on this root and machine. The matched-exporter study likewise applies to the root and ordered inputs on which it was run. Neither comparison identifies the cause of the full-scale Iowa growth. Two runs per condition give little information about run-to-run variability. The full Iowa stream, its x86-64 host, its kernel version, its pressure history and its page-size exposure were different or incompletely recorded. The experiment supplies no estimate of the memory needed to finish the large stock check with THP disabled. The decisive full-scale comparison would hold the full proof bytes and checker binary fixed, record per-process anonymous huge pages and memory pressure through time, and vary one page policy on a machine able to complete both runs.

\src{\hypertarget{ev-start-131}{}Matched guest trial and host observations. The \evlink{https://docs.kernel.org/admin-guide/mm/transhuge.html}{Linux kernel documentation} defines the page policies. The \evlink{https://math.mit.edu/~drew/grh/}{MIT verification record} supplies the five-theorem baseline. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-closed-primality/replay/host-memory/results.json}{\nolinkurl{results.json}}.\hypertarget{ev-end-131}{}}

\chapter{From a witness bound to an executable Miller test}\label{ch:executable-miller}

The preceding chapters concern the construction and verification of the
mathematical bound. This chapter asks whether an executable decision
procedure faithfully implements that bound.

Even a completely verified witness theorem does not by itself establish
that a particular program tests the required bases, computes its integer
endpoint correctly, or terminates on every admitted input. The following
chapters establish these arithmetic properties independently of the
analytic provider, before joining them to the discharged bound.

The Miller statement in Chapter~\ref{ch:standard} bounds the size of a base that witnesses compositeness. A program needs three additional decisions. It must turn the real bound into an integer, choose which bases to inspect, and compute the strong probable-prime predicate at each base. Small errors at any of these interfaces can affect the answer even when the witness theorem holds. For example, the final square is decisive at modulus five and base two. An implementation that stops one square early rejects a prime at that base.

Our earlier exact-cutoff theorem accepted an integer supplied by a caller. The local Python implementation produced that integer using a finite rational series; the cutoff analysis bounds the tail. We have now checked a Lean model of the computation, including the case in which the finite series gives too little precision. These experiments used the operator's Mac while the Iowa VM ran its separate application replay. The resource measurements below belong to the local proof exports.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XXX@{}}\toprule
Interface and domain & Possible result & Evidence\\\midrule
Lean witness loop, odd $n>1$, all natural $a$ & Pass or fail on base $a$ & Kernel equivalence to the pinned predicate.\\
Python witness routine, $1\le a<n$, odd $n>1$ & Pass or fail & Differential agreement on 16,319 tested pairs.\\
Lean finite-precision exact decision, all naturals & True, false, or unresolved & Returned Booleans characterize primes given the subgroup bound.\\
Terminating Lean reference, all naturals & True or false & Total exact cutoff for $n\ge2$ and correctness given the bound (Chapter~\ref{ch:unlimited-cutoff}).\\
\bottomrule\end{tabularx}
\caption{A base-level pass permits testing the next base. An unresolved precision budget produces no primality classification.}\label{tab:interfaces}\end{table}

\section{Which computation does the theorem describe?}

Write the odd input as \(n=1+2^s d\), where \(d\) is odd. For each admissible base \(a\), the pinned predicate examines \(a^d\bmod n\) and searches for a residue \(-1\) at the exponents \(2^r d\), \(0\le r<s\). Its executable definition computes each selected modular power directly. The Python program obtains \(x=a^d\bmod n\) once and uses \(x\leftarrow x^2\bmod n\) to reach successive terms. It rejects a nonunit base immediately. It accepts when the initial residue equals one or minus one, and otherwise searches the remaining \(s-1\) positions.

The induction in \code{scan\_iff} attaches a mathematical meaning to a loop with any number of steps. For a starting residue \(x<n\), a successful scan of length \(t\) is equivalent to the existence of \(r<t\) for which \(x^{2^r}=-1\) in \(\mathbb Z/n\mathbb Z\). At the inductive step, reducing \(x^2\) before casting into this ring gives the same element as squaring after the cast. The equality \((x^2)^{2^r}=x^{2^{r+1}}\) advances the exponent index by one. In particular the \(r=0\) branch is the current comparison. Keeping it separate makes the endpoint of the search explicit.

The gcd guard follows from a second argument. If a positive power of an element is \(1\) or \(-1\) in the residue ring, that power is a unit, and the element itself is a unit. For \(n>1\), the odd part \(d\) is positive. Thus the pinned test already rejects each nonunit for an odd \(n>1\). Returning false immediately at the gcd guard preserves its answer. The theorem \code{guardedBase\_eq\_pinned} quantifies over every natural base at such a modulus. The Python entry point restricts callers further to \(1\le a<n\).

The outer loop starts at base two, while the pinned range includes one. The missing base contributes true because \(1^d=1\). At integer bound \(B\), the last permitted base is \(\min(n-1,B)\); when this is zero or one the shortened list is empty. The branches for inputs below two, for two, and for larger even inputs precede the base loop. The theorem \code{withBound\_eq} establishes equality of the two decision bits at every pair of natural inputs \((n,B)\), including those empty ranges. This part of the result is independent of every analytic hypothesis.
Classical tables distinguish composites that pass a single base from those that pass several \cite{psw,jaeschke}. For $2047=23\cdot89$ the gcd guard permits both bases 2 and 3. There is just one strong-test round. The first power is 1 at base 2, so testing proceeds to base 3. Its residue 1565 supplies the rejecting witness. At $5{,}455{,}590{,}801$ the gcd guard instead rejects base 3 immediately. Section~\ref{sec:fm06mutationinstances} gives the checked instances.

\section{Certifying the integer cutoff}

A floating-point evaluation of \(2(\log n)^2\) cannot by itself certify its floor near an integer boundary. The program writes \(k=\lfloor\log_2 n\rfloor\), \(p=2^k\), and \(t=(n-p)/(n+p)\). It evaluates \(\log 2\) with parameter \(1/3\) and \(\log(n/p)\) with parameter \(t\). For \(0\le t<1\) its rational lower approximation and error allowance are
\[
 L_m(t)=2\sum_{j=0}^{m-1}\frac{t^{2j+1}}{2j+1},\qquad
 E_m(t)=\frac{2t^{2m+1}}{(2m+1)(1-t^2)} .
\]
Mathlib supplies convergence of the odd-power series to \(\log(1+t)-\log(1-t)\). Every omitted term is nonnegative. For the upper estimate, bound the denominator at index \(m+j\) below by \(2m+1\), keep its leading power \(t^{2m+1}\), and sum the geometric series in \(t^2\). This gives the exact rational expression \(E_m\) used by the code. The proof includes \(t=0\), which occurs at every power of two. The accumulator theorem separately identifies both quantities carried by the loop after \(m\) iterations: its partial sum and the next odd power.

The identity \((1+t)/(1-t)=n/p\) now converts the two enclosures into rational bounds \(0\le L\le\log n\le U\). Squaring preserves order on this interval. Whenever \(\lfloor2L^2\rfloor=\lfloor2U^2\rfloor\), monotonicity of the floor proves that common integer equals \(\lfloor2(\log n)^2\rfloor\). The theorem needs only \(2^k\le n\) for the enclosure to be sound. Taking the binary logarithm also makes the series efficient by keeping its argument small. The default precision schedule doubles from eight through 1,024 terms. If every attempt is inconclusive, the Lean model returns \code{none}, corresponding to the precision exception in the Python exact mode.

\section{What a returned answer establishes}

The final implication has two explicit premises. Supply the Bach subgroup statement at constant two, and suppose that the exact-mode model returns a Boolean \(v\) at input \(n\). Then \(v\) is true if and only if \(n\) is prime. At odd inputs the floor certificate supplies the missing argument of the earlier deterministic Miller theorem. The proof makes no assumption about a uniform separation between \(2(\log n)^2\) and its nearest integer. It consequently makes no assertion that the fixed precision schedule resolves every input. Returning a Boolean decides primality under the stated premise. Exhausting the schedule supplies no primality verdict.

The application proof in Chapter~\ref{ch:standard} and this adapter proof answer different replay questions. The local adapter export quantifies over the Bach premise. It does not import the multi-gigabyte Iowa proof. Those digests delimit the experiments at this checkpoint. Section~\ref{sec:short-provider} later supplies the discharged bound to the terminating Lean reference in one environment. The precision-limited adapter and the terminating reference have distinct executable contracts. We also distinguish an arithmetic model from the Python interpreter, its big-integer arithmetic, its exception mechanism, and its diagnostic strings. The finite comparison below exercises the unchanged Python implementation across that boundary.

\section{Controls and reproduction}

The executable comparison covered 16,319 admissible base--modulus pairs. The gcd was nontrivial in 3,031 cases. Among unit bases, 6,331 passed and 6,957 failed. For the composite 2,047, base two passed and base three failed. This control distinguishes a single-base result from a final primality decision. Five invalid-domain Python calls raised the specified exception. Every admitted pair had the same verdict in the pinned Lean predicate, the optimized Lean model and the unchanged Python base routine.

We compared both rational endpoints at 78 combinations of input and precision, including powers of two and adjacent integers. The two implementations agreed on all 156 exact fractions. At 25 individual precisions the endpoints straddled an integer floor and the model declined a cutoff. We deliberately sought integers close to a floor transition to exercise precision doubling. Floating point selected candidates. We then recomputed every endpoint using exact rationals. At inputs 1,246,274, 1,834,358, 3,795,237 and 4,053,633, eight terms did not determine the floor; sixteen terms returned 394, 416, 459 and 463 respectively. The unchanged Python routine with an eight-term cap raised its unresolved-precision exception on all four. Two of these inputs are even; the logarithm routine was exercised directly, while the full adapter handles their parity first.

On 525 complete inputs the default exact-mode Lean result agreed with the Python program and with direct trial division. There were 98 primes in this selected corpus. Trial division supplied a separate finite oracle independent of the witness bound. Agreement on this corpus complements the quantified arithmetic proof.

\begin{table}[htbp]\centering\small
\begin{tabular}{llrrr}\toprule
Stream & Stage & Wall (s) & CPU (s) & Peak RSS (GiB)\\\midrule
Base arithmetic & export & 68.46 & 17.18 & 4.773\\
Base arithmetic & stock & 4.04 & 3.40 & 0.102\\
Base arithmetic & con-ron & 6.53 & 7.81 & 0.176\\
Exact-mode model & export & 14.10 & 11.59 & 5.097\\
Exact-mode model & stock & 21.50 & 21.09 & 0.298\\
Exact-mode model & con-ron & 13.78 & 36.43 & 0.619\\
\bottomrule\end{tabular}
\caption{Local Mac replay on the pinned Darwin arm64 toolchain. CPU is the sum of child user and system time. The two exports ran at different points in the build sequence, with uncontrolled filesystem-cache state, so their wall times do not measure the cost of adding the arithmetic lemmas.}\end{table}

The base-arithmetic stream contains 5 named proof roots and 29,878,894 bytes. Both kernels accepted it, and con-ron counted 7,047 declarations. Both post-check digests matched \nolinkurl{2ff5869bc99c4acde71ab837a60950dd49bc85b2d76c372f7926d4e58241f274}.

The exact-mode stream contains 8 named proof roots and 162,119,623 bytes. Both kernels accepted it, and con-ron counted 28,607 declarations. Both post-check digests matched \nolinkurl{a830b2df0e509db15f423b80f951d5058ac3bbb17727bd32144cfc4dfcce55ea}.

The larger replay includes the conditional primality implication, the supplied-bound equivalence, the analytic enclosure, the integer-floor certificate and the precision-search argument. Its only axiom declarations are \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The earlier local exporter attempt selected an incompatible system installation and failed before it wrote a proof stream. The successful driver puts the pinned binaries first and fixes the Lean system root. All measured stages, executable identities, axiom readbacks, accepted outputs and test rows accompany the edition.

The repeated-squaring algorithm, the Miller criterion and the logarithm series have established prior art. The contribution here is the checked connection between these particular interfaces and the pinned FM-06 program model, together with explicit successful and inconclusive cutoff cases. The next chapter studies the limit imposed by fixed precision and probes the Python implementation at the boundaries of the arithmetic interfaces.
\src{\hypertarget{ev-start-132}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/executable-miller/SquareLoop.lean}{\nolinkurl{SquareLoop.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/executable-miller/UnlimitedReference.lean}{\nolinkurl{UnlimitedReference.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/executable-miller/receipts-PythonBase/comparison-summary.json}{\nolinkurl{comparison-summary.json}}.\hypertarget{ev-end-132}{}}

\chapter{The last base at a cutoff transition}\label{ch:w05-boundaries}

At the odd input $n=96{,}685{,}482{,}341{,}217$, the shipped Python adapter and the executable Lean reference both return $\lfloor 2(\ln n)^2\rfloor=2{,}074$. Evaluating \code{int(2*math.log(n)**2)} on the test machine returns $2{,}073$. A loop with this floating-point endpoint would omit base $2{,}074$. This experiment establishes a cutoff error in the alternative formula. The adapter uses 32 rational terms at this input. Its squared enclosure places the true value between $2{,}074+3.24\times10^{-14}$ and $2{,}074+3.25\times10^{-14}$. The floating-point value falls one representable step below $2{,}074$. The full adapter on this input returns composite at base two, and division by three independently confirms compositeness. Lowering the cutoff by one would therefore leave this particular verdict unchanged.

\section{Finding every transition up to a prescribed input}
Let $K(n)=\lfloor 2(\ln n)^2\rfloor$ for $n\ge 2$. The witness theorem guarantees coverage through this sufficient endpoint. Computing it exactly reproduces the prescribed schedule. A separately justified larger integer endpoint also suffices for correctness. Relative accuracy of a logarithm gives limited information about the floor of a value very close to an integer. Rounding error can be much smaller than one and still put the computed value on the opposite side of the discontinuity.

The corpus is deterministic. For every integer level $j$ from one through $K(2^{64})$, we sought the first integer $b$ at which $K(b)\ge j$. We kept the pair $(b-1,b)$ within $[2,2^{64}]$ and deduplicated inputs before comparing the exact floor to \code{int(2*math.log(n)**2)} on Darwin arm64. A decimal approximation to $\exp(\sqrt{j/2})$ seeded the search. The test then required rational endpoint certificates on the two adjacent integers for $K(b-1)<j\le K(b)$. Monotonicity on $[2,2^{64}]$ turns this adjacent pair into a certificate of the transition location. Consecutive levels can share a location where the function jumps by two. Deduplicating those locations preserves all levels. We also included the endpoints of the range. This design covers transitions throughout the interval without testing all $2^{64}$ integers. For scale, under independent uniform sampling of integers from 2 through $2^{64}$, the union bound gives a probability below $4.3\times10^{-10}$ of hitting even one of our 7,854 selected inputs in a million draws. This calculation concerns the specific survey inputs and does not bound the probability of encountering other floating-point discrepancies.

The sweep covered 3,935 integer levels and 3,933 distinct transition locations. On the 7,854 distinct inputs the executable Lean and Python computations agreed on both the returned floor and the first resolving precision. Of these inputs, 1,382 resolved at eight terms, 3,963 at sixteen and 2,509 at thirty-two. The floating-point expression on this platform returned one below the rational result on 457 inputs and one above on 1,269. These counts describe a stress test of the exact-cutoff contract, deliberately enriched for difficult boundaries. They do not estimate the frequency of either error for a randomly selected modulus. Selection uses the location of floor transitions and imposes no requirement that a composite survive the early base tests. It therefore supplies sensitivity to endpoint errors without establishing sensitivity to endpoint-caused misclassification. Implementations of the system logarithm can also differ. The archive supplies the level, both adjacent integers and their floors so a reader can reproduce the comparisons on another platform.

\subsection*{Three odd inputs on opposite sides of the cutoff}
Write $x(n)=2(\ln n)^2$ and let $j$ denote the nearby integer level. The sign of $x(n)-j$ determines whether the base $j$ belongs to the schedule. Table~\ref{tab:odd-cutoff} compares that signed gap with the floor returned by the Mac's floating-point expression. The executable Lean survey and the rational Python adapter first resolved all three floors at 32 terms. For the displayed decimal gaps we evaluated the rational enclosure again at 64 terms and rounded its endpoints.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrrrr@{}}\toprule
Odd input $n$ & $j$ & $x(n)-j$ (approx.) & Exact floor & Mac floor\\\midrule
96,685,482,341,217 & 2,074 & $+3.2463\times10^{-14}$ & 2,074 & 2,073\\
8,569,357,659,484,690,477 & 3,801 & $+2.3279\times10^{-19}$ & 3,801 & 3,801\\
13,372,804,019,132,971,549 & 3,879 & $-3.9112\times10^{-20}$ & 3,878 & 3,879\\\bottomrule
\end{tabular}
\caption{Exact and floating-point endpoints for three odd inputs. Signed distance is $2(\ln n)^2-j$. Its sign locates the input on one side of the integer level $j$. The Mac column evaluates \code{int(2*math.log(n)**2)}. The exact column is the floor specified by the Miller bound.}\label{tab:odd-cutoff}
\end{table}

For each of the 3,935 positive integer levels we took the first odd input at or above the transition and the last odd input below it, restricted to $2\le n\le2^{64}$. Monotonicity of $x$ makes these the only odd inputs that can minimize the distance on their respective sides for that level. Ranking the gaps at 78 decimal digits selected the second row as the closest odd approach from above and the third row as the closest from below. The latter was also the closest overall. The larger positive gap in the first row still produced the more consequential arithmetic error because it removed a base from the required schedule. The second row retained the required endpoint, and the third would incur an extra base test in a scan that reached its endpoint. These observations concern the cutoff. In the first row, base two already witnesses compositeness.
\src{\hypertarget{ev-start-133}{}The \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/de62e596b4265f8d9f9d501cb0caedad2194e478/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/executable-miller/receipts-AdaptivePrecision/transition-map.csv}{transition map} gives the certified adjacent integers. The \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/de62e596b4265f8d9f9d501cb0caedad2194e478/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/executable-miller/receipts-UnlimitedCutoff/unlimited-survey.stdout}{executable Lean output} records each exact floor and its first resolving precision.\hypertarget{ev-end-133}{}}

\section{When a single binary64 rounding changes the last base}\label{sec:binary64-count}
Even a perfectly rounded value of $x(n)=2(\ln n)^2$ can give the wrong integer cutoff when a program takes its floor. Consider the first affected odd input, $n=39{,}093{,}006{,}657{,}469$. The exact value is just below 1,959. Its nearest binary64 value is 1,959 itself, so taking the floor gives 1,959 where the reference gives 1,958. The first affected input of either parity is $7{,}327{,}287{,}341{,}932$, an even integer at level 1,755. Even inputs bypass the base loop in the primality routine. Both examples concern the arithmetic contract for the cutoff.

For each integer level $j$, let $p_j$ be the immediately preceding binary64 number and $m_j=(p_j+j)/2$. Since $j$ is exactly representable throughout this study, every real number strictly between $m_j$ and $j$ rounds up to $j$. Its exact floor is $j-1$. At a power of two the spacing \emph{below} $j$ is half the spacing above, so the midpoint must use $p_j$. Write $a_j$ for the first integer input in the range with $x(n)>m_j$ and $b_j$ for the first with $x(n)>j$. Strict endpoint checks exclude ties at both thresholds. Monotonicity gives precisely $[a_j,b_j)$ as the affected integer inputs for this level. When both crossings occur at the same input the interval is empty.

Two computations checked the coverage. The first located each crossing with decimal logarithm enclosures. A separate integer-arithmetic program verified the inequalities immediately on both sides of every crossing. It wrote $n=2^k u$ with $1\le u<2$ and bounded $\ln u$ using the first 64 terms of the positive series for $2\operatorname{atanh}((u-1)/(u+1))$. The same series at $1/3$ encloses $\ln 2$. With $0\le t\le1/3$, the omitted tail is bounded by $2t^{129}/(129(1-t^2))$. Rounding outwards on a 192-bit fixed-point scale preserves the enclosures through squaring. The checker validated the disjoint intervals across all 3,935 levels and verified that $x(2^{64})$ stays below the next rounding midpoint.

Summing the lengths of the 1,748 nonempty intervals gives \textbf{4,185,541 integer inputs} in $2\le n\le2^{64}$ on which ideal final rounding raises the floor by one. Of these, \textbf{2,092,750 are odd}. The widest interval occurs at level 3,935 and contains 23,524 consecutive integers. These totals cover the full domain by monotonicity and integer-checked boundary inequalities. The verification is an external finite computation. The Lean receipts in this chapter apply to the reference floors on the recorded survey inputs.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrrrr@{}}\toprule
& \multicolumn{3}{c}{Mac expression relative to the exact floor} & \\
Ideal final rounding & One low & Exact & One high & Total\\\midrule
Exact & 457 & 5,601 & 48 & 6,106\\
One high & 0 & 527 & 1,221 & 1,748\\\midrule
Total & 457 & 6,128 & 1,269 & 7,854\\\bottomrule
\end{tabular}
\caption{Two ways to compute the endpoint on the same 7,854 stress inputs. Each entry counts distinct integers. The ideal calculation rounds the exact real value once to nearest binary64 and then takes its floor. The tested Mac expression evaluates the logarithm and arithmetic in floating point. Rows and columns use the recorded Lean floors as their reference.}\label{tab:binary64-pair}
\end{table}

Table~\ref{tab:binary64-pair} shows why the direction of error matters. Ideal final rounding can admit one extra base. The Mac expression omitted the final base on 457 survey inputs. On 527 inputs it happened to return the exact floor where ideal final rounding was high. A cutoff discrepancy affects the verdict only if it changes which witness the scan finds. The shipped rational cutoff avoids both rounding paths.

The absolute distances in Table~\ref{tab:odd-cutoff} also reflect the shrinking step $x(n+1)-x(n)$. After scaling by the local step, the closest endpoint among the 3,933 levels whose first crossing is at $n\ge4$ is $25{,}115{,}272{,}447{,}804$, about $4.27\times10^{-6}$ of a step below level 1,904. The next integer is the first above it.
\src{\hypertarget{ev-start-134}{}The companion directory \code{manuscript/evidence/cutoff-and-paging/} includes the per-level intervals, the integer checker and its receipt. The paired comparison uses the archived transition map and Lean survey output cited under Table~\ref{tab:odd-cutoff}. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/cutoff-and-paging/binary64-error-intervals.csv}{\nolinkurl{binary64-error-intervals.csv}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/cutoff-and-paging/check_intervals.py}{\nolinkurl{check_intervals.py}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/cutoff-and-paging/integer-check.json}{\nolinkurl{integer-check.json}}.\hypertarget{ev-end-134}{}}

\section{Did a changed endpoint change the decision?}\label{sec:cutoff-verdicts}
Endpoint accuracy and primality classification can be measured on the same inputs. For each distinct integer in the saved 7,854-row Lean transition survey, we compared its certified floor with \code{int(2*math.log(n)**2)} on Darwin arm64. Where the floors differed we ran both inclusive schedules using the same strong-witness loop. Inputs below three or even took their ordinary early branches. For an odd input the first failing base determines the decision; an input that passes every admitted base returns true. Keeping the loop fixed isolates the effect of changing only the upper endpoint.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}Xr@{}}\toprule
Outcome among inputs with differing endpoints & Inputs\\\midrule
Even; decision made before the base scan & 874\\
Odd; both scans found a witness at base 2 & 811\\
Odd; all bases in both scans passed & 41\\\midrule
Total & 1,726\\\bottomrule
\end{tabularx}
\caption{Classifications on the 457 downward and 1,269 upward cutoff errors. Neither direction changed a Boolean decision on these inputs. The rows explain why decision agreement does not detect the endpoint errors in this corpus.}\label{tab:cutoff-verdicts}\end{table}
The other 6,128 inputs have identical schedules. All 1,726 classifications on differing schedules agreed with \code{sympy.isprime} in SymPy 1.13.3. This is a computational cross-check on selected transition neighbors. Among the changed schedules, 874 inputs exit by parity, 811 are rejected at base two, and the remaining 41 pass both complete scans. No observed decision depends on a witness near the changed endpoint. Thus zero verdict changes does not validate the floating-point cutoff or test whether another composite requires an omitted late base. The measured errors already violate the exact-endpoint contract. The full-domain figure of 4,185,541 in Section~\ref{sec:binary64-count} concerns a different rounding operation and counts changed floors. The verdict experiment does not extend to every integer through $2^{64}$. In particular, at 96,685,482,341,217 the omitted endpoint 2,074 violates the prescribed schedule, but the scan has already stopped at base two.
\src{\hypertarget{ev-start-135}{}Run \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/check_cutoff_verdicts.py}{\nolinkurl{check_cutoff_verdicts.py}} on \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/unlimited-survey.stdout}{\nolinkurl{unlimited-survey.stdout}} in \code{manuscript/evidence/}. The \code{--oracle} option repeats the SymPy comparison. The companion JSON records the survey digest, operating system, Python version and counts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/receipts/cutoffs.json}{\nolinkurl{cutoffs.json}}.\hypertarget{ev-end-135}{}}

\section{What a pass at one base establishes}
Chapter~\ref{ch:executable-miller} relates repeated squaring in Lean to the pinned Miller predicate at every odd modulus greater than one. An executable Lean command now exposes the base predicate, the cutoff and the full exact-mode decision. The Python implementation agrees with the verified arithmetic loop on 16,319 tested pairs. The quantified equivalence covers the Lean definitions. Executing Python adds a runtime, input checks and a separately written implementation which we assessed by differential tests.

Nineteen named base cases isolate the behavior at the boundary of the interface. The Python base routine admits $1\le a<n$ at odd $n>1$. Out-of-range representatives, including zero, $n$, $n+1$ and $2n$, are rejected at entry. At $n=9$ the valid representatives $1$ and $8$ both pass a single base despite the composite modulus. At $n=2{,}047$, base two passes and base three supplies a strong witness. These controls give different outcomes for a base test and the completed decision at the same composite. Four invalid input types and four direct Lean command-line calls exercised the parsing and error paths. Nine full Python calls were traced at the arithmetic entry point and compared to their uninstrumented output, including the reported reason, factor or witness.

The complete adapter handles zero and one, returns prime on two and rejects larger even inputs before entering the base loop. The prime 101 exercises both endpoints of the loop, checking every base from two through 42 inclusive. A composite with a factor in the schedule is an especially informative control when earlier bases pass. A deterministic search furnished $5{,}455{,}590{,}801=3\cdot691\cdot1481\cdot1777$. It passes the strong test at two. At the next base the outer gcd guard returns the factor three. The trace records exactly one invocation of the strong test, at two. Thus this run reached the guard while the candidate remained live and terminated there with an independently checkable factor.

\section{Why fixed precision eventually runs out}
Safe rounding and totality are different requirements. A successful exact-mode result needs the lower and upper rational endpoints to yield the same integer floor. The default schedule doubles from eight through 1,024 terms. At exhaustion it reports unresolved precision. We can prove an infinite class of failures for this specific schedule, even though every tested transition through $2^{64}$ resolves by 32 terms.

Write $k=\lfloor\log_2 n\rfloor$. Range reduction expresses $\ln n=k\ln 2+\ln(n/2^k)$. The enclosure for $\ln 2$ uses the argument $1/3$ of the inverse hyperbolic tangent series. If $L_m$ and $U_m$ denote its endpoints after $m$ terms, define $C_m=2(U_m^2-L_m^2)$. The full squared enclosure has width at least $k^2C_m$ because the omitted normalization contributions and cross terms are nonnegative. For $m\ge1$, its first term gives $L_m\ge2/3$, and the implemented remainder bound at $1/3$ simplifies to $3/[4(2m+1)9^m]$. Expanding the square gives
\[
 C_m \ge \frac{2}{(2m+1)9^m}.
\]
At $k\ge33\cdot3^{1024}$ this implies width at least one at every scheduled precision. The rational floors must then differ. The Lean theorem proves that every odd $n>2$ satisfying this bit-exponent threshold returns the unresolved result. This threshold is sufficient. It measures the exponent $k$, rather than $n$, and says little about the smallest input at which the full schedule fails. The derivation uses no primality premise.

We investigated the lower bound at manageable scales using exact integers and fractions. For the coefficient $C_m$ itself, the first integer $k$ satisfying $k^2C_m\ge1$ is 18,760 at eight terms and 171,484,033 at sixteen terms. The archived integer square-root calculation checks both inequalities at adjacent $k$ for every listed precision. On $n=2^{18759}$ even a width below one already straddles a floor. At $n=2^{18760}$ the width criterion alone suffices to force failure of eight terms. These are direct cutoff calls, which exercise rounding even at an input that the full adapter would classify by parity. The experiment also includes the adjacent odd integers.

\section{Choosing an executable contract}
With unlimited precision the two rational logarithm endpoints converge to $\ln n$ at each fixed input. The checked convergence proof squeezes the measured remainder between zero and a geometric sequence. Squaring the nonnegative endpoints preserves convergence to the target. If the target is strictly above its own integer floor, a neighborhood of the target lies inside a single floor interval, so every sufficiently large precision returns that floor. The strict lower gap is an explicit premise of this replay. This argument supplies neither a uniform precision cap nor a worst-case runtime for an unbounded search.

The existing conservative mode takes the square of the binary length as an integer upper bound on the required base range. Its separately checked Lean arithmetic model returns a Boolean at every natural input and, under the Bach witness bound, accepts exactly the primes. It may check additional bases. A caller selecting exact mode receives the certified floor or the explicit unresolved outcome. The distinction matters for interpreting claims about totality, base counts and complexity.

The precision export contains nine named proof roots and exactly the three standard axiom declarations. The corpus includes the signed difference from floating point for individual calculations through the supplied replay scripts. The checker receipts bind the quantified proofs to their serialized bytes. The executable tests bind observed Python behavior to the recorded source digest and individual inputs. Each answers a different part of the implementation question.

The third stream occupies 164,681,926 bytes. Stock Lean accepted it in 23.37 seconds. Con-ron accepted 28,806 declarations in 24.46 seconds. Both post-check digests matched the export digest \nolinkurl{d3bd3f91c710582612bded0ad1e6b74fc4c7c483292d7eca17486ba3b7353eef}.
\chapter{Can exact cutoff selection always terminate?}\label{ch:unlimited-cutoff}

A bounded precision budget and a certified floor both serve useful engineering purposes. Chapter~\ref{ch:w05-boundaries} demonstrated that the present eight-attempt interface cannot supply an exact answer on all inputs. It left a narrower mathematical question. If the input is fixed and we keep doubling the number of rational terms, must the two floors eventually agree? Endpoint convergence by itself does not answer this question at an integer. For example, lower approximations can approach an integer from below at every finite stage. We therefore need information about the value being approximated as well as about the algorithm.
This is a termination theorem about a real-to-integer computation. An enclosing interval can shrink indefinitely while straddling an integer equal to the target. The analytic step below excludes precisely that obstruction for $n\ge2$. No subgroup bound is needed until the resulting integer controls the primality test.

\section{Excluding the integer boundary}\label{sec:cutoff-nonintegrality}
We prove the strict inequality
\[
 \lfloor 2(\ln n)^2\rfloor < 2(\ln n)^2 \qquad(n\in\mathbb N,\ n\ge2).
\]
The logarithm is real. If $2(\ln n)^2=m$ were an integer, $\ln n$
would be a nonzero algebraic root of $2X^2-m$. Hermite--Lindemann then
makes its exponential $n$ transcendental, contradicting $n\in\mathbb N$
\cite{hermite-lindemann}. The formal construction below uses the Mathlib
estimate \code{LindemannWeierstrass.exp_polynomial_approx} directly. The
same lemma is used in the Lean 4.36 arithmetic development and the
Lean 4.35 integrated proof at their respective Mathlib pins
\cite{mathlib-lindemann}. The construction connects the pointwise
nonintegrality result to termination of the executable cutoff procedure.

Suppose for contradiction that $2(\ln n)^2=m$ is an integer. Set $x=2\ln n$, $d=2m$ and $q=n^2$. Then $x^2=d>0$, $e^x=q$ and $e^{-x}=1/q$. The conjugate arguments $x$ and $-x$ are both roots of $f(X)=X^2-d$, an integer polynomial with nonzero constant term. The pinned analytic lemma supplies a real constant $c$. For each sufficiently large prime $p$ it gives an integer $z$ with $p\nmid z$ and a polynomial $g$ with integer coefficients. At both roots $r$ it bounds
\[
 |ze^r-pg(r)|\le c^p/(p-1)! .
\]
The same $z$ and $g$ work at both roots. This simultaneity is essential to the following integer argument.

The sum $s=g(x)+g(-x)$ is an integer. Odd powers cancel in pairs, while an even power $x^{2j}$ equals $d^j$. The checked proof formalizes this observation by additive induction over integer monomials. Add the two exponential approximations and multiply by $q$ to obtain the integer
\[
 T=z(q^2+1)-pq s.
\]
Choose $p>q^2+1$. Its residue class modulo $p$ gives $T\ne0$, since both $z$ and $q^2+1$ are nonzero modulo $p$. It follows that $|T|\ge1$. The triangle inequality applied to the same two approximations gives $|T|\le2q c^p/(p-1)!$. Factorial growth drives the upper bound below one for a sufficiently large prime. This contradiction excludes the proposed integer value. The argument establishes strict separation at each individual input and leaves its numerical size unspecified.

The nonintegrality lemma connects a mathematical property of the real
logarithm to an operational property of the program. Convergence of the
rational endpoints becomes a terminating integer calculation because the
target lies strictly inside one floor interval. The proof therefore removes
a logical obstruction to totality without supplying a uniform quantitative
separation estimate.

\section{From a strict gap to a terminating program}\label{sec:cutoff-totality}
For fixed $n$, both squared rational endpoints converge to $2(\ln n)^2$. Strict separation from the lower integer, together with the defining strict upper inequality for the floor, puts the target inside one open unit interval. Thus beyond some input-dependent term count, both endpoint floors equal the true floor. The sequence $8,16,32,\ldots$ eventually exceeds that count. These deductions yield an existence proof for a successful trial on the doubling schedule.

The executable uses a decidable predicate on natural trial indices. At index $j$ it runs the actual rational series accumulator with $8\cdot2^j$ terms, checking whether the endpoint floors agree. Lean's \code{Nat.find} uses a well-founded search and returns the first successful index. The mathematical existence proof justifies termination and is erased during execution. No transcendental numerical oracle is called by this search. The certificate proves that every earlier trial returned unresolved and that the selected rational floor equals the exact real floor. The implementation evaluates the chosen trial again to retrieve its value, so it incurs a second computation at that precision.

This produces a separate executable Lean reference. Its exact-cutoff theorem holds for every $n\ge2$ without a witness-bound hypothesis. Substituting the returned integer into the verified inclusive base loop yields a Boolean Miller decision at every natural input. The theorem characterizing that decision as primality explicitly takes the Bach witness bound as an argument. These are different mathematical statements. The cutoff proof supplies termination and exactness independently of the number-theoretic premise used by the primality criterion.

The default Python program continues to expose a finite budget and may signal exhaustion. The new Lean program supplies a reference for an alternative unbounded policy. Both are useful when designing a caller that must decide whether to wait, return an explicit failure, or choose the separately supported conservative mode. Mathematical termination in unbounded arithmetic is compatible with excessive time or memory on a finite machine. No quantitative separation estimate or worst-case polynomial-time bound for this particular exact-floor implementation follows from the proof.
One modular exponentiation for an initial power followed by at most $s$ modular squarings bounds the work for one admitted base in terms of the input bit length. Summing over the inclusive base schedule accounts for the modular work. Exact cutoff selection also pays for the input-dependent refinement of rational logarithm enclosures. The termination argument gives a finite resolving stage for each input and supplies no uniform precision or running-time bound for that refinement.

On 7,854 boundary inputs the alternative executable reproduced the entire recorded sequence of input, first resolving precision and certified floor. Its classifications on 517 selected inputs agreed with the shipped Python program and independent trial division, including 98 primes. These observations check compiled execution on a finite corpus. The kernel theorem treats every input of the specified type.

The separate six-root export occupies 265,804,673 bytes. Stock Lean accepted the stream in 41.87 seconds using 0.446 GiB peak resident. Con-ron accepted 42,943 declarations in 28.91 seconds using 0.790 GiB peak resident. The axiom inventory contains the three standard axioms. The two post-check hashes equal \nolinkurl{cde003c86ed230781afe65e087043c6f7b1c1e24b0b9b604f42a8713bc588b43}.
\chapter{A reader's challenge to the Bach and Miller statements}\label{ch:mathlib-challenge}

Moving from an arbitrary positive residue to a unit changes Bach's bound. Changing the range of Miller's squaring rounds changes the expression a checker is asked to compare. A referee should be able to inspect both choices without first reading the finite checker, the analytic provider or the compression code. Kernel acceptance of a theorem and correspondence between its statement and the paper's claim answer different questions.
\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XXX@{}}\toprule
Method & Question & Interpretation\\\midrule
Compare mode & Does the solution justify the separately written challenge? & Full two-root con-ron comparison justified both named statements.\\
Lean equivalence theorem & Can two expressions define the same eligible witnesses? & The strict and weak cutoffs agree for integer witnesses at the nonintegral threshold in the proved domain.\\
Counterexample & Does an explicit input falsify the altered universal claim? & $q=3$ refutes the Bach coefficient 1. $n=9$ refutes the Miller coefficient $1/4$.\\
\bottomrule\end{tabularx}
\caption{The research team wrote the challenge separately from its solution wrapper. The second checker has an independent implementation. These are two distinct sources of independence.}\label{tab:semantics}\end{table}

\section{What the challenge imports}
The closed challenge is built from three Mathlib imports covering modular arithmetic, natural-number factorization and the real logarithm. We placed their pinned package graph on the Lean path and excluded every research package from the challenge environment. A separate conditional challenge imports the Mathlib definition of a Dirichlet $L$-function and writes out the premise. We wrote the challenge with the published signatures in view and retained the names by which the archived exports refer to the bound definitions. Its import environment is independent of the solution. The separately expressed equivalences below test the interpretation of those names. Under these names the challenge supplies full definitions using Mathlib terms. The two declarations at which a proof is requested have deliberate holes in the challenge alone. The verifier compares their types to the declarations carrying proofs in the solution and recursively compares the definitions on which those types depend.

For Bach, the modulus $q$ is a nonzero natural number. For every proper subgroup $H$ of $(\mathbb Z/q\mathbb Z)^\times$, the witness is a unit $u$ outside $H$ with canonical residue
\[
    \mathrm{val}(u)\le 2(\ln q)^2 .
\]
For Miller, $n$ is odd, $n>1$, and $n$ is composite. Write $s=v_2(n-1)$ and $d=(n-1)/2^s$. The conclusion supplies a positive natural $a\le2(\ln n)^2$ which fails the strong probable-prime test. Thus $a^d\ne1\pmod n$ and $a^{2^rd}\ne -1\pmod n$ for every $0\le r<s$. The outer statement imposes no separate coprimality assumption on $a$, and does not explicitly require $a<n$. The executable's guards in Chapter~\ref{ch:executable-miller} belong to a different interface.

For a primality implementation the reader also needs to identify the function being specified. The historical arithmetic challenge introduces the name and type $\mathbb N\to\mathrm{Bool}$; the solution supplies its value. This is a signature-only specification of the function: comparison checks the correctness theorem for the supplied definition, but does not compare that definition with an independently written executable algorithm or exact-cutoff schedule. Chapters~\ref{ch:executable-miller} and~\ref{ch:unlimited-cutoff} give the defining branches, the proof relating repeated squaring to the pinned witness predicate, and the terminating rational refinement. These source and proof records identify which algorithm has the proved behavior. The kernel acceptance of the actual solution and the narrower scope of the separate challenge are distinct facts. The later \hyperref[sec:arithmetic-body-controls]{verification update} combines arithmetic specifications and definition matching in a single six-theorem comparison.

\section{Independent formulations of the same claims}
We wrote three equivalences in Lean. The first reformulates the subgroup witness as an ordinary positive integer $a<q$, coprime to $q$, satisfying the integer floor bound and representing a unit outside $H$. In one direction a coprime representative gives a unit by Mathlib's \code{ZMod.unitOfCoprime}. In the other direction the canonical residue of a unit is already coprime to the modulus and strictly below it. A zero witness forces $q=1$ by coprimality, but then the unit group is trivial and its unique unit belongs to every subgroup. Passing between the real bound and its floor is valid because the residue is an integer.

The second equivalence states that the units at or below the integer cutoff generate the entire unit group. If every such unit lies in a proper subgroup, their generated subgroup lies there as well. Conversely, if the subgroup they generate is proper, the witness supplied for that subgroup is a small unit outside a subgroup that already contains all small units. This is an independent description of the \emph{conclusion}. The pinned predicate \code{LLS.Good2} is a sufficient intermediate certificate with a disjunction. Its generation branch certifies a bounded set of units directly. Its analytic branch supplies one of two positive budget inequalities. The pinned lemma \code{LLS.bach_of_good2} combines that branch with Dirichlet nonvanishing to obtain a witness.

The third equivalence explicitly negates the strong test, changes the real bound to an integer floor, and requires every squaring round strictly before $s$ to fail. Each equivalence relates two propositions. Proofs of the equivalences alone establish no existential number-theoretic bound. Comparison against the actual application declarations supplies the connection to the earlier mathematical work.

\section{Comparing the released records}
The conditional comparison uses the Lake comparator shipped with Lean 4.36.0 at revision \code{611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9}~\cite{lake-compare}. Its \code{compareAt} routine compares parsed constant records for named targets, then follows constants used in their types. The test uses structural equality on those records. Kernel replay performs its own definitional-equality checks. The invocation also audits the solution's axiom dependencies. A separate export scanner records which named proof bodies are present and binds the inventory to the stream digest. The two inputs are frozen exports. The macOS toolchain requires Linux namespaces for its default process sandbox. We retained the failed preflight and ran the documented export-only invocation under the host's existing environment. Lake flags the missing Linux sandbox. The local conditional and reader experiments overlapped in time. Their wall times are observations of these runs and do not isolate checker performance. This path processes existing data files and does not build a submitted Lake project.

For the discharged applications we reconstructed the original byte stream while hashing every byte. From that same stream we retained a subset of records for statement comparison. A selector builds a candidate index from the independent challenge and copies whole original records with unchanged identifiers and in their original order. The selection may include extra expressions because it uses fingerprints and ignores binder labels. The official Lean parser and Lake comparison function make the equality checks on the records themselves. A missing necessary record can cause the comparison to fail. The full-stream SHA-256 binds the selection to the independent kernel receipt in Chapter~\ref{ch:standard}.

The original exporter selected the two requested theorems. The first comparison requested all 26 primitive targets listed by Lake and stopped at \code{String.mk}. The inventory of the comparison view identified two absent names, \code{Nat.xor} and \code{String.mk}. We retained the failed preflight and tested the mathematical statement using both theorem names, all three axiom types and the 24 available primitive declarations. The driver submits these targets to \code{Lake.Check.compareAt}. At each named theorem it compares the actual type. It follows constants used by that type, including the bodies of definitions such as \code{Miller.IsStrongProbablePrime}. Two negative controls change one inequality in the independent challenge while retaining the same solution records. The full-proof kernel disposition and the statement-comparison disposition have separate receipts. For a new full Linux Lake comparison the reproduction guide gives a distinct export command that explicitly seeds the two roots, the axioms and every primitive. Its digest and verdict must be recorded separately.

\section{What a rejected change tells a referee}
A rejected variant shows that the comparison inspected a particular expression. Whether the changed expression selects different mathematical witnesses requires a separate argument. The first two mutations illustrate this distinction. For Bach at constant two, every candidate has an integral residue. The nonintegrality result from the exact-cutoff experiment implies that strict and weak comparison with $2(\ln q)^2$ select exactly the same residues for $q\ge2$. For $q=1$ the unit group has no proper subgroup. We replayed the argument for the strict version in a Mathlib-only environment. The strict and weak Bach propositions are logically equivalent, although Lake distinguishes their definitions.

For Miller the extra index $r=s$ would test $a^{n-1}=-1\pmod n$. This congruence is impossible for every odd $n>1$ and every base. To see why, suppose it holds. For any prime $p\mid n$ write $p-1=2^t v$ with $v$ odd, and put $s=v_2(n-1)$. Reduction modulo $p$ makes $a$ nonzero. If $t\le s$, then $(n-1)v$ is a multiple of $p-1$. Fermat's theorem gives $a^{(n-1)v}=1\pmod p$, while raising the proposed terminal congruence to the odd power $v$ gives $-1\pmod p$. The prime $p$ is odd, so these values differ. It follows that every prime factor of $n$ is $1$ modulo $2^{s+1}$. Multiplying the prime factors with their multiplicities gives $n\equiv1\pmod{2^{s+1}}$, contradicting the definition of $s$. The formal proof implements the last step by multiplicative induction. Consequently an extra terminal round cannot change the strong-test verdict on this domain. Exact correspondence to the pinned loop still matters for the program and its operation count.

We also tested changes with concrete differences in witness eligibility. In the Bach variant a positive residue may lie outside the image of the subgroup even when it is a nonunit. At modulus six and the identity subgroup, residue two qualifies under that variant. All positive coprime representatives below five are the identity, and five is the least unit outside it. This example distinguishes witness sets. Both versions can still have a witness under the stated constant at this modulus. In the Miller variant we removed the last \emph{permitted} round. For $n=15$ and $a=14$, $s=1$, $d=7$, and $14^7\equiv-1\not\equiv1\pmod{15}$. The original predicate accepts the base in round zero. Omitting that round rejects it. The two examples distinguish behavior at the level actually tested.

\section{Testing the discharge at each theorem separately}
The same name can be used for a theorem that takes a premise and for one that supplies it internally. To test which was archived we restored the full Dirichlet nonvanishing premise on the challenge side, first for Bach alone and then for Miller alone. The other target and the original solution records stayed fixed. These controls request the comparator's root-type diagnostic, which is distinct from the transitive definition diagnostics in the four mathematical mutations. Direct inspection of each original proof term supplies a complementary observation about how its premise was filled.

\subsection{The complete two-file comparison}
The Iowa command supplies the independently authored Mathlib challenge as the first file and the entire archived two-root solution as the second file. The pinned implementation verifies the solution first, then checks the challenge in the same expression store. When a challenge declaration uses the specification placeholder, the checker requires a verified declaration in the solution with its name and type and checks the declarations on which that type depends. A successful summary counts the challenge records, the justified obligations and the solution records separately. The two following lines identify the mathematical obligations by name. We retain all three counts and the raw names, as well as both input hashes. This interpretation follows the upstream implementation at revision \code{3f22699b8fd3}. \href{https://github.com/leanprover/con-ron/blob/3f22699b8fd370f97fa9a784f7df7c5decf8e100/crates/con-ron/src/compare.rs}{Upstream comparison driver.}

\section{Results and interpretation}
The two closed types passed the pinned Lake statement-comparison function. The input contained 62,113,469,673 bytes with full-stream digest \nolinkurl{622184b4e2dd53b619a7d1ad1e0e6f50b833fafac08a4586c22254d2599d5717}. The final comparison view occupied 70,828,656 bytes. Its digest was \nolinkurl{73b920fa7b0c9c62cc3b5dd23f6e1e5955f0325f0d2d33839663fa9ad1f33a4e}. Both proof records retained their original type and proof identifiers. Decoding the stored proof terms identified the applications of \code{FM06.FinalFinite.bach} and \code{FM06.FinalFinite.miller} to \code{LFunction_ne_zero_of_half_lt_re}. Lake rejected all six negative controls. Restoring the Dirichlet premise to either theorem in isolation produced a mismatch at that exact named conclusion. Both Bach definition changes were localized to the subgroup bound definition, and both Miller definition changes were localized to the strong probable-prime definition. The comparator identified these expression changes even if the names of the final results remained unchanged.

The original-record comparison covered both named conclusions, every definition reached from their types, the three axiom types and the 24 available primitives. A second comparison used a separate export of the pinned Lean core to examine all 26 primitive targets. All 587 overlapping declarations had equal parsed constant information. The supplement added only \code{Nat.xor}, \code{String.mk} and its auxiliary proof \code{String.mk._proof_1}. The full list passed in that environment. The raw original and supplemented results are recorded separately.

At 09:23:50 UTC on 5 December the macOS conditional comparison had finished its statement and axiom checks and entered stock default-kernel replay. The saved interim observation recorded no verdict at that time. The terminal receipt for the same challenge and solution records exit~0 and both acceptance messages. Lake used pre-exported inputs with its Linux process sandbox explicitly disabled on macOS. That setting describes the isolation of the invocation. The comparison still checked the requested types, allowed axioms and primitives, and the stock kernel checked the solution.

The Mathlib challenge occupies 356,424,844 bytes (SHA-256 \nolinkurl{64d90ba6afb361c722ab97b35a0866007917a1825a043752bcc9b75bfee04b86}). The solution occupies 1,010,031,522 bytes (SHA-256 \nolinkurl{9e86e87cf9da083cc19bd4439a3028dcbfc94f916127bbfda9d58a97f09ea91f}). Source-built \code{con-ron --verified} separately accepted all 347,894 declarations of this solution in proof-only mode and returned its original digest. The two processes overlapped, so their wall times do not give a matched performance comparison.

The roots \code{FM06.FinalFinite.bach} and \code{FM06.FinalFinite.miller} each accept \code{Erdos985.DirichletLNonvanishingRightOfHalf} as an argument. The permitted axioms were \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The logical premise appears in the type, independently of this axiom inventory. Discharging it changes the proof object and the obligations of a checker. Table~\ref{tab:artifact-modes} records which checker answered which question.

\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XrrX@{}}\toprule
Artifact & Bytes & Stock Lean & con-ron (\code{--verified})\\\midrule
Provider source tree & \multicolumn{3}{l@{}}{149,396 Lean files at the pinned revision (Section~\ref{case:2})}\\
Original LLS conditional pair & 598,805,484 & Accepted & Declined native axiom\\
Interrupted 25-root exports (each) & 2,417,868,800 & \multicolumn{2}{l@{}}{24 complete roots, final root incomplete}\\
FM-06 certified conditional pair & 1,010,030,680 & Accepted & Proof accepted (347,891)\\
Conditional Mathlib solution & 1,010,031,522 & Compared\rlap{$^{*}$} & Proof accepted (347,894)\\
Full Iowa provider & 61,614,167,571 & No verdict & Proof accepted (1,483,048)\\
Discharged Iowa pair & 62,113,469,673 & No verdict & Proof and comparison accepted (1,758,793)\\
Linked primality candidate & 62,119,065,622 & No verdict & No verdict\\\bottomrule
\end{tabularx}
\caption{Checker mode and identity of the solution stream. Counts in parentheses are accepted declarations. $^{*}$Lake matched the conditional specifications and the stock kernel accepted the solution. The earlier direct export and the Mathlib solution differ by 842 bytes; each has its own pair of receipts.}\label{tab:artifact-modes}
\end{table}

The independent formulations produced a separate 71,550,675-byte proof stream. Stock Lean accepted it and con-ron (\code{--verified}) accepted 16,177 declarations. The elaborated equivalences report the three standard axioms. Both checkers returned the original digest \nolinkurl{31abcdafcbf8519c17d533f9ad30ccc6e5609652e44f93d7e6ad6ed7105678b2}.

The Miller endpoint analysis and concrete domain controls produced a 40,169,265-byte export. Stock Lean accepted it and con-ron (\code{--verified}) accepted 9,729 declarations. Its SHA-256 was \nolinkurl{27c1a4382a50c909368cf14dd2e863fad87611a4302ae43f9b8f099c83b51b16}.

The strict Bach cutoff equivalence produced a 221,922,951-byte export. Stock Lean accepted it and con-ron (\code{--verified}) accepted 37,673 declarations. Its SHA-256 was \nolinkurl{de3ffa9c12c52d836502bbbd6cd148dc5a93e3bf2a762fb3dc47385af03c5669}.

The final comparison counted 15,997 challenge declarations, 2 justified obligations, and 1,758,793 accepted solution declarations.
The source-built con-ron (\code{--verified}) then read the entire archived two-root solution and the independent challenge together in compare mode. It justified both requested theorems and returned exit zero in 30.66 minutes. The post-run hashes reproduced both inputs.
 The child process peaked at 41.93 GiB resident and accumulated 104.04 CPU minutes. The monitor saw at most 4 simultaneously open process descriptors across 60 checker samples, with a soft limit of 1048576. Minimum observed free disk space over the monitoring interval was 23.92 GiB.
\section{Counterexamples and concrete witnesses}
\label{sec:fm06mutationinstances}
Changing a theorem can cause a comparison to fail even when the two propositions are mathematically equivalent. Our earlier strict-inequality and terminal-round experiments illustrated that distinction. Here the controls address a different question. Can one exhibit an input at which a modified universal statement is false, and exhibit witnesses for the original conclusion at named inputs? Each counterexample below is a proof of the negation of the modified statement. Removing a hypothesis or shrinking an existential witness budget strengthens the assertion one would have to prove.

\paragraph{The subgroup and the coefficient in Bach's bound.}
Take $q=3$. Its unit group consists of the residues $1$ and $2$. For the identity subgroup the least outside representative is $2$. Halving the published coefficient $2$ gives $c=1$. Since $3<4$ and $\log 2<0.7$, we have $0<\log 3<1.4$ and $(\log 3)^2<1.96<2$. A separate control uses the still smaller coefficient $1/2$. Thus the subgroup is proper and the changed assertion fails at this input. For the original coefficient the residue $2$ qualifies, since $e<3$ gives $\log 3>1$. The matching positive control uses the same modulus and subgroup. Dropping the properness hypothesis gives a second, independent contradiction at $q=3$. Set $H$ equal to the whole unit group. Every candidate belongs to $H$, for every real coefficient. A universal coefficient for the unit-only statement must therefore be at least $2/(\log 3)^2$. This necessary condition follows from one proper subgroup. Section~\ref{sec:bach-followup} gives the evidence for a separate analytic argument covering all moduli under ERH. The corresponding sharp-constant question for the nonunit-allowed statement has a different witness domain.

\paragraph{A small Miller coefficient.}
At $n=9$, the coefficient $1/4$ gives a bound less than $2$. Indeed $9<16$ and $\log 2<0.7$ give $\log 9<2.8$ and $\tfrac14\log^2 9<1.96$. Base $1$ passes the strong probable-prime predicate, so no positive admissible base witnesses compositeness. The proof quantifies over every possible natural base before deriving this contradiction. The coefficient $1/4$ is one eighth of the published coefficient $2$. A separate implementation control uses coefficient $1/2$, one quarter of the published value. A sieve enumerated all 421,502 odd composite inputs through $10^6$. For $k=\lfloor\log_2 n\rfloor$, the rational estimate $0.69<\log 2$ puts every base through $\lfloor4761k^2/20000\rfloor$ below the proposed half bound. The search found least witness $2$ on 421,456 inputs and least witness $3$ on the other 46. This reproduces a known finite-range phenomenon. Pomerance, Selfridge and Wagstaff tabulated the fixed-base pseudoprimes (\href{https://cr.yp.to/bib/1980/pomerance-pseudo.pdf}{Table~7 and accompanying text}, 1980). Jaeschke records the least simultaneous strong pseudoprimes to bases $2,3$ and to bases $2,3,5$ as $1{,}373{,}653$ and $25{,}326{,}001$ respectively (\emph{Mathematics of Computation} 61, 1993, pp.~915--916, \href{https://cr.yp.to/bib/1993/jaeschke.pdf}{primary paper}). Both endpoints are strict. For coefficient $1$, bases $2$ and $3$ are admissible at every odd composite $n\ge9$. Base $5$ also fits for $n\ge15$; $9$ is already handled by base $2$. The survey checks the implementation in a range where small witnesses are known. Neither these data nor the cited thresholds settle the optimal coefficient, a universal bound with $c=1$ or $c=1/2$, or the location of all possible counterexamples to a smaller coefficient.

\paragraph{Two positive Miller instances.}
For $2047=23\cdot89$, the odd part of $2046$ is $1023$. Base $2$ gives $2^{1023}\equiv1\pmod{2047}$. Base $3$ gives residue $1565$, which is neither permitted endpoint in the sole round. Thus a composite can pass the first base and still have a witness below the bound. The second input is $5{,}455{,}590{,}801=3\cdot691\cdot1481\cdot1777$. Here $n-1=2^4\cdot340{,}974{,}425$. Base $2$ reaches $-1$ at the initial odd power. Base $3$ shares a factor with $n$ and fails the stated mathematical predicate. Its four tested residues are $499{,}511{,}025$, $4{,}302{,}902{,}859$, $3{,}086{,}710{,}566$ and $518{,}108{,}598$. The Python adapter's earlier observed early exit at the gcd guard is consistent with this separate theorem about the mathematical witness. Both Lean instances prove oddness, compositeness, passage at base $2$, and failure at a positive base $3$ within $2\log^2 n$. Computations of the large odd powers use explicit modular squaring steps. The resulting proofs do not depend on the Dirichlet nonvanishing development.

Four additional runs of the pinned Lake comparison rejected the changed Bach coefficient, changed Miller half and quarter coefficients, and removal of properness. The three coefficient changes were localized to their named theorem statements and removal of properness to the subgroup bound definition. The Miller half comparison detects a changed expression even though the finite survey finds no counterexample.

The two export checkers accepted the seven named control theorems on one 154,516,601-byte stream. con-ron (\code{--verified}) counted 27,006 declarations. Its SHA-256 was \nolinkurl{0e12d9abd8ad4804b34cef4b114ca36dec6fa17eab03e55ead0845af4ac54a08}. The accompanying receipt lists each theorem's axiom closure and the commands and timings for both checks.
All coefficients here multiply $(\ln n)^2$ (or $(\ln q)^2$). Relative to the published coefficient 2, the coefficient 1 is half as large and $1/4$ is one eighth as large. The finite Miller search settles neither the universal coefficient-1 assertion nor its optimum.

\src{\hypertarget{ev-start-136}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/mathlib-challenge/BoundStatements.lean}{\nolinkurl{BoundStatements.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/mathlib-challenge/BachHalf.lean}{\nolinkurl{BachHalf.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-iowa-standard/replay/mathlib-challenge/MillerQuarter.lean}{\nolinkurl{MillerQuarter.lean}}.\hypertarget{ev-end-136}{}}

\chapter{From modular inference to a jointly verified primality theorem}\label{ch:closed-primality}

For a positive odd composite integer, Miller's test needs a reason to stop looking for a witness. Chapter~\ref{ch:finite} supplies finite certificates for the subgroup estimate used in that reason. The provider supplies the nonvanishing assertion used on the analytic side. Chapter~\ref{ch:unlimited-cutoff} constructs a terminating reference that computes the required integer cutoff. The experiment in this chapter connects these two branches of the investigation. It also asks how much of the resulting proof can be checked on the machine on which it was assembled.

\section{Which mathematical obligation disappears?}
Write $B_2$ for the unit-subgroup bound with constant two, and $F(n)$ for \code{FM06.LogGap.unlimitedMiller n}. The two available proofs have the following types:
\[
 b:B_2,\qquad r:B_2\longrightarrow\bigl(\forall n:\N,\ F(n)=\mathrm{true}\ \longleftrightarrow\ \operatorname{Prime}(n)\bigr).
\]
The Ankeny and Miller imports give the subgroup estimate different qualified names. Their definitions agree at every real coefficient by reflexivity, as checked in Chapter~\ref{ch:mathlib-challenge}. Modus ponens gives the all-input conclusion at the level of mathematical statements. In the separately assembled candidate stream the proposed proof body binds the integer under test and makes two applications. The first supplies the proof \code{FM06.ProviderReplay.bach} to \code{FM06.LogGap.unlimitedMiller_iff_prime}. The second supplies the input $n$. The candidate declaration \code{FM06.Primality.decidesPrime} has type $(n:\mathrm{Nat})\to(\texttt{FM06.LogGap.unlimitedMiller}\ n=\mathrm{true}\leftrightarrow\texttt{Nat.Prime}\ n)$.

The forward implication rules out acceptance of any composite, including inputs with a base that exposes a common factor. The reverse implication rules out rejection of a prime. Inputs zero and one return false, input two returns true, and every larger even input returns false. Odd inputs reach the repeated-squaring test. For $n\ge 2$ the reference computes $\lfloor 2(\log n)^2\rfloor$ by refining rational enclosures. The termination proof guarantees eventual agreement of the two endpoint floors along the doubling schedule. It supplies no uniform measured bound on the precision or wall time that a particular machine will need. The result concerns the Lean function. The evidence for the separately maintained Python program remains the differential testing of Chapters~12--14.
\begin{table}[htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}XX@{}}\toprule
Construction & Evidence supplied\\\midrule
Iowa proof of $B_2$ & The discharged Bach root passed con-ron comparison with the Mathlib statement.\\
Arithmetic proof of $B_2\to C$ & Stock Lean and con-ron accepted the arithmetic export. The separate comparison identifies the common $B_2$.\\
Logical conclusion $C$ & Modus ponens gives $\forall n,\ F(n)=\mathrm{true}\leftrightarrow\operatorname{Prime}(n)$.\\
Historical linked candidate & The 62,119,065,622-byte linked candidate has no full kernel verdict.\\
\bottomrule\end{tabularx}
\caption{The modular inference and the separate single-stream experiment. The accepted two-root Iowa applications occupy 62,113,469,673 bytes. Section~\ref{sec:short-provider} reports the later joint export.}\label{tab:modus}\end{table}

\section{Checking the common premise}
The modular argument requires the same proposition on both sides. It is not enough for two declarations to have similar names. For a nonzero natural modulus $q$, write $U_q$ for the group of units of $\mathbb{Z}/q\mathbb{Z}$, and $[a]_q$ for a unit's least nonnegative representative. The common proposition is
\[
 B_2:\qquad \forall q>0\ \forall H<U_q\ \exists a\in U_q\setminus H,
       \quad [a]_q\leq 2(\log q)^2 .
\]
Here $H<U_q$ denotes a proper subgroup. The Lean statement uses a natural modulus with a nonzero instance, a subgroup of units unequal to the top subgroup, and the real coercion of the least representative.

For the first premise we use the complete Iowa comparison in Chapter~\ref{ch:mathlib-challenge}. Its independent Mathlib specification defines \code{Ankeny.BachSubgroupBound}. Source-built con-ron justified the proof-bearing Bach theorem against this definition in the two-root solution with SHA-256 beginning \code{622184b4e2dd}. For the second premise we took the very same definition body from the Iowa challenge source. The local challenge imports only Mathlib. It gives the function \code{FM06.LogGap.unlimitedMiller} its interface $\mathbb N\to\mathrm{Bool}$ and asks the archived solution to supply that declaration and prove $B_2\to\forall n,\ F(n)=\mathrm{true}\leftrightarrow n.\mathrm{Prime}$. The solution supplies the terminating reference function at its pinned arithmetic definition. The challenge supplies the subgroup proposition independently; it uses the program by its specified name.

On the 265,790,279-byte exact-bound application control (SHA-256 beginning \code{072ace52e648}), con-ron (\code{--verified}) checked all 42,949 solution declarations and justified both named obligations. Stock Lean had already accepted this same solution. In particular, $B_2$ is a function argument of the arithmetic proof. The challenge's proof hole and its declared function signature create obligations for comparison. They supply no axioms to the proof-bearing solution. This comparison pins the common bound and the correctness interface; the identity of the executable algorithm also depends on the supplied function body and its source record.

We also compared the original 265,804,673-byte arithmetic export (SHA-256 beginning \code{cde003c86ed2}) directly against the same written bound under Miller's declaration name. The comparison justified the arithmetic theorem and its named function and accepted 42,947 solution declarations. The definition text of the bound was identical in the two challenges. The earlier bundled proof-only checker reported 42,943 declarations on this same arithmetic file. We preserve each implementation's count with its command and digest. The exact-bound application control adds a comparison under the Ankeny name used by Iowa, so the inference does not rest on a similarity of names.

A negative control replaced the coefficient $2$ with $1$ in the theorem requested by the challenge. Every other declaration and the proof-bearing solution stayed fixed. con-ron (\code{--verified}) rejected the comparison at the target theorem because its type had changed. This control tests the sensitivity of the interface match. It makes no claim about possible primality bounds with a smaller coefficient.

At the level of propositions, elimination of implication gives
$\forall n,\ F(n)=\mathtt{true}\leftrightarrow\operatorname{Prime}(n)$.
This inference uses the separately checked statements and their identified
interface. It requires neither replay of a 62 GB file nor a new
number-theoretic assumption. Whether a particular linked serialization of
this conclusion type-checks is a separate question. The following sections
record the construction and attempted replay of that historical candidate.
Section~\ref{sec:short-provider} then reports the completed direct build,
export and independent replay of the application theorems in a single
Lean environment using the shorter provider.

\section{Constructing the candidate stream}
The Mac had 24 GiB of installed memory. The archived application export occupies 62,113,469,673 bytes when expanded. We reconstructed it sequentially from its preserved mixed reference, ordered recovery plan and delta, then checked the complete byte count and SHA-256 against the Iowa record. We indexed names, universe levels and declarations as the bytes passed. The expression indices ran consecutively through 1,072,873,500, starting at zero. The record for the discharged Bach theorem has type index 17,567,188 and a stored proof at index 1,072,862,045. These observations establish which object supplies the argument $b$.

A control reconstructed the same prefix with an empty suffix. It returned 62,113,469,673 bytes and SHA-256 \nolinkurl{622184b4e2dd53b619a7d1ad1e0e6f50b833fafac08a4586c22254d2599d5717}, identical to the original discharged Iowa pair. This tests the recovery path on a known input. With zero appended bytes there is no new primality declaration to check. The separate construction below appends an actual proof term and has its own digest and checker status (Table~\ref{tab:artifact-modes}).

We used the earlier 265,804,673-byte arithmetic export as the starting point for the new application term. Its kernel-checked conditional theorem already contains the result type for every $n$. We retained that result type, constructed the two applications, and resolved the named Bach interface to the theorem in the immutable prefix. The linker compares Lean names component by component, preserving the distinction between string and numeric components. It copies previously absent declaration groups and their reachable expression nodes. A partly overlapping inductive group or a new axiom causes the build to stop. A second read of the preserved input computed the digest of the prefix and suffix together.

Two independent invocations of the linker reproduced the suffix and the detailed index audit byte for byte. The extension adds 149 theorem records, 35 definitions and 90,003 expression records. Its 5,595,949 bytes add approximately 0.0090\% to the previous application's size. The resulting 62,119,065,622-byte linked candidate retains the earlier Miller root as well as Bach. A single-root traversal of newly compiled modules may therefore produce different bytes. The full-stream identifier for this experiment is
\begin{center}\small\code{48c75d500cf19b14b90143e69b4e812f724dcb86c6a7fa83790840def4ceaf67}.\end{center}
Its axiom inventory contains \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The inventory describes the declarations in the stream. A kernel verdict must also check that the stored bodies inhabit their declared types when interpreted together.
The Mac elaborated the application source in an environment declaring Bach's bound as an axiom. The complete provider and the terminating reference did not coexist in that build. The published source also gives the import for a future single-environment build with the genuine provider. Reading its export independently gave the same resolved result type and proof body, including the binder and both named constants. The source readback against this interface names Bach as a fourth axiom. The three-axiom count above comes from the linked stream. The type attached to the temporary Bach declaration matched the type read directly from the archived, proof-bearing declaration. We then abstracted that argument explicitly in a separate export. Stock Lean and con-ron (\code{--verified}) both accepted the resulting control. This last check exercises conversion between the exact Ankeny and Miller interfaces. Its explicit premise identifies its scope. Stock Lean accepted the signature-only stream relative to its declared axioms. con-ron (\code{--verified}) declined that stream at the additional Bach axiom (exit~2). Reading only the stock success message would therefore obscure the trust difference between the two inputs. A separate reader then decoded the last theorem directly from the emitted suffix, resolved its numeric names against the frozen prefix index and recovered the same type and proof body as the Lean export.

We read back all 184 physically added declarations and compared their types and bodies to the application template after resolving their names and references. Every declaration matched exactly. We then compared the two inputs to the linker. They share 44,684 named declarations in 42,764 groups. In a strict comparison 43,201 named declarations matched. The other 1,483 belong to 1,413 groups. The independent decoder localized the first differences, in the recursors for the order structures \code{LT} and \code{LE}. Each pair differed only in the label of a lambda binder: one exporter printed \code{le}, the other \code{lt}. Lean represents a bound variable by its distance to the binding site, called a de Bruijn index. Those indices agreed in both records.

We therefore repeated the entire 62,113,469,673-byte comparison after dropping only the printed local names of lambda, universal and let binders. Constant names, binder kinds, indices, universe parameters and declaration data stayed in the comparison. This matched 44,606 of 44,684 shared named declarations. The remaining 78 groups consist of 72 theorems and 6 definitions. A type differs structurally in 61 records and a stored body in 44. These categories overlap. This comparison retained binder annotations and could therefore report a difference even where Lean identifies the two expressions. An independent comparison of declaration metadata with expression pointers erased matched 44,684 names. For a small positive control, both kernels accepted a recursor with only a printed binder label changed. The strict reader detected that edit and the binder-insensitive reader matched it. Replacing a theorem's proof by its type still produced a mismatch and both kernels rejected it. Structural agreement is a check on the composition and supplies no whole-stream kernel verdict. Both full traversals recovered the same SHA-256. Their streaming recovery times, including time waiting for the readers, were 17.9 and 24.4 minutes respectively.

The 90,003 emitted expressions refer directly to 1,608 distinct earlier constants or projection structures, including the discharged Bach theorem. Of the 78 groups that differ in this comparison, one appears directly in the new expressions. Its name is \code{Std.instLawfulBEqOrdOfLawfulOrderOrdOfLawfulOrderBEq}. This count localizes direct use. The kernel may also unfold definitions during type conversion, so a direct-name count cannot certify all transitive dependencies. Reading the actual theorem record from the archived prefix and expanding its type confirmed that its interface agrees with the arithmetic export after local binder renaming. Its stored proof differs at six binder annotations. The arithmetic export records each as default and the archived export records it as implicit. The numeric bound-variable indices at those positions agree.

\subsection{Why equal inputs can yield different serialized binders}
The pinned exporter maintains a table of previously emitted expressions. When an expression compares equal to an earlier entry, it reuses the earlier index. Lean's equality for these table keys ignores binder annotations, although the JSON representation retains them. Consequently the order in which declarations are visited can determine which annotations appear in several later records. The relevant code is the expression table and \code{getIdx} in \href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/LeanExport/Basic.lean}{LeanExport/Basic.lean} and the equality instance in \href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Lean/Expr.lean}{Lean/Expr.lean}.

We isolated this mechanism on the Mac. Two functions in one compiled module add a pair of natural numbers. One writes its second argument explicitly and the other marks it implicit. Both functions were exported together three times with the same binary and compiled input. With the explicit function first, both serialized proof-independent function bodies carry a default annotation for their second argument. With the implicit function first, both bodies carry an implicit annotation. Restoring the first order reproduced the first stream byte for byte. Stock Lean and con-ron (\code{--verified}) accepted every stream. This establishes a traversal-order effect within a single build. By itself the control cannot identify the historical origin of every differing record.

The two archival inputs also have very different root lists. Export traversal therefore provides a testable third explanation alongside a dependency mismatch and cross-platform elaboration variability. A matched re-export would require the same ordered list of roots in both installations. The diagnostic control demonstrates the mechanism without inferring a machine-specific cause from field differences alone.

\paragraph{The complete archival comparison.} We then read the entire 62,113,469,673-byte Iowa solution again and compared it with the complete arithmetic export. Relative to the preceding 78-group comparison, the reader now also ignores the lambda and universal binder annotation field. It retains bound-variable indices, universe levels, global names, let-dependency flags, expression constructors and declared bodies. Both inputs matched their recorded SHA-256 identities. Of 44,684 shared named declarations in 42,764 groups, 44,684 matched under this normalization. All 78 residual groups, including the 61 earlier type differences, are accounted for by the extra annotation field once printed binder names are ignored. The negative control still detected the deliberately ill-typed body. The historical discrepancy thus has a complete explanation at the level of the recorded expressions. This narrows the interoperability concern. It leaves the kernel check of the appended declarations in the combined environment open.
\begin{measures}
\rowv{44,684 declarations}{Names shared by the two complete inputs (42,764 declaration groups).}
\rowv{78 groups}{Residual group differences after normalizing local binder names.}
\rowv{44,684 matches}{All shared named declarations matched after the documented binder-annotation normalization.}
\end{measures}

\paragraph{Installed Mac files and the reported Linux hashes.}
We measured the installed Darwin arm64 files from the pinned Lean~4.36.0 and Mathlib environments. For the public Mathlib module \code{Mathlib.Order.GaloisConnection.Defs}, the entire SHA-256 matched the Linux cache digest supplied in review. For its private companion and the core module \code{Init.Data.Fin.Lemmas}, the review supplied eight hexadecimal characters each. Only those prefixes can be compared across installations. Table~\ref{tab:installed-modules} reports the scope of each match. The full Mac digests appear below.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrl@{}}\toprule
Installed file & Mac bytes & Match to reported Linux value\\\midrule
Mathlib \code{Defs.olean} & 331,544 & Full SHA-256 (64 hex digits)\\
Mathlib \code{Defs.olean.private} & 143,624 & Prefix \code{c30e1439} (8 digits)\\
Core \code{Lemmas.olean} & 530,816 & Prefix \code{4bd7269c} (8 digits)\\\bottomrule
\end{tabular}
\caption{Object identity checks on the installed files. The full matched digest for \code{Defs.olean} is \nolinkurl{8afdb8bcbcd34ef03d9de16bf095111a37d0a986750971628c02ebeb1ead0e89}.}\label{tab:installed-modules}
\end{table}

An eight-digit historical prefix checks 32 bits of the digest.\footnote{A full SHA-256 comparison uses all 64 hexadecimal digits. Expression normalization compares a specified representation, and a kernel checks typing. Each operation supplies its own evidence.} An installed module can originate in a shared cache. The hash comparison therefore leaves independent cross-platform build reproducibility unmeasured. The stronger evidence about the historical 78 groups is the complete expression comparison above, together with the traversal-order control on one compiled module. The historical linked candidate has no full kernel verdict.
\src{\hypertarget{ev-start-137}{}The Mac SHA-256 of \code{Defs.olean.private} is \nolinkurl{c30e14397a73122679834f5aadb6ad68dc5bc689948233a89c2a612d34df3364}. For \code{Init/Data/Fin/Lemmas.olean} it is \nolinkurl{4bd7269c1f2616a42bdcd9262ce5ddee5b9f8f1f0c8a828c8d69843c2d567a59}. The Linux references for these two files were supplied as prefixes. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/review-numbers.json}{\nolinkurl{review-numbers.json}}.\hypertarget{ev-end-137}{}}

\section{Which binder information survives export?}\label{sec:exporter-fidelity}
A declaration can pass a kernel check while its exported type displays a different calling convention from the one in its source. Consider the second argument of the function \code{ExportOrder.addImplicit}. In the live Lean environment its type contains \texttt{\{b : Nat\}}. The braces tell the elaborator to infer the argument when the caller omits it. In the stock export this binder is explicit and bears a different name. The change persists when this function is the only requested root: a dependency can supply the expression that the exporter encounters first. A reader reconstructing a signature from this stream would miss information relevant to writing a call. The kernel sees the elaborated expression, in which the argument has already been supplied.

The serialization problem and structural-key remedy predate this
evaluation. The standalone exporter issue opened by \code{ascrivener}
on 24 October 2026 identifies the expression-index collision. The
subsequently revised patch by \code{JoAdo07}, with
\code{nyapicom}'s analysis of the metadata-removal cache, applies
structural equality to both caches. The analogous bundled-exporter
issue was reported by \code{ericeallen}. Our contribution here is the
controlled evaluation of that remedy on the pinned bundled exporter,
including the separate-cache ablation; we do not claim discovery of
the defect or priority for the two-cache correction.
\src{\hypertarget{ev-start-158}{}\href{https://github.com/leanprover/lean4export/issues/58}{Original expression-cache report};
\href{https://github.com/leanprover/lean4export/blob/ad0cfd019e0a43635bb369956371e42454d7e6eb/Export.lean}{pinned two-cache correction};
\href{https://github.com/leanprover/lean4export/pull/59}{patch discussion};
\href{https://github.com/leanprover/lean4/issues/16672\#issuecomment-7212139250}{bundled-exporter second-cache analysis}.\hypertarget{ev-end-158}{}}

\paragraph{A comparison against the compiled environment.}
Anthropic's Claude supplied a six-declaration example, a patch to the pinned Lean exporter, and a comparison with two Mathlib roots. We rebuilt the tools on an arm64 Mac using Lean~4.36.0 at \code{611c117} and Mathlib at \code{fc4f59e}. For the demo we read each requested declaration's type and body in the compiled environment, independently decoded the exported JSON, and required that the lists of fields agree before comparing their contents. A second comparison used Lean's own stream parser on every declaration in the exported dependency closure. It removed expression metadata and reset the \code{nonDep} flag on let-expressions to match the export format's defaults. It then compared each type and each available pair of bodies twice. Lean's \code{Expr.eqv} ignores binder names and argument annotations. Its stricter \code{Expr.equal} retains both.

We exported the six demo roots in forward order, in reverse order, and individually. Each of the eight requests used both the stock exporter and Claude's patched exporter. In both joint orders the stock stream differed on seven of the twelve requested type and body fields. In forward order, comparing the entire closure found eleven differing fields among sixty-two. The difference in denominators matters: dependencies contribute fields even when only one function is requested. All observed strict differences still compared equal under \code{Expr.eqv}.

\paragraph{Changing the two caches separately.}
The exporter consults one cache when it removes metadata (\code{noMDataExprs}) and another when it assigns a previously seen expression its stream index (\code{visitedExprs}). In the stock implementation the keys of both caches compare expressions using \code{Expr.eqv}. Claude's patch uses \code{ExprStructEq} for both keys so that a cached expression can be reused only when the stricter comparison succeeds. We applied the supplied patch to the pinned source and obtained exactly the exporter module used in the experiment. To isolate the contribution of each change, we then built two additional exporters from the stock source, changing one cache key at a time.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
 & \multicolumn{2}{c}{Closure size} & \multicolumn{4}{c}{Fields differing from the environment}\\
\cmidrule(lr){2-3}\cmidrule(l){4-7}
Roots & Decls. & Fields & Stock & Metadata only & Index only & Both\\\midrule
Six demo roots & 42 & 62 & 11 & 11 & 0 & 0\\
Galois connection & 421 & 686 & 97 & 97 & 1 & 0\\
Prime lower bound & 670 & 1,111 & 152 & 152 & 1 & 0\\\bottomrule
\end{tabular}
\caption{Strict field differences after export and readback. Each row compares the same ordered roots under four exporter configurations. The demo uses forward order. The two Mathlib roots are \code{GaloisConnection.le_iff_le} and \code{Nat.Prime.two_le}. A declaration can contribute both a type and a body.}\label{tab:exporter-caches}
\end{table}

Changing only the expression-index key eliminated every measured difference in the demo. It left the same body, \code{Bool.noConfusionType}, different in each Mathlib stream. Both roots import this declaration, so these are two observations of one shared dependency. Changing only the metadata-removal key left all three stock counts unchanged. With both keys changed, all three comparisons matched the compiled environment on every field examined (Table~\ref{tab:exporter-caches}). The Mathlib cases explain why the demo alone would have supported an incomplete fix.

\paragraph{Kernel verdicts, stream sizes and scope.}
We regenerated the sixteen demo exports and the four stock or fully patched Mathlib exports. All twenty SHA-256 digests matched the submitted evidence. The two single-cache exporters added six runs over the three rows of Table~\ref{tab:exporter-caches}. Stock \code{leanchecker --from-export} and \code{con-ron --verified --jobs=1} each accepted all 26 outputs. These are 52 recorded acceptances across 26 export runs, with 18 distinct stream digests. Repeated digests occur when different configurations emit the same bytes. The comparison counts parsed declarations and their fields, while each kernel reports its own acceptance verdict.

In the stock Mathlib streams, 62 of 421 declarations in the Galois closure and 99 of 670 in the primality closure had at least one differing field. The fully patched exports grew from 648,144 to 686,740 bytes (6.0\%) and from 1,027,872 to 1,083,477 bytes (5.4\%), respectively. These are measurements on two selected roots. Even with both keys changed, reversing the demo roots produced a different stream digest. A tool that promises stable bytes across root permutations would need a separate policy for traversal order.

For the historical comparison in this chapter, all 44,684 shared declarations matched after the stated normalization. The new runs explain how one can also preserve the user-visible annotations on the tested roots and check that preservation directly against the compiled environment. A patched re-export of the large Iowa inputs and a kernel verdict for the historical linked candidate remain open.
\src{\hypertarget{ev-start-138}{}The ZIP directory \code{manuscript/evidence/exporter-fidelity/} contains the demo sources, exporter patch, both single-cache builds' instructions, all 26 streams, their SHA-256 digests, field comparisons and both checkers' terminal records. Its README gives separate commands for checking the saved bytes and regenerating them from source. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/exporter-fidelity/README.md}{exporter fidelity reader guide} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/exporter-fidelity/results/replay.json}{\nolinkurl{replay.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/exporter-fidelity/results/ablation.json}{\nolinkurl{ablation.json}}.\hypertarget{ev-end-138}{}}

\section{Controls and local replay limits}
We used two controls to separate the application rule from the much larger proof of its argument. In the first, a consumer expects a named proof of \texttt{True} and uses it twice to prove a conjunction. Linking the genuine proof of \texttt{True} yields a 5,022-byte stream. Stock Lean and con-ron (\code{--verified}) accepted it. Replacing only the conjunction's proof expression with its type produced a well-formed stream of the same length. Both kernels returned exit~1. Equal size and valid record structure therefore failed to conceal a type error in this control.

The second control uses the actual arithmetic reference. It exposes the bound as a universal argument and performs both applications inside the proof. Stock Lean and source-built con-ron (\code{--verified}) accepted its 265,805,237 bytes. Con-ron reported 42,948 declarations. Its input digest begins \code{62987f5c189a}. This exercises the exact repeated-squaring and cutoff dependencies under a supplied bound. The full application additionally resolves that argument to the proof-bearing Bach theorem. The earlier con-ron acceptance of the Iowa prefix and the two new control verdicts identify distinct pieces of evidence.

Table~\ref{tab:closed-replay} records two local capacity checks. con-ron (\code{--verified}) had already required 41.93 GiB on the slightly smaller Iowa comparison. The Mac stopped each process at its resource guard, so these observations carry no evidential weight for acceptance or rejection of the candidate. The 12 GiB guard measures a host limit. A smaller export can test a named dependency on its own. A verdict on the linked root still requires its dependency closure in the checking environment, including the provider. A byte split alone supplies no checked interface between the parts. The Mac ran the two attempts sequentially. We allowed up to 12 GiB of resident memory or charged physical footprint for a checker, and reserved 6 GiB of free disk for the shared host. The operating system was already using swap. These are experimental limits. They do not estimate the minimum memory of a different machine.
\begin{table}[htbp]\centering\small
\begin{tabularx}{\textwidth}{@{}lrrrX@{}}\toprule
Checker & Read GiB & Peak RSS GiB & Minutes & Outcome\\\midrule
Stock Lean & 8.29 & 4.36 & 6.31 & reached the local 12 GiB checker limit before a verdict \\
con-ron & 15.49 & 4.76 & 15.06 & reached the local 12 GiB checker limit before a verdict \\
\bottomrule\end{tabularx}
\caption{Local full-stream attempts. Read GiB is the largest observed input file offset. Peak RSS is sampled and can be smaller than the memory charged to the process after compression. Minutes include preparation of the regular-file input.}\label{tab:closed-replay}\end{table}

The peak sampled charged footprint for stock Lean was 12.00 GiB. The peak sampled charged footprint for con-ron was 12.00 GiB.

The replay program opens an ordinary file for each unmodified checker. A producer writes the original bytes ahead of the parser. On the Mac, it can release disk extents behind the open file offset. A small matched file first exercised this arrangement with source-built con-ron. The acceptance criterion for a completed full attempt requires the expected length, the full sequential digest, a successful exit and the checker's own acceptance message. A parser's file offset measures how many bytes the process has fetched. It does not measure completed kernel declarations. The data and scripts accompanying this chapter identify the input to each attempt and distinguish a resource stop from a mathematical rejection.

The stock-checker resource diagnoses and their limits are in Sections~\ref{sec:review-memory} and~\ref{sec:cpu-growth}. Table~\ref{tab:modus} identifies the logical step established by the two earlier artifacts. Section~\ref{sec:short-provider} checks that step within one environment using the shorter provider.

\src{\hypertarget{ev-start-139}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/manuscript/evidence/modular-comparison.json}{\nolinkurl{modular-comparison.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-proof-and-replay/edition/receipts/linked-root-readback.json}{\nolinkurl{linked-root-readback.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-closed-primality/replay/receipts/outcomes.json}{\nolinkurl{outcomes.json}}.\hypertarget{ev-end-139}{}}

\section{Closing the premise in a single checked export}\label{sec:short-provider}
This section establishes the paper's final result inside one Lean 4.35 environment. The readable provider supplies Dirichlet nonvanishing, and the combined export proves the Bach bound, the Miller bound and the all-input correctness of the Lean primality reference. Stock Lean accepted the combined stream, and verified con-ron accepted it and matched all three application types to the independent challenge. Each application uses the three standard axioms.

The earlier Iowa replays used the larger community-port closure and separate checker runs. Source-built con-ron accepted the full provider and the discharged two-root application export, while the stock replays ended without verdicts. Both checkers stopped at the memory guard on the separately linked primality candidate. Those runs record the verification and resource history that led to the direct build reported here.

The older candidate assembled in this chapter combined a community-port export
with a suffix that had been elaborated separately. The shorter readable
development by Luke Sernau offered a different experiment on the same FM-06
consequences. It was based on Levent Alpöge's original development and proves
\code{LFunction_ne_zero_of_half_lt_re}, the analytic premise used by these
applications \cite{short-provider}. Andrew Sutherland independently checked the
readable and compact editions \cite{short-mit}. These checks cover their five specified RH and
GRH roots. The experiment here uses the readable edition to check the Bach and
Miller bounds and correctness of the terminating Lean primality reference.

The premise proof must inhabit the type the existing reduction expects. For a
natural modulus $q$ with \code{NeZero q}, a complex Dirichlet character $\chi$
and $s\in\mathbb C$, both interfaces require $\Re(s)>1/2$ and exclude the joint
case $\chi=1$ and $s=1$. The intended conclusion is $L(\chi,s)\ne0$. The
shorter provider and the \code{Erdos985} consumer use different names for this
proposition. The initial interface check imported both definitions under
FM-06's original Lean 4.36 environment. Lean proved their equality by
reflexivity and converted a term between the two types by the identity
function. Both checkers accepted the 355,693,200-byte interface export.
This result verifies the interface and supplies a control for the subsequent
source build.

\paragraph{Choosing the toolchain.}
The readable provider was checked by Sutherland at Lean 4.35.0,
\code{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}, with Mathlib at
\code{56a005855ea17e0b0958f73ec801ae140b0a1679}. Its source did not build under
FM-06's newer pins. In the first dependency-ordered trial, 24 of 803 modules
compiled, 12 failed independently, and 767 had blocked prerequisites. The
native route kept the shorter provider and its dependencies fixed and adapted
the consumer to that environment. The existing finite certificates and the
terminating arithmetic are inputs to the new test.

Most repairs concerned identifiers and lemmas introduced between the two
Mathlib pins. The completed-function nonvanishing lemma in the half-plane
$\Re(s)\ge1$ follows from the uncompleted function and its Gamma-factor
identity. Nonvanishing of the primitive root number follows by applying the
functional equation twice at $2$ and $-1$, then cancelling the nonzero
completed value at $2$. The conductor identity supplies primitivity under
inversion. Under the native pins, both checkers accepted the repaired
\code{Erdos985.Analytic.completedLFunction_zero_ne_zero} proof with the three
standard axioms. Its export occupies 400,569,057 bytes.

\paragraph{Removing baseline-only imports.}
The earlier aggregate included intermediate comparison editions that checked
the types of the original native computations beside their replacements.
Keeping those imports in the replay made two workers recompute the legacy
chunks. The new aggregate imports the certified pieces and analytic reduction
directly. This reduced its initial source graph from 846 to 823 modules and
removed all fifteen original \code{LLS.Compute2} modules. The declarations
of the final finite proof and its two conditional applications were preserved.
The continuation reused 169 completed objects after comparing their sources,
dependency entries and object hashes.
Those checks establish the identity of the reused build inputs. This was
a resumed source build, not a separately demonstrated clean rebuild with
every object regenerated. The combined export was subsequently checked
by both implementations on the identified bytes; that replay judgment and
the build's provenance are separate parts of the record.

A separate native arithmetic control checked the Lean implementation of the
terminating reference from a proof of the coefficient-2 unit-subgroup bound.
Stock Lean accepted that 264,981,886-byte stream in 94.19 seconds. Source-built
\code{con-ron --verified --compare} checked 43,014 solution declarations and
matched the theorem to a separate challenge in 15.35 seconds. The challenge
specifies the conclusion for the named function and declares its signature
$\mathbb N\to\mathrm{Bool}$ without an executable body. The solution supplies
the function body and kernel proof. This establishes the arithmetic implication in
the native environment. The combined replay additionally has to prove the
bound used as its hypothesis.

\paragraph{What the combined check measures.}
In one Lean environment the nonvanishing theorem supplies the premise of the
certified Bach and Miller reductions. The correctness theorem for the Lean
reference takes the discharged Bach bound. The closure check reads back all
three axiom sets, requires each named theorem to have a proof record, compares
the applications to the independent challenge, and runs both checkers over the
same identified stream. The primality specification quantifies over all natural
inputs and asserts equivalence to \code{Nat.Prime}. In
\code{ShortChallenge.lean}, the reference function is declared as
\code{axiom FM06.LogGap.unlimitedMiller : Nat -> Bool}; it has no independently
specified body. The comparison therefore justifies correctness for the
function supplied by the solution, while the exact-cutoff algorithm is
identified by that solution's definition and arithmetic proofs. The
challenge's placeholder is not an axiom of the accepted solution.
The historical challenge leaves the body open. The later
\hyperref[sec:arithmetic-body-controls]{six-theorem comparison}
fixes the definitions and tests the three arithmetic identities as well.
The behavior of the Python port and the cost of refinement remain
separate questions.

\paragraph{The combined verdicts.}
All 803 modules in the readable provider and all 823 modules in the narrowed consumer closure compiled. The export contains proof-bearing records for the three applications, the adapted premise and Sernau's nonvanishing theorem. The exporter completed in 12 min 04.47 s with 7.87 GiB peak RSS. The resulting 4,960,411,841-byte stream has SHA-256 \code{7449de79b0ce3d17208f8cabdf519af37e161a228c43b6fd8211480d7bab5ecc}. Stock Lean accepted it. The stock replay and its post-check hashing took 70 min 08.29 s, with 11.54 GiB peak checker RSS. Source-built con-ron accepted all 493,483 solution declarations, accepted the challenge's 15,990 serialized declarations, and justified the three named theorems and the declared signature of the reference function. The internal fold count of 15,991 includes one synthesized prelude record. That comparison took 13 min 44.54 s at 4.95 GiB peak RSS. The solution and challenge hashes matched before and after the sequential checks. Figure~\ref{fig:short-provider-routes} shows which proof and roots each benchmark measures.\footnote{Stock Lean replayed the solution through
\code{leanchecker --from-export}. The source-built con-ron invocation used
\code{--verified --compare}, checking the solution and justifying the
separate challenge in the same run. No additional standalone con-ron
proof-only invocation is claimed for this integrated export.}

\noindent\begin{minipage}{\linewidth}
\begin{principalresult}\label{res:joint-applications}
In the pinned Lean 4.35 environment, the coefficient-2 Bach unit-subgroup
bound $B_2$, the corresponding Miller strong-witness bound $M_2$, and
\[
  C:\qquad \forall n\in\mathbb N,\quad
  F(n)=\mathtt{true}\longleftrightarrow\operatorname{Prime}(n)
\]
hold, where $F$ is the terminating exact-cutoff Lean reference of
Chapter~\ref{ch:unlimited-cutoff}. The three application declarations
occur in a common proof export accepted by stock Lean and source-built
con-ron in verified comparison mode. Their reported transitive axiom
dependencies are exactly propositional extensionality, classical choice,
and quotient soundness \cite{record-v5}.
\end{principalresult}
\end{minipage}

The application build records these three fully qualified declarations
\cite{record-v5}.
\begin{quote}
\begin{minipage}{\linewidth}
\begin{verbatim}
FM06.ShortProvider.bach :
    Ankeny.BachSubgroupBound 2

FM06.ShortProvider.miller :
    Miller.MillerStatement 2
\end{verbatim}
\noindent\texttt{FM06.ShortProvider.decidesPrime (n : \(\mathbb{N}\)) :}\\
\hspace*{1em}\texttt{FM06.LogGap.unlimitedMiller n = true} \(\leftrightarrow\)
  \texttt{Nat.Prime n}
\end{minipage}
\end{quote}

The correctness theorem applies the discharged Bach bound directly;
the discharged Miller witness theorem is also present as a separate
application root.

The result supplies a single independently replayed artifact for all three application theorems. The earlier Iowa artifacts answer a different reproducibility question about the original community-port closure. Their resource interruptions still inform the analysis of that export. The new measurement changes the provider, Lean and Mathlib versions, and proof closure. The observed resource difference therefore does not isolate the effect of one change.

\paragraph{Comparing the Bach and Miller challenges across toolchains.}
The Iowa Lean 4.36 challenge has 15,997 declaration records and names two obligations under \code{FM06.ProviderReplay}. The Lean 4.35 challenge has 15,990 records and names the two bounds and primality correctness under \code{FM06.ShortProvider}. We compared the exact streams used by the corresponding con-ron runs. The two copies of \code{BoundStatements.lean} are byte-identical. Resolving export IDs and ignoring local binder labels gives identical elaborated root types for the corresponding Bach and Miller declarations. The type and body fingerprints for \code{Ankeny.BachSubgroupBound}, \code{Miller.MillerStatement} and \code{Miller.IsStrongProbablePrime} also agree. This comparison retains binder annotations, bound-variable indices, constants, universes and instance arguments.

The deeper statement dependencies differ across the Mathlib revisions. Following statement types, transparent definitions and inductive records visits 1,921 names for Bach under Lean 4.36 and 1,940 under Lean 4.35. The corresponding Miller counts are 2,062 and 2,084. In each pair of closures, 79 shared records differ, including eight type records for Bach and nine for Miller. The matching outer types and direct specifications establish statement-level traceability. The two native checker receipts establish their judgments within their respective environments. A kernel proof of equivalence between the library environments is a separate claim. The \hyperref[app:cross-toolchain-challenges]{challenge comparison evidence} includes both exact exports, full hashes, source wrappers and a declaration-by-declaration diff.

The memory figures in Figure~\ref{fig:short-provider-routes} for Sutherland's readable five-root input come from his standalone timing logs. The reported maximum resident sizes were 6,538,604 KiB for stock Lean and 7,238,368 KiB for con-ron, giving 6.24 and 6.90 GiB after conversion to binary units. See the \href{https://math.mit.edu/~drew/shortgrh/readable-standalone-lean-default-kernel.log}{stock Lean log} and the \href{https://math.mit.edu/~drew/shortgrh/readable-standalone-con-ron.log}{con-ron log}.

\src{\hypertarget{ev-start-159}{}The \hyperref[app:short-provider-evidence]{reproducibility manifest} identifies the joint root audit, Lean types, checker outputs, and exact input hashes in the manuscript's ZIP.\hypertarget{ev-end-159}{}}

\begin{figure}[!htbp]\centering
\includegraphics[width=\linewidth]{FM06-Proof-Routes-v6.pdf}
\caption{Sernau's readable edition of Alp\"oge's formal proof and the FM-06 certificate-and-reduction route meet at the nonvanishing premise. The measured checker rows identify their respective proof streams.}
\label{fig:short-provider-routes}
\end{figure}

\subsection{Arithmetic contracts and function identity}
\label{sec:arithmetic-body-controls}
Can a correct decider pass a test written for a different algorithm?
If the challenge gives only the name and type of the function, the
answer is yes. We therefore asked for a proof of correctness with the
actual definitions fixed, together with three equalities linking those
definitions to an independently stated arithmetic specification.

The Mathlib-only \code{HardenedSpec.lean} defines a bounded strong
probable-prime test $S(n,B)$ with explicit small and even branches and
inclusive bases $2$ through $\min(n-1,B)$, empty when the endpoint is
below two. It specifies $K_0(n)=0$ for
$n<2$ and $K_0(n)=\lfloor2(\log n)^2\rfloor$ otherwise. Writing
$A$ for \code{FM06.SquareLoop.withBound} and $k$ for
\code{FM06.LogGap.unlimitedCutoff}, the fresh proof establishes, for all
$n,B\in\mathbb N$,
\[
 A(n,B)=S(n,B),\qquad k(n)=K_0(n),\qquad F(n)=S(n,k(n)).
\]
The three exported roots are \code{withBound_eq_spec},
\code{cutoff_eq_spec}, and \code{composition}, all in
\code{FM06.Hardened}. Their 261,025,895-byte solution contains 42,296
declaration records and exactly the three standard axioms. Stock Lean
and con-ron proof-only replay accepted it. The separate comparison
accepted 15,972 challenge records from 70,343,585 bytes and justified
six obligations: three function signatures and the three equalities.
These contracts do not require GRH or the Bach bound.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.37\linewidth}X@{}}
\toprule
Check & Recorded outcome and scope\\\midrule
Three arithmetic contracts & Stock replay, con-ron proof-only replay and independent semantic comparison accepted.\\
Old primality-interface slice & A valid generic prime decider accepted; 383 challenge records and two obligations. The Bach and Miller roots are outside this slice.\\
Actual-definition anchor & Actual native solution accepted; 41,817 records per side and one anchor obligation.\\
Anchor with generic replacement & Valid solution checked, then rejected at the reference-function dependency.\\
Body-fixed primality slice with generic replacement & Valid primality solution checked, then rejected at the same function dependency.\\
Joint challenge with fixed definitions & Stock Lean accepted the solution. Verified con-ron matched all six statements and checked the three definitions.\\
\bottomrule
\end{tabularx}
\caption{Arithmetic comparisons and controls. Each test uses a separate
challenge. The last test joins the arithmetic and application theorems.}
\label{tab:review-verification}
\end{table}

For the controls, a replacement defines the same function name by
\code{decide (Nat.Prime n)} and proves its primality theorem. Its stock
and independent proof replays pass, as does the old signature-only
primality slice. A second challenge imports the unchanged native
function and requests only a reflexive anchor
$\forall n,\ F(n)=F(n)$. Both the actual and replacement solutions prove
that anchor by reflexivity. Comparison accepts the actual solution and
rejects the replacement because the challenged type reads
\code{FM06.LogGap.unlimitedMiller}, which the solution does not declare
alike. A separate body-fixed \code{decidesPrime} slice gives the same
specific rejection. The valid theorem about the replacement does not
establish that the replacement uses the designated algorithm.
The anchor tests the comparator's walk through Lean definition records
and transparent dependencies, subject to its permitted universe-parameter
renaming. It proves no primality, termination or performance result and
establishes no machine-code identity.

The additional \code{BodyPinnedChallenge.lean} imports the actual
arithmetic definitions and the independent specification. It requests
the three historical application theorems together with the three new
equalities. Its 41,988-record, 259,150,754-byte export contains exactly
the six intended theorem obligations and the three standard axioms.
It supplies definition bodies for all three arithmetic functions.

\paragraph{A single solution.}
We kept the complete 4,960,411,841-byte application export as the first
part of the solution. Of the 42,296 declaration records in the arithmetic
export, 42,282 overlapped with that proof. An initial attempt to require
identical records failed at a binder name in \code{Not}. A second
comparison ignored binder names and binder annotations when detecting
overlap. It preserved bound-variable indices, types and definition bodies.
One private theorem, \code{_private.LogGap.0.FM06.LogGap.trace_int},
had a different proof of the same statement. We retained its original
proof and all other original declarations. The extension contributed
four definitions and ten theorems. It supplied no new axioms.

The overlap test served only to construct the input. The final
comparison used the unchanged challenge. On the 5,245,023,600-byte
solution, con-ron in verified mode accepted 493,497 solution records
and 41,988 challenge records. It justified precisely the six names in
Table~\ref{tab:joint-closures}. A separate comparison of the direct
records, including binder names and annotations, matched the six types
and the three arithmetic definitions.

Stock Lean 4.35.0 accepted the same solution through
\code{leanchecker --from-export}. Stock replay checks the proof terms.
The comparison with the separately exported challenge supplies the
statement and definition checks.

\clearpage
\subsection{Which parts of the test require analysis?}
The six assertions separate a computational question from a number-theoretic
one. The first asks what the reference computes on a given input. The
second asks why its search interval always suffices.
\begin{table}[!ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}lXc@{}}
\toprule
Declaration & Assertion & Uses $p:P$\\\midrule
\code{bach} & Bach subgroup bound $B_2$ & Yes\\
\code{miller} & Miller strong-witness bound $M_2$ & Yes\\
\code{decidesPrime} & $F(n)=\mathrm{true}\iff\operatorname{Prime}(n)$ & Yes\\
\midrule
\code{withBound_eq_spec} & $A(n,B)=S(n,B)$ & No\\
\code{cutoff_eq_spec} & $k(n)=K_0(n)$ & No\\
\code{composition} & $F(n)=S(n,k(n))$ & No\\
\bottomrule
\end{tabularx}
\caption{The six checked statements. The first three names belong to
\code{FM06.ShortProvider}, the last three to \code{FM06.Hardened}.
The last column records whether the exported dependency graph reaches
the supplied nonvanishing proof. All displayed natural arguments are
universally quantified.}
\label{tab:joint-closures}
\end{table}

\paragraph{An input with a small witness.}
For $n=25$, the cutoff is $\lfloor2(\log 25)^2\rfloor=20$.
Write $24=2^3\cdot3$. At the first base, $2$, the initial power and
the next two squares modulo $25$ are
\[
 2^3\equiv 8,\qquad 2^6\equiv14,\qquad 2^{12}\equiv21\pmod{25}.
\]
The first residue differs from $1$, and none equals $-1$ modulo $25$.
Thus base $2$ detects compositeness. The arithmetic identities explain
why the reference tests this base and returns false. For this input the
displayed residues suffice. The general correctness theorem must also
exclude a composite for which every tested base passes.

\paragraph{Where the analysis enters.}
Following the types and proof values from each root reaches precisely
\code{propext}, \code{Classical.choice} and \code{Quot.sound} as axioms.
The proof of \code{decidesPrime} reaches \code{bach} and the supplied
nonvanishing proof. It does not use the separately exported
\code{miller} theorem. The three arithmetic proofs reach neither
the nonvanishing proof nor either bound. Consequently, one can check
which bases the procedure tests without first proving that those
bases suffice to detect every composite. The dependency trace concerns
these particular proofs. It makes no assertion of logical necessity.

\src{The \hyperref[app:six-replay]{six-theorem replay supplement} identifies
the input digests and terminal records. The earlier arithmetic experiments
are documented in \code{checker/body-pinning/RESULTS.md} and
\code{checker/body-pinning/STATUS.json} in the prior verification supplement.
The comparison used con-ron revision
\code{3f22699b8fd370f97fa9a784f7df7c5decf8e100} with two workers for
the joint challenge.}

\chapter{From finite certification to verified primality}
\label{ch:final}

\section{The completed mathematical result}

The investigation concludes with three mathematical results proved within
one Lean environment and independently checked on a single identified
proof export. The results are the coefficient-2 Bach unit-subgroup bound,
the corresponding Miller strong-witness bound, and correctness of a
terminating Lean primality reference on every natural-number input. Luke Sernau's readable
edition of Levent Alp\"oge's formal proof supplies the analytic premise. The FM-06 construction
supplies the certified finite obligations, the adapted consuming reductions,
and the terminating exact-cutoff reference. Their composition establishes
the three application theorems in Section~\ref{sec:short-provider}.

Let $P$ denote the Dirichlet nonvanishing proposition introduced in
Chapter~\ref{ch:identity}. For every nonzero natural modulus $q$, complex
Dirichlet character $\chi$ modulo $q$, and $s\in\mathbb C$, it asserts
\[
  \Re(s)>\frac12\ \land\ (\chi\ne 1\lor s\ne 1)
  \quad\Longrightarrow\quad L(\chi,s)\ne 0.
\]
Sernau's readable edition of Alp\"oge's formal proof supplies a proof of
this proposition \cite{provider,short-provider}.
Sutherland's verification of the shorter development provides independent
evidence for that provider's own stated roots \cite{short-mit}.

Write $B_2$ for the coefficient-2 Bach unit-subgroup bound,
\[
  B_2:\qquad \forall q>0\;\forall H<G_q\;
  \exists a\in G_q\setminus H,\qquad [a]_q\le 2(\log q)^2,
\]
where $G_q=(\mathbb Z/q\mathbb Z)^\times$, $H<G_q$ denotes a proper
subgroup, and $[a]_q$ is the least nonnegative representative of the unit
$a$. The Miller statement $M_2$ gives, for every odd composite $n>1$, a
positive base $a\le 2(\log n)^2$ that fails the specified strong
probable-prime predicate. The formal statement and
its exact witness domain are given in Chapters~\ref{ch:standard} and
\ref{ch:mathlib-challenge}. Finally, let $F(n)$ denote
\code{FM06.LogGap.unlimitedMiller n}, and let $C$ be its all-input
correctness proposition,
\[
  C:\qquad \forall n\in\mathbb N,\quad
  F(n)=\mathtt{true}\ \longleftrightarrow\ \operatorname{Prime}(n).
\]

The finite-certification campaign and retained upstream reductions establish
$P\to B_2$ and $P\to M_2$. The arithmetic development independently
establishes $B_2\to C$. In the common Lean 4.35 environment, the provider
supplies $p:P$, and the resulting proof has the composition
\[
\begin{gathered}
  p:P,\qquad f:P\to B_2,\qquad g:P\to M_2,\qquad r:B_2\to C,\\[3pt]
  b=f(p):B_2,\qquad m=g(p):M_2,\qquad c=r(b):C.
\end{gathered}
\]
The three named application declarations thus express $B_2$, $M_2$ and
$C$, with the primality theorem directly consuming the discharged Bach
bound. They occur together in the proof-bearing export identified in
Section~\ref{sec:short-provider}.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}XX@{}}
\toprule
Mathematical component & Contribution and established result\\\midrule
Dirichlet nonvanishing & Sernau's readable edition of Alp\"oge's formal proof supplies $p:P$.\\
Finite certification and consuming reductions & FM-06 replaces the
fifteen original native-computation dependencies across 16,927 scheduled
blocks, preserving the upstream mathematical targets $P\to B_2$ and
$P\to M_2$.\\
Terminating primality reference & FM-06 establishes the exact integer
cutoff, termination of its refinement procedure, and correctness under
$B_2$, giving $B_2\to C$.\\
Integrated formal verification & Both checkers accept the original proof.
The extended comparison fixes the loop, cutoff and reference, then
checks all three applications and all three arithmetic identities.\\
\bottomrule
\end{tabularx}
\caption{The mathematical contributions and their composition in the
completed FM-06 proof.}
\label{tab:chain}
\end{table}

The original solution contains 4,960,411,841 bytes. Stock Lean accepted it through
\code{leanchecker --from-export}. Source-built con-ron, invoked in verified
comparison mode, accepted all 493,483 solution declarations and justified
the three application theorems against a separate Mathlib challenge
containing 15,990 serialized declaration records. The comparison also
justified the challenge's declaration of the reference function's signature.
It did not independently specify or compare the executable body; the
checked solution supplies that body and its arithmetic proofs. Both
processes returned exit zero, and the recorded solution and challenge
digests matched before and after the sequential checks \cite{record-v5}.
Section~\ref{sec:arithmetic-body-controls} extends the comparison to the
actual arithmetic definitions. A correct substitute can pass the first
interface test and fail the second because its definition differs.

The solution's serialized axiom inventory contains exactly \code{propext},
\code{Classical.choice}, and \code{Quot.sound}. Separate Lean readbacks
report these same three dependencies for the adapted premise and each
application. The challenge uses placeholders to describe what the solution
must supply. The combined verification closes the nonvanishing argument
in each application theorem.

The analytic theorem belongs to the provider development. The underlying
subgroup and primality reductions have established mathematical and formal
prior work \cite{bach,miller,lls,ankeny,miller-code}. FM-06 contributes the
replacement finite certificates, the reconstruction and adaptation of the
consuming reductions, the terminating arithmetic reference, and the
independently checked composition. This is a result about the stated
particular formal proof and executable reference.

\section{The finite proof and the preservation of its obligations}

The original reduction from Dirichlet nonvanishing to the subgroup bound
required fifteen finite fields whose correctness depended on native
computation. Chapters~\ref{ch:finite}--\ref{ch:join} investigate whether
those fields can instead be supplied by proof terms that independent
kernels can check under the standard Lean axioms.

The modulus-eight example introduced the central distinction of the
certificate method. The units $3$ and $5$ generate the unit group modulo
eight. A proof of that small generation statement does not, by itself,
establish the original scheduled block, which includes its own cutoff,
admissible generator list, and soundness conditions. The full certificate
connects the calculation to the pinned checker equality and its soundness
theorem. This same obligation persists when the construction is extended
to larger ranges.

The method exploits the disjunction in the finite predicate $\good(q)$.
Exact rational and integer comparisons establish the analytic-budget branch
where sufficient. Where that branch is inconclusive, a separate generation
proof supplies the alternative. Chinese-remainder lifting decomposes the
generation problem into local prime-power stages while preserving the
residues already attained. A maximal-order element can certify coverage
at an odd prime power. At sufficiently large powers of two, an index-two
cyclic subgroup and a second word outside it provide another route to
coverage. Small masks and checkpointed computations furnish further
representations for appropriate local factors.

Computational search proposes the certificates, while the formal argument
checks their admissibility, numerical inequalities, and local generation
claims. Failure of a proposed budget or representation leads to another
certificate without changing the original mathematical obligation. The
routing observations in Table~\ref{tab:six-routing} illustrate the
difference: divisibility by six identifies many pointwise generation cases,
but it is neither a necessary nor a sufficient condition for that proof
branch. The heuristic does not replace the checked coverage argument.

Composition preserves the quantifiers. The beginning of each original
block must agree with the endpoint of its predecessor, and the joined
recursion must reach the original terminal guard with sufficient fuel.
Correct proofs of individually selected intervals would otherwise be
compatible with a gap in the schedule. The completed finite join covers
all 16,927 original blocks over
\[
                         3\le q<2^{2500},
\]
with the retained upstream analytic tail taking over at $2^{2500}$.

The resulting conditional proofs no longer reach the fifteen additional
native-computation axioms. This does not eliminate computation from the
mathematics. It changes the manner in which computation contributes to
the result: the relevant calculations enter through checked certificates
and their soundness arguments instead of the original added trust
dependencies.

The final build preserves this distinction under the shorter provider's
native pins. Removing baseline-only comparison imports narrows the consumer
source graph from 846 to 823 modules and removes all fifteen original
\code{LLS.Compute2} modules. The finite theorem and conditional applications
retain their targets. Their presence in the accepted integrated solution
establishes that the certificate route remains sufficient when the analytic
premise is supplied.

\section{What the historical verification experiments taught us}

The successful composition followed a sequence of experiments on substantially
larger proof objects. The historical Iowa route is important because it
separates mathematical validity, the identity of a proof artifact, and the
operational cost of independently replaying it.

The bounded provider studies in Chapters~\ref{ch:provider}--\ref{ch:linux}
established positive controls for source reconstruction, export completeness,
and independent replay. A two-theorem experiment produced the same
731,120,730-byte stream on Mac and Linux hosts. The later joint experiment
contained all 25 selected declarations, including 23 theorem proofs and
two proposition definitions, and received both checker verdicts. These
results establish the selected declarations. The sample was chosen for
tractability and shares dependencies across the targets.

The full-provider experiments exposed constraints that the bounded studies
could not measure. Source import, compiled environment, serialized proof
closure and checker working state imposed different resource demands.
Memory-map limits obstructed imports, storage exhaustion interrupted
serialization, and compressed storage extended the observed export without
itself guaranteeing completion.

On the dedicated Iowa machine, source-built con-ron accepted the complete
61,614,167,571-byte provider export in proof-only mode. It subsequently
accepted the separate 62,113,469,673-byte export of the discharged Bach and
Miller bounds and justified both conclusions against their Mathlib challenge.
The corresponding stock Lean runs were interrupted without a terminal
kernel judgment. Their measurements remain evidence about the recorded
executions, not a mathematical rejection of the proof.

The application replay provides a particularly clear example of this
distinction. The interrupted stock process reached 228.96 GiB peak RSS, and its stop receipt recorded a simultaneous resident-plus-swapped footprint
of 344.34 GiB. During the recorded paging interval, system mode accounted
for 74.89\% of process CPU time (Section~\ref{sec:paging-window}). The
separate instrumented provider run localized accelerated memory growth
to one open kernel call, associated with
\code{GlobalTheory.CompanionTheory.SegFine2.not_isSubquotient_dec}.
The initial fitted rise preceded entry into that call; the faster phase
occurred during it (Section~\ref{sec:logged-provider}). The observations
identify a declaration and interval for subsequent profiling, without
establishing an allocation mechanism or a general memory requirement.

The separately linked 62,119,065,622-byte primality candidate also remains
a historical artifact without a terminal verdict: both local checker
attempts stopped at the resource guard. The independently established
premises supported the modular inference, but they did not certify those
particular linked bytes.

Sernau's readable development made a different direct-build route possible.
The final experiment retained the shorter provider's native Lean and
Mathlib revisions and adapted the FM-06 consumer to that environment.
The complete readable provider and narrowed consumer closures, containing
803 and 823 modules respectively, compiled under those pins. Unlike the
historical linked candidate, the new application export was produced
directly from the common environment.

The integrated solution is approximately 92.0\% smaller in serialized
size than the historical linked candidate. Its stock replay and post-check
hashing completed in 70 min 08.29 s with 11.54 GiB peak checker RSS, and
the con-ron comparison completed in 13 min 44.54 s with 4.95 GiB peak RSS.
Figure~\ref{fig:short-provider-routes} identifies the respective workloads.
The replay establishes practical feasibility for this composition. The
provider, toolchain, library revisions, selected roots, and proof closures
all changed between the two experiments.

The cross-toolchain challenge comparison provides statement-level
traceability. The shared \code{BoundStatements.lean} sources are
byte-identical. The corresponding elaborated Bach and Miller root types
agree under the specified normalization, as do the structural fingerprints
of the direct subgroup, Miller, and strong probable-prime specifications.
Deeper library dependencies nevertheless differ. The native checker
verdicts belong to their respective environments, and a kernel-certified
equivalence of the complete library environments is not asserted.
The appendix on cross-toolchain challenge comparison and
Section~\ref{sec:short-provider} preserve the detailed evidence.

The provider study also establishes how to read a proof dependency graph.
A source import makes declarations available. A value reference to
\code{NadelVanishingPair} can identify a proposition's definition.
A theorem such as \code{GlobalTheory.bhattScholze_coeff} can carry a supplied
premise to a conclusion. A proof of the requested root must account for
how its premises are supplied. These distinctions explain why counts of
imported modules or reached names cannot measure progress toward a closed
theorem (Chapter~\ref{ch:provider}).

A broader implication concerns the verification cost of mathematical
proofs. The same mathematical proposition can admit proof representations
with substantially different dependency closures and replay requirements.
The Iowa measurements and the shorter-provider result illustrate why proof
representation and computational feasibility matter to large formal
mathematical developments. They do not constitute a general scaling law.
The successful new route resolves the three applications without requiring
new verdicts for the historical community-port artifacts.

\section{The exact cutoff and executable correctness}

An explicit witness theorem becomes an executable primality criterion only
when its arithmetic interpretation is established. The real bound
$2(\log n)^2$ gives a sufficient inclusive integer endpoint. The exact
reference must realize its integer floor, implement the strong-witness
predicate, and handle exceptional inputs outside the odd-composite
formulation. A separately justified conservative upper schedule also
suffices for correctness; exactness is a stronger arithmetic contract.

For odd $n>1$, write $n-1=2^s d$ with $d$ odd. The repeated-squaring
development in Chapter~\ref{ch:executable-miller} establishes equivalence
between the implemented scan and the pinned strong probable-prime
predicate. It also establishes the validity of the greatest-common-divisor
guard, omission of the identity base, and the cap at $n-1$. These are
mathematical properties of the implemented base loop, independent of the
analytic provider.

The integer endpoint requires a separate arithmetic argument. Given
certified rational enclosures
\[
                       0\le L\le\log n\le U,
\]
agreement of the two floors
\[
                   \lfloor2L^2\rfloor=\lfloor2U^2\rfloor
\]
certifies $K(n)=\lfloor2(\log n)^2\rfloor$. Chapter~\ref{ch:w05-boundaries}
stress-tests this exact-endpoint contract. Among 7,854
inputs selected around cutoff transitions, the tested floating-point
expression returned an endpoint one too low on 457 inputs and one too
high on 1,269. None of these 1,726 discrepancies changed the observed
primality classification (Table~\ref{tab:cutoff-verdicts}): the changed
schedules either exited by parity or at base two, or passed all admitted
bases. Verdict agreement was therefore insensitive to the endpoint errors
on these inputs. An underestimated
endpoint can omit a base from the sufficient schedule and lose the
coverage guaranteed by the theorem. The guarantee leaves open whether
a shorter schedule would suffice; this transition-based corpus does not
establish that a shortened schedule is universally sufficient.

The termination argument in Chapter~\ref{ch:unlimited-cutoff} connects
transcendental analysis to the executable procedure. The formally proved
nonintegrality property
\[
                  2(\log n)^2\notin\mathbb Z,
                  \qquad n\in\mathbb N,\quad n\ge2,
\]
excludes the obstruction in which converging rational enclosures indefinitely
straddle an integer equal to their target. Since the target lies strictly
inside a floor interval, the doubling schedule eventually produces endpoints
with the same floor. This gives a terminating exact-cutoff reference without
a fixed precision cap.

The integrated application supplies the discharged subgroup bound to the
reference correctness proof, establishing $C$ for every natural input.
The explicit branches classify zero, one, two and the larger even inputs;
the exact-cutoff strong-witness loop handles the remaining cases.

The result concerns the named Lean function. The separately maintained
Python program has differential-testing evidence and its precision-limited
mode may report an unresolved cutoff. Its universal refinement to the
Lean reference has not been established. The pointwise termination proof
also does not yield a uniform polynomial bound on the cost of the exact
rational refinement. The separately verified conservative integer schedule
provides a useful alternative when exact endpoint calculation is not
required. These distinctions delimit the executable theorem without
weakening its all-input correctness claim.

\section{The related sharp coprime-witness question}
\label{sec:bach-followup}

The integrated proof establishes coefficient $2$ for the unit-subgroup
bound. A separate investigation considers whether the optimal coefficient
for the coprime-witness formulation of Bach's Theorem~3 under ERH is
\[
                         c_*=\frac{2}{(\log 3)^2}.
\]
The modulus-three example establishes this necessary lower bound. If
the companion argument establishes the universal weak inequality at
$c_*$, then $c_*$ is optimal for the weak formulation and is the
infimum of admissible coefficients for the strict formulation. Two character-method
implementations agree through $10^7$, and direct subgroup closure
independently agrees through $2\cdot10^4$. Outward-rounded Arb calculations
verify the 36 middle-range numerical inequalities used in the proposed
explicit-formula reduction, with the smallest certified margin exceeding
$4.08$. These are historical numerical margins, not a proof of the full
middle-range implication. The continuation described below has since
formalized a finite bound, tail arithmetic and a real-cutoff explicit
formula; the twelve controlling middle exclusions remain open.
The sharper coefficient is therefore not a conclusion of the integrated
three-theorem Lean proof \cite{bach,lls-paper}.

Parallel work addresses the same sharp-coefficient question. The pinned
report by Turaq Rayn-McLean, \code{bach-sharp-stepA}, builds on the
partial sharp-bound development in \code{senamakel/conjectures-lean}
\cite{bach-sharp-stepa}. It reports a conditional proof for all
$q\ge16{,}699{,}000{,}000{,}000$, with additional native-computation axioms
in the finite portion, and leaves the interval from $2^{17}$ up to that
threshold as a separate obligation. Its method extends the interval checker
by varying its prime cutoff. Our companion investigates an explicit-formula
route with certified interval margins and a different finite sweep.
We do not claim priority for posing the sharp-constant question, or treat
the reported partial formalization as a completed all-moduli standard-axiom
proof. We inspected the report rather than replaying its Lean development.

For a modulus $n$ with nontrivial unit group, write $G(n)$ for the
least cutoff $y$ at which the primes $p\le y$ with $p\nmid n$ generate
$(\mathbb Z/n\mathbb Z)^\times$ \cite{bh93}. Allowing all coprime integers
up to $y$ gives the same cutoff because each factors into such primes.
The reconstruction of Bach and Huelsbergen's record table reproduces
the four restored records credited in Bach's errata to Steven Finch
\cite[p.~5]{bach-errata}. It also identifies two original strict records
omitted from that corrected list:
\[
  G(2{,}225{,}685)=73,\qquad G(3{,}442{,}296)=79.
\]
Both values appear in the original Table~1 \cite{bh93}.

The two independent threshold sweeps agree through $10^7$, with
seventeen strict records. A scaled version of the C++ quotient method
examined every modulus $3\le n\le999{,}999{,}999$ and reproduced all
previously computed thresholds in the overlap. It establishes nineteen
strict records within the enlarged range. The two strict records above
$10^7$ are
\[
 G(47{,}973{,}864)=103,\qquad
 G(313{,}114{,}620)=127.
\]
Both values are absent from the original record list and Bach's errata
\cite{bh93,bach-errata}. The run reproduces all 23 printed values at their
respective moduli. Ten fail the strict record criterion. Table~\ref{tab:bh-records-720m}
shows the four cases above $10^7$.

\begin{table}[htbp]
\centering
\caption{Published high-modulus thresholds and the maxima over strictly
smaller moduli. Each earlier maximum meets or exceeds the printed value.}
\label{tab:bh-records-720m}
\begin{tabular}{rrrr}
\hline
Published modulus $n$ & $G(n)$ & Earlier maximum & First attained at \\
\hline
$60{,}369{,}855$  & 101 & 103 & $47{,}973{,}864$ \\
$191{,}895{,}456$ & 103 & 103 & $47{,}973{,}864$ \\
$475{,}528{,}443$ & 107 & 127 & $313{,}114{,}620$ \\
$715{,}236{,}599$ & 109 & 127 & $313{,}114{,}620$ \\
\hline
\end{tabular}
\end{table}

The exact maximum over the full published interval is $127$. It
is attained at $313{,}114{,}620$, $626{,}229{,}240$, and $939{,}343{,}860$.
Only the first attainment is a strict record. The extension above
$720{,}000{,}000$ adds the third tie and leaves the ordered record
sequence intact. The original table omits six strict records. Bach's
errata restores four low-modulus records, drops two genuine records,
and retains the four high-modulus nonrecords in Table~\ref{tab:bh-records-720m}.
It omits a total of four genuine records over the full interval.

For each of the two newly reconstructed records, the modulus is itself
a positive fundamental discriminant $D$. The associated Kronecker
character equals $1$ at every unit prime below the claimed threshold
and $-1$ at the threshold. This gives a direct obstruction below the
cutoff. Independent Smith normal form calculations give subgroup
indices $2$ before and $1$ at each threshold. The independent checks
cover all $190$ moduli with $G(n)\ge101$ and $526$ moduli in total.
Both discriminants occur in
\href{https://oeis.org/A241482}{OEIS A241482}, which catalogs least
positive fundamental discriminants with prescribed quadratic-character
behavior at the first primes. Here the sweep establishes their exact
unit-group thresholds and verifies strict record status over all
smaller moduli.

The value at $191{,}895{,}456=4\cdot47{,}973{,}864$ has a structural
explanation. For fixed odd $m$, the unit-prime generation tests for
$2^km$, $k\ge3$, depend on the same prime-order quotients as those for
$8m$. The two binary coordinates of the $2$-power factor depend only on
the residue modulo $8$, and the odd factors and the eligible primes
stay the same. Thus $G(2^km)=G(8m)$ for $k\ge3$. This gives the earlier
tie directly, independently of the sweep.

The \href{https://github.com/nousentllc/riemann-hypothesis/blob/9e44d5e39ab05b808f741174cd134b3ce92af833/research/uriel/experiments/fm06-dirichlet-grh/records/subgroup-record-sweep/results/summary.json}{full-range scan receipt}
records $999{,}999{,}997$ thresholds. The
\href{https://github.com/nousentllc/riemann-hypothesis/blob/9e44d5e39ab05b808f741174cd134b3ce92af833/research/uriel/experiments/fm06-dirichlet-grh/records/subgroup-record-sweep/results/point-checks.json}{independent Smith normal form receipt}
gives the pointwise checks, and the
\href{https://github.com/nousentllc/riemann-hypothesis/blob/9e44d5e39ab05b808f741174cd134b3ce92af833/research/uriel/experiments/fm06-dirichlet-grh/records/subgroup-record-sweep/results/table-comparison.json}{table comparison}
lists every omitted record and every printed nonrecord. The ZIP
includes the sweep source, both transcriptions, and all block digests
under \code{manuscript/evidence/subgroup-record-sweep/}.

\src{\hypertarget{ev-start-140}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-table1-review/edition/manuscript/evidence/bach-companions/arb-paired.json}{Arb interval bounds} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-table1-review/edition/manuscript/evidence/bach-companions/printed-check.csv}{23 exact printed-row checks} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/reports/connected-edition-table1-review/edition/manuscript/evidence/table1-errata/comparison.json}{finite sweep and errata comparison}.\hypertarget{ev-end-140}{}}

\section{The continuation: from the published record table to a sharper bound}
\label{sec:v9-continuation}

The preceding reconstruction concerns the full interval of Bach and
Huelsbergen's published table. Its subsequent extension is a different
experiment, with a different computational representation and a larger
domain. We retain the earlier sweep as a reproducible historical result.
The purpose of this section is to connect the later number-theoretic
investigations to the original certification and replay problem, rather
than to repeat the detailed methods and data of the separately released
companion studies.

\paragraph{The all-order numerical envelope.}
Let $H_y(n)$ denote the subgroup generated by the primes at most $y$
that do not divide $n$. For a prime order $\ell$, failure of generation
can be witnessed by an order-$\ell$ annihilating character on the finite
unit group. The primitive inducing character and the prime divisors
needed to suppress its nontrivial values supply a restricted arithmetic
search domain. This reduction is important for the extension: a scan of
quadratic characters alone cannot exclude an odd-prime-order obstruction.
The completed W04 continuation reconciles the original lower-range
certificates, the quadratic search and the remaining 88 shards of
odd-order work. The recorded aggregate establishes 24 strict records for
$3\le n\le10^{11}$. Beyond the previous nineteen records below $10^9$,
the five additions are as follows.

\begin{table}[htbp]\centering\small
\caption{Additional strict record pairs in the numerical continuation.
The full 24-row table and shard reconciliation are archived separately.
These are computational results, not a full Lean record certificate.}
\begin{tabular}{rr}\toprule
Modulus $n$ & $G(n)$\\\midrule
$2{,}710{,}139{,}064$ & 131\\
$3{,}356{,}929{,}784$ & 139\\
$37{,}764{,}610{,}555$ & 149\\
$48{,}194{,}014{,}340$ & 157\\
$83{,}441{,}524{,}724$ & 167\\\bottomrule
\end{tabular}
\end{table}

The extension tested 84,105,786,217 odd-character-order cases in its
90-billion candidate-cost extension, with no obstruction through the
specified cutoff 139. The aggregate result uses the earlier coverage and
the separately checked quadratic endpoints, not just this negative
finding. The continuation receipt describes the recovery and digest
checks of the original hosted artifacts. It does not constitute a new
execution of the full-scale computation or an independent laboratory
replication. During preparation of this edition, a separate exact
CRT-coordinate and Smith-normal-form implementation recomputed $G(n)$
at all 24 listed record moduli. At each endpoint the subgroup index is
two before its reported threshold and one at that prime. This confirms
the 24 pointwise thresholds; it does not establish record status or
replace the full-domain campaign. The script, input table, and receipt
are supplied under \code{manuscript/evidence/v9-continuation/endpoint-check/}. The published table correction and the enlarged numerical
frontier have distinct scopes \cite{record-correction-v1}. The standalone correction separately
checks the endpoint $G(10^9)=11$, verifies all nineteen strict record
endpoints on both sides, reproduces all 84 printed ancillary entries,
and gives a fixed-envelope verifier for the original range. Thus the
inclusive historical range is covered without claiming that the original
full-threshold sweep included its last modulus.

\src{\hypertarget{ev-start-160}{}\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/standalone-corrections/record-generating-bounds/manuscript.tex}{Published table-correction source};
\href{https://doi.org/10.5281/zenodo.25071866}{published standalone record correction}.\hypertarget{ev-end-160}{}}

\src{\hypertarget{ev-start-161}{}\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/continuation-2026-12-09/README.md}{W04 aggregate and continuation scope};
\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/continuation-2026-12-09/records-through-1e11.csv}{24-record table};
\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/continuation-2026-12-09/REPORT.md}{arithmetic and sharp-bound analysis}.\hypertarget{ev-end-161}{}}

\paragraph{The finite proof and its exact quantifiers.}
The later certificate construction makes the difference between checking a
supplied witness and proving that no witness was omitted explicit \cite{certification-v1}. Its
finite theorem was accepted by the Lean kernel, with no accepted
independent-checker replay identified at the recorded freeze. It states
that for every natural $3\le n\le10^7$
there is a natural cutoff $y$ with $H_y(n)$ equal to the full unit group
and
\[
  y\le b(n),\qquad b(n)=\frac{2(\log n)^2}{(\log 3)^2},
  \qquad n>3\ \Longrightarrow\ y<b(n).
\]
This is an existential generating-witness theorem; the least-cutoff
inequality follows by minimization. The reference proof certifies the
exact strict-record set for moduli $3\le n\le63$, with both upper and
lower witnesses. The distinct
all-order numerical record table reaches $10^{11}$. None of these three
claims implies the other two at their respective frontiers.

The accepted odd-prime-order aggregate imports 100 producer batches. Its
99 binary splits partition the inclusive conductor interval $[3,10^7]$;
the checked statements exclude primitive odd-prime-order characters with
suppression cost at most $10^7$ at cutoff 167. This aggregate is consumed by
the finite composition together with the accepted quadratic and small-band
results. The original terminal Lean judgments and axiom inventories are
retained. The separately audited compact Full100 receipt is 744,955 bytes
with SHA-256
\code{4f41f9d9f578a0ac9b637038d94e5e6365d89c13bad27ae3a06c0893cb7bf9ad}.
Its small size should not be mistaken for the size of the underlying
import closure. The recorded producer artifacts total 21,046,042,081
compressed bytes; the logical imported objects total 89,461,723,864 bytes.
The original scientific stages and artifact upload succeeded, while a
cleanup operation failed. The recorded workflow failure is retained.
No accepted independent replay of the ten-million proof has been
identified at the December 10 freeze. The earlier million-domain
cancellation and later bounded timeout are distinct observations.

\src{\hypertarget{ev-start-162}{}\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/companion-revisions/v0.3.1/w14/formal/W14-FORMAL-AUDIT.md}{Formal statement, resources and custody audit};
\href{https://github.com/nousentllc/riemann-hypothesis/blob/c5ae4447953ae134066a84fc8ae36ff696061cf8/research/uriel/experiments/fm06-dirichlet-grh/reports/technical/Wave-B-2026-12-10/full100/fm06-wave-b-full100-48514539474-1.zip}{public Full100 receipt};
\href{https://doi.org/10.5281/zenodo.25079485}{From Enumeration to Certification, v1.0}.\hypertarget{ev-end-162}{}}

\paragraph{What remains of the sharp analytic problem.}
The subsequent global assembly consumes the actual finite proof and
uniform tail arithmetic in a single Lean environment. Its named roots
\code{FM06.WaveB.GRHComposition.globalSharp},
\code{globalSharpEquality}, \code{globalStrict} and
\code{weakUniversalIffCoefficient} retain two explicit hypotheses:
\code{FM06.W09.Global.MiddlePremises}, a record of twelve uniform
middle-range generation exclusions, and
\code{Erdos985.DirichletLNonvanishingRightOfHalf}. The latter asserts
nonvanishing for all complex Dirichlet characters at $\Re(s)>1/2$,
except the principal-character pole at $s=1$. No provider proving that
proposition is imported by this separate composition. Axiom inventories
of the named roots contain only the three standard Lean axioms; this fact
does not discharge their proposition arguments. Under both hypotheses
the composition establishes a generating cutoff at most $b(n)$, a witness
attaining equality precisely at three, strictness above three, and the
corresponding universal weak-coefficient characterization.

The accepted real-cutoff explicit-formula development supplies another
piece of the analytic argument. For a primitive nonprincipal complex
Dirichlet character, real $x\ge1$, and $0<a<1/2$, under the precise
nonvanishing hypothesis it proves the normalized negative-shift identity
with multiplicity-weighted completed-$L$ zeros, the gamma family including
its first term, and the logarithmic derivative and its derivative at
$-a$. Both powered families are proved summable. The expanded inventory
contains 32 named roots including the earlier 11-root core. It does not
supply any of the twelve controlling middle exclusions. A principal/zeta
comparison with the same weight, quantitative bounds on the analytic
terms, the conductor-saving inequality and interval-wide numerical
contradictions remain required. The larger numerical record frontier
does not itself discharge those formal interfaces. The independent
replay record of the original coefficient-2 applications remains
unchanged; the separate replay of two tail/strictness roots is not a replay
of the expanded formula or global composition.

\src{\hypertarget{ev-start-163}{}\href{https://github.com/nousentllc/riemann-hypothesis/blob/c5ae4447953ae134066a84fc8ae36ff696061cf8/research/uriel/experiments/fm06-dirichlet-grh/reports/technical/W09-Explicit-Formula-2026-12-10/CHECKPOINT.md}{W09 statement and open-premise checkpoint};
\href{https://github.com/nousentllc/riemann-hypothesis/blob/56fb030e970f21fd4ba0858411f5734726104d45/research/uriel/experiments/fm06-dirichlet-grh/ci/w14-wave-b-grh-global/W14WaveBGRHGlobal.lean}{global composition source}.\hypertarget{ev-end-163}{}}

\paragraph{Statistical consequences of the obstruction representation.}
A companion study changes the question from certification of a uniform
bound to prediction of the finite incidence counts \cite{brg-v1}. In the original
range through $10^9$, the conditional uniform-rank null predicts
3,886.7774 distinct quadratic-obstructed moduli at cutoff 97, whereas
190 occur. The difference between expected incidence and distinct-modulus
counts is only 0.1449. That distinction is essential at smaller cutoffs,
where several character witnesses can occur at one modulus.

In the locally frozen follow-up on $(2\cdot10^9,3\cdot10^9]$, the observed
cutoff-97 count is 394 incidences. The same-training-data pooled prediction
is 317.7929 and magnitude-stratified prediction 366.4485, a 63.85 percent
reduction in absolute primary error. The stratified predictor still
underpredicts all four frozen nested endpoints. Separate enumeration
recovers the signed character/cost support; 88.67 percent of prefix
incidences involve previously represented characters. This is modulus
transport conditional on the observed cutoff-47 support, not
character-disjoint generalization. Alternative historical weighting and
a hybrid selected after the outcomes include unfavorable comparisons.
The finite observations do not establish a causal mechanism or decide an
asymptotic conjecture.

\src{\hypertarget{ev-start-164}{}\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/companion-revisions/v0.3.1/w0810/referee/ISSUES.md}{Statistical reproduction and claim-scope review};
\href{https://doi.org/10.5281/zenodo.25079487}{Beyond Random Generation, v1.0}.\hypertarget{ev-end-164}{}}

\paragraph{Quantitative arithmetic and exporter fidelity.}
The original Lean cutoff theorem in Chapter~\ref{ch:unlimited-cutoff}
establishes pointwise termination. The separate cutoff study \cite{exact-cutoffs-v1} now
specializes the quantitative Hermite--Lindemann estimate of
Nesterenko and Waldschmidt \cite{nesterenko-waldschmidt}: for $n\ge2$ of binary length $b$,
\[
  \operatorname{dist}(2(\ln n)^2,\mathbb Z)
  \ge \exp[-350000b\ln(6b)].
\]
A directed dyadic Horner enclosure gives a specified algorithm using
$O(b\log b)$ working precision and $O(b^3\log^3 b)$ schoolbook bit
operations. This is a conventional mathematical result for that
algorithm, not a verified complexity bound for the earlier Lean or
Python implementation. In addition to the original 7,854 transition
neighbors, the companion records 224 generated inputs through 8,192
bits and a separately checked ideal-final-rounding census of 1,748
intervals containing 4,185,541 integers through $2^{64}$. This last
census describes ideal rounding of the final real value, not a census
of errors of every binary64 implementation. No tested primality verdict
changed. The observed endpoint errors nevertheless violate the exact-cutoff
contract; unchanged decisions do not certify the floating-point endpoint.

The exporter study \cite{exporter-fidelity-v1} likewise distinguishes the prior discovery and
structural-key remedy from our evaluation. The existing two-cache
solution repairs expression numbering and metadata-removal caching.
In the pinned 24-run stable/nightly matrix both stock Lean and con-ron
accepted all 24 exported streams; Nanoda accepted the 12 stable
exports, with no nightly verdict. The patch eliminates the detected
normalized-field discrepancies in the selected tests. Full-Mathlib
measurements report a 1.78 percent raw-byte increase and a 10.3 percent
mean export-time increase across three runs per build. These are
workload-specific findings. The separate standalone supplement did not retain the earlier
four-way ablation's individual run receipts. They are preserved in this
monograph's recovered evidence package: all 26 streams, their field
readbacks, and both checkers' recorded terminal messages pass the
receipt-level audit. This recovery establishes the retained historical
evidence; it is not a fresh checker replay. Representation fidelity remains distinct from kernel soundness.

\src{\hypertarget{ev-start-165}{}\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/standalone-corrections/exact-miller-cutoffs/manuscript.tex}{Quantitative cutoff proof and census};
\href{https://doi.org/10.5281/zenodo.25071897}{published cutoff study};
\href{https://github.com/nousentllc/riemann-hypothesis/blob/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/standalone-corrections/binder-annotation-fidelity/manuscript.tex}{Exporter attribution and evaluation};
\href{https://doi.org/10.5281/zenodo.25071983}{published exporter study}.\hypertarget{ev-end-165}{}}

\paragraph{Evidence boundaries.}
For the present monograph, the original three independently replayed
applications remain the completed formal result. The new finite
generating-witness proof has Lean-kernel acceptance only; its independent replay and
durable public recovery of the full producer imports remain incomplete.
The larger record table is computational evidence. The sharp global
composition is an accepted theorem with the two displayed premises, not
a new proof of Dirichlet GRH or an unconditional sharp coefficient. These
distinctions govern the interpretation of the continuation and preserve
the original verification record.

\section{Scientific conclusions and remaining questions}

The investigation establishes a complete formal path from Dirichlet
nonvanishing to the correctness of the FM-06 terminating deterministic
primality reference. The contribution concerns this certified reduction,
its exact-cutoff arithmetic, and their integrated verification, rather
than priority for verified Miller testing. The parallel Lean developments
discussed in Chapter~\ref{ch:identity} differ in witness domain, coefficient,
finite certification, or cutoff contract. The finite construction
demonstrates how large computational
obligations can enter formal mathematics through explicit certificates and
soundness arguments, while preserving the original mathematical targets and
removing their additional native-computation axioms. The executable arithmetic
connects a real-valued number-theoretic bound to a precisely specified,
terminating program.

The verification experiments establish a complementary principle. Both
checkers accepted a well-formed control stream from which a requested
theorem had been omitted. Two further interrupted exports reproduced
identical bytes before the intended target list was complete. A kernel
verdict must consequently be read together with the intended statements,
the actual proof-bearing root records, the permitted axioms, and the identity
of the checked artifact (Table~\ref{tab:omission}). The exporter controls
in Table~\ref{tab:exporter-caches} further distinguish the serialization
of proof expressions from the kernel judgments that validate their typing.

The final experiment applies these lessons directly. The solution's root
inventory identifies the three application theorems, the adapted premise,
and Sernau's nonvanishing theorem. Stock Lean supplies a terminal replay
judgment. Source-built con-ron independently checks the same solution and
justifies its application statements against the challenge. The recorded
hashes bind these results to the same exported proof \cite{record-v5}.

Several research questions remain. Completing stock replay of the historical
Iowa streams would strengthen the verification record for those particular
artifacts. Isolating the declaration associated with accelerated memory
growth, then restoring its preceding declaration context under matched
conditions, could distinguish intrinsic reduction cost from accumulated
kernel state and memory-management effects. The continuation's sharp
coprime coefficient requires the remaining twelve analytic exclusions,
their composition and appropriate review and replay. The companion cutoff
study now supplies a conventional quantitative separation and complexity
bound for a specified directed dyadic algorithm. Relating that analysis
to the earlier Lean implementation remains a separate task. A
separate experiment could compare that cost with the extra base tests
of the conservative schedule. At $n=2^{256}-1$, for example, the exact
endpoint is 62,973 and the conservative endpoint is 65,536. These
endpoints bound the schedules. Actual work also depends on whether the
test stops early. Implementation-level verification of the Python
program is a further question.

The matched-compute study of AI-assisted certificate search remains
prospective. Its predeclared paired comparison, frozen task identities,
implementation revisions, seeds and environment are necessary to establish
any general improvement in search efficiency. The accepted certificates
establish the mathematical results they express; they do not themselves
measure a treatment effect attributable to AI assistance.

The open premise of the original investigation was Dirichlet nonvanishing.
Sernau's readable edition of Alp\"oge's formal proof supplies its proof, the FM-06 certificates
establish the finite portion of the consuming reduction, and the verified
arithmetic reference carries the resulting bound into a terminating decision
procedure. Within the stated formal foundation, this composition proves
the discharged Bach and Miller bounds and the correctness of the Lean
primality reference on every natural input. The finite proof and the
analytic premise meet in a single proof artifact accepted by both checker
implementations.

\appendix
\chapter{The remaining chunk-zero tranches}\label{app:tranches}
Chapter~\ref{ch:finite} follows the first tranche from its failed all-mask proof to the accepted replacement on $[1024,2048)$. Table~\ref{tab:chunk0-tranches} gives the cumulative schedule. The accounts below preserve the original intermediate claims, including which earlier segments could be reused and which new endpoints had to be proved. A count attached to a tranche describes work verified at that checkpoint. Terminal coverage and the axiom change for the entire finite proof appear in Chapter~\ref{ch:join}.

\section{Extending the verified prefix}

\subsection{Straddling the first two width transitions}\label{local:23}
The next range $[2048,4098)$ comprises 512 width-two blocks followed by 342 width-three blocks. In the first group starts increase by two from 2,048; the start at 3,070 ends at 3,072. The width-three part has starts $3072+3i$ for $0\le i<342$, so its final block is exactly $[4095,4098)$. These calculations expose the schedule errors an interval truncation could introduce.

The 23 cutoff families cover exact values 116 through 138. There are 248 pointwise and 254 shared-budget exceptions. With 854 transitions the standalone arrival proof uses fuel 855. The composed tail after 4,098 has fuel 128170 and begins with the first unchecked original width-four block. The existing theorem on interior segment peeling uses the same recurrence regardless of the variable widths.

The six-root export passed Lean in 274.062 seconds and con-ron (\code{--verified}) in 1,442.598 seconds, accepting 50,906 declarations. The latter wall time includes about seven minutes of deliberate suspension while another local replay finished. All 27 generated source and data files regenerated identically. Exact timings and the suspension are preserved for performance interpretation.
\src{\hypertarget{ev-start-141}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/next-slice/generation.json}{next slice generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/next-composition/Chunk0NextComposition.log}{\nolinkurl{Chunk0NextComposition.log}}.\hypertarget{ev-end-141}{}}
\subsection{From width ten through width fifteen}\label{local:26}
The original stride is $\lfloor a/1024\rfloor$ at a block start $a$ in this range. The interval $[10245,16389)$ begins with $[10245,10255)$ and ends with $[16374,16389)$. The nineteen cutoff families run from 170 to 188. The independent pointwise survey leaves 408 generation obligations. Shared lower budgets issue 416, including eight additional moduli. They reuse one exact generation proof and construct 1,455 masks, 238 order certificates and four checkpointed masks for the other cases.

At 15,360 the local factor is $1024$ and the exact cutoff is 185. The word $[7,11]$ has residue 77 and order 256 modulo 1,024, while the word $[7]$ contributes a residue outside its cyclic subgroup. The checked bridge proves the original Boolean \code{checkGen 15360 185 = true}. The new generator imports that theorem only at the matching modulus and cutoff. The same six-root export carries its proof as a dependency, allowing the independent checker to verify the reuse in context.

The Lean export checker accepted in 85.616 seconds. con-ron (\code{--verified}) accepted 55,708 declarations in 81.280 seconds with two workers. The 286,267,883-byte stream has SHA-256 \code{a12566ec326b6a506b6f914ff9509dcca51525ea689221e3456188fab685693b}. The export axiom inventory contains \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

The interior composition consumes 501 units of fuel and leaves the original call at 16,389 with fuel 126649. It also gives \code{LLS.Good2 q} for $3\le q<16389$. A fresh generation reproduced all 24 recorded files. Generating the preceding interval with the default route reproduced its 12 files byte for byte.
\src{\hypertarget{ev-start-142}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/fifth-slice/generation.json}{fifth slice generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/fifth-slice/stream-audit.json}{fifth slice stream inventory} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0FifthComposition.lean}{\nolinkurl{Chunk0FifthComposition.lean}}.\hypertarget{ev-end-142}{}}
\subsection{Linking the certified frontier block}\label{local:28}
The 300 newly certified original blocks in $[24580,32771)$ have widths
24 through 31 and form 13 cutoff families. They end at the first modulus
of the existing proof of $[32771,32803)$. That last block has width 32.
Pointwise budgets identify 240 generator cases in the new portion.
The shared budgets identify 243. The resulting CRT certificates use
951 masks, 130 modular-order tests and five checkpointed masks.

The adjoining block uses the established certificate for modulus 32,802.
The earlier standalone run assigned its declarations module names also
used by the first 1,024-block segment. The linked proof regenerates the
same frontier input data and uses distinct module and namespace names.
The audit matches the budgets and word witnesses byte for byte and
accounts for the import and namespace substitutions in the Lean source.

Appending the schedules and checking the original width rule gives
301 original transitions. For tail fuel $f$, the first segment reduces
the call with fuel $f+301$ to the call at 32,771 with fuel $f+1$.
The frontier certificate reduces that call to the endpoint 32,803 with
fuel $f$. The export carries the supporting proof bodies for the new
segment and the frontier.

The Lean export checker accepted in 78.261 seconds. con-ron (\code{--verified}) accepted 51,439 declarations in 73.958 seconds with two workers. The 279,507,583-byte stream has SHA-256 \code{2b78452e92317e533ec486a02bcb29c201c8f42f6451ce36bcea1ca1b3fb955d}. The export axiom inventory contains \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

Lean combines the linked result with the earlier prefix, leaving fuel
125922 at 32,803. Clean regeneration reproduced all 18 files for the
300-block segment and all six files for the renamed frontier build.
\src{\hypertarget{ev-start-143}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/seventh-slice/generation.json}{seventh slice generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/frontier-32803-link/generation.json}{frontier 32803 link generation record} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0Linked32803.lean}{\nolinkurl{Chunk0Linked32803.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0SeventhComposition.lean}{\nolinkurl{Chunk0SeventhComposition.lean}}.\hypertarget{ev-end-143}{}}
\subsection{Prime-power orders in the next 420 blocks}\label{local:29}
The first new original block is $[32803,32835)$ and the last is
$[49122,49169)$. The widths range from 32 to 47. The 420 blocks form
eighteen adjacent cutoff families with integer cutoffs from 216 through
233. Shared conservative budgets leave 367 generator cases. Four of
those moduli, 33,670, 35,040, 38,160 and 45,696, pass the pointwise
comparison. This difference measures the cost in extra generator proofs
of sharing the budget among blocks at the same cutoff.

The resulting local stages comprise 1,531 mask checks, 188 modular-order
checks and seven checkpointed masks. The largest two local factors are
$1331=11^3$ at modulus 39,930 and $1369=37^2$ at modulus 41,070.
Their cutoffs are 224 and 225. In each case the stage already covers the
units modulo 30. The prime word $[61]$ has residue one modulo 30. It can
therefore enlarge the subgroup on the new coprime factor while preserving
the projection to the preceding factor.

For the two odd prime powers, the exact-order criterion uses the full
unit group size $t$ and the proper exponents $t/p$ for all prime divisors
$p$ of $t$. The residue of $61^t$ equals one in both rows. Any proper divisor of
$t$ divides $t/p$ for some prime $p$ dividing $t$. The nonidentity
residues in the table therefore force exact order $t$.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Local factor & $t$ & Prime divisors $p$ & $61^{t/p}$ residues\\
\midrule
1,331 & 1,210 & $2,5,11$ & $1330,124,727$\\
1,369 & 1,332 & $2,3,37$ & $1368,787,149$\\
\bottomrule
\end{tabular}
\end{center}

Lean verifies the order tests and applies the existing CRT lift to obtain
the original generator equalities. The serialized proofs for these two
stages are present in the composed export. All 21 generated source
and data files, including metadata, regenerated byte for byte.
\src{\hypertarget{ev-start-144}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/eighth-slice/budgets.json}{\nolinkurl{budgets.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/eighth-slice/Chunk0After32803Lift02.lean}{\nolinkurl{Chunk0After32803Lift02.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/eighth-slice/Chunk0After32803Lift03.lean}{\nolinkurl{Chunk0After32803Lift03.lean}}.\hypertarget{ev-end-144}{}}
\subsection{The original step across 65,536}\label{local:31}
The next 298 original blocks start with $[49169,49217)$ and end with
$[65532,65595)$. In the original recurrence the width is determined by
the left endpoint. Since $65532=64\cdot1024-4$, its width is 63.
This block crosses $2^{16}=65536$, and the next scheduled start is
65,595. The first step of width 64 therefore begins at 65,595.
Certifying a segment ending at 65,536 would introduce a cut inside an
original block.

The widths in the tested segment range from 48 to 63. There are thirteen
consecutive cutoffs from 233 to 245. The pointwise budget comparison
leaves 339 generator cases. Sharing a lower budget within a cutoff family
adds two moduli, 53,508 and 55,200. This produces 341 distinct moduli for
generator certificates. The generator emitted 1,458 masks, 196 order
certificates and five checkpointed masks. All 18 generated source and
input files, including metadata, reproduced byte for byte.

Lean checks the scheduled widths and adjacency on the exact recorded
list. It derives the local acceptance equality with fuel 299, one more
than the block count, to allow the terminal guard at 65,595. Its peeling
equivalence for the original upper bound $2^{17}$ consumes 298 transitions.
This composes with the existing tail at 49,169, reducing the fuel from
125502 to 125204. The pointwise coverage theorem combines the two
segments by splitting at 49,169.

The 372,982,283-byte stream has SHA-256 \code{3eb8e2d78679ca0c45164aac8737f36b7c34aea528be43b9d566aacd682f5f25}. The Lean export checker accepted in 498.259 seconds. con-ron (\code{--verified}) accepted 127,693 declarations in 811.463 seconds with two workers.

The eight export roots include the two prefix theorems. The stream
contains only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The audit locates the earlier prefix theorems and the published order
proof at 1,038 in the same stream.
\src{\hypertarget{ev-start-145}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0NinthComposition.lean}{\nolinkurl{Chunk0NinthComposition.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/ninth-slice/budgets.json}{\nolinkurl{budgets.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/ninth-slice/link-audit.json}{\nolinkurl{link-audit.json}}.\hypertarget{ev-end-145}{}}
\subsection{Enclosing blocks for the largest local factors}\label{local:33}
The 418 original blocks start with $[65595,65659)$ and end with
$[98290,98385)$. Their widths run from 64 to 95. Nineteen adjacent
cutoff families use the integers 246 through 264. The pointwise survey
leaves 545 generator cases, and shared cutoff budgets add nine
moduli. The 554 generator proofs use 2,387 masks, 357 order
certificates and seven checkpointed masks. Regeneration reproduced all
24 generated source and data files.

Previous probes proved the generator equalities at 65,910 and 72,030.
Lean now certifies their enclosing blocks $[65851,65915)$ and
$[71990,72060)$. Their local factors are $13^3=2197$ and $7^4=2401$.
At both moduli a word with product one modulo 30 lifts coverage to
the remaining coprime factor.

The word $[31,61]$ has product 1,891 for the factor 2,197. The
single-letter controls give $31^{676}=1$ and $61^{1014}=1$ modulo
2,197. The word $[61]$ is used for 2,401. For a product $g$ and unit-group size $t$,
Lean verifies that $g^t=1$ modulo the local factor and that
$g^{t/p}$ differs from one for each prime divisor $p$ of $t$.
Any proper divisor of $t$ divides one of these exponents. The following
controls therefore certify full order.

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Factor & Product & $t$ & Residues $g^{t/p}$\\
\midrule
$2197$ & $1891$ & $2028$ & $2196,1036,339$ for $p=2,3,13$\\
$2401$ & $61$ & $2058$ & $2400,1047,1030$ for $p=2,3,7$\\
\bottomrule
\end{tabular}
\end{center}

The local reachability proofs establish the original generator equalities.
The combined export carries both order proofs as dependencies of the
interval and prefix theorems.
\src{\hypertarget{ev-start-146}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0OrderProbe.lean}{\nolinkurl{Chunk0OrderProbe.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/tenth-slice/Chunk0After65595Lift00.lean}{\nolinkurl{Chunk0After65595Lift00.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/tenth-slice/Chunk0After65595Lift01.lean}{\nolinkurl{Chunk0After65595Lift01.lean}}.\hypertarget{ev-end-146}{}}
\subsection{Reusing the order proof at 107,520}\label{local:35}
The new interval $[98385,123861)$ contains 237 original blocks, with
widths 96 through 120 and cutoffs 264 through 274. The shared budget
leaves 304 generator cases, including all 297 pointwise cases.
The generator emits 1,325 masks, 196 odd-order certificates and one
checkpointed mask. One further generator case uses an existing
theorem. All fifteen generated source and data files reproduced
byte for byte.

At modulus 107,520 the original block is $[107477,107581)$, with
cutoff 268. The factor 1,024 has 512 units. The residues 13 and 11
generate these units. Lean checks $13^{128}=513$ and $13^{256}=1$
modulo 1,024. Thus 13 generates a subgroup of order 256. Its
elements reduce to one modulo four. The residue 11 reduces to
three, so adjoining it covers the second coset. The existing proof
lifts this local result through the factors 3, 5 and 7 and
establishes \code{checkGen 107520 268 = true}.

The default generated certificate uses twenty mask transitions for
the factor 1,024. Selecting the existing theorem changes the second
lift module, its witness data and the generation metadata. The
schedule and budget files are byte-identical across the two
generated forms. The default build was stopped before export.
The archived comparison records proof selection and provenance.
The terminal replay measurements below describe the composed order
route, which includes the imported theorem as a proof body.
\src{\hypertarget{ev-start-147}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/eleventh-slice/proof-selection.json}{\nolinkurl{proof-selection.json}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/even-order/Chunk0EvenProbe.lean}{\nolinkurl{Chunk0EvenProbe.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/eleventh-slice/link-audit.json}{\nolinkurl{link-audit.json}}.\hypertarget{ev-end-147}{}}
\subsection{Linking the dense family through 126,539}\label{local:36}
The new interval reaches 123,861 after 237 accepted transitions.
Its original local schedule uses fuel 238, which includes the terminal
guard. The linked prefix retains the full endpoint $2^{17}$.
The first tail equivalence reduces the call at 98,385 from fuel
124786 to fuel 124549 at 123,861.

The prior standalone proof covers the following 22 original blocks,
from 123,861 through the exclusive endpoint 126,539. Its cutoff is
275 throughout. The proof's eleven short divisor scans support the
same original block list. This run checks byte identity of the
dense source inputs against the previously published certificate.
The dense peeling theorem consumes 22 further transitions and
leaves fuel 124527. The same boundary separates the two cases
of the full-prefix \code{Good2} theorem.

The 408,449,299-byte stream has SHA-256 \code{7b683e9bfd8baa91feb27503533ed28f46e11719699c57197c5a8be336960ac3}. The Lean export checker accepted in 857.824 seconds. con-ron (\code{--verified}) accepted 156,479 declarations in 984.523 seconds with two workers.

The eight selected roots contain the six new interval claims and the
two composed prefix claims. The link audit locates the intermediate
prefix through 123,861, both proof bodies for the imported even-order
case, and the dense acceptance, coverage and peeling proofs.
The composed prefix now covers 6,542 original blocks. The last 37
original blocks start at 126,539 and end at $2^{17}$.
\src{\hypertarget{ev-start-148}{}\evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/Chunk0EleventhComposition.lean}{\nolinkurl{Chunk0EleventhComposition.lean}}, \code{dense/Chunk0DenseSegment.lean}, and the paired receipts. \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/dense/Chunk0DenseSegment.lean}{\nolinkurl{Chunk0DenseSegment.lean}} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/eleventh-slice/conron_segment.json}{eleventh slice con-ron verdict} \textperiodcentered{} \evlink{https://github.com/nousentllc/riemann-hypothesis/blob/06a2a1054b05bab517827506fb164d0a17cc73fd/research/uriel/experiments/fm06-dirichlet-grh/records/chunk0/evidence/dense/stream-audit.json}{dense stream inventory}.\hypertarget{ev-end-148}{}}

\backmatter
\chapter{Sources, experiment records and reproduction}
\label{app:sources}
\section*{Finding an experiment in the paper}
The bundled \code{SECTION-GUIDE.csv} lists printed pages and PDF destinations for the chapters, cases, tables and figures. Chapter~\ref{ch:finite} covers finite certificates. Chapter~\ref{ch:synthesis} reviews the bounded provider replays. Chapter~\ref{ch:final} follows the complete inference to the primality reference and identifies the remaining experiments.
\paragraph{Companion publications and historical report.}
\href{https://doi.org/10.5281/zenodo.24949053}{\emph{Three Verifiable Corrections}, v2}
is the archived omnibus. Its later specialist studies are maintained
separately: \href{https://doi.org/10.5281/zenodo.25071866}{\emph{A Correction to Bach and Huelsbergen's Record Generating Bounds}},
\href{https://doi.org/10.5281/zenodo.25071897}{\emph{Exact Integer Cutoffs in Deterministic Miller Primality Testing}}, and
\href{https://doi.org/10.5281/zenodo.25071983}{\emph{Binder Annotation Fidelity in Lean's NDJSON Exporter}}.
The \href{https://github.com/nousentllc/Nous-enterprises/blob/main/PUBLICATIONS.md}{publication register} distinguishes these releases
from the monograph and the later certification and statistical studies.
Section~\ref{sec:v9-continuation} relates the latter studies to the original
research without reproducing their full manuscripts.
\section*{From an observation to its primary evidence}
The \href{https://github.com/nousentllc/riemann-hypothesis/tree/76b5eb5c17258c9baa6c052e2f61a2584e1ab068/research/uriel/experiments/fm06-dirichlet-grh}{finite experiment archive} contains the \code{records} directories cited in the case accounts. The \code{baseline} directory holds the statement manifest, dependency and license map, the subgroup data, executable adapter and the prospective matched-compute protocol. The \code{block8}, \code{analytic}, \code{uniform}, \code{dyadic}, \code{chunk13}, \code{chunk11}, \code{lower} and \code{chunk4} directories record the individual finite experiments and supply the context for the chronological milestones in Chapter~\ref{ch:finite}. Later finite results and the complete schedule proofs are indexed in the \href{https://github.com/nousentllc/riemann-hypothesis/tree/1cec44e584b68d956d777ea627f257b8ad49a6f5/research/uriel/experiments/fm06-dirichlet-grh}{subsequent finite checkpoint}.

The \href{https://github.com/nousentllc/riemann-hypothesis/tree/07b4931e639c02abc2bac38062cfbfa359d773c6/research/uriel/experiments/fm06-dirichlet-grh/linux-bounded-results}{Linux branch and primary full-provider receipts} include the selected roots, runner configuration, stage measurements and exit statuses. The whole-volume and output-only compression runs ended during export. The \href{https://zenodo.org/records/24922454/files/The-Finite-Proof-and-the-Open-Premise-v6.zip?download=1}{archived reproducibility ZIP} preserves their complete job logs as \code{receipts/github-actions/47063703238-144105211585.log} and \code{receipts/github-actions/47086444963-144183678272.log}, respectively. Check the files against \code{SHA256SUMS}. Neither run reached a full-provider checker verdict. The linked historical run directories supply the machine-readable terminal measurements and compact input data for the figures. Public upstream dependency sources and binaries should be acquired by the revisions and hashes in the recording project's manifests.
\section*{Three ways to reproduce a result}
For the joint proof, start with the receipt and source reconstruction commands in \hyperref[app:short-provider-evidence]{Shorter-provider replay receipts}. Receipt inspection checks the archived record. Source reconstruction recovers the pinned toolchains, dependencies and patched consumer. A full fresh replay builds those sources, exports all three application roots, and runs both checkers on the resulting solution. The guide below also covers compact analyses and the historical large-proof experiments.

The historical main-paper ZIP and the present revision packet serve
different purposes. The latter contains the new manuscript and the
six-theorem records in \code{proof/}. The earlier publication and review
archives retain their original filenames and historical statements of
scope. References below to the main-paper ZIP identify the earlier
archive containing the exporter fixtures, the worked modulus-eight replay,
\code{PROOF-OBJECTS.csv} and the transition survey.

\paragraph{Inspect an existing receipt.} Follow the evidence link beside the claim and consult \code{EVIDENCE.csv} for its exact repository revision, path and digest. The ZIP contains the terminal conditional comparison, the diagnostic trace samples, the lifting calculations and the small target-omission fixture. Its sample and event projections reproduce the interval join and slope measurements in Section~\ref{sec:logged-provider}. The complete event stream is identified by digest. A standard workstation can read the receipts and run the compact controls.

\paragraph{Repeat a compact analysis.} From the extracted ZIP, use the commands in \code{README.md} to rebuild Table~\ref{tab:six-routing}, the cutoff examples and the two-stage memory fits. Compare the resulting counts and numeric fields with the archived JSON. The same guide gives the small two-checker control. These are laptop-scale operations. A report rebuild uses the supplied plots, editable TeX and LuaLaTeX.

\paragraph{Rebuild a large proof.} Select a named target from \code{PROOF-OBJECTS.csv}. Follow its pinned statement and dependency manifests and the checker configuration linked in the corresponding chapter. The stand-alone Iowa provider stream alone uses 61,614,167,571 bytes and its exporter reached 132.40 GiB RSS. Large proof files are identified by hash and distributed separately where available. The attached compact inputs reproduce designated analyses; they do not reconstruct these streams without the upstream inputs. Compare named roots, proof values, axiom closure and a terminal verdict on matching bytes.

\section*{Shorter-provider replay receipts}\label{app:short-provider-evidence}
The earlier shorter-provider evidence for Section~\ref{sec:short-provider}
is stored under \code{manuscript/evidence/shorter-provider-replay/}
in its original archive. The file \code{verified-joint.json}
registers the selected theorem and proof records, axiom closure, input digests,
checker verdicts, and resource measurements. The directory also contains the
Lean type and axiom readbacks, original checker logs, the export timing, and
\code{FM06-Short-GRH-Replay-v2.zip}, which provides source reconstruction and
replay commands. \code{SHA256SUMS} identifies the files in the paper's ZIP.

The export command requests three application roots. The inventory also locates the adapted premise and its provider theorem. Stock Lean replays the solution. Con-ron checks the solution and compares the challenge in one invocation. The reference function's declared type is the fourth comparison obligation. That obligation fixes its signature, while the solution supplies the executable body; it is not an independent specification of the exact-cutoff algorithm.

\section*{Replaying the six theorems}\label{app:six-replay}
The original application proof is a byte-for-byte prefix of the extended
solution. The arithmetic extension adds 284,611,759 decoded bytes.
The two compressed frames total 845,309,926 bytes. This experiment
replays saved proofs. It does not regenerate them from source.

\begin{measures}
\rowv{Lean release}{4.35.0, \code{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}}
\rowv{Solution SHA-256}{\code{8b818aba0c232bc8e984fe9676f2b096b27e7e8fd9baedb72d710e879acd2a9e}}
\rowv{Challenge SHA-256}{\code{6bce0c8dc20482114fe04c16b3e1ef0237b2b3246f526b670d06b36ba99a42d0}}
\rowv{Original con-ron comparison}{Six of six justified, 1,486.3 seconds, 4.51 GiB peak resident memory.}
\rowv{Stock Lean}{Accepted, 5,883.3 seconds, 10.02 GiB peak resident memory.}
\rowv{Repeat con-ron comparison}{Six of six justified, 1,202.0 seconds, 3.48 GiB peak resident memory.}
\end{measures}

An earlier stock process stopped with signal~9 after receiving the full
input. It issued no verdict. The signal alone does not establish the
cause. The completed replay read the decoded solution from a regular
file. Its exit status was zero, and the solution and challenge hashes
were unchanged. The fresh comparison used a separately restored copy of both files. The checker timings describe runs with different
tasks. They do not measure relative kernel speed.

The proof archive at commit
\code{a990010142cab7197aecee61ca593565527b2584} supplies
134 historical pieces, eight extension pieces and 15 pieces of the
challenge kit. Two further pieces hold the original receipt archive.
The instructions in \code{proof/README.md} describe restoration,
comparison and replay. The challenge source is
\code{proof/BodyPinnedChallenge.lean}. The dependency traces in
\code{proof/dependencies.json} follow expression references and
declaration bodies in the solution. They supplement the proof checks.
The two checkers share the same exported solution, so neither offers
a second derivation or an independent check of the exporter.

\section*{Cross-toolchain challenge comparison}\label{app:cross-toolchain-challenges}
The directory \code{manuscript/evidence/cross-toolchain-challenges/} in the reproducibility ZIP contains the Lean 4.36 Iowa and Lean 4.35 shorter-provider challenge exports, compressed separately. Their uncompressed SHA-256 digests are shown below. The same directory contains the two source wrappers, the byte-identical shared specification, manifests and toolchain files, the wrapper diff, \code{provenance.json}, the structural comparison \code{comparison.json}, and \code{declaration-diff.csv}. The CSV identifies all changed and unshared names and the differences in each relevant statement closure. Its companion \code{README.md} gives the exact reproduction commands.

\begin{measures}
\rowv{Iowa challenge SHA-256}{\code{9c3e8115a55d359b35ac28c2114c304ba840f585fedd55e5adc8395c417e636a}}
\rowv{Shorter-provider challenge SHA-256}{\code{4fe14cc9da59607621229282d98223793b7f8f322c3655f410025c2c751860b8}}
\rowv{Shared Bach type fingerprint}{\code{635a8472800fd5eef663f4d62e1a2b3e7b4a6b5a2b90543305a302465fe9be56}}
\rowv{Shared Miller type fingerprint}{\code{72e2404a18421240b8cb6c128dc8c179fb388240b5c6ce22708a3f68f407d346}}
\end{measures}

\chapter{Human--AI Collaboration and Author Responsibility}\phantomsection\label{app:author-roles}
Justin Candler conceived and directed FM-06 and co-designed and implemented
its experiments with Uriel. Their method combines AI-assisted mathematical
exploration, proof construction, and code generation with independent
checker implementations and reproducible computational controls.

Identified proof-bearing Lean declarations, axiom inventories, and two
checker implementations support the principal formal results. The systems
findings draw on recorded measurements and controls. Candler retains
responsibility for research direction, experimental design, interpretation,
contributor attribution, final claims, and release.

Candler supplied the research repository,\footnote{I thank Cinna Davis for drawing my attention to the repository that prompted this study.} supporting papers and additional context that informed the design and interpretation of the experiments. He brought the low-modulus certificate and subsequent technical reviews into the investigation. He selected the finite schedules and the questions to put to independent checkers.

Candler funded the Iowa virtual-machine experiments. He and Uriel worked together to set up the cloud account, configure the experiments and carry out the replays. When stock Lean began paging heavily, Candler chose to preserve the measurements and redirect the remaining machine time to the Bach and Miller proofs. He also set the spending limits and decided which findings and revisions to carry into the paper.

The work used Uriel, a project-level research harness developed through this collaboration and configured within OpenAI's ChatGPT environment. Uriel brings together project instructions, retained research materials, retrieval rules, and documented tool and verification workflows. For this study, OpenAI's models assisted through Codex with Lean proof development, certificate generation, export and checker runs, analysis of the recorded results, and manuscript drafting. The research session records identify \code{gpt-6-astra}, \code{gpt-6.2-astra} and \code{gpt-6.2-sol}. The working materials included pinned Lean sources, the original finite schedules, witness tables, exported declarations and checker logs.

The concluding synthesis and reader guides were revised under Justin Candler's direction. Codex compared the two base schedules with the archived Lean cutoff survey, cross-checked all changed-schedule decisions with SymPy, and reran the packaged exporter fixtures with both kernels. The public supplement records the inputs, commands and outcomes.

Anthropic's Claude supplied the low-range certificate in Chapter~\ref{ch:finite}. Its review prompted checks of three cutoff examples, installed Mac module hashes and chunk-zero fallbacks. We compared floors with saved Lean output and rational enclosures, hashed the files and counted moduli in the original survey. Google's Gemini suggested isolating resource contention in Iowa. The solo trials measured process memory and paging. For the later memory review the contributor identified Claude Opus 5.5 (\code{claude-opus-5-5}). We replayed its two-breakpoint fit, independently fitted the traces, varied the fitting interval and reconciled the peak with the stop receipt. Claude's subsequent review proposed the binary64 midpoint and paging analyses. We checked 3,935 cutoff levels with integer arithmetic, compared 7,854 inputs with saved Lean floors and recalculated paging from the recorded counters. Claude supplied the exporter fixture and an implementation of the previously reported two-cache remedy. Through Uriel we regenerated its twenty streams and isolated each cache change in six more runs (Section~\ref{sec:exporter-fidelity}). Claude also developed the companion explicit-formula argument and reconstructed the generating-set records. Through Uriel we independently compared every finite threshold through ten million, checked the 23 printed values by Smith normal form, and enclosed the 36 middle-range inequalities with Arb. These are the checks reported in Section~\ref{sec:bach-followup}. Earlier Claude and Gemini reviews have no recorded model identifier.

Claude proposed recording the declaration active during the memory rise and reviewed the numerical relationships and presentation of the resulting companion study. Using Codex, we joined the event offsets to the resource samples, repeated the fit under different sampling intervals, and checked the two terminal conditional receipts against the preserved exports. The lifting examples were checked by finite enumeration with independent quadratic-character tests. These comparisons and their inputs are identified in the reproduction appendix.

Gemini identified parallel Lean developments. ChatGPT and Codex checked
their pinned witness statements, cutoff definitions, and reported replay
scope. The review record identifies Gemini by service only.

At Candler's request, DeepSeek conducted several rounds of adversarial manuscript review (red teaming). It questioned whether the reported block counts followed from the stated schedule and whether the abstract distinguished a mathematical inference from a verdict on a single proof file. Through Codex we recomputed the block counts from the pinned recurrence and checked the archived axiom lists for each theorem. The revised schedule table gives both the precision and width parameters. The earlier revision distinguished the modular mathematical inference from
the absence of a kernel verdict on the historical linked candidate. The
present abstract leads with the subsequently completed integrated proof in
Section~\ref{sec:short-provider}, while preserving the earlier review and
resource-limited replay as part of the experimental record. The review record identifies DeepSeek by service name only.

Candler commissioned the full-range record sweep. Through Uriel, Codex
scaled Claude's earlier sweep, verified gap-free coverage and replayed
the upper tail with Smith normal form. The block digests and
pointwise checks are identified in Section~\ref{sec:bach-followup}.

Candler directed the shorter-provider investigation, consolidated release,
and comparison figure. Through Uriel, Codex backported the consumer,
rebuilt both pinned source trees, and ran stock Lean and verified con-ron
on the combined export. Section~\ref{sec:short-provider} links the inputs and
verdicts. Tables~\ref{tab:six-routing}, \ref{tab:odd-cutoff} and
\ref{tab:installed-modules} identify the fallback, cutoff, and module records.

At Candler's request, ChatGPT drafted the conclusion and suggested edits to
the theorem names, sharp-coefficient claim, and cutoff guarantee. Codex
checked the edits against the pinned records and rebuilt the paper.
The review record gives ChatGPT's service name.
\paragraph{Version 9 preparation.}
At Candler's direction, Uriel used OpenAI's ChatGPT and Codex tools to
integrate the accepted continuation records, compare the stated
quantifiers and outstanding premises with the pinned source receipts,
check citation and evidence links, and prepare the manuscript and compact
reproduction archive. Separate AI-assisted review and an exact
CRT/Smith-form computation checked the 24 displayed record endpoints.
The version-9 build and audit receipts describe that earlier edition.
These preparation checks do not constitute a new full-domain computation,
an independent ten-million proof replay, or an external referee endorsement.
The historical contributions described above remain attributed to their
original contributors.

\paragraph{Version 10.}
At Candler's direction, Uriel generated the exponent certificates,
adapted the lifting proof, ran the Lean checks and comparison controls,
designed and measured the timing pilot, and prepared this revision.
ChatGPT and Codex also assisted in assembling the extended export,
tracing its theorem dependencies and recording the checker outcomes.
No additional human verification or external review is implied.
\end{document}